\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{yhmath}
\usepackage{mathtools}
\usepackage{enumerate}
\usepackage{amsfonts}
\usepackage{eucal}
\usepackage{tikz-cd}
\usepackage[all]{xy}
\CompileMatrices
\usepackage{hyperref}
\definecolor{webgreen}{rgb}{0,.5,0}
\definecolor{webbrown}{rgb}{.6,0,0}
\definecolor{ocre}{RGB}{52,177,201}
	\definecolor{royalblue(web)}{rgb}{0.25, 0.41, 0.88}
\hypersetup{
 colorlinks=true,linktocpage=true,pdfstartpage=1,
 pdfstartview={FitV null},breaklinks=true,pdfpagemode=UseNone,
 pageanchor=true,pdfpagemode=UseOutlines,
 plainpages=false,bookmarksnumbered,
 bookmarksopen=true,bookmarksopenlevel=1,
 hypertexnames=true,pdfhighlight=/O,
 urlcolor=webbrown,linkcolor=royalblue(web),
 citecolor=webgreen,
 hyperfootnotes=false,pdfpagelabels,
 pdfcreator={pdfLaTeX},
 pdfproducer={LaTeXwithArsClassica}
 }
\usepackage{enumitem}
\usepackage[normalem]{ulem}
\usepackage{slashed}
\usepackage{scalerel}
\usepackage{galois}
\usepackage{esvect}
\usepackage{imakeidx,etoolbox}
\usepackage[usestackEOL]{stackengine}
\makeindex[title=Index,columns=2]

\newcommand{\defoperator}[1]{\expandafter\def\csname#1\endcsname{\operatorname{#1}}}
\newcommand{\deffrak}[1]{\expandafter\def\csname#1\endcsname{\mathfrak{#1}}}
\newcommand{\defbb}[1]{\expandafter\def\csname#1#1\endcsname{\mathbb{#1}}}
\newcommand{\dbar}{\bar{\partial}}

\newcommand{\sO}{{\mathcal O}}

\defbb{Z}
\defbb{R}
\defbb{C}
\defbb{H}
\defbb{V}
\deffrak{g}
\deffrak{t}
\defoperator{Im}
\defoperator{Re}
\defoperator{Id}
\defoperator{id}
\defoperator{End}
\defoperator{Hom}
\defoperator{Aut}
\defoperator{Iso}
\defoperator{Diff}
\defoperator{ad}
\defoperator{pr}
\defoperator{Ad}
\defoperator{At}
\defoperator{rank}
\defoperator{ker}
\defoperator{coker}
\defoperator{im}
\defoperator{tr}
\defoperator{Str}
\defoperator{ind}
\defoperator{diag}
\defoperator{ord}
\defoperator{Spec}
\defoperator{Proj}
\defoperator{Ext}
\defoperator{Gal}
\defoperator{Jac}
\defoperator{Gr}
\defoperator{Ric}
\defoperator{Isom}
\defoperator{DF}

\defoperator{GL}
\defoperator{SL}
\defoperator{PSL}
\defoperator{U}
\defoperator{SU}
\defoperator{PSU}
\defoperator{SO}
\defoperator{Spin}
\defoperator{grad}
\defoperator{Alb}
\defoperator{Stab}

\makeatletter
\newcommand*\rel@kern[1]{\kern#1\dimexpr\macc@kerna}
\newcommand*\widebar[1]{%
  \begingroup
  \def\mathaccent##1##2{%
    \rel@kern{0.8}%
    \overline{\rel@kern{-0.8}\macc@nucleus\rel@kern{0.2}}%
    \rel@kern{-0.2}%
  }%
  \macc@depth\@ne
  \let\math@bgroup\@empty \let\math@egroup\macc@set@skewchar
  \mathsurround\z@ \frozen@everymath{\mathgroup\macc@group\relax}%
  \macc@set@skewchar\relax
  \let\mathaccentV\macc@nested@a
  \macc@nested@a\relax111{#1}%
  \endgroup
}
\makeatother

\newcommand{\I}{\mathrm{i}}
\newcommand{\E}{\mathrm{e}}

\DeclareFontFamily{OT1}{rsfs}{}
\DeclareFontShape{OT1}{rsfs}{n}{it}{<-> rsfs10}{}
\DeclareMathAlphabet{\mathscr}{OT1}{rsfs}{n}{it}
\renewcommand*{\setminus}{-}
\DeclareEmphSequence{\bfseries}

\makeatletter
\newcommand*{\Rom}[1]{\expandafter\@slowromancap\romannumeral #1@}
\makeatother

\theoremstyle{plain}
  \newtheorem{theorem}{Theorem}
  \numberwithin{theorem}{section}
	
  \newtheorem{proposition}[theorem]{Proposition}
  \newtheorem{lemma}[theorem]{Lemma}
  \newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

  \newtheorem{definition}[theorem]{Definition}

  \newtheorem{example}[theorem]{Example}
  \newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

{
  \begin{enumerate}[label=(#1*),leftmargin=1.7\parindent]
}%
{
  \end{enumerate}
}

\newcommand{\D}{\mathrm{d}}

\newcommand{\calH}{\mathcal{H}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}
\usepackage{graphicx}

\newcommand{\sP}{{\mathcal P}}
\newcommand{\FF}{{\mathcal F}}
\newcommand{\GG}{{\mathcal G}}
\newcommand{\bc}{\boldsymbol c}
\newcommand{\bm}{\boldsymbol m}
\newcommand{\bl}{\boldsymbol\lambda}
\newcommand{\ba}{\boldsymbol a}
\newcommand{\be}{\boldsymbol\epsilon}
\newcommand{\bt}{\boldsymbol t}
\newcommand{\Dth}{D''_\theta}
\newcommand{\La}{\Lambda_\omega}
\newcommand{\op}{\mathrm{op}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\pdeg}{\operatorname{pardeg}_\omega}
\newcommand{\pch}{\operatorname{parch}}
\newcommand{\vol}{\operatorname{Vol}_\omega(X)}
\newcommand{\met}{\mathsf d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ddc}{\D\D^{\mathrm c}}
\newcommand{\Irr}{\mathcal I}
\newcommand{\act}{\mathfrak a}
\defoperator{ch}

\title[Hermitian--Yang--Mills metrics for semi-good filtered Higgs sheaves]{Hermitian--Yang--Mills metrics for semi-good filtered Higgs sheaves over quasi-compact complex manifolds}
\date{}
\author{Nianzi Li}
\email{lnz@mail.tsinghua.edu.cn}
\address{Yau Mathematical Sciences Center, Tsinghua University, Beijing 100084, China}

\author{Mao Sheng}
\email{msheng@tsinghua.edu.cn}
\address{Yau Mathematical Sciences Center, Tsinghua University, Beijing 100084, China \& Yanqi
Lake Beijing Institute of Mathematical Sciences and Applications, Beijing, 101408, China}
\begin{document}
\begin{abstract}
Let $X$ be a compact complex manifold endowed with a Gauduchon metric and let $D$ be a simple normal crossing divisor on $X$. We introduce semi-good filtered reflexive Higgs sheaves on $(X,D)$ as a natural generalization of good filtered reflexive Higgs sheaves. For such a sheaf we construct a model metric at the prescribed real weights. We estimate the Chern curvature and the Higgs commutator separately against functions in $W^{1,2}(X)$. Using this metric we prove that polystability is equivalent to the existence of an adapted Hermitian--Yang--Mills metric with the prescribed Einstein constant. Semistability is equivalent to the existence of adapted approximate solutions with uniformly small error. We allow singularities of the sheaf both on and off $D$. We show that every adapted solution with the prescribed Einstein constant is locally admissible away from $D$ and that the curvature of its Hitchin--Simpson connection is globally square-integrable. If the Gauduchon metric is also astheno-K\"ahler, we further obtain a parabolic Bogomolov--Gieseker inequality. We also show how the exterior derivatives of the joint eigenforms of the Higgs field enter the criterion for the existence of an adapted pluriharmonic metric.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
By a theorem of Simpson \cite[Th.~1(2)]{Si1}, a Higgs bundle on a compact K\"ahler manifold admits a Hermitian--Yang--Mills metric if and only if it is polystable. Suppose in addition that its degree vanishes and that, in dimension at least two, the pairing of the second component of its Chern character with the complementary power of the K\"ahler class vanishes. The Hitchin--Simpson connection of any such metric is then flat. On the complement of a divisor, additional data are needed. Our criteria for existence and flatness require us to prescribe the behavior of the metric along the divisor. Throughout this paper, by a \emph{quasi-compact complex manifold} we mean the complement $X^\circ=X\setminus D$ of a simple normal crossings divisor in a compact complex manifold denoted by $X$. We fix this compactification, on which the filtrations and degrees depend.

For a smooth projective variety with a simple normal crossings divisor, Mochizuki established a correspondence between good wild harmonic bundles and polystable good filtered Higgs bundles with vanishing parabolic characteristic numbers. For the direction that assigns to a good wild harmonic bundle a polystable filtered object with vanishing characteristic numbers, see \cite[Props.~13.6.1 and 13.6.4]{Mochizuki2011}. For good filtered flat bundles, Mochizuki proved existence in the stable case and the corresponding equivalence in the polystable case in \cite[Th.~16.1.1 and Cor.~16.1.3]{Mochizuki2011}. His later results \cite[Th.~2.23, Cor.~2.24]{Mochizuki2021good} concern filtered $\lambda$-flat bundles for arbitrary $\lambda$. Taking $\lambda=0$ recovers the Higgs bundle case. Here the polarization is given by an ample line bundle. See also \cite[Th.~4.1]{Mochizuki2021good} for the existence theorem on curves and \cite[Cond.~5.1, Th.~5.7]{Mochizuki2021good} for a Hermitian--Einstein metric on a projective surface with respect to an auxiliary form $\omega_\epsilon$. For the surface result Mochizuki imposes further conditions on the weights and the residues and prescribes the determinant separately from the trace-free equation.

For a connected complex reductive group $G$, Huang and Sun \cite[pp.~3 and 6, Ths.~3.11 and 3.14]{HuangSun2023Meromorphic} studied the degree-zero correspondence on curves under the assumption that the irregular types are very good. Ono \cite[Th.~4.1]{Ono2024v2} established the projective wild correspondence in the presence of a compatible symplectic form.

We ask whether polystability alone suffices for the existence of an adapted Hermitian--Yang--Mills metric for a given Gauduchon metric on a compact complex manifold. We first seek an initial metric at the prescribed weights for which one can control both the Chern curvature and the commutator of the Higgs field with its adjoint. For a reflexive Higgs sheaf we must also control the Chern curvature near the singularities of the sheaf, even when $D=\varnothing$, as in the work of Bando and Siu. For Higgs sheaves on compact K\"ahler manifolds, see Biswas and Schumacher \cite[Conds.~A1--A2, Def.~2.5 and Th.~3.1]{BiswasSchumacher09} and Li, Zhang and Zhang \cite[p.~2, Ths.~1.1--1.2 and \S5]{LiZhangZhang2017}.

For the zero Higgs field on a compact K\"ahler pair, Jiang and Li \cite[Def.~1.1 and Th.~6.14]{JiangLi2026} proved a correspondence for saturated reflexive parabolic sheaves, allowing interior singularities and expressing the compatibility of a metric with the parabolic structure in terms of curvature currents. On a connected compact K\"ahler pair of dimension at least two, Jiang and Li prove the parabolic Bogomolov--Gieseker inequality for stable regular parabolic Higgs sheaves in \cite[Th.~A]{JiangLi2026v2}. Under the same assumptions on $(X,\omega,D)$, \cite[Th.~B]{JiangLi2026v2} gives an adapted pluriharmonic metric on a polystable regular parabolic Higgs sheaf if the parabolic degree and the integrated second parabolic Chern character vanish on each stable direct summand. Their use of scalar barriers and weighted curvature integrals motivates several arguments below.

Gauduchon \cite[Th.~2]{Gauduchon1985} proved that every compact complex manifold of dimension at least two admits a Gauduchon metric in each Hermitian conformal class. On a compact Gauduchon manifold, Jacob \cite[Th.~1]{Jacob2015} characterizes stability of an indecomposable twisted Higgs pair by subsequential convergence of the metric flow to a Hermitian--Einstein metric. Nie and Zhang \cite[Th.~1.1]{NieZhang2018} characterized semistability of Higgs bundles in terms of approximate Hermitian--Einstein metrics. For a stable reflexive sheaf with zero Higgs field, Chen and Zhang \cite[Th.~1.3 and Rem.~1.4]{ChenZhang2025} constructed a solution on the open set where the sheaf is locally free and pointed out the difficulties in proving its admissibility. Pan \cite[Th.~C]{Pan2025} obtained a related result on normal complex spaces. The question of whether a stable reflexive Higgs sheaf admits an admissible solution was explicitly raised in \cite[Question~4.1]{ShenZhang2025}.

In the parabolic case with zero Higgs field, Li and Tian \cite[Ths.~1.1--1.2]{LiTian2025} studied vector bundles on Gauduchon surfaces with a simple normal crossings divisor and treated the case of arbitrary dimension when the divisor is smooth. Their paper on compactification \cite{LiTian2026} treats the rank-two case on a surface when the divisor is smooth and connected. The compatibility condition in \cite[Def.~2.11]{LiTian2025} has three requirements. The metric and the reference metric $H_{\rm par}$ must be mutually bounded, $\dbar(H_{\rm par}^{-1}H)$ must be square-integrable, and the contraction of the Chern curvature must be integrable. In this paper, we prescribe a growth condition on local holomorphic sections for each weight. The metric may still contain logarithmic factors. This approach also applies at points where the sheaf is singular or the flags do not split simultaneously.

\subsection{Semi-good filtered Higgs sheaves}
Let $(X,\omega)$ be a compact connected complex manifold of dimension $n\geq1$ equipped with a \emph{Gauduchon metric}, that is, a Hermitian metric satisfying $\partial\dbar\omega^{n-1}=0$. Fix a reduced simple normal crossings divisor $D=\bigcup_{i=1}^mD_i$ on $X$ with smooth irreducible components (we allow $D=\varnothing$). Suppose $E$ is a reflexive coherent sheaf of rank $r>0$, and write $\calV=E(*D)$ for the sheaf of meromorphic sections of $E$ with possible poles along $D$. A \emph{lattice} in $\calV$ is a coherent $\sO_X$-submodule $L$ with $L(*D)=\calV$. It says which sections over $X^\circ$ are allowed along the boundary.

A \emph{filtered sheaf} $E_*$ consists of $E$ together with a saturated parabolic flag along each component $D_i$. We use Simpson's decreasing convention \cite[p.~908]{simpson1988construct}, \cite[pp.~716--717 and 735--736]{simpson90harmonic}. Each flag is a decreasing, left-continuous family of lattices $F_i^aE$, indexed by $a\in\RR$, with $F_i^0E=E$ and $F_i^{a+1}E=(F_i^aE)(-D_i)$. Its finitely many jumps in $[0,1)$ are the \emph{weights} along $D_i$, each counted with the rank of its graded quotient. The flag is \emph{saturated} if $E/F_i^aE$ is torsion-free on $D_i$ for all $0\leq a\leq1$. Writing $\bc=\ba+\bm$ with $0\leq a_i<1$ and $\bm\in\ZZ^m$, we put
\[
E^{\bc}=\Bigl(\bigcap_iF_i^{a_i}E\Bigr)\Bigl(-\sum_im_iD_i\Bigr).
\]
For $D=\varnothing$, this is just $E$. In Mochizuki's increasing indexing it reads $E^{\bc}=\sP_{-\bc}\calV$. We also set
\[
\Sigma=\operatorname{Sing}E,\qquad X^\circ=X\setminus D,\qquad U=X^\circ\setminus\Sigma,\qquad\D V_\omega=\omega^n/n!,\quad V=\int_X\D V_\omega.
\]
\begingroup\emergencystretch=2em
The singular locus $\Sigma$ has codimension at least three in $X$, since $E$ is reflexive (see \cite[Prop.~A.3(2)]{LiTian2025}). In \cite[Def.~2.1(1)]{JiangLi2026v2}, the sheaf is assumed to be locally free on all of $X^\circ$. Here we allow $\Sigma$ to meet both $D$ and $X^\circ$.
\par\endgroup

Choose local coordinates such that $D_i=\{z_i=0\}$ for $1\le i\le\ell$. Let $e_1,\ldots,e_r$ be a holomorphic frame of $E$. We call it a \emph{splitting frame} if there are weights $a_{ij}\in[0,1)$ such that
\[
E^{\bc}=\bigoplus_{j=1}^r\sO\,\prod_{i=1}^{\ell} z_i^{\lceil c_i-a_{ij}\rceil}e_j
\quad\text{for every }\bc\in\RR^\ell.
\]
Thus a single frame simultaneously splits the flags along all components $D_i$ passing through the point in question. We say that $E_*$ is a \emph{filtered bundle} if every point of $X$ has a neighborhood on which a splitting frame exists.

A \emph{meromorphic Higgs field} on $E$ is an $\sO_X(*D)$-linear map $\theta:\calV\to\calV\otimes\Omega_X^1$ satisfying $\theta\wedge\theta=0$. We say that $\theta$ is \emph{logarithmic} if all its coefficients in the coframe consisting of the $\D z_i/z_i$ ($i\le\ell$) and the $\D z_p$ ($p>\ell$) preserve every lattice $E^{\bc}$.

A \emph{semi-good filtered Higgs sheaf} $(E_*,\theta)$ may have higher-order poles. Locally, we pass to the cover $\rho$ given by $z_i=w_i^e$ ($i\le\ell$) and $z_p=w_p$ ($p>\ell$). At a general point of $D_i$, we replace the frame vector $v$ of weight $a$ by $w_i^{-\lfloor ea\rfloor}\rho^*v$ and assign it weight $ea-\lfloor ea\rfloor$. Reflexive extension then determines the \emph{normalized pullback}. We require this normalized pullback to admit a formal direct sum decomposition compatible with every lattice. On each summand we have $\rho^*\theta=\D\act\,I+R_\act$, where $\act$ is a meromorphic function and $R_\act$ is logarithmic, with coefficients preserving the given summand in every lattice. The class of $\act$ modulo holomorphic functions is called the \emph{irregular value} of this summand. For the precise conditions, see Definition \ref{def:semigood}.

Mochizuki's goodness condition further requires that every nonzero irregular value and every nonzero difference of two irregular values admit a representative of the form $w^{-\bm}u$, where $\bm\in\ZZ_{\ge0}^\ell$ and $u$ is a holomorphic unit. The vectors $\bm$ associated with these differences must form a totally ordered set under the componentwise partial order. We drop both requirements. For example, we allow the irregular values $0$ and $w_2/w_1$ at the origin, in which case the leading coefficient of their difference along $w_1=0$ vanishes at the origin. Semi-good filtered Higgs sheaves include the regular parabolic Higgs sheaves of \cite[Def.~2.1]{JiangLi2026v2} and the good filtered Higgs bundles of \cite[\S2.4]{Mochizuki2021good}.

Let $H$ be a smooth Hermitian metric on $E|_U$. Denote its Chern curvature by $F_H$ and write $\theta^{\dagger_H}$ for the adjoint of $\theta$. This adjoint is a form of type $(0,1)$. Set
\[
\Psi_H=F_H+[\theta,\theta^{\dagger_H}],\qquad B_H=\partial_H\theta,\qquad\calK_H=\I\La\Psi_H.
\]
Here $\partial_H$ denotes the exterior covariant derivative of type $(1,0)$, and the brackets denote the graded commutator. Let $b_i$ be the sum of the weights in $[0,1)$ at a general point of $D_i$, counted with multiplicity. For $E_*$, we define the \emph{parabolic first Chern class} and the \emph{parabolic degree} by
\[
\alpha=\pch_1(E_*)=c_1(\det E)+\sum_i b_i[D_i],\qquad d=\pdeg(E_*)=\int_X\alpha\wedge\frac{\omega^{n-1}}{(n-1)!}.
\]
Here $\det E=(\bigwedge^rE)^{**}$ and $[D_i]=c_1(\sO(D_i))$, and all Chern classes are taken in Bott--Chern cohomology. The Gauduchon condition ensures that $d$ is independent of the choice of representative of $\alpha$. We use the same form $\omega$ to define the \emph{slope} $\mu_\omega(E_*)=d/r$ and to contract the curvature, the former operation taking place on $X$ and the latter on $U$. We say that the pair $(E_*,\theta)$ is \emph{stable} if the inequality $\mu_\omega(\FF_*)<\mu_\omega(E_*)$ holds for every coherent subsheaf invariant under $\theta$, say $\FF$, of rank strictly between $0$ and $r$ and such that $E/\FF$ is torsion-free. We equip $\FF$ with the filtration induced by intersection. Allowing equality gives the definition of \emph{semistability}. We say that $(E_*,\theta)$ is \emph{polystable} if it is a direct sum of stable filtered Higgs sheaves of the same slope.

We say that the metric $H$ is \emph{adapted} to $E_*$ if, in every coordinate neighborhood where $D=\{z_1\cdots z_\ell=0\}$ and for every $\bc\in\RR^\ell$, the holomorphic sections defined away from $D\cup\Sigma$ whose norm is $O(\prod_i|z_i|^{c_i-\sigma})$ for every $\sigma>0$ are precisely the sections of $E^{\bc}$. Near points of $\Sigma\cap X^\circ$, the product above is empty, so we require only that the norm be locally bounded. We say that $H$ is \emph{locally admissible} on $X^\circ$ if
\[
\int_{A\setminus\Sigma}|F_H|_{H,\omega}^2\,\D V_\omega<\infty,\qquad
\sup_{A\setminus\Sigma}|\La F_H|_H<\infty
\quad\text{for each }A\Subset X^\circ.
\]
When $D=\varnothing$, this recovers the notion of admissibility due to Bando and Siu.

For a splitting frame $(e_j)$ with weights $a_{ij}$, set
\[
\met(e_j,e_k)=\delta_{jk}\prod_{i=1}^{\ell}|z_i|^{2a_{ij}},\qquad\tau_i=1-\log|z_i|^2,\qquad W=\prod_{i=1}^{\ell}\tau_i.
\]
We take $|z_i|<1$, and all local estimates are understood to hold on a smaller, relatively compact coordinate neighborhood.

\subsection{A model metric at the prescribed weights}
On surfaces, Mochizuki constructed an initial metric under a condition on the weights and the assumption that the graded residues are semisimple \cite[Cond.~5.1 and Prop.~5.6]{Mochizuki2021good}. In the proof of the wild correspondence on surfaces, one passes to arbitrary weights by perturbing the filtration \cite[\S\S3.7.2 and 7.2]{Mochizuki2021good}. On curves, a direct construction of an initial metric for the given filtration is already known \cite[Lem.~4.2]{Mochizuki2021good}. In the logarithmic case, Jiang and Li used powers of logarithms to obtain estimates that remain uniform as the weights of the refined filtration approach one another. For each stable summand, away from a certain analytic subset of codimension at least three, both the limiting comparison metric and the limit of a subsequence of normalized Hermitian--Einstein metrics recover the original growth lattices \cite[Lem.~7.2, Prop.~7.3 and Cor.~7.13, Eq.~(7.51)]{JiangLi2026v2}.

In this paper, we fix the parabolic weights and $\omega$. To specify the estimates we need for the \emph{model metric} $K$, take a smoothly bounded domain $U_j\Subset U$. On $U_j$ we solve the Dirichlet problem
\[
\calK_H+\epsilon b s=\lambda_EI,\qquad s=\log(K^{-1}H),\qquad H|_{\partial U_j}=K,\qquad\lambda_E=\frac{2\pi d}{rV},
\]
where $\epsilon>0$ is a parameter and $b$ is a smooth function on $U$ satisfying $0<b\le1$. Consider the path $J_t=K\E^{ts}$ and write $\Dth s=\dbar s+[\theta,s]$. Taking the inner product of the variation of $\calK_{J_t}$ with $s$, then integrating and using the Gauduchon condition, we obtain
\begin{equation}\label{eq:intro-path}
\int_{U_j}\!\int_0^1|\Dth s|_{J_t,\omega}^2\D t\,\D V_\omega+\epsilon\int_{U_j} b|s|_K^2\D V_\omega
=-\int_{U_j}\tr\bigl((\calK_K-\lambda_EI)s\bigr)\D V_\omega.
\end{equation}
The extension by zero of $f=|s|_K$ belongs to $W^{1,2}(X)$ (since $s$ vanishes on $\partial U_j$). Diagonalizing $s$ at each point, we see that the diagonal entries of $\dbar s$ control $\dbar f$ and that their norm is independent of $t$. It follows that $\|\dbar f\|_{L^2(X)}^2\le\int_{U_j}\int_0^1|\Dth s|_{J_t,\omega}^2\D t\,\D V_\omega$. Combining $\|\dbar f\|_{L^2(X)}$ with the average of $f$ bounds $\|f\|_{W^{1,2}(X)}$ by the Poincar\'e inequality. One therefore seeks to estimate $\int_U f|\calK_K|_K\D V_\omega$ in terms of $\|f\|_{W^{1,2}(X)}$.

First, we fix the determinant. Equip each line bundle $\sO(D_i)$ with a smooth Hermitian metric, and let $\sigma_i$ be its canonical section. Select a smooth metric $k_0$ on $\det E$ such that
\[
k_E=k_0\prod_i|\sigma_i|^{2b_i},\qquad\I\La F_{k_E}=r\lambda_E\quad\text{on }U.
\]
Finding such a metric reduces to solving a scalar Poisson equation on $X$ whose right-hand side integrates to zero.

\begin{theorem}[Theorem \ref{thm:model}]\label{thm:intro-model}
For any semi-good filtered Higgs sheaf $(E_*,\theta)$ on $(X,D)$, one can find a smooth Hermitian metric $K$ on $E|_U$, normalized by $\det K=k_E$, such that every real-valued function $f\in W^{1,2}(X)$ satisfies
\begin{equation}\label{eq:intro-model-dual}
\int_U|f|\bigl(1+|F_K|_{K,\omega}+|[\theta,\theta^{\dagger_K}]|_{K,\omega}\bigr)\D V_\omega
\leq C\|f\|_{W^{1,2}(X)}.
\end{equation}
In addition, there exists a closed analytic subset $Z$ of codimension at least three satisfying $\Sigma\subseteq Z\subseteq D\cup\Sigma$ such that $E_*$ decomposes locally into filtered lines on $X\setminus Z$. In each splitting frame on $X\setminus Z$ we have
\[
C^{-1}W^{-A}\met\leq K\leq CW^A\met.
\]
In particular, $K$ is adapted on $X\setminus Z$. For a filtered bundle we may take $Z=\varnothing$.
\end{theorem}

For the Dirichlet solution $H$ on $U_j$, \eqref{eq:intro-model-dual} applies to the zero extension of $|\log(K^{-1}H)|_K$ with $C$ independent of $j$. At points of $Z$ we use the Hermitian--Yang--Mills equation to recover the growth lattices of the solution.

\subsection{The DUY correspondence}
Taking the model metric as boundary data on the exhausting domains, we prove the existence part of the following Donaldson--Uhlenbeck--Yau (DUY) correspondence.

\begin{theorem}[Theorem \ref{thm:main} and Proposition \ref{prop:admissibility}]\label{thm:intro-main}
Let $(E_*,\theta)$ be a semi-good filtered Higgs sheaf. It is $\mu_\omega$-polystable if and only if a smooth adapted Hermitian metric $H$ exists on $E|_U$ solving
\begin{equation}\label{eq:intro-hym}
\I\La\bigl(F_H+[\theta,\theta^{\dagger_H}]\bigr)=\lambda_EI,\qquad\lambda_E=\frac{2\pi d}{rV}.
\end{equation}
Every such solution is automatically locally admissible on $X^\circ$, and $|\theta|_{H,\omega}$ remains locally bounded there even near $\Sigma$. In every splitting frame we have the two-sided estimate $C^{-1}W^{-A}\met\leq H\leq CW^A\met$. If the pair is stable, $H$ is unique up to multiplication by a positive constant.
\end{theorem}

For the converse, the precise value of $\lambda_E$ is essential. The direct sum of two line bundles of distinct degrees, both with zero Higgs field, may still admit a solution satisfying the growth conditions for a different value of the constant.

To treat semistable sheaves, we estimate the error in equation \eqref{eq:intro-hym} uniformly on all of $U$.

\begin{theorem}[Theorem \ref{thm:approx} and Proposition \ref{prop:admissibility}]\label{thm:intro-approx}
\emergencystretch=2em A semi-good filtered Higgs sheaf is $\mu_\omega$-semistable if and only if, for every $\delta>0$, there exists a smooth adapted metric $H$ on $E|_U$ satisfying
\[
\sup_U|\calK_H-\lambda_EI|_H<\delta.
\]
Moreover, these metrics can be constructed to be locally admissible on $X^\circ$ and to satisfy the normalization condition $\det H=k_E$.
\end{theorem}

The semi-good condition is preserved under tensor products, duals, symmetric powers, and nonzero exterior powers (Lemma \ref{lem:tensor}). For the tensor product, we add the weights, absorb the integer parts of the resulting weights into the lattice of index zero, and then take the reflexive extension. By Corollary \ref{cor:tensor}, the tensor product of two semi-good filtered Higgs sheaves of positive rank is semistable (respectively, polystable) if and only if both factors are semistable (respectively, polystable).

Even on a punctured curve, the Chern curvature $F_H$ of an adapted solution need not be square-integrable near $D$. Associated with the semi-good filtered Higgs sheaf $(E_*,\theta)$ is the \emph{Hitchin--Simpson connection} $\nabla_H+\theta+\theta^{\dagger_H}$, where $\nabla_H$ denotes the Chern connection. Its curvature has squared norm $|\Psi_H|^2+2|B_H|^2$. We bound that curvature integral by triangularizing the commuting coefficients of $\theta$ simultaneously at every point. The one-forms on the diagonal are the \emph{joint eigenforms} of $\theta$. On the complement $U'$ of a proper analytic subset of $U$ the distinct eigenforms are locally holomorphic sections $\eta_\nu$ of $T^*U'$ with locally constant multiplicities $m_\nu$. Put
\[
S_\omega(\theta)=\int_{U'}\sum_\nu m_\nu|\D\eta_\nu|_\omega^2\,\D V_\omega.
\]
The sum is independent of the ordering of the $\eta_\nu$. We prove that $S_\omega(\theta)<\infty$.

For $n\ge2$ set $\Omega=\omega^{n-2}/(n-2)!$. When $\omega$ is also \emph{astheno-K\"ahler}, i.e., $\partial\dbar\Omega=0$, we put $p=\int_X\pch_2(E_*)\wedge\Omega$. For $n=2$ we have $\Omega=1$. The Bott--Chern class $\pch_2(E_*)$ is determined by its restriction to $X\setminus Z$, with $Z$ as in Theorem \ref{thm:intro-model}. On $X\setminus Z$, $\pch_2(E_*)$ is the degree-four component of the weighted average of $\ch(E^{-\boldsymbol t})$ over $[0,1]^m$, with weight $\E^{-\sum_i t_i[D_i]}$.

\begin{theorem}[Theorem \ref{thm:energy}]\label{thm:intro-energy}
Suppose that $n\ge2$ and let $(E_*,\theta)$ be a semi-good filtered Higgs sheaf. For every adapted solution of \eqref{eq:intro-hym} the Hitchin--Simpson curvature is square integrable on $U$. The approximate solutions in Theorem \ref{thm:intro-approx} can also be chosen with square integrable Hitchin--Simpson curvature. If $\partial\dbar\Omega=0$, every adapted solution of \eqref{eq:intro-hym} satisfies
\[
\int_U\bigl(|\Psi_H|_{H,\omega}^2+2|B_H|_{H,\omega}^2\bigr)\D V_\omega\leq-8\pi^2p+\frac{4\pi^2d^2}{rV}+2S_\omega(\theta).
\]
\end{theorem}

The term $S_\omega(\theta)$ vanishes if $\D\Omega=0$, in particular on surfaces and on K\"ahler manifolds. If $D=\varnothing$, the weaker condition $\partial\dbar\Omega=0$ suffices. For $D\ne\varnothing$, $S_\omega(\theta)$ can be positive even for a logarithmic Higgs line bundle on an astheno-K\"ahler threefold. To obtain a numerical inequality we replace $\theta$ by $t\theta$ and use $S_\omega(t\theta)=t^2S_\omega(\theta)$ as $t\to 0^+$.

\begin{theorem}[Theorem \ref{thm:bg}]\label{thm:intro-bg}
Suppose that $n\ge2$ and $\partial\dbar\Omega=0$. For every $\mu_\omega$-semistable semi-good filtered Higgs sheaf, we have
\begin{equation}\label{eq:intro-bg}
\mathfrak D_\omega(E_*)=\frac{1}{2r}\int_X\alpha^2\wedge\Omega-p\geq0.
\end{equation}
If the sheaf is polystable and $H$ is an adapted solution of equation \eqref{eq:intro-hym}, then $\mathfrak D_\omega(E_*)=S_\omega(\theta)=0$ if and only if $\Psi_H$ is scalar and $B_H=0$. In this case, the filtration splits locally as a direct sum of filtered line bundles.
\end{theorem}

Theorem \ref{thm:intro-bg} generalizes the Bogomolov--Gieseker inequality of Jiang and Li \cite[Th.~A]{JiangLi2026v2}. Indeed, suppose that $\omega$ is a K\"ahler metric and that $(E_*,\theta)$ is a stable regular parabolic Higgs sheaf in the sense of \cite[Defs.~2.1 and 2.5]{JiangLi2026v2}. Since the logarithmic Higgs field preserves each flag, it also preserves the intersections of these flags and their integral translates. Thus the Higgs field is good with zero as its only irregular value. Both slopes coincide, because saturating the induced flags preserves their ranks at the generic points of every $D_i$. Mapped into de Rham cohomology, our first two parabolic Chern characters match the ones in \cite[Def.~2.4]{JiangLi2026v2}. Denote the parabolic discriminant by $\Delta_{\rm par}$. Then
\[
2r\mathfrak D_\omega(E_*)=\int_X\Delta_{\rm par}(E_*)\wedge\Omega,\qquad
\Delta_{\rm par}(E_*)=\alpha^2-2r\pch_2(E_*).
\]
From \eqref{eq:intro-bg}, it follows at once that $\int_X\Delta_{\rm par}(E_*)\wedge\Omega\ge0$. Notice that this covers semistability, irregular singularities with turning points, and reflexive sheaves that can be singular in $X\setminus D$. On $\omega$, we ask only that it be Gauduchon and astheno-K\"ahler.

Because $\pch_2=\tfrac12\alpha^2-\operatorname{par}c_2$, one can rewrite $\Delta_{\rm par}(E_*)$ as $2r\,\operatorname{par}c_2-(r-1)\alpha^2$. Approximate solutions let us establish \eqref{eq:intro-bg} directly for semistable sheaves.

Specializing to $D=\varnothing$, Theorems \ref{thm:intro-main}, \ref{thm:intro-approx}, and \ref{thm:intro-bg} resolve Questions 4.1 and 4.2 of \cite{ShenZhang2025} affirmatively for reflexive Higgs sheaves. For logarithmic Higgs fields, Theorem \ref{thm:intro-approx} likewise supplies approximate solutions for the semistable parabolic Higgs bundles appearing in \cite[Question~4.3]{ShenZhang2025}; these are taken with respect to the metric restricted from the compactification, and sections of each $E^{\bc}$ obey the prescribed growth.

We call a Hermitian metric $H$ \emph{pluriharmonic} if $\Psi_H=0$ and $B_H=0$ (equivalently, $\nabla_H+\theta+\theta^{\dagger_H}$ is a flat connection).

\begin{corollary}[Corollary \ref{cor:flat}]\label{cor:intro-flat}
Suppose that $n=1$, or that $n\ge2$ and $\partial\dbar\Omega=0$. A semi-good filtered Higgs sheaf admits an adapted pluriharmonic metric if and only if it is polystable and $d=0$, with $p=S_\omega(\theta)=0$ when $n\ge2$. In this case it is a semi-good filtered Higgs bundle, $\alpha=0$ in Bott--Chern cohomology, and every adapted solution of \eqref{eq:intro-hym} is pluriharmonic.
\end{corollary}

Thus an adapted pluriharmonic metric gives a wild harmonic bundle on $X^\circ$. It is good on $(X,D)$ if we start with a good filtered Higgs sheaf. In general it becomes good after a modification by \cite[Th.~2.19]{Mochizuki2021good}. For a K\"ahler metric, the pairings defining $d$ and, when $n\ge2$, $p$ are the usual cohomological pairings. In particular, for a polarization on a smooth projective variety, Corollary \ref{cor:intro-flat} recovers the existence criteria of \cite[Th.~1.4]{Mochizuki2006} and \cite[Prop.~2.22, Th.~2.23 and Cor.~2.24]{Mochizuki2021good} for tame harmonic bundles and good wild harmonic bundles.

\subsection{Outline of the proof}
We first examine the construction used in the proof of Theorem \ref{thm:intro-model}. On the summand corresponding to $\act$, subtracting $\D\act\,I$ does not change the commutator of $\rho^*\theta$ with its adjoint. To estimate $[\theta,\theta^{\dagger_K}]$ on the entire bundle, however, we still need to control the relative position of the summands with respect to the metric $K$. Initially, the decomposition is only formal and may exist only after passage to a ramified cover. To separate two distinct irregular values, we choose a component along which their difference has a pole. Comparing orders along this component shows that every endomorphism commuting with the Higgs field preserves the formal summands. We use this observation to recover their projections analytically.

We therefore resolve the filtered lattices while keeping the irregular decompositions over local ramified coverings. Call the modification $\pi:Y\to X$, and define $\theta_Y=\pi^*\theta$. The exceptional divisors lying over $\Sigma\cap X^\circ$ are included in the reduced boundary. Work now on a logarithmic block, and denote by $A_i$ the coefficient of $\D w_i/w_i$. Fix a small circle about each distinct eigenvalue $\lambda$ of the residue along $w_i=0$; for a given $i$, these circles are pairwise disjoint. Let $P_{i,\lambda}$ be the \emph{Riesz projection} of $A_i$ onto the generalized eigenspaces for the eigenvalues inside the circle centered at $\lambda$. After shrinking the coordinate neighborhood sufficiently, the endomorphisms
\[
N_i=A_i-\sum_\lambda\lambda P_{i,\lambda}
\]
are holomorphic, commute with one another, and restrict on the respective components to the nilpotent parts of the residues. On the covering space, fix a splitting frame $u_j$ with weights $b_{ij}$. For each product $P=\prod_iP_{i,\lambda_i}$, introduce the generators
\[
\Bigl(\prod_{i=1}^{\ell}w_i^{-b_{ij}}(1-\log|w_i|^2)^{m_i}\Bigr)N_1^{m_1}\cdots N_\ell^{m_\ell}Pu_j,\qquad0\leq m_i<r.
\]
Here the real powers are defined using local branches. Multiplication by $N_i$ increases the $i$-th index by one and introduces the factor $(1-\log|w_i|^2)^{-1}$. When $m_i=r-1$, we use the fact that $w_i$ divides $N_i^r$. This treats all components of the divisor simultaneously, even at points where the Jordan type of a residue changes.

Now take smooth functions $\chi_\nu$ supported in respective coordinate neighborhoods of $Y$ and satisfying $\sum_\nu\chi_\nu^2=1$. In the coordinate neighborhood indexed by $\nu$, let $d_\nu$ be the degree of the cover and multiply each generator on each sheet by $\chi_\nu/\sqrt{d_\nu}$. Assembling these column vectors gives a local surjection $S$ from a trivial Hermitian bundle. This defines the \emph{quotient metric} $h$ by $|y|_h=\min_{Sz=y}|z|$. Note that $h$ is unchanged by permuting the sheets of the cover or changing the branches used for the real powers.

On the domain of $S$, the differentials of the irregular parts and the semisimple parts of the logarithmic residues act by scalars on pairwise orthogonal blocks. On passage to the quotient, the commutator is the compression of the original commutator plus a positive semidefinite term. Thus, for every tangent vector $v$, we obtain a lower bound for $[\theta_Y(v),\theta_Y(v)^{\dagger_h}]$ and, since its trace vanishes, an immediate upper bound as well. To obtain \eqref{eq:intro-model-dual}, it remains only to normalize the determinant and estimate the Chern curvature on $Y$.

Let $H_j$ be a solution on $U_j$ with parameter $\epsilon_j$, boundary value $K$, and determinant $k_E$. (If $U=X$, we solve the perturbed equation directly on $X$.) Write $f_j=|\log(K^{-1}H_j)|_K$, extend it by zero, and let $\ell_j$ denote its average over $X$. The local estimates allow us to choose $b$ so that $bf_j\leq C(1+\ell_j)$. Suppose that $\ell_j\to\infty$ along a subsequence. Combining \eqref{eq:intro-path} and \eqref{eq:intro-model-dual}, we necessarily have $f_j/\ell_j\to1$ in $W^{1,2}(X)$. Using the spectral projections of a weak limit of $\log(K^{-1}H_j)/\ell_j$, we obtain a saturated subsheaf invariant under $\theta$, denoted by $\FF$, such that $0<\rank\FF<r$ and $\mu_\omega(\FF_*)\ge\mu_\omega(E_*)$. This contradicts stability, so $\sup_j\ell_j<\infty$.

In the semistable case, equality is possible. Divide \eqref{eq:intro-path} by $\ell_j$ and consider the resulting identity along a subsequence such that $\ell_j\to\infty$. The differences obtained by subtracting the slopes of the resulting subsheaves from the slope of $E_*$ are all nonnegative. The perturbation term $\epsilon_j\ell_j\int_U b(f_j/\ell_j)^2\D V_\omega$ must therefore tend to zero. Since $\int_U b(f_j/\ell_j)^2\D V_\omega\to\int_U b\,\D V_\omega>0$, it follows that $\epsilon_j\ell_j\to0$ along every subsequence such that $\ell_j\to\infty$. Thus, once we fix $\epsilon_j=\epsilon>0$, the averages must remain bounded. When $\epsilon_j\to 0^+$, along any subsequence on which $\ell_j$ remains bounded, we also have $\epsilon_j\ell_j\to0$. We therefore exhaust $U$ with $\epsilon>0$ fixed and, once the exhaustion is complete, pass to the limit as $\epsilon\to 0^+$. For these approximate solutions, the estimate $bf_j\le C(1+\ell_j)$ implies $\sup_U|\calK_H-\lambda_EI|_H\to0$. We construct local morphisms directly from generators of the reflexive sheaves themselves, which allows us to recover the prescribed lattices.

In dimension $n\ge2$, the main difficulty in estimating the curvature integrals is that $\Omega$ need not be closed. We first verify on the modification that the form representing the second Chern character of the reference metric is absolutely integrable. As for the forms $\D\eta_\nu$, they extend over resolutions of the spectral spaces and contribute $S_\omega(\theta)$. Using a concave function of the exhaustion, we compare the reference metric with a Dirichlet solution on $X\setminus Z$. Concavity lets us control the terms with first derivatives of $\Omega$. To cross $Z$, we use $\operatorname{codim}_X Z\ge3$ and estimate the integral of the variation of the metric over tubular neighborhoods of $Z$. Together with the local bound on $|\theta|_{H,\omega}$ near interior singularities, this curvature bound gives local admissibility on $X^\circ$.

In the equality case we have to recover a filtered bundle on $X$ itself. After a local scalar normalization the metric is pluriharmonic. At a general point of each component of $D$ we can use Mochizuki's estimates for good wild harmonic bundles. Applying the maximum principle in the variables tangential to this component extends the estimates for the projections and the logarithmic remainders to the turning points. This yields a bound on the Chern curvature with respect to the product Poincar\'e metric, allowing us to apply the prolongation theorem for acceptable bundles.

\section{Filtered sheaves and scalar estimates}\label{sec:data}

Let $(X,\omega)$ be a compact connected complex manifold of dimension $n\geq1$, where $\omega$ is a \emph{Gauduchon metric}, that is, a Hermitian form satisfying $\partial\dbar\omega^{n-1}=0$. Fix a reduced simple normal crossings divisor $D=\bigcup_{i=1}^mD_i$, possibly empty, with smooth irreducible components. For a reflexive coherent sheaf $E$ of rank $r>0$, set
\[
X^\circ=X\setminus D,\qquad\Sigma=\operatorname{Sing}E,\qquad U=X^\circ\setminus\Sigma.
\]
The singular locus $\Sigma$ has codimension at least three in $X$ (by \cite[Prop.~A.3(2)]{LiTian2025}). Near any point, we renumber the components passing through it so that in local coordinates we have $D=\{z_1\cdots z_\ell=0\}$. In what follows, all local estimates are understood to hold on a smaller, relatively compact coordinate neighborhood with $|z_i|<1$ for $i\leq\ell$.

\subsection{Lattices, weights and simultaneous splitting}\label{sec:frames}
Let $j:U\hookrightarrow X$ denote the inclusion and $\sO_X(*D)$ the sheaf of meromorphic functions with poles allowed only along $D$. Set $\calV=E(*D)=E\otimes_{\sO_X}\sO_X(*D)$. A \emph{lattice} in $\calV$ is a coherent $\sO_X$-submodule $L\subset\calV$ such that $L(*D)=\calV$. Thus $L$ agrees with $E$ away from $D$ and specifies which meromorphic sections are allowed along $D$. For flags, we adopt the conventions of \cite[Def.~2.1(2)--(3), Eqs.~(2.1)--(2.2)]{JiangLi2026v2}.
\begin{definition}\label{def:sheaf}
By a \emph{filtered sheaf} $E_*$ on $(X,D)$ we mean a reflexive coherent sheaf $E$ together with, for each $D_i$, a decreasing, left-continuous family of lattices $F_i^aE\subset\calV$ ($a\in\RR$) having finitely many jumps per period and satisfying
\[
F_i^0E=E,\qquad F_i^{a+1}E=F_i^aE(-D_i).
\]
In addition, the flag on $E|_{D_i}$ must be \emph{saturated}, meaning that $E/F_i^aE$ is a torsion-free $\sO_{D_i}$-module whenever $0\leq a\leq1$. Put $F_i^{>a}E=\bigcup_{b>a}F_i^bE$. Those values $a\in[0,1)$ for which $\Gr_i^a E=F_i^aE/F_i^{>a}E$ has positive rank on $D_i$ are the \emph{weights} along $D_i$. Each such $a$ has multiplicity equal to the rank of $\Gr_i^aE$. Given $\bc=\ba+\bm$ with $0\leq a_i<1$ and $\bm\in\ZZ^m$, define
\[
E^{\bc}=\Bigl(\bigcap_iF_i^{a_i}E\Bigr)\Bigl(-\sum_im_iD_i\Bigr).
\]
The lattice $E^{\boldsymbol0}=E$ is termed the \emph{zero lattice}; when $D=\varnothing$, the sole lattice is $E$. Under the increasing convention, one writes $\sP_{\bt}\calV=E^{-\bt}$.
\end{definition}

By a \emph{filtered morphism} $T:E_{1,*}\to E_{2,*}$ we mean an $\sO_X(*D)$-linear map $E_1(*D)\to E_2(*D)$ with $T(E_1^{\bc})\subseteq E_2^{\bc}$ for all $\bc$. If $T:E_1\to E_2$ is a morphism, checking $T(F_i^aE_1)\subseteq F_i^aE_2$ for all $i$ and $0\leq a<1$ suffices. The map $T$ then preserves flag intersections, and tensoring with $\sO_X(-\sum_i m_iD_i)$ yields the inclusion for arbitrary $\bc$.

If an $\sO_X(*D)$-linear map $\theta:\calV\to\calV\otimes\Omega_X^1$ satisfies $\theta\wedge\theta=0$, we call it a \emph{meromorphic Higgs field} on $E$ and call $(E_*,\theta)$ a \emph{filtered Higgs sheaf}. If a filtered morphism $T$ also satisfies $\theta_2T=(T\otimes\Id)\theta_1$, we call it a \emph{filtered Higgs morphism}.

Each lattice $E^{\bc}$ is reflexive. Indeed, for $0\leq a\leq1$, saturation implies that $E/F_i^aE$ has depth at least one at every point of codimension at least two in $X$ where it is nonzero. Applying the depth lemma to the short exact sequence $0\to F_i^aE\to E\to E/F_i^aE\to0$, we see that the sheaf $F_i^aE$ has depth at least two at these points. Thus $F_i^aE$ is reflexive. Now consider a section of $\bigcap_i F_i^{a_i}E$ defined away from an analytic subset of codimension at least two. By reflexivity, it extends to a section of each $F_i^{a_i}E$, and these extensions agree in $E$. The intersection is therefore reflexive, as is its twist $E^{\bc}$. Moreover, as $\bc$ ranges over a bounded set, only finitely many distinct lattices occur.

Let $e_1,\ldots,e_r$ be a local holomorphic frame of $E$. We call it a \emph{splitting frame} of $E_*$ if there exist weights $a_{ij}\in[0,1)$ such that, for every $\bc$, we have
\begin{equation}\label{eq:lattice}
E^{\bc}=\bigoplus_{j=1}^r\sO\,\prod_{i=1}^\ell z_i^{\lceil c_i-a_{ij}\rceil}e_j.
\end{equation}

In other words, if $D_i$ contains the center of the coordinate neighborhood and $0\le a\le1$, the images of the frame vectors $e_j$ with $a_{ij}\geq a$ form a frame of $F_i^aE/E(-D_i)$. A single frame simultaneously splits all the flags. A filtered sheaf admitting a splitting frame near every point of $X$ is called a \emph{filtered bundle}.

Such a frame always exists near a general point of each $D_i$. To construct it, we remove the other components of $D$, the locus where $E$ is not locally free, and the loci where the graded quotients $\Gr_i^aE$ are not locally free on $D_i$. The remaining set is a dense open subset of $D_i$, since saturation ensures that these quotients are torsion-free. We can then choose a frame of $E|_{D_i}$ adapted to this flag of subbundles and lift it to $E$. After shrinking the coordinate neighborhood, the lifted sections form a holomorphic frame.

For a splitting frame $e=(e_j)$, set
\begin{equation}\label{eq:d}
\met(e_j,e_k)=\delta_{jk}\prod_{i=1}^{\ell}|z_i|^{2a_{ij}},\qquad\tau_i=1-\log|z_i|^2,\qquad W=\prod_{i=1}^{\ell}\tau_i.
\end{equation}
We keep using $\tau_i$ and $W$ on any divisor chart, even if $E_*$ has no splitting frame there (for $\ell=0$, the products in \eqref{eq:d} equal one).
Now let $T$ be a meromorphic map between two filtered bundles. In splitting frames $e=(e_j)$ and $e'=(e'_k)$ with weights $a_{ij}$ and $a'_{ik}$, respectively, write $Te_j=\sum_kT_{kj}e'_k$. Then $T$ is filtered if and only if each entry $T_{kj}$ is holomorphic and
\begin{equation}\label{eq:div}
z_i\mid T_{kj}\quad\text{whenever }a'_{ik}<a_{ij}.
\end{equation}
To check this, observe first that $T$ must send the zero lattice into the zero lattice. Reduce $Te_j=\sum_kT_{kj}e'_k$ modulo $z_i$: then $Te_j|_{D_i}$ belongs to the flag of weight $a_{ij}$ if and only if $T_{kj}|_{D_i}=0$ for all $k$ with $a'_{ik}<a_{ij}$. Because the $z_i$ are pairwise relatively prime, it follows that $\prod_{\{i:a'_{ik}<a_{ij}\}}z_i$ divides $T_{kj}$.

Suppose $\met_e$ and $\met_{e'}$ are the metrics in \eqref{eq:d} associated with two splitting frames of $E_*$. Let $T$ be the transition matrix of the identity from $e$ to $e'$. Rescale $e$ and $e'$ so that they become orthonormal with respect to $\met_e$ and $\met_{e'}$; in these frames, the $(k,j)$-entry has modulus $|T_{kj}|\prod_i|z_i|^{a'_{ik}-a_{ij}}$. Whenever an exponent $a'_{ik}-a_{ij}>-1$ is negative, \eqref{eq:div} supplies a factor of $z_i$ inside $T_{kj}$ that offsets it. On every smaller, relatively compact coordinate neighborhood, we have $\met_{e'}\le C\met_e$, and the reverse estimate $\met_e\le C\met_{e'}$ follows by applying \eqref{eq:div} to $T^{-1}$. Both estimates remain valid when we replace $z_i$ by $u_iz_i$, where $u_i$ is a holomorphic unit, since $|u_i|$ and $|u_i|^{-1}$ are locally bounded.

\subsubsection*{Comparison of the two index conventions}
Let us make precise the relation between this convention and the increasing filtration of \cite[Eq.~(2.2)]{Mochizuki2021good}. Near a general point of $D_i$, consider a frame vector $v$ of weight $b$ along $D_i$. In the lattice of index $t$, the module of coefficients of $v$ is $z_i^{-\lfloor t-b\rfloor}\sO_X$. Replacing $v$ by $z_i^kv$ changes the coefficient module to $z_i^{-\lfloor t-b\rfloor-k}\sO_X$, so that $z_i^kv$ has weight $b-k$. Take $k=\lceil b\rceil$ on each component. The weights $b_{ij}$ then all lie in $(-1,0]$, and the renormalized vectors form a frame of the lattice of index zero. Setting $a_{ij}=-b_{ij}$, we have
\[
-\lfloor-c_i-b_{ij}\rfloor=\lceil c_i-a_{ij}\rceil,
\]
whence $\sP_{-\bc}\calV=E^{\bc}$ in \eqref{eq:lattice}. Conversely, setting $b_{ij}=-a_{ij}$ recovers the increasing filtration. The condition that the filtration split locally as a direct sum of filtered line bundles as in \eqref{eq:lattice} is commonly called \emph{local abelianness}.

In the tame case, \cite[Def.~3.12 and \S3.2.1]{Mochizuki2006} requires the flags to be compatible and the graded quotients to be locally free. Applying \cite[Def.~4.37 and Cor.~4.48]{Mochizuki2007I} to these flags (with the trivial decomposition and the trivial group) gives a splitting frame of $E_*$. Note that $\theta$ need not preserve the summands $\sO e_j$ (see \eqref{eq:lattice}).

\begin{example}\label{ex:three}
Let $X=\mathbb P^3$. Take $D$ to be the union of three coordinate hyperplanes passing through a common point, and set $E=\sO_X^2$ and $\theta=0$. Along $D_1,D_2,D_3$, assign weight $1/2$ to the constant lines $\CC e_1$, $\CC e_2$, and $\CC(e_1+e_2)$, respectively, and weight zero to the corresponding quotients. Each flag separately is a flag of subbundles. At the common point of intersection, however, at most two of these three lines can be coordinate lines in a single basis. Thus, although each of the three flags is saturated, there is no simultaneous splitting of the form \eqref{eq:lattice}.
\end{example}

\subsection{Saturated subobjects and their degree}

A coherent subsheaf $\FF\subset E$ is said to be \emph{saturated} if the quotient $E/\FF$ is torsion-free. Fix a saturated subsheaf $\FF$ of rank $q>0$, and let $\be_i$ denote the $i$th standard basis vector, so that $F_i^aE=E^{a\be_i}$. Over a dense open subset of $D_i$, intersecting $\FF|_{D_i}$ with $F_i^aE/E(-D_i)$ for $0\leq a\leq1$ yields the induced flag on $\FF|_{D_i}$. Write $b_i(\FF)$ for the sum of its induced weights, counted with multiplicities; as a special case, $b_i(E)=\sum_{a\in[0,1)}a\,\rank\Gr_i^aE$.

Fix an integer $b$ large enough that $\theta(E)\subseteq E\otimes\Omega_X^1(bD)$. We say that $\FF$ is \emph{$\theta$-invariant} if $\theta(\FF)\subseteq\FF\otimes\Omega_X^1(bD)$. It suffices to check the inclusion on $U$, since the composite $\FF\xrightarrow{\theta}E\otimes\Omega_X^1(bD)\to(E/\FF)\otimes\Omega_X^1(bD)$ has torsion-free target.

Let $\det\FF=(\bigwedge^q\FF)^{**}$ be the determinant line bundle. We define the \emph{parabolic degree} and the \emph{parabolic slope} by
\begin{equation}\label{eq:degree}
\pdeg(\FF_*)=\int_X\Bigl(c_1(\det\FF)+\sum_ib_i(\FF)[D_i]\Bigr)
\wedge\frac{\omega^{n-1}}{(n-1)!},
\qquad\mu_\omega(\FF_*)=\frac{\pdeg(\FF_*)}{q}.
\end{equation}
Here $[D_i]=c_1(\sO(D_i))$ and the first Chern class of a line bundle is represented by $\I F/(2\pi)$ for any smooth Hermitian metric on it. The difference between any two such representatives is $\partial\dbar$-exact, so the integral is independent of the representatives by the Gauduchon condition and integration by parts twice. We say that $(E_*,\theta)$ is \emph{stable} if $\mu_\omega(\FF_*)<\mu_\omega(E_*)$ for every saturated $\theta$-invariant subsheaf of rank $0<q<r$. Replacing the strict inequality by $\leq$ gives the definition of \emph{semistability}. We say that $(E_*,\theta)$ is \emph{polystable} if it is a direct sum of stable filtered Higgs sheaves of the same slope.

For $E_*$, we denote the \emph{parabolic first Chern class} and the parabolic degree, respectively, by
\[
\alpha=\pch_1(E_*)=c_1(\det E)+\sum_i b_i(E)[D_i],\qquad d=\pdeg(E_*).
\]

We now compare the stability criterion arising from \eqref{eq:degree} with that of \cite[\S\S2.2.1--2.2.2]{Mochizuki2021good} for a projective pair $(X,D)$. Here $\omega$ is a K\"ahler form representing $c_1(L)$, where $L$ is an ample line bundle, and $\mu_L$ denotes Mochizuki's parabolic slope with respect to $L$. Consider a coherent $\sO_X(*D)$-submodule $\mathcal W\subset\calV$ of rank strictly between $0$ and $r$. The local sections of its \emph{saturation} $\mathcal W^{\rm sat}$ are precisely the sections $v$ of $\calV$ such that $fv\in\mathcal W$ for some nonzero $f\in\sO_X(*D)$. If $\mathcal W$ is invariant, writing $f\theta(v)=\theta(fv)$ in a local coframe shows that $\mathcal W^{\rm sat}$ is invariant as well. With both terms equipped with the induced filtrations, $\mathcal W\hookrightarrow\mathcal W^{\rm sat}$ is generically an isomorphism. Replacing $\mathcal W$ by $\mathcal W^{\rm sat}$ does not decrease the slope (by \cite[Lem.~2.5]{Mochizuki2021good}). It therefore suffices to test stability on saturated meromorphic submodules.

Now suppose that $\mathcal W$ is saturated in $\calV$. By clearing denominators, we can locally embed the torsion-free quotient $\calV/\mathcal W$ in a free $\sO_X(*D)$-module. Multiplying the composite map $\calV\to\calV/\mathcal W\hookrightarrow\sO_X(*D)^N$ by a sufficiently high power of $z_1\cdots z_\ell$ and then restricting it to $E$ gives a holomorphic map $E\to\sO_X^N$ with kernel $E\cap\mathcal W$. Thus $E\cap\mathcal W$ is coherent and saturated in $E$. Conversely, if $\FF\subset E$ is saturated, then $\FF(*D)\cap E=\FF$ since $E/\FF$ is torsion-free. The induced flags on $\FF$ and on the lattice of index zero of $\FF(*D)$ agree in codimension one. Each weight $a\in[0,1)$ corresponds to the weight $-a\in(-1,0]$ with the same multiplicity as in \cite[Eq.~(2.1)]{Mochizuki2021good}. It thus follows from \eqref{eq:degree} that $\mu_\omega(\FF_*)=\mu_L(\sP_*\FF(*D))/(n-1)!$, and the two stability criteria agree.

We recall a property of \emph{Bott--Chern cohomology} that we will use to compute the first two components of the Chern character on the modification. Write $H^{p,p}_{\rm BC}(M)$ for the quotient of $\D$-closed smooth complex $(p,p)$-forms by the $\partial\dbar$-images of smooth $(p-1,p-1)$-forms; the real classes are those invariant under conjugation.

\begin{lemma}\label{lem:bc}
Let $M$ be a complex manifold and $Z$ a closed analytic subset of complex codimension at least three. Then for $p=1,2$ the restriction map
\[
H^{p,p}_{\rm BC}(M)\longrightarrow H^{p,p}_{\rm BC}(M\setminus Z)
\]
is injective. We can also compute $H^{p,p}_{\rm BC}$ with currents. Thus any proper holomorphic map between complex manifolds of the same dimension induces a pushforward on $H^{p,p}_{\rm BC}$ that commutes with restriction to open subsets of the target.
\end{lemma}
\begin{proof}
By \cite[Props.~4.2--4.3 and \S4.d, pp.~14--16]{Schweitzer2007v1}, $H^{p,p}_{\rm BC}(M)$ is naturally isomorphic to the hypercohomology in degree $2p$ of the following complex
\[
\CC\xrightarrow{(+,-)}\sO_M\oplus\overline{\sO_M}
\xrightarrow{(\partial,\dbar)}\Omega_M^1\oplus\overline{\Omega_M^1},
\]
where the degrees start at zero and the last term is omitted if $p=1$. To make this isomorphism explicit in low degrees, we send each pair consisting of a holomorphic form and an antiholomorphic form to their sum in the shifted complex of smooth forms. For $p=1$, functions annihilated by $\partial\dbar$ belong locally to $\sO+\overline{\sO}$, and the image of the constants is precisely the kernel of the addition map. For $p=2$, only constants lie in the kernel of $\D$ on functions. Let $u=u^{1,0}+u^{0,1}$ satisfy $(\D u)^{1,1}=0$. Then $\partial u^{1,0}$ is a closed holomorphic form and $\dbar u^{0,1}$ is a closed antiholomorphic form. Locally, choose a holomorphic form $\xi$ with differential $\partial u^{1,0}$ and then an antiholomorphic form $\zeta$ with differential $\dbar u^{0,1}$. Then $u-\xi-\zeta$ is closed and hence locally exact. Conversely, if the sum of a holomorphic 1-form and an antiholomorphic 1-form is the differential of a function, both forms are closed and locally admit holomorphic and antiholomorphic primitives, respectively. The remaining degrees are treated using \cite[Lem.~4.1]{Schweitzer2007v1}. The inclusion of smooth forms into currents induces the identity on the hypercohomology of the above complex. Pushforward commutes with $\partial$ and $\dbar$ and hence also acts on $H^{p,p}_{\rm BC}$.

We now prove the vanishing results for cohomology with supports that we shall need below. For every $j\ge0$, we have
\[
H_Z^q(M,\CC)=0\quad(q<6),\qquad H_Z^q(M,\Omega_M^j)=0\quad(q<3).
\]
The exact sequence for two nested families of supports allows us to work first away from the singular locus of $Z$ and then to argue by induction on the dimension of the remaining set. We may therefore assume that $Z$ is smooth. For $q<6$, the vanishing $H_Z^q(M,\CC)=0$ follows immediately from the Thom isomorphism. To prove that $H_Z^q(M,\Omega_M^j)=0$ for $q<3$, we use the local-to-global spectral sequence to reduce to the case of a polydisc in which $Z$ is defined by the equations $z_1=\cdots=z_k=0$ with $k\ge3$.

Fix such a polydisc $P$. The open sets $P_i=P\cap\{z_i\ne0\}$ for $1\le i\le k$ form a Stein cover of $P\setminus Z$, and all their intersections are also Stein. By Cartan's theorem B and the exact sequence for cohomology with supports, $H_Z^q(P,\Omega^j_P)$ is computed by the augmented \v{C}ech complex, with sections over $P$ in degree zero and sections over intersections of $q$ open sets in degree $q\ge1$. Expand each coefficient in a Laurent series and group the terms according to the set $S$ of indices for which the exponent is negative. On $\bigcap_{i\in I}P_i$, the corresponding subseries can occur only if $S\subset I$, and it converges normally on compact subsets of $\bigcap_{i\in S}P_i$ (where the intersection of the empty family is understood to be $P$). If $S\ne\{1,\ldots,k\}$, choose $i_0\notin S$. Inserting $i_0$ at the beginning of the index sequence of alternating cochains gives a contracting homotopy on the direct summand indexed by $S$, since all the coefficients extend across $z_{i_0}=0$. The only surviving summand is the one corresponding to $S=\{1,\ldots,k\}$, which lies in degree $k$. Thus $H_Z^q(P,\Omega^j_P)=0$ for every $q<k$.

Now consider the spectral sequence with supports for the holomorphic de Rham complex
\[
E_1^{a,b}=H_Z^b(M,\Omega_M^a)\Longrightarrow H_Z^{a+b}(M,\CC).
\]
The rows of index strictly less than three vanish, so the kernel of $\partial:H_Z^3(M,\sO_M)\to H_Z^3(M,\Omega_M^1)$ survives to $E_\infty$. The kernel of $\partial$ is therefore zero since $H_Z^3(M,\CC)=0$, and the same holds for the kernel of $\dbar$ by conjugation. Consider now the first page of the spectral sequence associated with the Bott--Chern complex above. For $p=2$, the only possibly nonzero term of total degree four is the term in column 1, namely $H_Z^3(M,\sO_M\oplus\overline{\sO_M})$. We have just shown that the differential $(\partial,\dbar)$ out of this term is injective. For $p=1$, all terms of total degree two already vanish on this page. Thus, for $p=1,2$, the hypercohomology in degree $2p$ with support in $Z$ vanishes, and the exact sequence for cohomology with supports implies that the restriction map is injective.
\end{proof}

We shall also need the Chern character of a holomorphic vector bundle on a complex orbifold, with values in the Bott--Chern cohomology of invariant forms. For a Hermitian metric $h$, the Chern character is represented by $\tr\exp(\I F_h/(2\pi))$, which is closed by the Bianchi identity. For a smooth family $h_t$, set $s_t=h_t^{-1}\dot h_t$ and $F_t=F_{h_t}$. We have
\[
\frac{\D}{\D t}\tr(F_t^j)=j\dbar\partial\tr(s_tF_t^{j-1})
\]
since $\dot F_t=\dbar\partial_{h_t}s_t$. Integrating with respect to $t$ shows that the Bott--Chern class of $\tr(F_t^j)$ is independent of $h_t$. Multiplicativity follows immediately from the formula for the connection on a tensor product.

To prove additivity, consider an exact sequence $0\to A\to L\to Q\to0$, choose a smooth invariant splitting, and denote by $\beta$ the upper right block of $\dbar_L$. On the product with $\mathbb P^1$, consider the direct sum of $A\otimes\sO(1)$ and $Q$, omitting pullback symbols. Let $\sigma$ be a section of $\sO(1)$ with a simple zero at $0$ that does not vanish at $\infty$. Take the upper right block of the Dolbeault operator to be $\beta\otimes\sigma$. This new Dolbeault operator is integrable, because $\dbar_{\Hom(Q,A)}\beta=0$. We trivialize $\sO(1)$ at $0$ and take $\sigma(\infty)$ as a basis vector at $\infty$. That gives back $A\oplus Q$ over $0$ and $L$ over $\infty$. If $\xi$ is a Chern character form of this family and $z$ is the affine coordinate, the Poincar\'e--Lelong formula gives
\[
\xi|_0-\xi|_\infty=\frac{\I}{2\pi}\partial\dbar\int_{\mathbb P^1}\log|z|^2\,\xi.
\]
The fiber integral is smooth, from local integrability of the logarithm together with differentiation in the base directions. All the splittings, metrics, and fiber integrals stay invariant on the orbifold charts, so $\ch(L)=\ch(A)+\ch(Q)$ in Bott--Chern cohomology.

\subsection{Semi-good and good filtered Higgs sheaves}
Now fix $x\in D$ and suppose that the local equation $D=\{z_1\cdots z_\ell=0\}$ holds in a neighborhood of $x$. An \emph{irregular value} $\act$ is a class in $\sO_X(*D)_x/\sO_{X,x}$.

Let $e\geq1$ be an integer. A \emph{root chart} is a chart equipped with a covering map $\rho$ given in coordinates by $z_i=w_i^e$ for $i\le\ell$ and $z_p=w_p$ for $p>\ell$. For a filtered bundle with a splitting frame $(e_j)$, we define its \emph{normalized pullback} by the following frame and weights
\begin{equation}\label{eq:pullback}
\tilde e_j=\prod_iw_i^{-\lfloor ea_{ij}\rfloor}\rho^*e_j,\qquad\tilde a_{ij}=ea_{ij}-\lfloor ea_{ij}\rfloor.
\end{equation}
In the filtered pullback in the sense of \cite[\S2.3.2]{Mochizuki2021good}, the weight of $\rho^*e_j$ is $ea_{ij}$ along $w_i=0$. Dividing by $w_i^{\lfloor ea_{ij}\rfloor}$ brings this weight into $[0,1)$. To check independence of the splitting frame, write $e_j=\sum_kT_{kj}e'_k$ for two splitting frames $(e_j)$ and $(e'_k)$ with weights $a_{ij}$ and $a'_{ik}$, respectively. In the frames $(\tilde e_j)$ and $(\tilde e'_k)$ of \eqref{eq:pullback} we have
\[
\tilde e_j=\sum_k\widetilde T_{kj}\tilde e'_k,\qquad
\widetilde T_{kj}=(\rho^*T_{kj})\prod_iw_i^{\lfloor ea'_{ik}\rfloor-\lfloor ea_{ij}\rfloor}.
\]
Put $d_i=\lfloor ea'_{ik}\rfloor-\lfloor ea_{ij}\rfloor$ for fixed $k,j$. If $a'_{ik}<a_{ij}$, then $w_i^e$ divides $\rho^*T_{kj}$ by \eqref{eq:div}. Since $d_i\ge1-e$, we have $\operatorname{ord}_{w_i=0}\widetilde T_{kj}\ge e+d_i\ge1$. If $a'_{ik}\ge a_{ij}$, then $d_i\ge0$. Moreover, $\tilde a'_{ik}<\tilde a_{ij}$ implies $d_i=e(a'_{ik}-a_{ij})+\tilde a_{ij}-\tilde a'_{ik}>0$ in the latter case. Thus $\widetilde T$ is holomorphic and satisfies \eqref{eq:div} for the weights $\tilde a_{ij},\tilde a'_{ik}$. Interchanging $(e_j)$ and $(e'_k)$ gives \eqref{eq:div} for $\widetilde T^{-1}$. Hence $(\tilde e_j)$ and $(\tilde e'_k)$ determine the same lattice at every index $\bc$.

For a filtered sheaf $E_*$, the normalized pullback lattice $L_e^{\bc}$ is defined as the reflexive extension of \eqref{eq:pullback} from the locus where $E_*$ admits splitting frames. Let us write it down explicitly. Set $\boldsymbol k=(k_1,\ldots,k_\ell)$ and write $w^{-\boldsymbol k}=\prod_iw_i^{-k_i}$ for short. We claim that
\begin{equation}\label{eq:root}
\rho_*L_e^{\bc}=\bigoplus_{0\le k_i<e}w^{-\boldsymbol k}E^{(\bc+\boldsymbol k)/e}.
\end{equation}
Fix $\bc$. The sheaves $E^{(\bc+\boldsymbol k)/e}$, for $\boldsymbol k\in\ZZ^\ell$, form a coherent parabolic system with denominator $e$ in which all inclusions commute with one another and the composite of $e$ successive inclusions in direction $i$ is the canonical inclusion given by twisting by $-D_i$. Applying \cite[Prop.~3.3]{JiangLi2026v2} to this system of sheaves gives an equivariant coherent sheaf on the root chart. We adopt the convention that $w_i$ has character $-1$ under the action of the factor indexed by $i$ of the covering group. The summand of character $\boldsymbol k$ is then precisely $w^{-\boldsymbol k}E^{(\bc+\boldsymbol k)/e}$. If $k_i>0$, multiplication by $w_i$ maps the summand indexed by $\boldsymbol k$ into the one indexed by $\boldsymbol k-\be_i$ via the inclusion. If $k_i=0$, we use the identity $w_i=z_iw_i^{-(e-1)}$ to pass to the summand whose index has $i$-th component $e-1$.

The equivariant sheaf in \eqref{eq:root} is torsion-free since it is a subsheaf of the meromorphic pullback. Now let $A$ be an analytic subset of codimension at least two in the root chart. Then $\rho(A)$ also has codimension at least two since $\rho$ is finite. Any section defined off $A$ yields, by restriction to the complement of $\rho^{-1}(\rho(A))$, a family of sections of the summands in \eqref{eq:root}. Since each $E^{(\bc+\boldsymbol k)/e}$ is reflexive, each component extends across $\rho(A)$. As the sheaf is torsion-free, the resulting extension on the cover agrees with the original section off $A$, proving reflexivity.

We now check that \eqref{eq:root} agrees with \eqref{eq:pullback}. In codimension one, choose a splitting frame $(e_j)$. In the summand of character $\boldsymbol k$, the smallest exponent of the variable $w_i$ that can occur in the coefficient of $\rho^*e_j$ is
\[
e\left\lceil\frac{c_i+k_i}{e}-a_{ij}\right\rceil-k_i.
\]
This is the smallest integer congruent to $-k_i$ modulo $e$ and greater than or equal to $c_i-ea_{ij}$. Summing over all characters gives the module $\prod_iw_i^{\lceil c_i-ea_{ij}\rceil}\sO$ of coefficients of $\rho^*e_j$. This recovers \eqref{eq:pullback} since $\lceil c_i-\tilde a_{ij}\rceil-\lfloor ea_{ij}\rfloor=\lceil c_i-ea_{ij}\rceil$.

Taking roots of order $q$ once more gives the normalized pullback of order $eq$, since in codimension one we have $q\lfloor ea_{ij}\rfloor+\lfloor q\tilde a_{ij}\rfloor=\lfloor qea_{ij}\rfloor$. A filtered morphism acts on each summand of \eqref{eq:root}, so its pullback preserves every $L_e^{\bc}$.

\begin{definition}\label{def:semigood}
A filtered Higgs sheaf $(E_*,\theta)$ is a \emph{semi-good filtered Higgs sheaf} if the following condition holds at each point of $D$. For some $e$, the completions of the normalized lattices $L_e^{\bc}$ with respect to the maximal ideal of the chosen point of the root chart admit compatible direct sum decompositions indexed by a finite set $\Irr$ of irregular values on the root chart. After inverting $w_1\cdots w_\ell$, the decompositions for all $\bc$ coincide. On the $\act$-summand we have
\begin{equation}\label{eq:formal}
\rho^*\theta|_{\act}=\D\act\,I+R_{\act},\qquad R_{\act}\ \text{logarithmic and preserving every lattice}.
\end{equation}
More precisely, each coefficient of $R_\act$ in the coframe $\D w_i/w_i,\D w_p$ preserves the $\act$-summand of the completion of every $L_e^{\bc}$. The summands need not be free. If $E_*$ is a filtered bundle, we call $(E_*,\theta)$ a \emph{semi-good filtered Higgs bundle}.
\end{definition}
In direct sum decompositions of filtered Higgs sheaves and their lattices, we omit zero summands. We use meromorphic germs as representatives of the irregular values. Replacing $\act$ by $\act+f$ with $f$ holomorphic replaces $R_\act$ by $R_\act-\D f\,I$.

\begin{definition}\label{def:good}
If an irregular value $\act$ has a representative $z^{-\bm}u$ where $\bm\in\ZZ_{\geq0}^{\ell}\setminus\{0\}$ and $u$ is a holomorphic unit, we call $\bm$ the \emph{pole vector} of $\act$. Its $i$th entry is the pole order along $D_i$. The pole vector of $0$ is zero. A finite set $\Irr$ of irregular values is \emph{good} if the pole vectors of all $\act\in\Irr$ and all $\act-\act'$ with $\act,\act'\in\Irr$ exist and the pole vectors of the differences are totally ordered componentwise.

We call a semi-good filtered Higgs sheaf (resp.\ bundle) a \emph{good filtered Higgs sheaf} (resp.\ \emph{good filtered Higgs bundle}) if at each point of $D$ one can choose the decomposition in Definition \ref{def:semigood} with $\Irr$ good.
\end{definition}

Our pole vectors are the negatives of the orders in \cite[\S2.4.1]{Mochizuki2021good}. For a filtered bundle, Definition \ref{def:good} agrees with \cite[\S2.4.2, Eqs.~(2.4)--(2.5)]{Mochizuki2021good} at $\lambda=0$. Choosing a common multiple of the orders gives a single power covering that dominates the coordinate power coverings in \cite[\S2.3.2]{Mochizuki2021good}. In fact, because $\ZZ^\ell$ is the fundamental group of the punctured polydisc, any connected finite cover over the punctured polydisc has a coordinate power cover dominating it. If the extension is finite and normal, normality allows us to extend the lift across the boundary. Indeed, the coordinate functions on the cover satisfy monic equations and are therefore locally bounded. By \eqref{eq:root}, the splitting persists under further pullback. Lemma \ref{lem:analytic} below will show that a locally split filtration remains locally split on direct summands.

The stability conditions stated after \eqref{eq:degree} apply to any filtered Higgs sheaf. Indeed, any saturated subsheaf invariant under $\theta$, denoted by $\FF\subset E$, is reflexive by the depth lemma since $E/\FF$ is torsion-free. Its induced lattices are $\FF(*D)\cap E^{\bc}$. For $0\leq a\leq1$, saturation gives $\FF\cap E(-D_i)=\FF(-D_i)$, and $\FF/(\FF\cap F_i^aE)$ embeds into $E/F_i^aE$. Thus all the induced flags are saturated. We compare slopes for all such $\FF$ of rank strictly between $0$ and $r$, without imposing any restriction on their irregular values.

Passing from Definition \ref{def:semigood} to Definition \ref{def:good} changes neither the subsheaves to be tested nor their slopes. The splittings as filtered Higgs sheaves are also the same, and Lemma \ref{lem:analytic} below shows that every direct summand of a good filtered Higgs sheaf is good. On a projective pair with $[\omega]=c_1(L)$ for $L$ ample, the comparison following \eqref{eq:degree} gives the same notions of stability and semistability as in \cite[\S2.2.2]{Mochizuki2021good} for $\lambda=0$. The common factor $1/(n-1)!$ in the slopes does not affect their comparison.

For polystability, \cite[\S2.2.2]{Mochizuki2021good} requires the direct sum of the stable summands to be semistable. By additivity, this forces all summands to have the same slope. Conversely, consider two semistable summands of the same slope and an invariant meromorphic submodule of their direct sum. Intersect this submodule with the first summand and project it onto the second. Equip the intersection with the induced filtration and the image with the quotient filtration. Here we use the notion of a filtered sheaf in the sense of \cite[\S2.1]{Mochizuki2021good}, so the image need not be reflexive. The parabolic degree is additive because the corresponding sequence is exact on each lattice and hence also, in codimension one, on each graded piece. Replacing the quotient filtration on the image by the filtration induced by the second summand can only increase the degree or leave it unchanged. This follows from \cite[Lem.~2.5]{Mochizuki2021good} since the identity map respects the filtrations when passing from the former to the latter. For each nonzero term equipped with the induced filtration, semistability gives an upper bound for its slope if its rank is strictly less than that of the corresponding summand. If it has full rank, we apply the same lemma to its inclusion into the corresponding summand. Adding the two degree inequalities gives the desired upper bound. Induction then yields the equivalence of the two definitions of polystability.

We say that $\theta$ is \emph{logarithmic} if we can write locally
\begin{equation}\label{eq:theta}
\theta=\sum_{i\le\ell}A_i\,\frac{\D z_i}{z_i}
+\sum_{p>\ell}A_p\,\D z_p,\qquad
A_p(E^{\bc})\subset E^{\bc}\quad\text{for all coefficients and all }\bc.
\end{equation}
Every logarithmic filtered Higgs sheaf is good and unramified, with zero as its only irregular value. Since the wedge products of distinct elements of the coframe taken in increasing order of indices are linearly independent, the relation $\theta\wedge\theta=0$ implies $[A_p,A_q]=0$ for all $p,q$. For example, on the disc we may take $A_1e_1=e_2$ and $A_1e_2=0$ with weights satisfying $a_{11}\le a_{12}$. Then $(e_1,e_2)$ splits the filtration even though $A_1$ is a nonzero nilpotent endomorphism.

\subsection{Metrics}
We write $\omega=\I g_{p\bar q}\D z_p\wedge\D\bar z_q$, summing over repeated coordinate indices, and set
\[
\D V_\omega=\omega^n/n!,\quad V=\vol=\int_X\D V_\omega,\quad\Delta=\I\La\partial\dbar=g^{p\bar q}\partial_p\partial_{\bar q}.
\]
Here $\sum_q g^{p\bar q}g_{i\bar q}=\delta_i^p$, and $\Delta$ denotes the \emph{complex Laplacian} on functions. The associated Riemannian metric $g$ satisfies $\Delta_g=\operatorname{div}_g\nabla_g=\Delta+\Delta^*$, with $\Delta^*$ denoting the formal adjoint of $\Delta$ relative to $\D V_\omega$.

With respect to a holomorphic frame, $|v|_H^2=v^*Hv$ and $F_H=\dbar(H^{-1}\partial H)$. Endomorphisms always carry the Hilbert--Schmidt norm and forms carry the metric induced by $\omega$, unless stated otherwise. On endomorphisms, define $\Dth s=\dbar s+[\theta,s]$; the two summands have different types and are orthogonal.

Abbreviate $M_\omega=\omega^{n-1}/(n-1)!$ and $\ddc=\I\partial\dbar$. Every smooth function $\phi$ then obeys
\begin{equation}\label{eq:adjoint}
(\Delta^*\phi)\D V_\omega=\ddc(\phi M_\omega).
\end{equation}
The operator $\Delta^*-\Delta$ has order at most one and has no zeroth-order term since $\ddc M_\omega=0$. In particular, $\Delta^*1=0$. By the maximum principle, the kernels of $\Delta$ and $\Delta^*$ on $X$ consist only of constant functions. Fredholm theory for elliptic operators therefore ensures that the equation $\Delta f=v$ has a smooth solution for every smooth function $v$ with integral zero. We always interpret $\Delta u$ in the sense of distributions, letting $u$ act on $\Delta^*\phi$.

Hermitian inner products are linear in the first variable, so $\langle v,w\rangle_H=w^*Hv$. To take the adjoint of an endomorphism-valued form, we take the fiberwise adjoints of its coefficients and conjugate the differential form part without changing the order of the factors in the wedge product. For forms of degrees $j,k$, respectively, this gives
\[
(\alpha\wedge\beta)^{\dagger_H}=(-1)^{jk}\beta^{\dagger_H}\wedge\alpha^{\dagger_H}.
\]
Now let $H$ be a smooth Hermitian metric on $E|_U$ with Chern connection $\nabla_H=\partial_H+\dbar$, and set
\[
\Psi_H=F_H+[\theta,\theta^{\dagger_H}],\qquad B_H=\partial_H\theta,\qquad\calK_H=\I\La\Psi_H,
\]
where the brackets denote the graded commutator. The \emph{Hermitian Yang--Mills equation} takes the form
\begin{equation}\label{eq:hym}
\calK_H=\lambda_{E}I,\qquad\lambda_E=\frac{2\pi d}{rV}.
\end{equation}
We say that $H$ is \emph{pluriharmonic} if $\Psi_H=B_H=0$, or equivalently if the \emph{Hitchin--Simpson connection} $\nabla_H+\theta+\theta^{\dagger_H}$ is flat.

Writing $\theta=\sum_pA_p\zeta^p$ in a unitary coframe $\zeta^1,\ldots,\zeta^n$ gives
\[
[\theta,\theta^{\dagger_H}]=\sum_{p,q}[A_p,A_q^{\dagger_H}]\,\zeta^p\wedge\bar\zeta^q,\qquad\I\La[\theta,\theta^{\dagger_H}]=\sum_p[A_p,A_p^{\dagger_H}].
\]
The second formula follows from $\I\La(\zeta^p\wedge\bar\zeta^q)=\delta_{pq}$. Taking the trace gives $\tr\calK_H=\I\La F_{\det H}$. In a unitary coframe, the squared norm of a form is the sum of the squared norms of its coefficients in the basis of wedge products taken in increasing order of indices.

\begin{definition}\label{def:adapt}
The \emph{growth sheaf} $\sP^{\bc}(H)\subset j_*(E|_U)$ is defined locally as follows. Its sections are the holomorphic sections $v$ defined on the intersection of the chart with $U$ that satisfy the estimate
\[
|v|_H\leq C_\varepsilon\prod_{i=1}^{\ell}|z_i|^{c_i-\varepsilon}\quad\text{for every }\varepsilon>0
\]
on every relatively compact subchart. We say that $H$ is \emph{adapted} to the filtration if $\sP^{\bc}(H)=E^{\bc}$ for every local real multi-index.
\end{definition}
Near a point of $\Sigma\cap X^\circ$, holomorphic sections on $U$ extend to sections of $E$ by reflexivity. Thus adaptedness on $X^\circ$ amounts to local boundedness of $|v|_H$ for each local section $v$ of $E$ on $X^\circ$. Moreover, removing an analytic subset of codimension at least two from $U$ does not affect the adaptedness of a smooth metric on $U$. Indeed, holomorphic sections extend across the deleted set in $U$ by Hartogs' theorem, and the estimates for their norms extend by continuity.

On a chart admitting a splitting frame, an adapted metric satisfies
\begin{equation}\label{eq:upper}
H\leq C_\varepsilon\prod_i|z_i|^{-2\varepsilon}\met.
\end{equation}
By Definition \ref{def:adapt}, $|e_j|_H\le C_\varepsilon\prod_i|z_i|^{a_{ij}-\varepsilon}$. Writing $v=\sum f_je_j$, Cauchy--Schwarz gives
\[
|v|_H^2\le r\sum_j|f_j|^2|e_j|_H^2\le C_\varepsilon\prod_i|z_i|^{-2\varepsilon}\sum_j|f_j|^2\prod_i|z_i|^{2a_{ij}}.
\]
Conversely, suppose \eqref{eq:upper} holds together with $H\geq C_\varepsilon^{-1}\prod_i|z_i|^{2\varepsilon}\met$ for all $\varepsilon>0$, and take $v\in\sP^{\bc}(H)$. From the lower bound we get $|f_j|\le C_\varepsilon\prod_i|z_i|^{c_i-a_{ij}-2\varepsilon}$. Fix all the other coordinates away from $D$. Integrating over $|z_i|=\rho$ bounds the coefficient of $z_i^k$ in the Laurent series of $f_j$ by a constant multiple of $\rho^{c_i-a_{ij}-2\varepsilon-k}$. Given any integer $k<c_i-a_{ij}$, pick $2\varepsilon<c_i-a_{ij}-k$ and send $\rho$ to zero; the coefficient of $z_i^k$ must vanish. Only nonnegative powers appear in the Laurent series of $f_j\prod_i z_i^{-\lceil c_i-a_{ij}\rceil}$, so this quotient is holomorphic on a smaller polydisc. It follows from \eqref{eq:lattice} that $v\in E^{\bc}$.

\begingroup\emergencystretch=2em
For the reverse inclusion $E^{\bc}\subseteq\sP^{\bc}(H)$, observe that every generator in \eqref{eq:lattice} has $\met$-norm $\prod_i|z_i|^{\lceil c_i-a_{ij}\rceil+a_{ij}}\le\prod_i|z_i|^{c_i}$. Estimate \eqref{eq:upper} then keeps its $H$-norm at most $C_\varepsilon\prod_i|z_i|^{c_i-\varepsilon}$.
\par\endgroup

Below we will require two sharper bounds. Let $s$ be a local section of $E^{\bc}$, and consider the inequality
\begin{equation}\label{eq:section-growth}
|s|_H^2\leq CW^A\prod_{i=1}^{\ell}|z_i|^{2c_i}.
\end{equation}
Here $C,A>0$ may depend on $s$, $\bc$ and the smaller chart. On a chart with a splitting frame we also consider the two-sided estimate
\begin{equation}\label{eq:log}
C^{-1}W^{-A}\met\leq H\leq CW^A\met.
\end{equation}
Since $W^A\le C_\varepsilon\prod_i|z_i|^{-2\varepsilon}$ for every $\varepsilon>0$, \eqref{eq:log} implies adaptedness on the chart.

Fix smooth Hermitian metrics on $\sO(D_i)$ such that the canonical sections $\sigma_i$ have norm at most $\E^{-1}$. For a line bundle $M$, write $\deg_\omega M=\int_Xc_1(M)\wedge M_\omega$. Given $b=(b_i)_{i=1}^m\in\RR^m$, we can choose a metric
\begin{equation}\label{eq:line}
k(M,b)=k_0\prod_i|\sigma_i|^{2b_i},\qquad
\I\La F_{k(M,b)}=\frac{2\pi}{V}
\int_X\Bigl(c_1(M)+\sum_ib_i[D_i]\Bigr)\wedge\frac{\omega^{n-1}}{(n-1)!}
\end{equation}
on $U$, where $k_0$ is a smooth Hermitian metric on $M$ over $X$. Indeed, by the Poincar\'e--Lelong formula \cite[Prop.~A.2]{LiTian2025}, $-\partial\dbar\log|\sigma_i|^2$ on $U$ is the restriction of the curvature of the chosen metric on $\sO(D_i)$. Thus $(\I\La F_{k(M,b)})\D V_\omega=\I F_{k(M,b)}\wedge M_\omega$ gives the right-hand side of \eqref{eq:line} as the average of $\I\La F_{k(M,b)}$. Multiplying $k_0$ by $\E^f$ subtracts $\Delta f$ from $\I\La F_{k(M,b)}$. We therefore solve $\Delta f=\I\La F_{k(M,b)}-V^{-1}\int_U\I\La F_{k(M,b)}\D V_\omega$ for the initial choice of $k_0$. The right-hand side extends smoothly to $X$ and has integral zero.

We write $b(\FF)=(b_i(\FF))_i$ and $k_\FF=k(\det\FF,b(\FF))$. In particular, $\I\La F_{k_E}=r\lambda_E$. For the determinant metric in rank two on a surface with a smooth divisor, see \cite[Prop.~2.9]{LiTian2026}.

\subsection{Two removal arguments}\label{sec:removal}
We give two removable singularity arguments which will be used below. In distributional identities involving $\Delta$ we use the volume form $\D V_\omega$. Recall that the logarithm of the absolute value of a nonzero holomorphic function is locally in every finite $L^p$. Indeed, by the Weierstrass preparation theorem it suffices, on a smaller polydisc, to consider the translates of the logarithm of the absolute value in one variable. For $p<\infty$ and $R>0$, the norms $\|\log|z-a|\|_{L^p(|z|<R)}$ are uniformly bounded for $|a|\le R$ by the $L^p$ norm of $\log|z|$ on $|z|<2R$.

\begin{lemma}\label{lem:cut}
Suppose that $\Delta u=g-f$ away from a closed analytic subset $S$, where $f$ is locally integrable across $S$ and $g\geq0$ is locally integrable away from $S$. Under either of the following assumptions, $g$ is locally integrable across $S$ and $\Delta u=g-f$ holds in the sense of distributions across $S$, with no residual measure.
\begin{enumerate}[label=(\arabic*)]
\item Locally, $S=\{z_1=0\}$ and $|u|\leq C_\varepsilon+\varepsilon\tau_1$ on every relatively compact subchart for each $\varepsilon>0$.
\item The complex codimension of $S$ is at least two, and $u$ is locally in $L^2$ across $S$.
\end{enumerate}
If $u$ satisfies (1) or (2) and $\Delta u\geq0$ off $S$, then $\Delta u\geq0$ distributionally across $S$.
\end{lemma}
\begin{proof}
We first consider the case of a smooth divisor. Let $\phi$ be a nonnegative smooth function with compact support in the chart. We test $\Delta u=g-f$ against $\chi_T\phi$, where $\chi_T=\chi(\tau_1/T)$ and $\chi$ is a smooth nonincreasing function equal to one up to $1$ and to zero from $2$ onwards. By \eqref{eq:adjoint} we have $\int u\Delta^*(\chi_T\phi)\D V_\omega=\int\chi_T\phi(g-f)\D V_\omega$. Since $\partial\dbar\tau_1=0$ away from the divisor, we have
\[
|\D\chi_T|\leq C/(T|z_1|),\qquad|\Delta\chi_T|\leq C/(T^2|z_1|^2)
\]
on $T\leq\tau_1\leq2T$, and both derivatives vanish elsewhere. In the expansion of $\Delta^*(\chi_T\phi)$, the contribution from the terms involving one derivative of $\chi_T$ tends to zero by radial integration. On the support of the test function we have $\int_{\{T\leq\tau_1\leq2T\}}|z_1|^{-2}\D V_\omega=O(T)$, so the term carrying two derivatives is bounded by $C(C_\varepsilon/T+\varepsilon)$. Send $T$ to infinity first and $\varepsilon$ to zero afterward; monotone convergence on $g$ together with dominated convergence on $f,u$ gives $\int u\Delta^*\phi\,\D V_\omega=\int\phi(g-f)\D V_\omega$.

Turn next to the second case, starting with a smooth stratum of complex codimension $k\geq2$. Pick a cutoff function $\chi_\rho$ vanishing within transverse distance $\rho$ of the stratum and equal to one past $2\rho$, such that $\chi_\rho\nearrow 1$ off the stratum as $\rho\searrow 0$. The first derivatives of the cutoff $\chi_\rho$ are $O(\rho^{-1})$, and its second derivatives are $O(\rho^{-2})$. Since the volume of the tube on a compact subset is $O(\rho^{2k})$, the Cauchy--Schwarz inequality bounds both error terms by $C\rho^{k-2}\norm{u}_{L^2(\mathrm{tube})}$. As $\rho\to 0^+$, $\|u\|_{L^2(\mathrm{tube})}\to0$ even for $k=2$. Thus $\Delta u=g-f$ extends across the regular part of $S$. Induction on the dimension of the remaining analytic set gives the extension across $S$.

For $\Delta u\geq0$ we pass to the limit in $\int u\Delta^*(\chi_T\phi)\D V_\omega\geq0$ in case (1) and in $\int u\Delta^*(\chi_\rho\phi)\D V_\omega\geq0$ in case (2).
\end{proof}

\begin{corollary}\label{cor:maximum}
Let $u$ be a smooth \emph{subharmonic} function on $U$, i.e., $\Delta u\ge0$. Assume that $u_+=\max(u,0)$ is locally in $L^2$ across $D\cup\Sigma$. Assume also that near the smooth points of each $D_i$, outside an analytic subset of $D$ of complex codimension at least two in $X$, we have $u\leq C_\varepsilon+\varepsilon\tau_i$ for every $\varepsilon>0$. Then $u$ is constant.
\end{corollary}
\begin{proof}
Set $v=\log(1+\E^u)$. Convexity gives $\Delta v\ge0$, and clearly $0\le v-u_+\le\log2$. By Lemma \ref{lem:cut}(1), $\Delta v\ge0$ extends across the smooth part of $D$ where $u\le C_\varepsilon+\varepsilon\tau_i$. Next, by Lemma \ref{lem:cut}(2), the preceding inequality extends across the rest of the analytic set, including $\Sigma$ and the crossings of $D$, since $v$ is locally square integrable. On $X$, the positive measure $\Delta v$ has total mass $\langle\Delta v,1\rangle=\langle v,\Delta^*1\rangle=0$, so $\Delta v=0$. By compactness and elliptic regularity, $v$ is constant, and hence so is $u$.
\end{proof}

We shall also need a local consequence of the maximum principle for distributional subsolutions. If $v\ge0$ is locally integrable on a coordinate ball $B$ and satisfies $\Delta v\ge0$, then on every smaller concentric ball $B'\Subset B$ we have the estimate
\begin{equation}\label{eq:mean}
\mathop{\rm ess\,sup}_{B'}v\le C\int_Bv\,\D V_\omega.
\end{equation}
Indeed, let $\phi\ge0$ be a smooth function compactly supported in $B'$. Solve the equation $-\Delta^*w=\phi$ with zero boundary values on an intermediate ball $B_0$ such that $B'\Subset B_0\Subset B$. We obtain $w\ge0$. Testing this equation against the solution of $-\Delta u=1$ with zero boundary values gives $\int w=\int u\phi\le C\int\phi$, where all integrals are taken with respect to $\D V_\omega$. Both functions vanish on the boundary, so there is no boundary term. Fix a closed annulus $A$ separating $B'$ from $\partial B_0$. Interior elliptic estimates give $\|w\|_{C^1}\le C\int w$ on this annulus. To see this, we use the Sobolev embedding theorem. On a slightly thicker annulus, the $H^{-m}$ norm is controlled by the $L^1$ norm whenever $m>n$. Repeatedly applying interior regularity for the homogeneous equation and then using the Sobolev embedding theorem again gives $\|w\|_{C^1(A)}\le C\|\phi\|_{L^1(B_0)}$. Now choose a nonnegative cutoff function $\chi$ that is identically one on $B'$ and varies only in $A$. In the inequality $\Delta v\ge0$, take $\chi w$ as a test function. Expanding $\Delta^*(\chi w)$ gives $\int v\phi\le C\int\phi\int_Bv$, which proves \eqref{eq:mean}. If we have only a constant lower bound for $\Delta v$, it suffices to add a suitable multiple of $|z|^2$ to the function.

\section{Irregular decompositions and resolution of the lattices}\label{sec:split}

\subsection{Analytic splitting}

\begin{lemma}\label{lem:analytic}
Let $(E_*,\theta)$ be a semi-good filtered Higgs sheaf. After restriction to a sufficiently small root chart, the decomposition \eqref{eq:formal} holds analytically on each normalized lattice $L_e^{\bc}$. Suppose further that $P$ is a \emph{filtered Higgs idempotent}, that is, a filtered Higgs endomorphism of $(E_*,\theta)$ satisfying $P^2=P$. With the induced filtrations, $\operatorname{im}P$ and $\ker P$ are again semi-good filtered Higgs sheaves. If $E_*$ is a filtered bundle, then $\operatorname{im}P$ and $\ker P$ are also filtered bundles. If $(E_*,\theta)$ is good, both summands are good.
\end{lemma}
\begin{proof}
We begin with the filtration. Each lattice $E^{\bc}$ is preserved by $P$ and thus splits as a direct sum $E^{\bc}=P(E^{\bc})\oplus(I-P)(E^{\bc})$. Both summands inherit reflexivity. Along $D_i$, the quotients of their induced flags are direct summands of the corresponding torsion-free quotients of the flag of $E$.

Now suppose that $E_*$ admits a splitting frame $e_1,\ldots,e_r$ near a point $x$, and extend the componentwise partial order to a total order on the set of distinct weight vectors $\ba_j=(a_{ij})_{i\le\ell}$. Once the frame is arranged in this order, $P(x)$ is block triangular (see \eqref{eq:div}), and the diagonal block $P_{\ba}$ is idempotent for each weight vector $\ba$. Consider the space spanned by the $e_j$ for which $\ba_j=\ba$. In this space, choose a basis $(v_k)$ of $\operatorname{im}P_{\ba}$ and a basis $(v'_l)$ of $\ker P_{\ba}$, both with constant coefficients. As $\ba$ varies, the block triangular form shows that the resulting sections $Pv_k$ and $(I-P)v'_l$ form a basis at $x$. They therefore form a holomorphic frame near $x$. Assign to each of the sections $Pv_k$ and $(I-P)v'_l$ the weight vector $\ba$ of its block. Since $P$ and $I-P$ preserve the filtration, this change of frame preserves each flag. Its restriction to any member of a flag is an injection between spaces of the same dimension and hence an isomorphism. The inverse change of frame also preserves the flags. We thus obtain splitting frames for $\operatorname{im}P$ and $\ker P$, respectively. The same splitting argument applies to $P$ on the root chart.

We now show that the decomposition \eqref{eq:formal} is analytic. Work at the origin of the root chart and denote by $R$ the local ring, by $\mathfrak m$ its maximal ideal, and by $\widehat R=\CC[[w_1,\ldots,w_n]]$ its completion. Let $M=L_e^{\bc}$ be a lattice at the origin and let $\widehat M_\act$ denote the summand of its completion corresponding to $\act$. We first show that every endomorphism of $\widehat M$ commuting with $\rho^*\theta$ preserves each $\widehat M_\act$.

Indeed, let $S:\widehat M_{\act'}\to\widehat M_\act$ be an off-diagonal component of such an endomorphism, with $\act\ne\act'$. The meromorphic function germ $\act-\act'$ has a pole along one of the divisors $w_i=0$ since its poles are supported on the coordinate divisors and the class it represents is nonzero. Localize $\widehat R$ at the prime ideal $(w_i)$. Both summands are free over the resulting discrete valuation ring. Indeed, $M$ embeds into a free module of finite rank over $R$, and by flatness this map remains injective after completion. Denote the coefficient of $\D w_i/w_i$ in $R_\act$ by $A_{\act,i}$. Equating the coefficients of this same form in the intertwining relation gives
\[
w_i\partial_{w_i}(\act-\act')S=SA_{\act',i}-A_{\act,i}S.
\]
If the pole has order $m>0$, the scalar on the left has valuation $-m$ since $w_i\partial_{w_i}$ multiplies the leading coefficient by $-m$. The matrices $A_{\act,i}$ and $A_{\act',i}$ both have entries in the valuation ring. If $S\ne0$, the minimum valuation of its entries decreases by $m$ on the left, whereas it cannot decrease on the right. Thus $S=0$ after localization, and by torsion-freeness this equality already holds on $\widehat M$. The choice of index $i$ may depend on the pair $\act,\act'$ under consideration.

By periodicity and the finiteness of the set of jumps modulo integral translations, it suffices to consider finitely many lattices $M$. Let $A$ be the algebra over $R$ of the following endomorphisms. Inverting $w_1\cdots w_\ell$ in these lattices gives a common module, and we take those endomorphisms of this module that commute with $\rho^*\theta$ and preserve each $M$. We claim that $\widehat A$ is the corresponding algebra for the completed lattices. Indeed, in the finite direct sum of the $\End_R(M)$, impose two systems of linear equations. To express compatibility, fix a lattice $M_0$ and choose for each $M$ a monomial $h_M$ such that $h_MM_0\subset M$. Given two endomorphisms acting on $M_0$ and $M$, respectively, we require multiplication by $h_M$, viewed as a map from $M_0$ to $M$, to intertwine these two endomorphisms. By torsion-freeness, this is equivalent to their being equal after localization. To express commutation, multiply the coefficients of $\rho^*\theta$ by a common monomial so that the resulting coefficients preserve all the lattices, and then impose commutation with each of the resulting endomorphisms on every $M$. Completion preserves the kernels of both systems of equations and, by finite presentation and flatness, commutes with the $\Hom$ functor between the finitely generated modules involved. This proves our claim.

Choose pairwise distinct constants $c_\act\in\CC$ for $\act\in\Irr$. By the compatibility condition in Definition \ref{def:semigood}, the endomorphism acting as $c_\act I$ on each $\widehat M_\act$ belongs to $\widehat A$. Choose $T\in A$ whose image in $\widehat A/\mathfrak m\widehat A=A/\mathfrak m A$ agrees with that of this endomorphism. By the first part of the proof, $T$ preserves each formal summand, and we have
\[
(T-c_\act I)\widehat M_\act\subset\mathfrak m\widehat M_\act.
\]
Indeed, the congruence shows that the left-hand side is contained in $\mathfrak m\widehat M$, whose intersection with $\widehat M_\act$ is precisely $\mathfrak m\widehat M_\act$ by the direct sum decomposition. Choose a representative of $T$ on a sufficiently small chart.

Since $M$ need not be free, we construct the spectral projections using a minimal set of generators at the origin. This set gives a surjection $p_M:\sO^{d_M}\to M$. Lift $T$ to a holomorphic matrix $T_M$ such that $p_MT_M=Tp_M$. By minimality, $p_M$ induces an isomorphism on the fibers at the origin, so $T_M(0)$ represents the action of $T$ on $M/\mathfrak m M$. Let $c$ range over the distinct values of the $c_\act$. For each such value, choose a small positively oriented circle $\Gamma_c$ centered at $c$ so that the closed discs bounded by these circles are pairwise disjoint. Shrinking the chart if necessary, we may assume that the spectrum of each $T_M$ is contained in the union of the corresponding open discs. For $\zeta\in\Gamma_c$, the adjugate formula expresses $(\zeta I-T_M)^{-1}$ as a polynomial in $T_M$ with scalar coefficients holomorphic on the chart, so this operator preserves $\ker p_M$. Consequently, the \emph{Riesz projection}
\[
\frac{1}{2\pi\I}\int_{\Gamma_c}(\zeta I-T_M)^{-1}\,\D\zeta
\]
descends to an endomorphism $P_c$ of $M$. On $\rho^{-1}U$, $P_c$ is the spectral projection of $T$ corresponding to the eigenvalues inside $\Gamma_c$. By torsion-freeness, $P_c$ is independent of the choice of lift $T_M$ and compatible with all inclusions between lattices. Moreover, by construction, $\rho^*\theta$ commutes with $T$, so $P_c$ also commutes with $\rho^*\theta$.

We check that $\widehat P_c$ is precisely the projection onto the summand $\bigoplus_{c_\act=c}\widehat M_\act$ in the decomposition \eqref{eq:formal}. Write $T=c_\act I+Z$ on the summand $\widehat M_\act$. For every $q\ge1$, we have $Z^q=0$ on $\widehat M_\act/\mathfrak m^q\widehat M_\act$ since $Z(\widehat M_\act)\subset\mathfrak m\widehat M_\act$, and on this quotient
\[
(\zeta I-T)^{-1}=\sum_{k=0}^{q-1}\frac{Z^k}{(\zeta-c_\act)^{k+1}}.
\]
Integrating along $\Gamma_c$ and dividing by $2\pi\I$ gives on $\widehat M_\act/\mathfrak m^q\widehat M_\act$ the identity if $c_\act=c$ and the zero endomorphism otherwise. Since the resolvent of the lift, $(\zeta I-T_M)^{-1}$, is holomorphic in a neighborhood of the product of $\Gamma_c$ with a sufficiently small coordinate ball, we may take its Taylor coefficients under the integral sign. Thus the reduction of $P_c$ modulo $\mathfrak m^q$ induces precisely the indicated projection. This holds for every $q$ and hence also on $\widehat M$.

Set $M_\act=P_{c_\act}(M)$. The completion of $M_\act$ is then $\widehat M_\act$. On this summand, consider any coefficient of $\rho^*\theta-\D\act\,I$ in the logarithmic coframe and choose a monomial $h$ that clears its poles. After multiplication by $h$, this coefficient induces a map $M_\act\to M_\act/hM_\act$ that vanishes after completion by \eqref{eq:formal}. By faithful flatness, the map itself vanishes, so the coefficient preserves $M_\act$. Shrinking the chart once for all the finitely many lattices considered above and then translating the indices gives the result for every $\bc$.

Finally, the pullback of $P$ acts on each $L_e^{\bc}$ by \eqref{eq:root}. The intertwining argument above shows that the induced endomorphism of the completion preserves each $\widehat M_\act$. By faithful flatness, the pullback of $P$ therefore commutes with the analytic projections. Restricting the decomposition \eqref{eq:formal} on the cover to $\operatorname{im}P$ and $\ker P$ shows that both summands are semi-good. Since every subset of a good set is good, the last assertion follows as well.
\end{proof}

We may always replace the order $e$ of the root cover by any multiple $qe$. After taking further roots of order $q$, the analytic projections and the coefficients of $R_\act$ still act on each lattice by \eqref{eq:root}, logarithmic differentials remain logarithmic under pullback, and each original vector of pole orders $\bm$ becomes $q\bm$. Covering $D$ by finitely many charts thus gives a common order for the root covers.

When we move the center of the chart, we group together the summands for which the difference $\act-\act'$ becomes holomorphic. We choose a representative of each resulting class and absorb the differentials of the holomorphic differences into the corresponding remainder terms. If the original set is good, the new set is still good. Indeed, for a representative $w^{-\bm}u$, we absorb into $u$ every factor $w_i^{-m_i}$ for which $w_i$ is now a unit. Thus the new vector of pole orders is precisely the projection of $\bm$ onto the remaining coordinates. This projection preserves the componentwise partial order, and the units in question remain invertible on a smaller chart.

\subsection{Spectral closure}\label{sec:closure}
Set $W_b=\Omega_X^1(bD)$, where $b$ is chosen so that $\theta(E)\subset E\otimes W_b$. The \emph{spectral set} $S_b\subset W_b$ consists of the points $\eta\in(W_b)_x$ satisfying
\[
\det(\eta(v)I-\theta(v))=0\quad\text{for all }v\text{ in the dual fiber}.
\]
More precisely, on $X\setminus\Sigma$ we regard $\det(\eta(v)I-\theta(v))$ as a polynomial in $v\in(W_b)_x^\vee$ and take all its coefficients. By Hartogs' theorem, these extend holomorphically across the singular locus since $\Sigma$ has codimension at least three. Their common zero set $S_b$ is a closed analytic subset of $W_b$. For every $x\notin\Sigma$, the endomorphisms occurring as coefficients of $\theta$ commute with one another and hence are simultaneously triangularizable. We call the diagonal covectors $\eta_1,\ldots,\eta_r$, counted with multiplicity, the \emph{joint eigenforms} of $\theta$ at $x$. In this triangularization, the determinant is $\prod_j(\eta-\eta_j)(v)$. It vanishes identically in $v$ if and only if $\eta=\eta_j$ for some $j$. Evaluating in each coordinate direction gives a monic polynomial in the corresponding component of $\eta$. On compact subsets of $X$, the roots of these polynomials are locally bounded, and every fiber of $S_b\to X$ is finite. Consequently, $S_b\to X$ is a finite map.

The description of the joint eigenvalues is exactly the same for any holomorphic family of commuting matrices with values in a bundle of 1-forms. On $U$, the pairwise commuting operators $\theta(v)$ give $E|_U$ the structure of a module over the symmetric algebra of $T_U$. The corresponding sheaf on $T^*U$ is called the \emph{spectral sheaf} of $\theta$. On each fiber, the simple factors of a composition series of this module are precisely the characters given by simultaneous triangularization, so its support is $S_b|_U$.

We now consider the closure of $S_b|_U$ in the projective completion of $T^*X$. We homogenize the determinant equations of $\theta$ in ordinary cotangent coordinates and clear all poles from their coefficients. There are no points at infinity over $U$ (the equations there read $\eta(v)^r=0$ for all $v\in T_xX$). Now drop all irreducible components of the common zero locus lying over $D\cup\Sigma$. Each surviving component meets $T^*U$ in a dense open set, so their union is the closure of $S_b|_U$.

On the root chart of Lemma \ref{lem:analytic}, let $S(R_\act)$ be the closure in the logarithmic cotangent bundle of the spectrum of $R_\act$ over $\rho^{-1}U$. Then $S(R_\act)$ is proper over the chart. Indeed, take all the coefficients in $v$ of $\det(\eta(v)I-R_\act(v))$ in a logarithmic coframe and extend them across the nonfree locus by Hartogs' theorem. As above, the monic equations obtained by evaluating in the coordinate directions show that the common zero locus of all the coefficients is finite over the chart. Over $\rho^{-1}U$, the full determinantal identity characterizes the joint eigenforms exactly. Thus the union of the irreducible components that meet the fibers over $\rho^{-1}U$ is precisely $S(R_\act)$. If $\Sigma\subset D$ and $H$ is pluriharmonic, the analyticity of the closure of the spectrum in the projective compactification of $T^*X$ makes this harmonic bundle wild in the sense of \cite[\S2.7.1]{Mochizuki2021good}. If $(E_*,\theta)$ is good, the properness of each $S(R_\act)$ further implies that this wild harmonic bundle is good.

\subsection{A modification with a semi-good filtered Higgs bundle}

Jiang and Li \cite[Prop.~3.3]{JiangLi2026} studied the resolution of saturated reflexive parabolic sheaves. They also compared the pairings of the first two components of the parabolic Chern character with powers of the K\"ahler class before and after resolution. For regular parabolic Higgs sheaves on a compact K\"ahler manifold, Jiang and Li \cite[Lem.~3.2, Th.~3.9 and \S3.6]{JiangLi2026v2} constructed a modification on which the flags split locally. They first refine the flags so that the residues act semisimply on the graded pieces and then let the weights of the refined flags tend to the original weights. We give another proof of the resolution result for the underlying filtration. We also extend this construction to semi-good filtered Higgs sheaves that may have singularities even away from $D$. We retain the original flags wherever the modification is an isomorphism and explain how to pull back \eqref{eq:formal} along the exceptional divisor.

\begin{proposition}\label{prop:resolve}
Let $(E_*,\theta)$ be a semi-good filtered Higgs sheaf on $(X,D)$. There exist a projective modification $\pi:Y\to X$, with $Y$ a smooth compact complex manifold, and a closed analytic subset $Z\subset X$ of codimension at least three such that
\[
\Sigma\subset Z\subset D\cup\Sigma,\qquad B=\bigl(\pi^{-1}(D\cup\Sigma)\bigr)_{\rm red}
\]
where the reduced divisor thus defined is a simple normal crossings divisor on $Y$ and $\pi$ is an isomorphism over $X\setminus Z$. Moreover, there exists a semi-good filtered Higgs bundle $(V_*,\theta_Y)$ on $(Y,B)$ that is identified with $\pi^*(E_*,\theta)$ on $Y\setminus\pi^{-1}Z$. If $(E_*,\theta)$ is good, we can choose $(V_*,\theta_Y)$ to be good as well. In particular, $E_*$ is locally split on $X\setminus Z$. If $E_*$ is already a filtered bundle, we may take $\pi=\Id_X$.
\end{proposition}
\begin{proof}
Choose $N$ to be a multiple of the common order of root extraction in Lemma \ref{lem:analytic}, large enough that $a\mapsto\lfloor Na\rfloor$ separates all distinct weights in $[0,1)$ along each $D_i$. We construct the \emph{root orbifold} of order $N$ along $D$, with local charts $\rho$ of the form $z_i=w_i^N$ for $i\le\ell$ and the remaining coordinates unchanged. Here $G=\mu_N^\ell$ acts by multiplying the $w_i$ by independently chosen roots of unity of order dividing $N$. By \cite[Prop.~3.3]{JiangLi2026v2}, the family of sheaves $(E^{\boldsymbol k/N})_{\boldsymbol k\in\ZZ^m}$ corresponds to a coherent sheaf $\calA$ on this root orbifold. In each local chart, $L_N^{\boldsymbol0}$ represents $\calA$ (see \eqref{eq:root}). Thus $\calA$ is reflexive.

Wherever $\calA$ is locally free, this correspondence yields a simultaneous splitting of all the lattices indexed by $\boldsymbol k/N$. With the convention for characters in \eqref{eq:root}, if the frame vector $u_j$ has character $(m_{ij})_i$, with $0\le m_{ij}<N$, it gives rise to an invariant frame vector $e_j=\prod_iw_i^{m_{ij}}u_j$ of weight $m_{ij}/N$ along $D_i$. On a disk transverse to $D_i$ at a general point, restricting the indices to $\frac1N\ZZ$ rounds each weight $a$ down to $\lfloor Na\rfloor/N$. The map $a\mapsto\lfloor Na\rfloor/N$ preserves all strict inequalities between weights. If we replace $\lfloor Na\rfloor/N$ by $a$ again, the resulting lattices are independent of the choice of splitting frame $(e_j)$ by \eqref{eq:div}. These lattices agree with $E^{\bc}$ in codimension one and hence, by reflexivity, on the entire open set where $\calA$ is locally free.

Now set $\mathfrak a=\operatorname{Fitt}_r(\calA)$, the $r$-th \emph{Fitting ideal} of $\calA$. For any local presentation with $b$ generators and relation matrix $C$, the ideal $\mathfrak a$ is generated by the minors of $C$ of order $b-r$. (By convention, the minor of order zero is one.) This ideal is unchanged if we replace the generating set of relations or add or remove a generator together with its defining relation. It is therefore independent of the presentation, and its formation commutes with pullback. Its zero locus $V(\mathfrak a)$ is precisely the locus where $\calA$ fails to be locally free. Indeed, if some minor is a unit, we can eliminate $b-r$ generators. Over an integral domain, any surjection from a free module of rank $r$ onto a module of rank $r$ is injective. Conversely, a free module admits a presentation with only $r$ generators. Since $\calA$ is reflexive on the smooth charts of the root orbifold, $V(\mathfrak a)$ has codimension at least three.

On the base of each chart of the root orbifold, introduce the ideal
\[
\mathfrak b=(\rho_*(\mathfrak a^N))^G\subset\sO_X.
\]
The map $\rho$ is finite, and averaging over $G$ gives a projection onto the invariant part, so $\mathfrak b$ is coherent. On overlaps, the identifications of the charts of the root orbifold differ only by a deck transformation, which fixes the invariant part. The local ideals $\mathfrak b$ therefore glue together. Whenever a factor of the covering splits into several disjoint copies, the invariant sections are naturally identified with the sections on any one of these copies. Decomposing a finite set of local generators of $\mathfrak a$ into character components, we obtain local generators $f_1,\ldots,f_s$ that are all eigenfunctions for the action of $G$. The order of each character divides $N$, so each $f_j^N$ is invariant. This yields
\begin{equation}\label{eq:fitt-powers}
(f_1^N,\ldots,f_s^N)\subset\mathfrak b\,\sO_{\rm cover}\subset\mathfrak a^N,
\end{equation}
where $\mathfrak b\,\sO_{\rm cover}$ stands for the ideal generated by pulled-back sections of $\mathfrak b$. From \eqref{eq:fitt-powers}, the set $Z=V(\mathfrak b)$ equals the image of $V(\mathfrak a)$ under the finite map $\rho$, whence $\operatorname{codim}_X Z\ge3$. We have $\Sigma\subset Z$, since $E_*$ splits locally on the locally free locus of $\calA$. Over $X^\circ$, the root orbifold is canonically identified with $X^\circ$ itself and $\calA|_{X^\circ}=E|_{X^\circ}$, which gives $Z\setminus D=\Sigma\setminus D$. If $E_*$ is a filtered bundle, then $\calA$ is locally free by \eqref{eq:pullback}, so $Z=\varnothing$.

Now order the components of $D$ and apply \cite[Th.~1.3, Defs.~2.1--2.2 and p.~611]{BierstoneMilman08} to the marked ideal $(X,X,D,\mathfrak b,1)$. This theorem applies to complex analytic manifolds, and the compactness of $X$ ensures that the process terminates after finitely many blowups. Denote the transformed ideal at each stage by $\mathfrak b_j$, starting with $\mathfrak b_0=\mathfrak b$. The center of the next blowup $\sigma$ lies in $V(\mathfrak b_j)$ and has normal crossings with the boundary already constructed. The total transform of $\mathfrak b_j$ is the product of $\mathfrak b_{j+1}$ and the ideal of the inverse image of this center. At the last stage, the transformed ideal is the unit ideal. By induction, the composite map $\pi:Y\to X$ is an isomorphism away from $Z$, and $\mathfrak b\,\sO_Y$ is an invertible ideal with zero locus $\pi^{-1}Z$. The strict transforms of the $D_i$ and the components of $\pi^{-1}Z$ together form a simple normal crossings divisor. Their union with its reduced structure is $B$, since $\Sigma\subset Z\subset D\cup\Sigma$. If $Z=\varnothing$, we may simply take $\pi=\Id_X$.

Note that $\pi$ is projective and that there exists an effective exceptional divisor $F$ with support $\pi^{-1}Z$ such that $\sO_Y(-F)$ is relatively ample. Indeed, for each nontrivial blowup $\sigma$ with exceptional divisor $F_\sigma$, the tautological line bundle $\sO(-F_\sigma)$ is relatively ample. If $F'$ is the divisor chosen at the preceding stage, the composition property of relative ampleness allows us to take $F_\sigma+m\sigma^*F'$ for $m$ sufficiently large. By compactness of the base, we can choose the same integer $m$ on all the open sets of a finite cover. (Blowing up a smooth divisor is an isomorphism, so we may omit this step in the construction of $F$.) When $\pi=\Id_X$, take $F=0$.

Next, take roots of order $N$ simultaneously along all the components of $B$ to lift $\pi$ to a morphism $f$ from the root orbifold of $(Y,B)$ to that of $(X,D)$. If the coordinates $y_a$ define the components of $B$, write
\[
z_i\comp\pi=v_i\prod_a y_a^{p_{ia}},\qquad y_a=x_a^N,
\]
where the $v_i$ are holomorphic units. Pulling the $v_i$ back to the chart of the root orbifold over $Y$, we obtain a local lift of $\pi$ by setting $w_i=v_i^{1/N}\prod_a x_a^{p_{ia}}$ and simply pulling back the remaining coordinates of $X$ from the base. This lift is equivariant with respect to the homomorphism $(\zeta_a)_a\mapsto(\prod_a\zeta_a^{p_{ia}})_i$. On overlaps, once we account for the change of defining functions, the $N$-th powers of the corresponding coordinates agree. Thus two local lifts differ only by a deck transformation on the target. Away from $B$, these transformations act freely, so the identifications on overlaps satisfy the cocycle condition there. By continuity, this condition still holds on $B$. Thus the equivariant pullbacks of $\calA$ glue together, as do their quotients by their torsion subsheaves.

Set $\calB=f^*\calA/\operatorname{torsion}$. We show that $\calB$ is locally free. Let $R$ be the local ring at a point of a chart of the root orbifold over $Y$, and let $I=(f^*f_1,\ldots,f^*f_s)$ be the ideal generated by the image of $\mathfrak a$. Since $\mathfrak b\,\sO_Y$ is invertible, the ideal generated by the image of $\mathfrak b$ in $R$ has a nonzero generator $d$. For each irreducible element of the unique factorization domain $R$, let $\nu$ denote the order of vanishing along that element. The two inclusions in \eqref{eq:fitt-powers} give
\[
N\min_j\nu(f^*f_j)\ge\nu(d)\ge N\min_j\nu(f^*f_j).
\]
Thus $d$ differs from $q^N$ only by a unit, with $q\in R$ and $I\subset(q)$. Since we also have $d\in I^N$, it follows that $(q^{-1}I)^N=R$ and hence $I=(q)$.

Now consider a presentation of the $R$-module $f^*\calA$ with $b$ generators, and let $C$ be the relation matrix. Since $f^*\calA$ is free of rank $r$ away from the boundary, $C$ has rank $c=b-r$ over the fraction field $K$ of $R$. If $c=0$, there are no nonzero relations, so suppose $c>0$. The minors of $C$ of size $c$ generate the principal ideal $I$, and because $R$ is local, a single one of them generates $I$. After permuting rows and columns, we may assume that $\det C_0$ generates $I$, where $C_0$ is the top-left $c\times c$ block; let $C_1$ be the block underneath $C_0$. Then the first $c$ columns of $C$ span $\operatorname{im}(C\otimes K)$, identifying this subspace with the graph of $C_1C_0^{-1}:K^c\to K^{b-c}$. By Cramer's rule, every entry of $C_1C_0^{-1}$ is (up to sign) a minor of $C$ of size $c$ divided by $\det C_0$. Thus every entry lies in $R$. It follows that $\operatorname{im}(C\otimes K)\cap R^b$ is the graph of $C_1C_0^{-1}$ over $R^c$, a direct summand of $R^b$. Clearing denominators shows that this graph is precisely the saturation of $\operatorname{im}C$. Thus $\calB$ is the quotient of $R^b$ by this graph and is therefore free of rank $r$.

Applying the inverse correspondence of \cite[Prop.~3.3]{JiangLi2026v2} to $\calB$, we obtain on $Y$ a locally split filtered bundle. Along the exceptional components, we retain the weights given by the characters, while along each strict transform $\widetilde D_i$, we replace $\lfloor Na\rfloor/N$ by $a$ (indeed, the characters along $\widetilde D_i$ are determined by those at general points of $\widetilde D_i$, where $\pi$ is an isomorphism). All equalities and strict inequalities between weights are preserved along each component of $B$. By \eqref{eq:div}, the result is therefore independent of the choice of splitting frame. Denote this filtered bundle by $V_*$. Since replacing $\lfloor Na\rfloor/N$ by $a$ does not change the integer part of the weight multiplied by $N$, $\calB$ remains the normalized lattice of index zero of $V_*$ on the chart of the root orbifold, by \eqref{eq:pullback}.

We now construct $\theta_Y$. In the coordinates used above to describe $f$, each $w_i$ is the product of a monomial in the variables $x_a$ and a holomorphic unit. Pulling back the analytic projectors on $L_N^{\boldsymbol0}$ provided by Lemma \ref{lem:analytic} via $f$ and then taking the quotient by torsion, we obtain a direct sum decomposition of $\calB$ indexed by the irregular values $\beta\in\Irr$. On the summand indexed by $\beta$, the pulled-back Higgs field takes the form $\D(f^*\beta)\,\Id+f^*R_\beta$. The remainder $f^*R_\beta$ is logarithmic, since $f^*(\D w_i/w_i)=\frac1N\D v_i/v_i+\sum_a p_{ia}\D x_a/x_a$ and the pulled-back endomorphisms preserve the torsion subsheaf.

Over $\pi^{-1}U$, this field on $\calB$ is precisely the pullback of $\theta$ induced by the differential of $\pi$. Let us verify that $\pi^*\theta$ extends to a meromorphic Higgs field $\theta_Y$ on $V_*$.

Choose a frame $(e_j)$ giving a local splitting of $V_*$ on $Y$. By \eqref{eq:pullback}, the change-of-frame matrix from the pullback of $(e_j)$ to the normalized frame $(\tilde e_j)$, which is a frame of $\calB$, is diagonal with monomial entries on the diagonal. Choose also a holomorphic coframe on $Y$. After we invert the defining coordinates $x_a$, its pullback is a coframe on the chart of the root orbifold. With respect to the pullbacks of $(e_j)$ and of the chosen coframe on $Y$, the matrix coefficients of the Higgs field on $\calB$ are meromorphic functions with poles only along $\prod_ax_a=0$. Away from the boundary, they represent $\pi^*\theta$ and are therefore invariant under the group of deck transformations. In particular, in their Laurent series, all exponents of the $x_a$ belong to $N\ZZ$. They thus descend to meromorphic functions of the $y_a$ and the remaining coordinates. By analytic continuation from $\pi^{-1}U$, these local extensions $\theta_Y$ agree on overlaps and satisfy $\theta_Y\wedge\theta_Y=0$.

Over $X^\circ$, there are no normal coordinates associated with $D$. Once we fix a local holomorphic coframe on $X^\circ$, the coefficients of $\theta$ are pairwise commuting endomorphisms of $E$. Their pullbacks preserve the torsion subsheaf and hence act on $\calB$, while the pulled-back differential forms remain holomorphic. Over $X^\circ$, the only irregular value is zero, even over $\Sigma\cap X^\circ$.

Let us now verify that the projectors on $\calB$ and the coefficients of the logarithmic remainders preserve each normalized lattice of $V_*$. At a general point of any exceptional component of $B$, all normalized weights are zero. By periodicity, it suffices to verify that $\calB$ itself is preserved, which follows from the construction. On the other hand, at a general point of $\widetilde D_i$, $\pi$ is an isomorphism, and the assertion for each lattice follows from Lemma \ref{lem:analytic} applied to $(E_*,\theta)$. Checking preservation in codimension one suffices, because every normalized lattice is reflexive.

If some of the $f^*\beta$ coincide modulo holomorphic functions, merge the corresponding summands as after Lemma \ref{lem:analytic}. This proves the assertion for semi-good filtered Higgs sheaves.

If $(E_*,\theta)$ is good, we choose good sets of irregular values on the root charts. The map $f$ sends a pole vector $\bm$ to $(\sum_i p_{ia}m_i)_a$. Each entry $p_{ia}$ is a nonnegative integer, so componentwise order is preserved. Whenever $w_i$ vanishes at the chosen center, its pullback is a nonunit. It follows that $\bm\ne0$ maps to a nonzero vector, while the units in the representatives still pull back to units. Pass to a common further root if necessary; this produces the decomposition asked for in Definition \ref{def:good}.
\end{proof}

\subsection{The parabolic Chern character}

When $E_*$ is a filtered bundle, we use the integral formula of Iyer and Simpson \cite[\S8.5, Eq.~(15)]{IyerSimpson2008} for real weights. With our decreasing filtration convention, their $F_{\boldsymbol\alpha}$ corresponds to $E^{-\boldsymbol\alpha}$. As in \cite[Def.~2.4]{JiangLi2026v2}, we define the \emph{parabolic Chern character} of $E_*$ through degree four by the formula
\begin{equation}\label{eq:pch}
\pch(E_*)=
\frac{\displaystyle\int_{[0,1]^m}\E^{-\sum_it_i[D_i]}
\ch(E^{-\boldsymbol t})\,\D\boldsymbol t}
{\displaystyle\int_{[0,1]^m}\E^{-\sum_it_i[D_i]}\,\D\boldsymbol t}.
\end{equation}
In Bott--Chern cohomology, we truncate the exponentials and integrate term by term. The constant term of the denominator is one. Let us first verify the plus sign in \eqref{eq:degree} when $\FF=E$. Consider a filtered line bundle of weight $a$ along the divisor $D_i$. The twist by the divisor $D_i$ occurs in $E^{-\boldsymbol t}$ if and only if $1-a\leq t_i\leq1$, an interval of length $a$. In degree two, the terms arising from the rank and the exponential cancel in \eqref{eq:pch}. For a filtered bundle of arbitrary rank, we consider the contribution to $c_1(\det E^{-\boldsymbol t})$ at a general point of each $D_i$ and obtain $\pch_1(E_*)=c_1(\det E)+\sum_i b_i(E)[D_i]$ by integration.

Now suppose that $E_*$ is a reflexive filtered sheaf. Applying Proposition \ref{prop:resolve} to $(E_*,0)$ gives a modification $\pi:Y\to X$ and a filtered bundle $V_*$. Set
\[
\pch_2(E_*)=\pi_*\pch_2(V_*).
\]
On $X\setminus Z$, the class $\pi_*\pch_2(V_*)$ agrees with the degree-four component of \eqref{eq:pch}. For any two modifications, the resulting classes agree outside the union of the images of their respective exceptional loci. Their equality on all of $X$ then follows from Lemma \ref{lem:bc}. We prove additivity under direct sums in the same way, first verifying it on the common open set and then applying Lemma \ref{lem:bc}. To integrate Bott--Chern classes, we may represent them by smooth forms or currents and pair these with $\partial\dbar$-closed forms of complementary bidegree.

In particular, if $(E_*,\theta)$ is a semi-good filtered Higgs sheaf, we can compute $\pch_2(E_*)$ using the modification provided by Proposition \ref{prop:resolve}. Set $\alpha_Y=\pch_1(V_*)$. Then
\begin{equation}\label{eq:push}
\pi_*\alpha_Y=\alpha,\qquad\pi_*(\alpha_Y^2)=\alpha^2,\qquad\pi_*\pch_2(V_*)=\pch_2(E_*).
\end{equation}
All three equalities in \eqref{eq:push} hold on $X\setminus Z$, since $\pi$ is an isomorphism there. Hence they also hold on $X$ by Lemma \ref{lem:bc}.

Let us briefly compare our definition with that of \cite[Def.~2.4]{JiangLi2026v2}. Let $X$ be a compact K\"ahler manifold and $E_*$ a regular parabolic sheaf in the sense of Jiang and Li. On $X\setminus Z$, all the lattices are locally free, and both definitions reduce to \eqref{eq:pch} in de Rham cohomology. For $k=2,4$, the restriction map $H^k(X,\CC)\to H^k(X\setminus Z,\CC)$ is injective. Indeed, successive applications of the Thom isomorphism to the smooth strata of $Z$, all of real codimension at least six, give $H_Z^k(X,\CC)=0$ for $k<6$. Thus the two definitions agree on $X$ in degrees two and four.

When $X$ is projective, it follows from \cite[Ths.~2--3]{Serre1956GAGA} that the coherent lattices $E^{\bc}$ and the morphisms between them are algebraic. We can now compare our conventions with those of Mochizuki. Take the lattice of index zero $E^{\boldsymbol0}$ and let $b=-a$ denote the weight of the increasing filtration corresponding to the weight $a\in[0,1)$ of the decreasing filtration. Along $D_i$, the formula for $\pch_1$ in \cite[Eq.~(2.1)]{Mochizuki2021good} multiplies $\rank\Gr_i^aE$ by $-b=a$.

We take the expression for $\pch_2$ from the second displayed formula in \cite[\S2.3.6]{Mochizuki2021good}. For a locally split filtration, \cite[Th.~3.2, Eq.~(8) and \S4.1]{Taher2010} shows that Mochizuki's expression for $\pch_2$ coincides with \eqref{eq:pch}. To check the coefficients, denote the inclusion by $\iota_i:D_i\hookrightarrow X$. Then $(\iota_i)_*c_1(\Gr_i^aE)$ carries coefficient $-b=a$, while $[D_i]^2$ at that same weight has coefficient $(b^2/2)\rank\Gr_i^aE=(a^2/2)\rank\Gr_i^aE$. Mochizuki sums over ordered pairs of distinct components. Along each component of $D_i\cap D_j$, the pair $\{D_i,D_j\}$ with weights $a,a'$ accordingly adds $bb'=aa'$ times the rank of the joint graded piece.

Given a reflexive filtered sheaf, apply this Chern-character comparison to $V_*$ on the modification $\pi:Y\to X$ from Proposition \ref{prop:resolve}. Both $\pi$ and $X$ are projective, so $Y$ is projective as well. These formulas for $\pch_1$ and $\pch_2$ match on $X\setminus Z$. Injectivity of restriction in de Rham cohomology in degrees two and four then carries the equality to $X$.

\subsection{Residues of the logarithmic remainders}
\begin{lemma}\label{lem:res}
Consider a connected root chart of order $e$ as in Lemma \ref{lem:analytic}, together with a rank-$s$ summand having irregular value $\act$. Assume that the component $D_{i,e}=\{w_i=0\}$ of the covering divisor is connected, and let $A_i$ be the coefficient of $\D w_i/w_i$ in $R_\act$. Then the polynomial
\[
P_i(T)=\det(TI-A_i)\big|_{w_i=0}
\]
is constant along $D_{i,e}$ and independent of $\bc$. We compute it on the direct summand corresponding to $\act$ in the lattice $L_e^{\bc}$. To define this polynomial, we first extend the coefficients of $\det(TI-A_i)$ holomorphically from the open set where the lattice is locally free. Even at points where the lattice is not locally free, we still have $\deg P_i=s$, regardless of the dimension of its fiber.

If $\rho$ is the map obtained by a further extraction of roots, of the form $w_j=u_j^q$ in the normal directions, then the polynomial $P'_i$ associated with the pullback of the summand satisfies
\begin{equation}\label{eq:rescale-res}
P'_i(T)=q^s\rho^*P_i(T/q)\qquad\text{on }u_i=0.
\end{equation}
\end{lemma}

\begin{proof}
First choose a meromorphic representative of $\act$. For each $\bc$, let $M$ denote the direct summand corresponding to $\act$ in $L_e^{\bc}$. By Lemma \ref{lem:analytic}, $A_i$ preserves $M$, so the coefficients of $\chi_i(T)=\det(TI-A_i)$ are holomorphic wherever $M$ is locally free. Because $M$ is a direct summand of a reflexive sheaf, its nonfree locus has codimension at least three. Hartogs' theorem then extends the coefficients of $\chi_i$ holomorphically across the whole chart. Off the covering divisor, $A_i$ does not depend on $M$, so the identity theorem makes the extended polynomials coincide. Also, shifting the representative by a holomorphic function $h$ replaces $A_i$ with $A_i-w_i(\partial h/\partial w_i)I$. As a result, $P_i=\chi_i|_{D_{i,e}}$ is unaffected by the choice of representative of $\act$.

Next we prove \eqref{eq:rescale-res}. Take the representative $\rho^*\act$ on the further root, and write $A_i'$ for the $\D u_i/u_i$-coefficient of the pulled-back remainder. Since $\rho^*(\D w_i/w_i)=q\,\D u_i/u_i$, the matrices $A'_i$ and $q\rho^*A_i$ are conjugate on the locally free locus away from the covering divisor. On this open set, we have
\[
\det(TI-A'_i)=q^s\rho^*\chi_i(T/q)
\]
by invariance of the determinant under conjugation. By Hartogs' theorem, the coefficients of both polynomials are holomorphic on the entire chart. Setting $u_i=0$ gives \eqref{eq:rescale-res} (note that the change of frame in \eqref{eq:pullback} need not be invertible along $u_i=0$).

We now show that $P_i$ is constant by comparing the regular parts of the eigenvalues along transverse disks. Set $D_i^\circ=D_i\setminus(Z\cup\bigcup_{j\ne i}D_j)$, where $Z$ is as in Proposition \ref{prop:resolve}. In a chart of order $e$, denote by $P_{i,\act}$ the polynomial $P_i$ for the summand under consideration, of rank $s_\act$. If $y\in D_{i,e}$ lies over $x\in D_i^\circ$, form the monic polynomial of degree $r$
\[
Q_{i,y}(T)=\prod_{\act\in\Irr}e^{-s_\act}P_{i,\act}(eT)\big|_y.
\]
We show that $Q_{i,y}$ depends only on $x$.

Take two root charts of orders $e$ and $e'$, respectively, and points $y,y'$ in the respective charts lying over $x$. Let $\delta$ be a holomorphic disk transverse to $D_i$ at $\delta(0)=x$, and set $m=\operatorname{lcm}(e,e')$. After shrinking the disk if necessary, we can lift the map $t\mapsto\delta(t^m)$ to each of the two charts so that the lifts pass through $y$ and $y'$, respectively. Indeed, in the first chart, the defining function of $D_i$ has a simple zero on the disk. The normal coordinate of the lift is therefore of the form $w_i(t)=t^{m/e}u(t)$, where $u$ is a holomorphic unit. The other ramified coordinates are roots of holomorphic units. It suffices to choose the branches according to the prescribed values at $y$ so that they take those values at $t=0$. In the second chart, the normal coordinate is $\widetilde w_i(t)=t^{m/e'}\widetilde u(t)$, where $\widetilde u$ is a holomorphic unit, and we choose the branches of the other roots so that the lift passes through $y'$.

Now pull back $\theta$ by $t\mapsto\delta(t^m)$ and evaluate the resulting form on $t\partial_t$. On the summand indexed by $\act$ in the first chart, this operator acts by
\[
t\frac{\D a}{\D t}I+C_\act(t),\qquad C_\act(0)=\frac me A_i(y),
\]
where $a$ is the pullback of the representative of $\act$. By \eqref{eq:pullback}, Proposition \ref{prop:resolve}, and Lemma \ref{lem:analytic}, each summand indexed by $\act$ admits a frame near $y$ in which the matrix $C_\act$ remains holomorphic at the origin. Indeed, $tw_i'(t)/w_i(t)=m/e+tu'(t)/u(t)$, and evaluating the other differential forms of the logarithmic coframe on $t\partial_t$ gives functions that all vanish at the origin. Hence $\prod_\act\det(TI-C_\act(t))$ tends to $m^rQ_{i,y}(T/m)$, and $\prod_{\act'}\det(TI-C'_{\act'}(t))$ tends to $m^rQ_{i,y'}(T/m)$ in the second chart.

For $t\ne0$, both charts give the eigenvalues (counted with multiplicities) of the same endomorphism. Matching them up gives equalities
\[
t\frac{\D a}{\D t}+\mu(t)=t\frac{\D a'}{\D t}+\mu'(t),
\]
where $a'$ comes from the second chart and $\mu(t),\mu'(t)$ are eigenvalues of $C_\act(t)$ and $C'_{\act'}(t)$ respectively. Both of these stay uniformly bounded. Only finitely many differences $a-a'$ appear. For each such difference, the modulus of $t\,\D(a-a')/\D t$ blows up if $a-a'$ has a pole, and tends to zero if it does not. Once $|t|$ is small enough, a matched pair can happen only if $a-a'$ is holomorphic. It follows that $\mu(t)-\mu'(t)$ shrinks to zero uniformly across all matched pairs. Comparing elementary symmetric functions forces $m^rQ_{i,y}(T/m)=m^rQ_{i,y'}(T/m)$, which settles the claim.

Write $Q_i(x,T)=Q_{i,y}(T)$. The coefficients of $Q_i$ are holomorphic on $D_i^\circ$, since the map $D_{i,e}\to D_i$ is locally biholomorphic over $D_i^\circ$. Near every point of $D_i$, including a crossing or a point of $Z$, the coefficients of $\prod_\act e^{-s_\act}P_{i,\act}(eT)$ are holomorphic on a finite root chart and bounded after shrinking the base chart. Hence the coefficients of $Q_i$ are locally bounded near $D_i\setminus D_i^\circ$ and extend holomorphically to $D_i$ by the removable singularities theorem. Since $D_i$ is compact and connected, $Q_i(x,T)$ is independent of $x$. Write $Q_i(T)$ for the resulting polynomial.

On the given chart every root of $P_{i,\act}$ over $D_i^\circ$ is therefore $e$ times a root of $Q_i$. Even allowing roots of arbitrary multiplicity, there are only finitely many monic polynomials of degree $s_\act$ whose roots all belong to the finite set $\{e\lambda:Q_i(\lambda)=0\}$. By density and continuity, each coefficient of $P_{i,\act}$ takes only finitely many values on all of $D_{i,e}$. By connectedness, $P_{i,\act}$ is therefore constant.
\end{proof}

\begin{remark}
The characteristic polynomial $P_i$ does not determine the rank of the residue after normalization. Consider again the logarithmic example immediately following \eqref{eq:theta}, with weights $0,1/2$ and relations $A_1e_1=e_2$ and $A_1e_2=0$. Pass to the cover $z=w^2$. Omitting pullback symbols, we obtain the normalized frame $u_1=e_1$, $u_2=w^{-1}e_2$ by \eqref{eq:pullback}. The coefficient of $\D w/w$ sends $u_1$ to $2wu_2$ and $u_2$ to zero. On the normalized lattice, the residue drops to rank zero, in contrast to rank one on the original lattice; yet both characteristic polynomials equal $T^2$.
\end{remark}

\begin{example}\label{ex:cover}
Consider the cover $z=w^2$. On it, place two rank-one summands of weight zero, spanned by $v_\pm$ and equipped with Higgs fields $\pm\D(1/w)$, that the deck transformation swaps. Downstairs, the frame $e_1=v_++v_-$, $e_2=w(v_+-v_-)$ carries weights $0,1/2$, and the Higgs field acts by
\[
\theta e_1=-e_2\,\D z/(2z^2),\qquad\theta e_2=-e_1\,\D z/(2z).
\]
Upstairs, the normalized frame is $e_1,w^{-1}e_2$. Now tensor with a weight-zero logarithmic summand carrying Higgs field $N\,\D y/y$, where $N$ is a constant nilpotent endomorphism. This gives an example in which an irregular term and a logarithmic term occur simultaneously at the intersection point $z=y=0$.
\end{example}

\subsection{Tensor products and duals}\label{sec:tensor}

Let $(E_{1,*},\theta_1)$ and $(E_{2,*},\theta_2)$ be two filtered Higgs sheaves of respective ranks $r_1,r_2>0$. Denote their \emph{reflexive filtered tensor product} by $T_*=E_{1,*}\otimes E_{2,*}$. Inside $(E_1\otimes E_2)^{**}(*D)$, set
\begin{equation}\label{eq:tensor}
T^{\bc}=\Bigl(\sum_{\ba+\bt=\bc}\operatorname{im}(E_1^{\ba}\otimes E_2^{\bt}\longrightarrow (E_1\otimes E_2)^{**}(*D))\Bigr)^{**}.
\end{equation}
Put $T=T^{\boldsymbol0}$ and $F_i^aT=T^{a\be_i}$. The Higgs field on the tensor product is $\theta_1\otimes I+I\otimes\theta_2$. For the \emph{filtered dual} of $(E_*,\theta)$, we take the Higgs field $-{}^t\theta$ and the lattices
\[
(E_*^\vee)^{\bc}=\Bigl\{\xi\in E^\vee(*D)\ \Big|\ \xi(E^{\ba})\subseteq\sO_X\Bigl(-\sum_i\lceil a_i+c_i\rceil D_i\Bigr)\ \text{for all }\ba\Bigr\}.
\]
Here $E^\vee$ is the usual dual of the sheaf $E$. By periodicity, in both constructions it suffices to let $\ba$ range over $[0,1)^m$. For fixed $\bc$, this yields only finitely many distinct images or conditions. The lattices of the dual are all reflexive, since each is the intersection of finitely many dual sheaves twisted by line bundles.

\begin{lemma}\label{lem:tensor}
For filtered Higgs sheaves, we have
\[
\mu_\omega(T_*)=\mu_\omega(E_{1,*})+\mu_\omega(E_{2,*}),\qquad
\mu_\omega(E_*^\vee)=-\mu_\omega(E_*).
\]
Tensor products, duals, symmetric powers, and nonzero exterior powers preserve semi-goodness. Applied to semi-good filtered Higgs bundles, these operations again yield semi-good filtered Higgs bundles.
\end{lemma}
\begin{proof}
Take splitting frames $(e_j)$ and $(f_k)$ with respective weights $a_{ij}$ and $b_{ik}$. The module of coefficients of $e_j\otimes f_k$ in \eqref{eq:tensor} is generated by $\prod_i z_i^{\lceil c_i-a_{ij}-b_{ik}\rceil}$. Indeed,
\[
\lceil a_i-a_{ij}\rceil+\lceil c_i-a_i-b_{ik}\rceil\geq\lceil c_i-a_{ij}-b_{ik}\rceil,
\]
with equality for every $i$ when $a_i=a_{ij}$. Similarly, in the dual lattice, the module of coefficients of $e_j^\vee$ is generated by $\prod_i z_i^{\lceil c_i+a_{ij}\rceil}$. To see this, it suffices to test the condition on $E^{\ba}$ with $a_i=a_{ij}$ and use \eqref{eq:lattice} for the remaining indices. In both cases, writing $v$ for the frame vector and $u_i$ for the quantity $a_{ij}+b_{ik}$ or $-a_{ij}$, we obtain a splitting frame of the lattice of index zero by taking
\begin{equation}\label{eq:tensor-frame}
\Bigl(\prod_i z_i^{-\lfloor u_i\rfloor}\Bigr)v
\quad\text{of weights}\quad u_i-\lfloor u_i\rfloor.
\end{equation}

These formulas hold outside an analytic subset of codimension at least two. By reflexivity and the finiteness of the jumps on every bounded set, the inclusions, periodicity, left continuity, and intersection formula in Definition \ref{def:sheaf} therefore hold everywhere. When $0\leq a\leq1$, the quotient $T/T^{a\be_i}$ is annihilated by the ideal of $D_i$. Consider a local section of $T$ lifting a torsion section on $D_i$. This local section belongs to $T^{a\be_i}$ outside a subset of $X$ of codimension at least two and hence everywhere by reflexivity. The same argument applies to the dual. This proves saturation. Passing to the double dual allows us to extend the induced Higgs field meromorphically, and integrability, which holds on a dense open set, thus holds everywhere.

At a general point of $D_i$, set $m_i=\sum_{j,k}\lfloor a_{ij}+b_{ik}\rfloor$. Taking determinants in \eqref{eq:tensor-frame} gives
\[
\det T\simeq(\det E_1)^{\otimes r_2}\otimes(\det E_2)^{\otimes r_1}\otimes\sO_X\Bigl(\sum_i m_iD_i\Bigr).
\]
Since $b_i(T)=r_2 b_i(E_1)+r_1 b_i(E_2)-m_i$, the integer parts cancel in \eqref{eq:degree}. For the dual, the same cancellation occurs with $u_i=-a_{ij}$, and the resulting degree is the negative of the original degree.

Normalized pullback commutes with both constructions. Indeed, on a chart of the root orbifold of order $e$, consider the exponent of $w_i$ in the coefficient of the vector $\rho^*v$ for the lattice of index $\bc$. This exponent is $\lceil c_i-eu_i\rceil$, whether we first apply \eqref{eq:tensor-frame} or first normalize the factors. This follows from \eqref{eq:pullback} and the identity
\[
e\lfloor u_i\rfloor+\lfloor e(u_i-\lfloor u_i\rfloor)\rfloor=\lfloor eu_i\rfloor.
\]
Here again, it suffices to check the equality in codimension one.

Now suppose that all the factors are semi-good. Choose a common chart for root extraction and apply Lemma \ref{lem:analytic}. The tensor products of the projectors onto the direct summands preserve each lattice in \eqref{eq:tensor}, since they act on the sum appearing there and hence on its double dual. On the summand indexed by $(\act,\mathfrak b)$, the irregular value is $\act+\mathfrak b$ and the logarithmic remainder is $R_\act\otimes I+I\otimes R_{\mathfrak b}$. By the same argument, its coefficients preserve each lattice. For the dual, we take the transposed projectors, the irregular value $-\act$, and the remainder $-{}^tR_\act$. The condition on $\xi$ in the definition shows that each lattice of the dual is preserved. As indicated after Lemma \ref{lem:analytic}, we group together the summands with the same irregular value.

Finally, in a tensor power, the lattices expressed in a splitting frame depend only on the sum of the weights and are independent of the parenthesization. Permutations of the factors therefore induce filtered Higgs automorphisms, first in codimension one and then everywhere. We define the symmetric and exterior powers as the images of the symmetrization and antisymmetrization idempotents, respectively. Lemma \ref{lem:analytic} applies to both.
\end{proof}

\begin{remark}
Even on a pair consisting of a compact manifold and a divisor, the tensor product of two good filtered Higgs line bundles need not be good. On $X=\mathbb P^1\times\mathbb P^1$, take affine coordinates $z_1,z_2$ on the two factors, respectively, and set $D=\{z_1=0\}\cup\{z_2=0\}$. Equip the two trivial line bundles with zero weights and take $\D(1/z_1)$ and $\D(1/z_2)$ as their respective Higgs fields. At the intersection point, the irregular value of their tensor product is $1/z_1+1/z_2$. After $z_i=w_i^e$ it has pole order $e$ on each axis, but multiplying any representative by $w_1^ew_2^e$ gives a function vanishing at the origin. Thus it has no pole vector.

For an example involving differences of irregular values, take the four values of \cite[\S2.1.1.4, p.~27]{Mochizuki2011},
\[
\act_1=\frac1{z_1},\qquad \act_2=\frac2{z_1},\qquad
\act_3=\frac{3(1+z_2)}{z_1},\qquad \act_4=\frac{4(1+z_2)}{z_1}.
\]
On a small bidisc with $D=\{z_1=0\}$ the direct sum of the four lines of weight zero with Higgs fields $\D\act_j$ is good. But the endomorphism bundle has irregular values $\act_4-\act_3$ and $\act_2-\act_1$, and the second exterior power has $\act_4+\act_1$ and $\act_3+\act_2$. In each pair the difference is $z_2/z_1$, which has no pole vector at the origin, even after taking roots. Indeed, the leading coefficient vanishes there. The values in each pair are forced, since the valuation argument in the proof of Lemma \ref{lem:analytic} applied to the identity between two decompositions on a common root chart rules out any component between distinct irregular values. Both bundles are semi-good.
\end{remark}

\section{Model metric}\label{sec:model-metric}

\subsection{Construction for filtered Higgs bundles}\label{sec:model}

Throughout this subsection, let $(E_*,\theta)$ be a semi-good filtered Higgs bundle on $(X,D)$, so $U=X\setminus D$. In Section \ref{sec:dual} we shall apply the construction to the bundle $(V_*,\theta_Y)$ on the modification $(Y,B)$ of Proposition \ref{prop:resolve}.

For a parabolic bundle on a Gauduchon surface, Li and Tian \cite[Prop.~2.10]{LiTian2025} construct a reference metric with bounded contracted Chern curvature. Our \emph{model metric} $K$ will serve as the initial metric for the Dirichlet problem. We estimate $F_K$ and $[\theta,\theta^{\dagger_K}]$ separately to control the integrals of their pointwise norms against the absolute values of functions of class $W^{1,2}$ (see \eqref{eq:model-dual}).

Let $\sigma_i$ be the canonical section of $\sO(D_i)$ (see \eqref{eq:line}) and set $t_i=1-\log|\sigma_i|^2$. Define two functions on $U$ by
\begin{equation}\label{eq:barrier}
P=1+\sum_i\frac{1}{|\sigma_i|^2t_i^2},\qquad L=1+\sum_i\log t_i.
\end{equation}
On any smaller divisor chart, using the notation $\tau_i$ and $W$ of \eqref{eq:d}, we see that $P$ is comparable to $P_0=1+\sum_{i\leq\ell}|z_i|^{-2}\tau_i^{-2}$ and that $L=1+\log W+O(1)$. It follows that
\begin{equation}\label{eq:p}
PL\in L^1(X,\D V_\omega),\qquad-\Delta L\geq bP-C
\end{equation}
for a suitable constant $b>0$. To see why, integrate $(1+\log\tau_i)/(|z_i|^2\tau_i^2)$ in $z_i$; a constant multiple of $\int_2^\infty(1+\log t)t^{-2}\D t$ bounds the result, and distinct normal variables integrate separately. For the second estimate, note that $\Delta t_i$ stays bounded and $\partial t_i=-\D z_i/z_i+O(1)$ near $D_i$. We then sum $-\Delta\log t_i=|\partial t_i|^2/t_i^2-\Delta t_i/t_i$ over all $i$ to recover $-\Delta L\geq bP-C$.

Next, introduce
\[
\varphi=2+\sum_it_i,\qquad l=1+\log\varphi,\qquad\gamma=\omega+\sum_i\frac{\I\partial t_i\wedge\dbar t_i}{t_i^2}.
\]
We have $l\asymp L$, while $\ddc\varphi$ extends smoothly across $D$. On every smaller divisor chart, $\gamma$ is comparable to $\omega+\sum_{i\leq\ell}\I\,\D z_i\wedge\D\bar z_i/(|z_i|^2\tau_i^2)$. Thus $\La\gamma\asymp P$ and we have
\begin{equation}\label{eq:moments}
\int_Ul^q\gamma^k\wedge\omega^{n-k}<\infty\quad(0\leq k\leq n,\ q\geq0).
\end{equation}
\begingroup\emergencystretch=2em
Indeed, each normal direction occurs at most once among the singular factors in any term of $\gamma^k$, and $\int_2^\infty(1+\log t)^qt^{-2}\D t<\infty$ for every $q\geq0$.
\par\endgroup

We denote by $\gamma[v]$ the value of the Hermitian form associated with $\gamma$ on the tangent vector $v$. Inequalities between forms of type $(1,1)$ with values in Hermitian endomorphisms are always understood \emph{in the sense of Griffiths} (we compare the values obtained by evaluating the forms on a tangent vector and a vector in the fiber).

To estimate the energy of orthogonal projections later on, we shall study the integral of $|F_K|_{K,\omega}$ with respect to $\D V_\omega$. Computing the second Chern character also calls for control of wedge products of curvature forms. Taken alone, $|F_K|_{K,\omega}\leq CP$ gives only an order-$P^2$ bound on $F_K\wedge F_K$, yet $|z_i|^{-4}\tau_i^{-4}$ is not locally integrable. So we bound $\I F_K$ as a $(1,1)$-form as well.

\begin{proposition}\label{prop:model}
There exists a smooth Hermitian metric $K$ on $E|_U$ with $\det K=k_E$ satisfying \eqref{eq:log} and
\begin{equation}\label{eq:model}
|F_K|_{K,\omega}+|[\theta,\theta^{\dagger_K}]|_{K,\omega}\leq CP.
\end{equation}
We can also choose $K$ so that
\begin{gather}
\norm{[\theta(v),\theta(v)^{\dagger_K}]}_{\op,K}\leq C\gamma[v],\label{eq:comm}\\
\pm\I F_K\leq C\mathcal TI,\qquad
\mathcal T=\ddc a+C_0(\gamma+l^4\omega)\geq0,\qquad|a|\leq Cl\label{eq:T}
\end{gather}
for some smooth real-valued function $a$ on $U$ and constants $C,C_0$, where \eqref{eq:comm} holds for all $v\in T^{1,0}U$.
\end{proposition}

\begin{proof}
\emph{Local generators.} Fix a chart obtained by taking roots of order $e$. For each irregular value $\act$, Lemma \ref{lem:analytic} provides a splitting frame $(u_j)$ for the direct summand indexed by $\act$ in the normalized pullback. The weights of this frame are $b_{ij}\in[0,1)$. Write the logarithmic remainder in \eqref{eq:formal} as
\[
R_\act=\sum_{i\leq\ell}A_i\,\D w_i/w_i+\sum_{p>\ell}A_p\,\D w_p.
\]
The coefficients $A_1,\ldots,A_n$ are holomorphic, commute pairwise, and preserve all the filtrations. By Lemma \ref{lem:res}, the polynomial $P_i(T)=\det(TI-A_i)|_{w_i=0}$ is independent of the base point for every $i\leq\ell$. As $\lambda$ ranges over the distinct roots of $P_i$, choose pairwise disjoint closed disks centered at the respective roots $\lambda$ and give their boundaries $\gamma_{i,\lambda}$ the positive orientation. After shrinking the chart, we may assume that no eigenvalue of $A_i$ lies on any of the contours $\gamma_{i,\lambda}$, since the coefficients of $\det(TI-A_i)$ are holomorphic. By the argument principle, the number of eigenvalues inside $\gamma_{i,\lambda}$, counted with multiplicity, equals the multiplicity of $\lambda$ as a root of $P_i$. At every point of the chart, the union of these disks contains the entire spectrum of $A_i$.

Each spectral projection
\[
P_{i,\lambda}=\frac{1}{2\pi\I}\int_{\gamma_{i,\lambda}}(\zeta I-A_i)^{-1}\D\zeta
\]
is holomorphic and preserves each flag, since the resolvent preserves every subspace invariant under $A_i$. All $P_{i,\lambda}$ commute both pairwise and with every $A_p$. For each tuple $\bl=(\lambda_1,\ldots,\lambda_\ell)$, the operators $P_{\bl}=\prod_{i\leq\ell}P_{i,\lambda_i}$ are pairwise annihilating idempotents obeying $\sum_{\bl}P_{\bl}=I$. Define
\[
N_i=A_i-\sum_{\bl}\lambda_iP_{\bl},\qquad N_i^r=w_iB_i.
\]
Let us verify that $B_i=w_i^{-1}N_i^r$ is holomorphic and preserves each lattice of the $\act$-summand. Denote the rank of this summand by $s$, and expand $\det(xI-N_i)=x^s+\sum_{k=0}^{s-1}c_kx^k$. Over $w_i=0$, the operator $N_i$ acts on the generalized $\lambda$-eigenspace of $A_i$ as $A_i-\lambda I$. It follows that $\det(xI-N_i)|_{w_i=0}=x^s$, which implies that $w_i$ divides every $c_k$ with $0\leq k<s$. Now multiply the Cayley--Hamilton identity for $N_i$ by $N_i^{r-s}$ and divide by $w_i$. This gives
\[
B_i=-\sum_{k=0}^{s-1}(c_k/w_i)N_i^{r-s+k}.
\]
Since $N_i$ preserves each lattice and commutes with all the $A_p$ and $P_{\bl}$, so does $B_i$. Here $r\ge s$, so all the exponents $r-s+k$ in the formula for $B_i$ are nonnegative. The formula for $B_i$ remains valid even at points where the rank of a power of the residue jumps.

Set $\hat\tau_i=1-\log|w_i|^2$. For each choice of $\act,\bl,j$ and $\bm=(m_1,\ldots,m_\ell)$, consider the column vector
\begin{equation}\label{eq:generators}
\Big(\prod_{i\leq\ell}w_i^{-b_{ij}}\hat\tau_i^{m_i}\Big)N_1^{m_1}\cdots N_\ell^{m_\ell}P_{\bl}u_j,\qquad0\leq m_i<r.
\end{equation}
Fix branches of the $w_i^{-b_{ij}}$ on a simply connected sector of the cover disjoint from the divisor. If the chart does not meet $D$, the products in \eqref{eq:generators} are empty and it suffices to take a holomorphic frame.

\emph{Quotient metric.} Take a finite cover of $X$ by charts $U_\nu$ as in \eqref{eq:generators}. Choose nonnegative functions $\rho_\nu\in C_c^\infty(U_\nu)$ such that $\sum_\nu\rho_\nu>0$ throughout $X$. Set $q_\nu=\exp(-1/\rho_\nu)$ where $\rho_\nu>0$ and $q_\nu=0$ elsewhere, then normalize by setting $\chi_\nu=q_\nu/(\sum_\mu q_\mu^2)^{1/2}$.

Now let $x\in U$. Since the cover is finite, we can choose a simply connected neighborhood $\Omega\subset U$ of this point contained in all the relevant charts $U_\nu$ (those for which $x\in\operatorname{supp}\chi_\nu$) and disjoint from all the other supports. Denote by $d_\nu$ the degree of the cover obtained by taking roots over $U_\nu$. On each sheet over $\Omega$, choose branches of the $w_i^{-b_{ij}}$, regard the columns in \eqref{eq:generators} as sections of $E|_\Omega$, and multiply each by $\chi_\nu/\sqrt{d_\nu}$. For indices such that $\chi_\nu|_\Omega=0$, add zero columns. These columns define a morphism $S$ from the trivial bundle with its standard Hermitian metric to $E|_\Omega$.

In a local frame, set $G=SS^*$, where $S^*$ denotes the conjugate transpose. Continuation merely permutes the sheets and multiplies each column by a scalar of modulus one, so $G$ is globally well defined. For $\bm=0$, summing the columns in \eqref{eq:generators} over the indices $\bl$ gives $(\prod_iw_i^{-b_{ij}})u_j$. The columns of $S$ therefore span each fiber of $E|_U$ (since $\sum_\nu\chi_\nu^2=1$), so $h=G^{-1}$ is a smooth metric on $E|_U$. If we change the frame of $E$ by a matrix $C$, then $S$ becomes $C^{-1}S$ and $h$ becomes $C^*hC$.

Note that $h$ is the \emph{quotient metric} induced by $S$, that is, $|y|_h=\min_{Sz=y}|z|$ for every vector $y$ in the target space. Indeed, the adjoint $S^\dagger=S^*h$ satisfies $SS^\dagger=Gh=I$. If $Sz=y$, we can write $z=S^\dagger y+x$ with $x\in\ker S$. By orthogonality, $|z|^2=|S^\dagger y|^2+|x|^2=|y|_h^2+|x|^2$.

We now estimate the behavior of $h$ near a point $x\in D$. On the base, choose a chart centered at $x$ and a splitting frame $(e_k)$ with weights $a_{ik}$. On a sector in $U$, use the frame $f_k=\prod_iz_i^{-a_{ik}}e_k$. It is holomorphic and orthonormal with respect to $\met$ (see \eqref{eq:d}). After shrinking the chart, we may assume that every cutoff function $\chi_\nu$ that occurs satisfies $x\in\operatorname{supp}\chi_\nu$. In each chart $U_\nu$, renumber the branches of $D$ through $x$ to agree with the numbering in the fixed chart. For each branch $D_i$ through $x$, the quotient $w_i^e/z_i$ is a holomorphic unit. In the frame $(f_k)$, each column of $S$ takes the form $\chi_\nu Qb$, where $Q=\prod_i\hat\tau_i^{m_i}$. The vector $b$ is holomorphic on the sector and incorporates the factor $d_\nu^{-1/2}$. The component with index $k$ of $b$ is the product of a holomorphic function on the cover and powers of the coordinates $w_i$ corresponding to the branches of the divisor through $x$. The exponents of these powers are
\[
\beta_i=\{ea_{ik}\}-b_{ij}+\mathbf1_{\{ea_{ik}\}<b_{ij}}\ \in[0,1).
\]
Here $\{ea_{ik}\}=ea_{ik}-\lfloor ea_{ik}\rfloor$ denotes the fractional part. To verify the formula for $\beta_i$, write $N_1^{m_1}\cdots N_\ell^{m_\ell}P_{\bl}u_j=\sum_kT_{kj}\tilde e_k$ in the normalized frame of \eqref{eq:pullback}. Over a smaller chart, the powers of the holomorphic units on the cover and their derivatives are bounded. In the case of a single normal variable, we obtain, up to a unit,
\[
w^{-b_j}\sum_kT_{kj}\tilde e_k=\sum_kw^{-b_j-\lfloor ea_k\rfloor}z^{a_k}T_{kj}f_k=\sum_kw^{\{ea_k\}-b_j}T_{kj}f_k.
\]
The endomorphism $N_1^{m_1}\cdots N_\ell^{m_\ell}P_{\bl}$ preserves all the filtrations, so $w$ divides $T_{kj}$ whenever $\{ea_k\}-b_j<0$ (see \eqref{eq:div}). In the case of several variables, $T_{kj}$ is divisible by the product of the coordinates $w_i$ over all indices such that $\{ea_{ik}\}<b_{ij}$. Factoring out this product gives the indicator term in the expression for $\beta_i$.

For branches of $D$ that do not pass through $x$, the corresponding factors are bounded in $b$ and smooth in $Q$. Near $D$, set $R=\min_{i\leq\ell}|z_i|$ and $T=1-\log R^2$. In the frame $(f_k)$, there exist $\delta>0$ and an integer $M$ such that
\begin{equation}\label{eq:der-b}
|b|\leq C,\qquad|\D b|\leq CR^{-1+\delta},\qquad Q\leq CT^M,\qquad cI\leq G\leq CT^{2M}I.
\end{equation}
To see this, differentiate the holomorphic factors on the cover with respect to the base coordinates. The resulting derivatives are bounded in absolute value by $CR^{-1+1/e}$. Likewise, the absolute value of the derivative of $w_i^{\beta_i}$, when $\beta_i>0$, is bounded by $CR^{-1+\beta_i/e}$. Take $\delta$ to be the minimum of $1/e$ and all positive ratios $\beta_i/e$ occurring across the finitely many charts and columns. For the third bound, it suffices to pick $M\ge\sum_im_i$ uniformly over all columns, because $\hat\tau_i\le CT$. Adding $\chi_\nu^2Q^2bb^*$ over all columns gives $G\le CT^{2M}I$.

For the lower bound $G\ge cI$, choose an index $\nu$ such that $\chi_\nu$ stays bounded away from zero near $x$, and fix a sheet over the sector. Let $C_\nu$ be the matrix in $(f_k)$ of the frame given by $(\prod_iw_i^{-b_{ij}})u_j$ across all irregular summands. Applying \eqref{eq:div} to the inverse filtered change of frame shows that $C_\nu^{-1}$ has bounded entries. Indeed, a factor $w_i^{b_{ij}-\{ea_{ik}\}}$ with $b_{ij}<\{ea_{ik}\}$ is multiplied by an entry divisible by $w_i$. Summing the columns of $S$ with $\bm=0$ over $\bl$ gives $(\chi_\nu/\sqrt{d_\nu})C_\nu$. Thus $(\chi_\nu/\sqrt{d_\nu})C_\nu=SA$ for a fixed matrix $A$ with entries zero or one, and $cI\le(\chi_\nu^2/d_\nu)C_\nu C_\nu^*\le\|A\|_{\op}^2G$. Since $T\le W$ and $(f_k)$ is orthonormal for $\met$, inverting \eqref{eq:der-b} gives \eqref{eq:log} for $h$.

\emph{The norm of the Chern curvature.} For each column $v=\chi_\nu Qb$ of $S$ we have $|G^{-1/2}v|\leq1$, since $vv^*\le G$. Three further estimates hold as well:
\[
|\D\log Q|\leq C\sqrt P,\qquad|\partial\dbar\log Q|\leq CP,\qquad T^MR^{-1+\delta}\leq C\sqrt P.
\]
Off $D$, we have $\partial\hat\tau_i=-\D w_i/w_i$ and $\partial\dbar\hat\tau_i=0$; differentiating $\log Q=\sum_im_i\log\hat\tau_i$ produces the bounds on $\D\log Q$ and $\partial\dbar\log Q$. As for $T^MR^{-1+\delta}\le C\sqrt P$, combine $\sqrt P\geq c/(RT)$ with the fact that $T^{M+1}R^\delta$ is bounded. Abbreviate $b'=\chi_\nu b$. From \eqref{eq:der-b}, we get $\D v=(\D\log Q)v+Q\D b'$, where $Q\D b'=O(\sqrt P)$. Given any two coordinates $z_p,z_q$, compute
\[
v_{p\bar q}=\frac{Q_{p\bar q}}{Q}v+(\partial_p\log Q)Qb'_{\bar q}+(\partial_{\bar q}\log Q)Qb'_p+Qb'_{p\bar q}.
\]
Note that $Q_{p\bar q}/Q=(\log Q)_{p\bar q}+(\log Q)_p(\log Q)_{\bar q}=O(P)$. The product of any first derivative of $\log Q$ with either of the two terms $Qb'_{\bar q},Qb'_p$ is also $O(P)$. Since $b$ is holomorphic, we have $b'_{p\bar q}=(\chi_\nu)_{p\bar q}b+(\chi_\nu)_{\bar q}b_p$, hence $Qb'_{p\bar q}=O(\sqrt P)$. Using also $|G^{-1/2}v|\le1$ and $G\ge cI$, we obtain
\[
|G^{-1/2}\D v|\le C\sqrt P,\qquad|G^{-1/2}v_{p\bar q}|\le CP.
\]
Write $G=\sum_v vv^*$, where $v$ ranges over the columns of $S$. The differential of $vv^*$ is $(\D v)v^*+v(\D v)^*$, and the mixed partial derivatives of $G$ are given by
\[
G_{p\bar q}=\sum_v(v_{p\bar q}v^*+v_pv_q^*+v_{\bar q}v_{\bar p}^*+vv_{q\bar p}^*).
\]
For any two vectors $u,w$, the matrix $G^{-1/2}uw^*G^{-1/2}$ has norm $|G^{-1/2}u|\,|G^{-1/2}w|$. Applying the estimates for $v$, $\D v$, and $v_{p\bar q}$ to each product, we find
\[
|G^{-1/2}(\D G)G^{-1/2}|\leq C\sqrt P,\qquad|G^{-1/2}(\partial\dbar G)G^{-1/2}|\leq CP.
\]
In the frame $(f_k)$, we have $h^{-1}\partial h=-(\partial G)G^{-1}$. The coefficient of $\D z_p\wedge\D\bar z_q$ in $F_h$ is therefore
\[
(F_h)_{p\bar q}=G_{p\bar q}G^{-1}-G_pG^{-1}G_{\bar q}G^{-1}.
\]
Notice that $|(F_h)_{p\bar q}|_h$ is just the standard matrix norm of $G^{-1/2}(F_h)_{p\bar q}G^{1/2}$. The two terms here are $G^{-1/2}G_{p\bar q}G^{-1/2}$ and $(G^{-1/2}G_pG^{-1/2})(G^{-1/2}G_{\bar q}G^{-1/2})$, bounded in norm by $CP$ and $(C\sqrt P)^2$ respectively. This gives $|F_h|_{h,\omega}\leq CP$.

\emph{A lower bound for the Chern curvature.} Let $\zeta$ be a nowhere vanishing local holomorphic section of $E^*$ on $U$. If $v=\chi_\nu Qb$ is a column, we write $\zeta b$ for the pairing of $\zeta$ and $b$, and set
\[
F=|\zeta|_{h^*}^2=\sum_vF_v,\qquad F_v=\chi_\nu^2Q^2|\zeta b|^2.
\]
At a given point, assign the weights $p_v=F_v/F$ to the columns, retaining only those for which $F_v>0$. We claim that
\[
\ddc\log F\ \ge\ \sum_{F_v>0}p_v\ddc\log F_v.
\]
At any zero of $F_v$, we have $\partial F_v=0$ and $\ddc F_v\ge0$ (since $F_v$ is smooth and nonnegative). Evaluate $\ddc\log F-\sum_{F_v>0}p_v\ddc\log F_v$ on a tangent vector $\xi$. Dropping the nonnegative term $F^{-1}\sum_{F_v=0}(\ddc F_v)[\xi]$ leaves
\[
\sum_{F_v>0}p_v|u_v|^2-\left|\sum_{F_v>0}p_vu_v\right|^2,\qquad u_v=\partial\log F_v(\xi).
\]
Since $\sum_{F_v>0}p_v=1$, this expression equals $\frac12\sum_{v,w}p_vp_w|u_v-u_w|^2\ge0$, where the sum runs over all pairs of vectors $v,w$ such that $F_v,F_w>0$.

On $\{F_v>0\}$, the holomorphic function $\zeta b$ is nowhere zero, so $\ddc\log|\zeta b|^2=0$. Differentiating $\log Q$ also gives $\ddc\log Q\geq-C\gamma$. Finally, for the cutoff function $\chi_\nu$ and the weight $p_v$, we have
\[
\pm\ddc\log\chi_\nu\le C(1+|\log\chi_\nu|)^4\omega,\qquad F_v/F\leq\min(1,C\chi_\nu^2\varphi^{2M}).
\]
To obtain the bound for $\ddc\log\chi_\nu$ in the first inequality, it suffices to differentiate $-1/\rho_\nu-\frac12\log\sum_\mu q_\mu^2$ and use $\rho_\nu^{-1}\le C+|\log\chi_\nu|$. The bound for $p_v$ follows from \eqref{eq:der-b}, which gives $|b|\le C$, $Q\le C\varphi^M$, and $F\ge c|\zeta|^2$ in the frame orthonormal with respect to $\met$ that we denoted by $(f_k)$. Set $x=-\log\chi_\nu\ge0$. When $x\le(M+1)\log\varphi$, we immediately have $p_v(1+x)^4\le(1+x)^4\le Cl^4$. When $y=x-(M+1)\log\varphi>0$, we instead get $p_v\le C\varphi^{-2}\E^{-2y}$ and therefore
\[
p_v(1+x)^4\le C\varphi^{-2}\E^{-2y}(l^4+y^4)\le C'l^4
\]
since $\E^{-2y}y^4$ stays bounded for $y>0$. Substitute $\ddc\log F_v=2\ddc\log\chi_\nu+2\ddc\log Q$ into our lower bound for $\ddc\log F$; summing over the finitely many columns produces $\ddc\log F\ge-C(\gamma+l^4\omega)$.

Now fix a point $x\in U$, specify any nonzero value of $\zeta(x)$, and choose the holomorphic first derivatives of $\zeta$ so that $\nabla_{h^*}\zeta(x)=0$. At the point $x$, we obtain
\[
\ddc\log|\zeta|_{h^*}^2=-\frac{\langle\I F_{h^*}\zeta,\zeta\rangle_{h^*}}{|\zeta|_{h^*}^2}.
\]
The identity $F_{h^*}=-{}^tF_h$ then gives $\I F_h\ge-C(\gamma+l^4\omega)I$.

\emph{Normalization of the determinant.} Set $a=\log(k_E/\det h)$. By \eqref{eq:line}, the quotient $k_E/\det\met$ is bounded above and bounded below by a strictly positive constant on each smaller chart. Taking determinants in the estimates in \eqref{eq:log} for $h$ gives $|a|\le C(1+\log W)\le Cl$. We have the following identities
\[
\tr(\I F_h)=\ddc a+\I F_{k_E},\qquad K=\E^{a/r}h,\qquad\I F_K=\I F_h-\frac{\ddc a}{r}I.
\]
Abbreviate $\Xi=\gamma+l^4\omega$, and pick $C_1$ large enough that $\I F_h+C_1\Xi I\ge0$. Once evaluated on a tangent vector, $\I F_h+C_1\Xi I$ becomes a nonnegative endomorphism, whose eigenvalues cannot exceed its trace. As $F_{k_E}$ extends smoothly across $D$, it follows that
\[
0\le\I F_h+C_1\Xi I\le(\ddc a+\I F_{k_E}+rC_1\Xi)I\le\bigl(\ddc a+(rC_1+C_2)\Xi\bigr)I.
\]
Choose $C_0\ge rC_1+C_2+1$ in \eqref{eq:T}; then $\mathcal T\ge\Xi$ and $-C_1\Xi I\le\I F_h\le\mathcal TI$. The identity $\ddc a=\mathcal T-C_0\Xi$ implies $\pm\ddc a\le C\mathcal T$. Inserting this into $\I F_K=\I F_h-r^{-1}(\ddc a)I$ establishes \eqref{eq:T}. On the other hand, $|\ddc a|_\omega=|\tr(\I F_h)-\I F_{k_E}|_\omega\le CP$ by the norm estimate for $F_h$. Thus $|F_K|_{K,\omega}\le CP$. Since $|a|\le Cl$, multiplication by $\E^{a/r}$ preserves \eqref{eq:log}.

\emph{The commutator.} Let $v\in T^{1,0}U$ and set $A=\theta(v)$. We construct a block diagonal matrix $M_v$ on the source of $S$ such that $AS=SM_v$. Group the columns \eqref{eq:generators} according to the chart, the sheet, the irregular value $\act$ and the multi-index $\bl$. For each group write $M_v=\lambda I+R_v$ on the corresponding block, where
\[
\lambda=\D\act(\tilde v)+\sum_i\lambda_i(\D w_i/w_i)(\tilde v),
\]
and $\tilde v$ is the lift of $v$ to the chosen sheet. It remains to represent the action of
\[
\sum_{i\leq\ell}N_i(\D w_i/w_i)(\tilde v)+\sum_{p>\ell}A_p\D w_p(\tilde v)
\]
on the columns in \eqref{eq:generators} by a matrix $R_v$ with $\|R_v\|_{\op}^2\le C\gamma[v]$.

If $m_i<r-1$, applying $N_i$ to a column in \eqref{eq:generators} increases $m_i$ by one and introduces the factor $\hat\tau_i^{-1}$. If $m_i=r-1$, use $N_i^r=w_iB_i$ and commute $B_i$ past $P_{\bl}$ and the remaining $N_a$. Writing $B_iu_j=\sum_kB_{ikj}u_k$, we find that the coefficient of the column indexed by $u_k$ with $m_i$ reset to zero is
\[
w_i\hat\tau_i^{r-1}B_{ikj}\prod_{a\le\ell}w_a^{b_{ak}-b_{aj}}.
\]
Indeed, dividing the factor $\prod_aw_a^{-b_{aj}}\hat\tau_a^{m_a}$ of the original column by that of the target column yields $\hat\tau_i^{r-1}\prod_aw_a^{b_{ak}-b_{aj}}$. Prior to multiplying by $(\D w_i/w_i)(\tilde v)$, the column indexed by $u_k$ (with $m_i=0$) carries a coefficient of modulus at most
\[
C\hat\tau_i^{r-1}|w_i|^{1+b_{ik}-b_{ij}}\le C/\hat\tau_i,
\]
because $1+b_{ik}-b_{ij}>0$ and, by \eqref{eq:div}, $w_a$ divides $B_{ikj}$ if $b_{ak}<b_{aj}$. When $p>\ell$, move $A_p$ past $P_{\bl}$ and every $N_i$ by commutativity. The column attached to $u_k$ (with $\bm$ unchanged) then receives the coefficient $(A_p)_{kj}\prod_aw_a^{b_{ak}-b_{aj}}$, which remains bounded by \eqref{eq:div}. Relative to our coordinates, $|\D w_i(\tilde v)/w_i|/\hat\tau_i\le C\sqrt{\gamma[v]}$, while $|\D w_p(\tilde v)|\le C\sqrt{\gamma[v]}$ for $p>\ell$; hence $\|R_v\|_{\op}^2\le C\gamma[v]$ on each block.

Denote by $\Pi=S^\dagger S$ the orthogonal projection onto $(\ker S)^\perp$. Combining $AS=SM_v$ with $SS^\dagger=I$ shows that $SM_v(I-\Pi)=AS(I-\Pi)=0$ and $A=SM_vS^\dagger$. We have $A^{\dagger_h}=SM_v^*S^\dagger$, so
\[
AA^{\dagger_h}=SM_v\Pi M_v^*S^\dagger=SM_vM_v^*S^\dagger,\qquad A^{\dagger_h}A=SM_v^*\Pi M_vS^\dagger.
\]
It follows that
\[
[A,A^{\dagger_h}]=S[M_v,M_v^*]S^\dagger+SM_v^*(I-\Pi)M_vS^\dagger.
\]
We have $SM_v^*(I-\Pi)M_vS^\dagger=B^{\dagger}B\ge0$, where $B=(I-\Pi)M_vS^\dagger$. On each block, $[M_v,M_v^*]=[R_v,R_v^*]$ and $\|[R_v,R_v^*]\|_{\op}\le2\|R_v\|_{\op}^2\le C\gamma[v]$. Since $\|S^\dagger\|_{\op}=1$, we obtain $[A,A^{\dagger_h}]\ge-C\gamma[v]I$. Moreover, since $\tr[A,A^{\dagger_h}]=0$, the largest eigenvalue of $[A,A^{\dagger_h}]$ is bounded above by $(r-1)C\gamma[v]$. We have $A^{\dagger_K}=A^{\dagger_h}$ because $K=\E^{a/r}h$. This proves \eqref{eq:comm}. Polarizing in a frame orthonormal with respect to $\omega$ and using $\La\gamma\asymp P$, we obtain $|[\theta,\theta^{\dagger_K}]|_{K,\omega}\le CP$, completing the proof of \eqref{eq:model}.
\end{proof}

\begin{remark}
We now compare $K$ with the initial metrics in Mochizuki's surface construction and with Biquard's logarithmic model. On a bidisk, let $D=\{z=0\}$ and choose a holomorphic frame $(e_1,e_2,e_3)$ all of whose weights are zero. Set $\theta=N\,\D z/z$, where $Ne_1=e_2$ and $Ne_2=Ne_3=0$. Set $t=-\log|z|^2$, $\tau=1+t$, and $u=1+\tau^2$. In \eqref{eq:generators}, take the identity map as the covering and choose the cutoff functions so that only this chart contributes on a smaller bidisk. Since $N^2=0$, we obtain
\[
G=I+\tau^2NN^*=\diag(1,u,1),\qquad K=b^{1/3}\diag(u^{1/3},u^{-2/3},u^{1/3}),
\]
where $b=|e_1\wedge e_2\wedge e_3|_{k_E}^2$ extends across $D$ as a smooth strictly positive function.

The weight filtration of $N$ satisfies $W_{-1}=\langle e_2\rangle$, $W_0=\ker N$, and $W_1=E|_D$. With Mochizuki's convention of increasing filtrations, the perturbation in \cite[\S3.7.2 and proof of Th.~6.1, p.~53]{Mochizuki2021good} gives, for $\psi_\epsilon(0)=0$, the weights $\epsilon,-\epsilon,0$ corresponding respectively to $e_1,e_2,e_3$. Take $\epsilon=1/m$, where $m$ is a sufficiently large multiple of $6$. On the cover $z=w^m$, the lattice of index zero has a frame $(we_1,w^{-1}e_2,e_3)$ in which the matrix of the pulled-back Higgs field is $mwN\,\D w$. The Higgs field is therefore holomorphic, as required by \cite[Cond.~5.12]{Mochizuki2021good}. Declaring this frame orthonormal gives a smooth invariant metric of determinant one. By the local construction in \cite[\S\S5.3--5.4]{Mochizuki2021good}, this metric descends to an initial metric
\[
J_\epsilon=\diag(|z|^{-2\epsilon},|z|^{2\epsilon},1).
\]
Setting $\epsilon=0$ in this particular formula gives $J_0=I$.

The construction does not determine the limit uniquely. Set $a_\epsilon=(1-|w|^4)/(2\epsilon)$ and take the smooth invariant metric $\diag(a_\epsilon,a_\epsilon^{-1},1)$ in the same frame. It descends to $H_{2\epsilon}$, where
\[
H_\delta=\diag(L_\delta,L_\delta^{-1},1),\qquad
L_\delta=\frac{|z|^{-\delta}-|z|^\delta}{\delta}\quad(\delta>0),\qquad L_0=t.
\]
On a punctured transverse disk, this is precisely the direct sum of Mochizuki's rank-two model \cite[\S3.8.4]{Mochizuki2021good} and a trivial line bundle. Since $|z|^{2\epsilon}L_{2\epsilon}\to1/(2\epsilon)$ as $z\to0$ for each fixed $\epsilon>0$, the two initial metrics are mutually bounded. Away from $D$, as $\epsilon\to 0^+$, they converge to $J_0$ and $H_0$, respectively. With the given Jordan splitting, the reference metric given by the identity matrix, and a defining section of norm $|z|$, Biquard's model \cite[\S2.A and Eq.~(2.2)]{Biquard1997} is precisely $H_0$, since the $\mathfrak{sl}_2$-weights in this frame are $1,-1,0$. The squared norms of $e_1$ with respect to $J_\epsilon$, $K$, and $H_0$ are comparable to $|z|^{-2\epsilon}$, $\tau^{2/3}$, and $t$, respectively. Consequently, even for $\epsilon=0$, no two of these three metrics are mutually bounded.

To compare their curvatures, set
\[
\Omega_z=\frac{\D z\wedge\D\bar z}{|z|^2},\qquad Q=\diag(1,-1,0),\qquad A=\tfrac13\diag(1,-2,1).
\]
For $H=\diag(h_1(t),h_2(t),h_3(t))$, we have $F_H=-(\log H)''\Omega_z$ and $[\theta,\theta^{\dagger_H}]=-(h_2/h_1)Q\Omega_z$, where primes denote derivatives with respect to $t$. Using $(\log L_\delta)''=-L_\delta^{-2}$ and restoring the scalar factor $b^{1/3}$ in $K$, we obtain
\[
\renewcommand{\arraystretch}{1.35}
\begin{array}{c|cc}
H & F_H & [\theta,\theta^{\dagger_H}]\\ \hline
J_\epsilon & 0 & -|z|^{4\epsilon}Q\Omega_z\\
K & \tfrac13 F_{k_E}I+2(\tau^2-1)u^{-2}A\Omega_z & -u^{-1}Q\Omega_z\\
H_\delta & L_\delta^{-2}Q\Omega_z & -L_\delta^{-2}Q\Omega_z
\end{array}
\]
These formulas also hold for $\epsilon=0$ and $\delta=0$. In all three cases $\partial_H\theta=0$, since the nonscalar part of the connection form is a multiple of $\D z$. Thus $\Psi_H$ is the full curvature of the Hitchin--Simpson connection.

With respect to the fixed smooth metric $\omega$, both terms for $H_0$ have norm comparable to $|z|^{-2}\tau^{-2}$ and cancel exactly. For $K$ each term has the same order. The commutator vanishes on $e_3$, so the third diagonal entry of $F_K$ gives $|\Psi_K|_{K,\omega}\asymp|z|^{-2}\tau^{-2}$. This is locally integrable across $D$, but does not belong to $L^p$ for any $p>1$. For $J_\epsilon$ we have $|\Psi_{J_\epsilon}|_{J_\epsilon,\omega}\asymp|z|^{4\epsilon-2}$. Its integral in the normal direction grows like $1/\epsilon$ as $\epsilon\to 0^+$, and $\Psi_{J_0}$ is not locally integrable across $D$. For fixed $\epsilon>0$, the norm with respect to Mochizuki's $\omega_\epsilon$ is bounded, since the squared norm of $\D z$ is then $O_\epsilon(|z|^{2-2\epsilon})$ by \cite[\S5.1.1]{Mochizuki2021good}.
\end{remark}

\subsection{The integral estimate for filtered Higgs sheaves}\label{sec:dual}
Let us return to the semi-good filtered Higgs sheaf $(E_*,\theta)$ on $(X,D)$ and fix $\pi:Y\to X$, $B$, and $(V_*,\theta_Y)$ from Proposition \ref{prop:resolve}. Let $\vartheta$ be a Gauduchon form on $Y$, and put $\omega_0=\pi^*\omega$. Here $\pi$ identifies $Y\setminus B$ with $U$. We add a subscript $Y$ to the objects built in Section \ref{sec:model} from $(Y,B,\vartheta,V_*,\theta_Y)$. So $\det K_Y=k_V$, where $k_V$ comes from \eqref{eq:line} for $\det V$ with weights $b_a(V)$ along the components $B_a$ of $B$. Over $U$, introduce
\begin{equation}\label{eq:normK}
K=K_Y(\pi^*k_E/k_V)^{1/r},\qquad\mathcal W=1+|F_K|_{K,\omega}+|[\theta,\theta^{\dagger_K}]|_{K,\omega}.
\end{equation}
The identification of $\pi^*\det E$ with $\det V$ on $Y\setminus B$ makes $\pi^*k_E/k_V$ a positive function on $U$. It follows that $\det K=k_E$, and $[\theta,\theta^{\dagger_K}]=[\theta_Y,\theta_Y^{\dagger_{K_Y}}]$ on $U$. The Chern curvature of $K$ reads
\begin{equation}\label{eq:curvK}
F_K=F_{K_Y}+\frac{\pi^*F_{k_E}-F_{k_V}}rI.
\end{equation}
Formula \eqref{eq:line} shows that $\pi^*F_{k_E}-F_{k_V}$ extends smoothly to all of $Y$.

Let $M_0=\omega_0^{n-1}$ and $\calA_0=\mathcal T_Y+\gamma_Y+\vartheta$. Combining \eqref{eq:comm}, \eqref{eq:T}, and \eqref{eq:curvK} yields
\begin{equation}\label{eq:weights}
\mathcal W\,\D V_\omega\le C\calA_0\wedge M_0.
\end{equation}
To see why, consider any real $(1,1)$-form $\alpha$ satisfying $-A\le\alpha\le A$; polarizing in an $\omega$-unitary frame gives $|\alpha|_\omega\le C\La A$. We also polarize in the bundle vectors to handle the endomorphism-valued forms $\I F_K$ and $\I[\theta,\theta^{\dagger_K}]$. The estimate then follows from $(\La\calA_0)\D V_\omega=\calA_0\wedge M_0/(n-1)!$ on $U$. Given a real function $f$, define
\[
m(f)=V^{-1}\int_U|f|\D V_\omega,\qquad D_0(f)=\int_U|\dbar f|_\omega^2\D V_\omega.
\]

\begin{proposition}\label{prop:dual}
Locally on $X\setminus Z$, the metric $K$ obeys \eqref{eq:log}. Suppose $s$ is a local section of $E$ and $\xi$ is a local section of $E^\vee$. Fix a chart on $Y$, contained in the preimage of their common domain, in which $B=\{\prod_a y_a=0\}$. Every relatively compact subchart then admits constants $C,N'>0$ such that
\[
|\pi^*s|_K+|\pi^*\xi|_{K^*}\le C\Big|\prod_a y_a\Big|^{-N'}
\]
away from $B$. In addition, every real-valued $f\in W^{1,2}(X)$ satisfies
\begin{equation}\label{eq:dual}
\int_U|f|\mathcal W\,\D V_\omega\le C\int_U|f|\calA_0\wedge M_0\le C'\bigl(m(f)+D_0(f)^{1/2}\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Over $X\setminus Z$, the modification $\pi$ is an isomorphism, and we have $b_a(V)=b_i(E)$ for each $B_a$ that is the strict transform of $D_i$. By \eqref{eq:line}, the ratio $\pi^*k_E/k_V$ extends to a smooth positive function on $\pi^{-1}(X\setminus Z)$. Hence \eqref{eq:log} for $K_Y$ gives \eqref{eq:log} for $K$ on $X\setminus Z$.

To bound $|\pi^*s|_K$ and $|\pi^*\xi|_{K^*}$ near $B$, we inspect the meromorphic identification in Proposition \ref{prop:resolve}. Take a root chart $\rho$ of order $N$ over $X$, put $\widetilde E=\rho^*E/\mathrm{torsion}$, and write $w=\prod_iw_i$. The sheaf $\calA$ appearing in the proof of Proposition \ref{prop:resolve} satisfies
\[
\widetilde E\subseteq\calA\subseteq w^{1-N}\widetilde E.
\]
The first inclusion holds because the direct summand indexed by $\boldsymbol k=\boldsymbol0$ (see \eqref{eq:root} with $\bc=\boldsymbol0$) already contains the generators of $\widetilde E$. For the second, note that $E^{\boldsymbol k/N}\subseteq E$ for $0\le k_i<N$, so multiplication by $w^{N-1}$ maps each direct summand in \eqref{eq:root} into $\widetilde E$. Let $\widetilde\pi$ be a lift of $\pi$ between the charts obtained by taking roots. Pull back both inclusions by this lift and then take their images in the common sheaf of meromorphic sections. Denoting by $\widetilde V=\widetilde\pi^*\calA/\mathrm{torsion}$ the normalized lattice of index zero of $V_*$ in the chart obtained by taking roots over $Y$, we have
\[
\widetilde\pi^*\widetilde E/\mathrm{torsion}\subseteq\widetilde V\subseteq(w\comp\widetilde\pi)^{1-N}\bigl(\widetilde\pi^*\widetilde E/\mathrm{torsion}\bigr).
\]
Thus $\pi^*s$ lifts to a section of $\widetilde V$ and $(w\comp\widetilde\pi)^{N-1}\pi^*\xi$ to a section of $\widetilde V^\vee$.

Up to a holomorphic unit, $w\comp\widetilde\pi$ is a monomial in the coordinates obtained by taking roots. By \eqref{eq:pullback}, when we pull back a splitting frame of $V_*$ and normalize it in $\widetilde V$, the change-of-frame matrix from the pulled-back frame to the normalized one and its inverse are diagonal with monomial entries on the diagonal. Thus the coefficients of $\pi^*s$ and $\pi^*\xi$ in the splitting frame and its dual, respectively, can have poles only over $B$. Taking the top exterior power of the meromorphic isomorphism above and using \eqref{eq:line}, we see that $\pi^*k_E/k_V$ and $k_V/\pi^*k_E$ are both bounded above by a constant times a power of $|\prod_a y_a|^{-1}$. Combining this with the two estimates in \eqref{eq:log} for $K_Y$ gives $|\pi^*s|_K+|\pi^*\xi|_{K^*}\le C|\prod_a y_a|^{-N'}$ for some $N'>0$.

Note also that $1+\sum_at_{Y,a}\in L^p(U,\D V_\omega)$ for every $1\le p<\infty$, since $\omega_0^n\le C\vartheta^n$ and $t_{Y,a}=-\log|y_a|^2+O(1)$ near $B_a$.

\smallskip
\noindent\emph{Exceptional divisor.}
We first prove \eqref{eq:dual} for $f\in C_c^\infty(U,\RR)$. Let $F$ be the effective exceptional divisor in the proof of Proposition \ref{prop:resolve} and let $s_F$ be the canonical section of $\sO_Y(F)$. There exist a smooth metric on $\sO_Y(F)$ and constants $b,C>0$ such that $T=1-\log|s_F|^2\ge1$ and, on $U$,
\[
-\ddc T\ge b\vartheta-C\omega_0.
\]
Indeed, $\sO_Y(-F)$ is relatively ample. Local relative projective embeddings yield metrics on $\sO_Y(-F)$ with strictly positive curvature in the directions of $\ker\D\pi$. Patching the local logarithms of these metrics together with a partition of unity pulled back from $X$ preserves strict positivity of the curvature in the directions of $\ker\D\pi$. Denote by $h_{-F}$ the resulting metric on $\sO_Y(-F)$ and equip $\sO_Y(F)$ with its dual metric, scaled by a constant so that $T\ge1$. Then $\I F_{h_{-F}}=-\ddc T$ on $U$. By compactness, $\I F_{h_{-F}}+C\omega_0$ is positive definite on $Y$ for all sufficiently large $C$, whence $-\ddc T+C\omega_0\ge b\vartheta$ on $U$. (If $\pi=\id_X$, it suffices to take $T=1$.)

Next, take a smooth partition of unity $(\psi_j)$ subordinate to a cover of $X$ by coordinate charts. The Poincar\'e inequality gives $\sum_j\|\psi_jf\|_{W^{1,2}(X)}\le C(m(f)+D_0(f)^{1/2})$. By a slight abuse of notation, we again write $f$ for one of the products $\psi_jf$. Take a relatively compact subchart $\Omega$ containing $\operatorname{supp}\psi_j$. Set $\kappa=\I\sum_p\D z_p\wedge\D\bar z_p$ and $M=(\pi^*\kappa)^{n-1}$, the latter form being defined on $\pi^{-1}\Omega$. Then $M$ is closed and uniformly comparable to $M_0$. Under the preceding identification, any integral over $U$ involving $M$ is computed over $U\cap\Omega$.

Differentiating $\log T$ gives
\[
-\ddc\log T\ge bT^{-1}\vartheta-CT^{-1}\omega_0+\I\partial\log T\wedge\dbar\log T.
\]
Set $I=\int_Uf^2\I\partial\log T\wedge\dbar\log T\wedge M$. Multiply both sides of the lower bound for $-\ddc\log T$ by $f^2$, wedge with $M$, and integrate. This gives
\[
b\int_Uf^2T^{-1}\vartheta\wedge M+I
\le C\int_U f^2\D V_\omega+C D_0(f)^{1/2}I^{1/2}.
\]
For the last term, integration by parts (since $\D M=0$) gives $-\int_U f^2\ddc\log T\wedge M=2\Re\int_U f\I\partial f\wedge\dbar\log T\wedge M$, so the Cauchy--Schwarz inequality yields $|\int_U f^2\ddc\log T\wedge M|\le CD_0(f)^{1/2}I^{1/2}$. Absorbing $I/2$ into the left-hand side, we obtain $\int_U f^2T^{-1}\vartheta\wedge M\le C\|f\|_{W^{1,2}(X)}^2$. Another application of the Cauchy--Schwarz inequality gives
\[
\int_U|f|l_Y^4\vartheta\wedge M
\le\left(\int_Uf^2T^{-1}\vartheta\wedge M\right)^{1/2}
\left(\int_UTl_Y^8\vartheta\wedge M\right)^{1/2}\le C\|f\|_{W^{1,2}(X)}.
\]
Here we have used the fact that $\int_UTl_Y^8\vartheta\wedge M<\infty$, since $T=O(1+\sum_at_{Y,a})$ near $B$ and all powers of $\log|y_a|$ are locally integrable with respect to a smooth volume form on $Y$.

\smallskip
\noindent\emph{Terms involving $\gamma_Y$ and $\ddc a_Y$.}
For each $t=t_{Y,a}$, we have
\[
\I\partial t\wedge\dbar t/t^2=-\ddc\log t+T_t/t,\qquad T_t=\ddc t,
\]
where $T_t$ extends smoothly across $B$. For either $u=\log t$ or $u=a_Y$, we claim that
\[
\int_U\I\partial u\wedge\dbar u\wedge M\le C\int_U|\partial u|_\vartheta^2\,\frac{\vartheta^n}{n!}<\infty.
\]
On $Y$, use for the metric $\met_Y$ the orthonormal frame $(f_k)$ constructed from a splitting frame of $V_*$. Write $a_Y=\log(k_V/\det\met_Y)+\log\det G$. Here $\met_Y$ is the diagonal metric in \eqref{eq:d} associated with $V_*$, and $G$ is the inverse matrix of the quotient metric before normalization. By \eqref{eq:line}, the quotient $k_V/\det\met_Y$ extends to a smooth strictly positive function. Finally, using $\partial\log\det G=\tr(G^{-1/2}\partial G\,G^{-1/2})$ and the estimate for $G^{-1/2}(\D G)G^{-1/2}$ (see the proof of Proposition \ref{prop:model}), we obtain $|\partial a_Y|_\vartheta\le C\sqrt{P_Y}$. Meanwhile, \eqref{eq:barrier} directly gives $|\partial\log t|_\vartheta\le C\sqrt{P_Y}$. Applying \eqref{eq:p} on $Y$ then shows that $\partial u\in L^2(Y,\vartheta)$. This implies
\[
\left|\int_U|f|\,\ddc u\wedge M\right|\le CD_0(f)^{1/2}.
\]
To justify it, integrate by parts against the closed form $M$ and apply Cauchy--Schwarz. Because $|\partial|f||\le|\partial f|$ almost everywhere, the integral is bounded by $C D_0(f)^{1/2}(\int_U\I\partial u\wedge\dbar u\wedge M)^{1/2}$ (to make this rigorous, first replace $|f|$ with $(f^2+\sigma^2)^{1/2}-\sigma$ and send $\sigma\to 0^+$). Setting $u=\log t$ and noting $\pm T_t/t\le C\vartheta$ handles the terms $\I\partial t\wedge\dbar t/t^2$ appearing in $\gamma_Y$. The choice $u=a_Y$ then takes care of the remaining Hessian inside $\mathcal T_Y=\ddc a_Y+C_0(\gamma_Y+l_Y^4\vartheta)$. Since $l_Y\ge1$, our estimate on $\int_U|f|l_Y^4\vartheta\wedge M$ also bounds $\int_U|f|\vartheta\wedge M$. Sum over the charts and invoke \eqref{eq:weights}. This establishes \eqref{eq:dual} for $f\in C_c^\infty(U,\RR)$.

Finally, let $\chi$ be a smooth nonincreasing function equal to one on $(-\infty,1]$ and zero on $[2,\infty)$ and put $\eta_L=\prod_a\chi(t_{Y,a}/L)$. Radial integration on $L\le t_{Y,a}\le2L$ gives $\int_Y|\dbar\eta_L|_\vartheta^2\vartheta^n=O(1/L)$, as in the proof of Lemma \ref{lem:cut}. Since $0\le\eta_L\le1$ and $\eta_L\nearrow 1$ off $B$, we have $\eta_L\to1$ in $W^{1,2}(Y)$. For $f\in C^\infty(X,\RR)$ the product $\eta_L\pi^*f$ descends to $f_L\in C_c^\infty(U,\RR)$. By $M_0\le C\vartheta^{n-1}$ and $\omega_0^n\le C\vartheta^n$, we have $\|f_L-f\|_{W^{1,2}(X)}\le C_f\|\eta_L-1\|_{W^{1,2}(Y)}$. Thus $C_c^\infty(U,\RR)$ is dense in $W^{1,2}(X,\RR)$. For any real $f\in W^{1,2}(X)$ take an approximating sequence converging also almost everywhere on $U$. The second bound in \eqref{eq:dual} comes from Fatou's lemma with respect to the measure $\calA_0\wedge M_0$, while \eqref{eq:weights} supplies the first.
\end{proof}

Together, Proposition \ref{prop:model} on $(Y,B)$ and Proposition \ref{prop:dual} yield a model metric on $(X,D)$.

\begin{theorem}[Model metric]\label{thm:model}
Suppose $(E_*,\theta)$ is a semi-good filtered Higgs sheaf on $(X,D)$, and prescribe $k_E=k_0\prod_i|\sigma_i|^{2b_i(E)}$ on $\det E|_U$ with smooth $k_0$ on $\det E$ and $\I\La F_{k_E}=2\pi d/V$. There exists a smooth Hermitian metric $K$ on $E|_U$ with $\det K=k_E$ such that, for every real $f\in W^{1,2}(X)$,
\begin{equation}\label{eq:model-dual}
\int_U|f|\bigl(1+|F_K|_{K,\omega}+|[\theta,\theta^{\dagger_K}]|_{K,\omega}\bigr)\D V_\omega
\leq C\|f\|_{W^{1,2}(X)}.
\end{equation}
There is a closed analytic subset $Z$ of codimension at least three in $X$ with $\Sigma\subseteq Z\subseteq D\cup\Sigma$ such that $E_*$ splits locally into filtered lines on $X\setminus Z$. In each splitting frame $(e_j)$ on a chart in $X\setminus Z$, with $\met$, $\tau_i$ and $W$ as in \eqref{eq:d}, we have
\[
C^{-1}W^{-A}\met\leq K\leq CW^A\met,\qquad
|F_K|_{K,\omega}+|[\theta,\theta^{\dagger_K}]|_{K,\omega}
\leq C\Bigl(1+\sum_{i=1}^\ell\frac{1}{|z_i|^2\tau_i^2}\Bigr).
\]
In particular, $K$ is adapted on $X\setminus Z$. If $E_*$ is a filtered bundle, we can take $Z=\varnothing$.
\end{theorem}
\begin{proof}
Take $\pi$, $Z$, and $(V_*,\theta_Y)$ from Proposition \ref{prop:resolve}. We apply Proposition \ref{prop:model} on $(Y,B)$ and normalize $K_Y$ by \eqref{eq:normK} so that $\det K=k_E$. The estimate \eqref{eq:model-dual} follows immediately from \eqref{eq:dual}, since $m(f)\leq V^{-1/2}\|f\|_{L^2(X)}$ and $D_0(f)^{1/2}=\|\dbar f\|_{L^2(X)}$.

Now look at a relatively compact chart in $X\setminus Z$, where we identify $\pi$ with the identity; on this chart $\vartheta$ and $\omega$ are smooth and uniformly equivalent. Any defining function for $D_i$ varies only by a holomorphic unit, making $P_Y$ comparable to $1+\sum_{i=1}^\ell|z_i|^{-2}\tau_i^{-2}$. The difference $\pi^*F_{k_E}-F_{k_V}$ is smooth, and the normalization leaves the commutator unchanged. Hence \eqref{eq:model} and \eqref{eq:curvK} imply $|F_K|_{K,\omega}+|[\theta,\theta^{\dagger_K}]|_{K,\omega}\le CP_Y$. Proposition \ref{prop:dual} gives \eqref{eq:log}. The Laurent series argument following Definition \ref{def:adapt} then shows that the metric is adapted on $X\setminus Z$. When the given sheaf is a filtered bundle, Proposition \ref{prop:resolve} allows us to take $\pi=\id_X$ and $Z=\varnothing$.
\end{proof}

\section{Projection energy and parabolic degree}\label{sec:degree}

Consider a Higgs bundle $(E,\theta)$ equipped with a smooth Hermitian metric $J$ and a holomorphic subbundle $\FF\subset E$ such that $\theta(\FF)\subset\FF\otimes\Omega^1$. Let $\Pi$ denote the orthogonal projection with respect to $J$ onto $\FF$ and let $J_\FF$ denote the induced metric on $\det\FF$. The pointwise identity used in the proof of Simpson's Chern--Weil formula \cite[Lem.~3.2]{simpson1988construct} gives
\begin{equation}\label{eq:gauss}
\I\La F_{J_{\FF}}=\tr(\Pi\calK_J)-|\Dth\Pi|_J^2.
\end{equation}
Identity \eqref{eq:gauss} holds for an arbitrary Hermitian form $\omega$, since its proof involves only the curvature of the induced connection and pointwise contraction. Relative to the orthogonal decomposition $E=\FF\oplus\FF^{\perp_J}$, the two summands in
\[
|\Dth\Pi|_J^2=|\dbar\Pi|_J^2+|[\theta,\Pi]|_J^2
\]
measure the squared norms of the second fundamental form of $\FF$ and of the block $\Pi\theta(I-\Pi)$, respectively. We define the \emph{energy of the projection} $\Pi$ to be the integral of $|\Dth\Pi|_J^2$ against $\D V_\omega$.

Now let $\FF$ be a saturated $\theta$-invariant subsheaf of rank $q$, defined on an open set over which $E$ is a bundle and $J$ is smooth. The open set where $E/\FF$ is locally free is called the \emph{subbundle locus} of $\FF$. Because $E/\FF$ is torsion-free, the complement of this locus has complex codimension at least two. Over the subbundle locus, the map $\det\FF\to\bigwedge^q E$ takes a local holomorphic frame $e$ of $\det\FF$ to a holomorphic vector $v$; by Hartogs' theorem, it extends across the complement. Pick a component $v_j\not\equiv0$ with respect to a local frame of $\bigwedge^q E$. Shrinking the chart, we have $c|v_j|\leq|v|_{\wedge^qJ}\leq C$, so $\log|e|_{J_\FF}^2=\log|v|_{\wedge^qJ}^2$ lies locally in $L^2$. Note that $\I\La F_{J_\FF}=-\Delta\log|e|_{J_\FF}^2$, while $\tr(\Pi\calK_J)$ stays locally bounded. Applying Lemma \ref{lem:cut}(2) to \eqref{eq:gauss} forces $|\Dth\Pi|_J^2\in L^1_{\loc}$ and extends \eqref{eq:gauss} to the entire open set in the distributional sense. Setting $\theta=0$ recovers the analogous formula for any saturated subsheaf.

By a \emph{weakly holomorphic projection} with respect to $J$, we mean an endomorphism $P$ of class $W^{1,2}_{\loc}$ obeying $P^2=P=P^{\dagger_J}$ and $(I-P)\dbar P=0$ almost everywhere. Later we need a local form of the Uhlenbeck--Yau theorem on weakly holomorphic subbundles \cite[\S7]{uhlenbeck_yau1986existence} (cf. \cite{Popovici2005simple} and \cite[\S3.3, Eq.~(3.4) and Th.~3.6]{Zhang2024Hermitian}). We give the local proof here so the exact regularity needed when passing from $K$ on $U$ to a smooth metric on a coordinate chart in $X$ is clear.

\begin{lemma}\label{lem:weak}
Let $P$ be a matrix of class $W^{1,2}_{\loc}$ on a polydisk in $\CC^n$ and let $J$ be a smooth Hermitian metric on the trivial holomorphic bundle of rank $N$. Suppose that the identities
\[
P^2=P=P^{\dagger_J},\qquad(I-P)\dbar P=0
\]
hold almost everywhere. Then $\sO^N$ has a unique saturated coherent subsheaf whose orthogonal projection with respect to $J$ agrees almost everywhere with $P$.
\end{lemma}
\begin{proof}
On every relatively compact subpolydisk, $J$ is uniformly equivalent to the constant metric, so $P$ is bounded there. The rank $q=\tr P$ is constant almost everywhere. Indeed, differentiating $\sin(2\pi\tr P)=0$ in the weak sense gives $\D\tr P=0$, since $\tr P$ takes integer values almost everywhere. We may assume that $0<q<N$.

Fix any one of the $n$ coordinate directions. By Fubini's theorem and the slicing property of Sobolev functions, the restriction of $P$ to almost every coordinate disk is a map of class $W^{1,2}_{\loc}$ satisfying $P^2=P=P^{\dagger_J}$ and $(I-P)\partial_{\bar z}P=0$, where $z$ denotes the coordinate on the disk. Set $A=\partial_{\bar z}P$ and define on a smaller disk $B$ the \emph{Cauchy transform}
\[
Tf(z)=\frac1\pi\int_B\frac{f(\zeta)}{z-\zeta}\,\D A(\zeta),
\]
where $\D A$ denotes planar area measure. On $B$, we have $\partial_{\bar z}Tf=f$ in the sense of distributions. The Hardy--Littlewood--Sobolev inequality in the plane also gives $\|Tf\|_{L^4(B)}\le C\|f\|_{L^{4/3}(B)}$, with a constant $C$ independent of $B$. Indeed, extend $f$ by zero and let $\mathcal M f$ denote the Hardy--Littlewood maximal function of $|f|$. Summing over dyadic annuli shows that the integral over $|z-\zeta|<R$ is bounded in absolute value by $CR\,\mathcal M f(z)$, while H\"older's inequality bounds the absolute value of the integral over $|z-\zeta|\ge R$ by $CR^{-1/2}\|f\|_{4/3}$. Choosing $R$ to make the two bounds equal, we obtain $|Tf(z)|\le C(\mathcal M f(z))^{1/3}\|f\|_{4/3}^{2/3}$. The desired $L^4$ estimate now follows from the boundedness on $L^{4/3}$ of the maximal operator $\mathcal M$.

Now regard $g\mapsto T(Ag)$ as an operator on functions with values in matrices of size $N\times N$ that belong to $L^4(B)$. Its norm is bounded by $C\|A\|_{L^2(B)}$. Around any point we can shrink $B$ to make $C\|A\|_{L^2(B)}$ arbitrarily small. The Neumann series then yields a solution of $g=I-T(Ag)$ satisfying $\|g-I\|_{L^4(B)}<|B|^{1/4}$ (we use the Hilbert--Schmidt norm on matrices). Since every singular matrix is at distance at least one from $I$, the matrix $g$ is invertible on a set of positive measure. Using $(I-P)A=0$, we obtain
\[
\partial_{\bar z}(Pg)=Ag-PAg=0
\]
on $B$ in the sense of distributions. To justify the product rule, regularize $P$ locally by convolution with smooth kernels. This gives uniformly bounded smooth matrices $P_\nu$ converging to $P$ almost everywhere and in $W^{1,2}$. By H\"older's inequality, $(\partial_{\bar z}P_\nu)g\to Ag$ in $L^{4/3}$. Since $\partial_{\bar z}g=-Ag$, the dominated convergence theorem gives $P_\nu\partial_{\bar z}g\to-PAg$ in $L^{4/3}$. Thus $Pg$ has a holomorphic representative $Q$. All minors of $Q$ of order $q+1$ vanish identically. On the other hand, since $g$ is invertible on a set of positive measure, some minor of order $q$ is nonzero at some point. It follows that $\Im Q=\Im P$ almost everywhere on $B$.

Now consider the \emph{Pl\"ucker line} $L=\bigwedge^q\Im P\subset\bigwedge^q\CC^N$. Fix an ordering of the exterior products of $q$ columns of $P$, and pick the first nonzero one to produce a measurable generator $w$ of $L$ almost everywhere. Every line has an annihilator of measure zero in the dual space, so Fubini's theorem lets us pick a linear functional $\ell$ on $\bigwedge^q\CC^N$ satisfying $\ell(w)\ne0$ almost everywhere. Define $w_0=w/\ell(w)$ where $\ell(w)\ne0$, and choose arbitrary values on the remaining null set.

Along almost every coordinate disc, the components of $w_0$ agree almost everywhere with meromorphic functions. To see why, pick an exterior product $w_B$ of $q$ generically independent columns of $Q$ on any sufficiently small disc $B$. Both $w_B$ and $w$ span $L$ almost everywhere on $B$, so $w_0=w_B/\ell(w_B)$ almost everywhere. The meromorphic quotients agree on overlaps by the identity theorem, and a countable covering suffices. For $n\ge2$, \cite[Cor.~2, pp.~240--241]{Shiffman1986} now gives a meromorphic vector $v$ on the polydisc with $v=w_0$ almost everywhere. For $n=1$ the disc argument already gives $v$.

Locally choose a holomorphic function $a\not\equiv0$ such that $av$ is holomorphic. Let $\mathcal S$ be the kernel of $u\mapsto u\wedge(av)$ from $\sO^N$ to $\bigwedge^{q+1}\sO^N$. Then $\mathcal S$ is coherent and saturated, since $\sO^N/\mathcal S$ embeds in $\bigwedge^{q+1}\sO^N$. On the subbundle locus the fiber of $\mathcal S$ equals $\Im P$ almost everywhere because $av$ spans $\bigwedge^q\Im P$ almost everywhere. Given any two such kernels $\mathcal S_1$ and $\mathcal S_2$, look at the natural map $\mathcal S_1\to\sO^N/\mathcal S_2$. This morphism vanishes at a general point and hence everywhere by torsion-freeness. Interchanging the indices gives $\mathcal S_1=\mathcal S_2$, so these local kernels glue to a unique saturated coherent subsheaf.
\end{proof}

\begin{proposition}[Extension across $D\cup\Sigma$]\label{prop:extend}
Consider the metric $K$ defined in \eqref{eq:normK} and let $\Pi\in W^{1,2}_{\loc}(U,\End E)$ satisfy
\[
\Pi^2=\Pi=\Pi^{\dagger_K},\qquad(I-\Pi)\dbar\Pi=0,\qquad(I-\Pi)\theta\Pi=0,\qquad\int_U|\dbar\Pi|_K^2\D V_\omega<\infty.
\]
Here the identities are assumed to hold almost everywhere. Then $\Pi$ agrees almost everywhere with the orthogonal projection with respect to $K$ onto a saturated coherent subsheaf invariant under $\theta$, and this subsheaf of $E$ on $X$ is unique.
\end{proposition}
\begin{proof}
We shall apply Lemma \ref{lem:weak} twice, first to the restriction of $\Pi$ to $U$ and then to a projection in a trivial bundle on a chart meeting $D\cup\Sigma$.

The metric $K$ is smooth on $U$, and $\Pi$ is a weakly holomorphic projection with respect to $K$. Lemma \ref{lem:weak} therefore gives a unique saturated coherent subsheaf $\FF_U\subset E|_U$ such that the orthogonal projection onto it with respect to $K$ agrees almost everywhere with $\Pi$. On the open set where $\FF_U$ is a subbundle, the smooth representative of $\Pi$ satisfies $(I-\Pi)\theta\Pi=0$ everywhere by continuity. The morphism $\FF_U\to E|_U\xrightarrow{\theta}E|_U\otimes\Omega^1_U\to(E|_U/\FF_U)\otimes\Omega^1_U$ must vanish identically on $U$ (since $E|_U/\FF_U$ is torsion-free), so $\FF_U$ is invariant under $\theta$.

Now take a chart $W_0\subset X$ and a surjection $\sO^N\to E^\vee$. By reflexivity, dualizing gives an injection $\iota:E\hookrightarrow\sO^N$. Over $W_0\cap U$, this surjection splits locally, so $\iota$ is a subbundle inclusion there. Let $J$ be the standard flat metric on $\sO^N$, and let $p$ be the $J$-orthogonal projection onto $\iota(\FF_U)$ on the subbundle locus. To bound $|\dbar p|_J^2$, write $J_{\FF_U}$ and $K_{\FF_U}$ for the metrics induced on $\det\FF_U$ by $\iota^*J$ and $K$, and set $u=\log(J_{\FF_U}/K_{\FF_U})$. Applying \eqref{eq:gauss} (with zero Higgs field) to $\iota(\FF_U)\subset\sO^N$ and $\FF_U\subset E|_U$ and taking the difference, we get
\begin{equation}\label{eq:transfer}
\Delta u=|\dbar p|_J^2-|\dbar\Pi|_K^2-\tr(p\,\I\La F_J)+\tr(\Pi\,\I\La F_K).
\end{equation}
The distributional version of \eqref{eq:gauss} shows that \eqref{eq:transfer} holds throughout $W_0\cap U$, including at points where $\FF_U$ is not a subbundle. Here $F_J=0$ and, by hypothesis, $|\dbar\Pi|_K^2$ is integrable. For the last term, we have $|\tr(\Pi\,\I\La F_K)|\leq C|F_K|_{K,\omega}$, so $\tr(\Pi\,\I\La F_K)\in L^1(U)$ by \eqref{eq:dual} applied to $f=1$.

We now estimate $u$. Using Proposition \ref{prop:resolve} to identify $\pi^{-1}(W_0)\setminus B$ with $W_0\cap U$, we work in a chart of $\pi^{-1}(W_0)$ in which $B$ is defined by $b=\prod_ay_a$. The components of $\iota$ are sections of $E^\vee$. Thus $|v|_J\leq C|b|^{-m_0}|v|_K$ for every $v\in E|_U$ and some constant $m_0>0$ given by Proposition \ref{prop:dual} (here we identify $v$ with $\iota(v)$). To prove the reverse inequality, take a set $s_j$ of local generators of $E$ and let $M$ be the matrix whose columns are the $\pi^*(\iota(s_j))$. Away from $B$, the matrix $M$ has rank $r$. The common zero set of the minors $\delta_{I,J'}=\det M_{I,J'}$, where $I,J'$ range over sets of $r$ row and column indices, respectively, is therefore contained in $B$. After shrinking the chart, the analytic Nullstellensatz gives
\[
b^m=\sum_{I,J'}f_{I,J'}\delta_{I,J'}
\]
where $m\ge1$ is an integer and the $f_{I,J'}$ are holomorphic functions. On a relatively compact subchart, the functions $f_{I,J'}$ are bounded, so $\max_{I,J'}|\delta_{I,J'}|\ge c|b|^m$.

At any point outside $B$, choose a pair of index sets $I,J'$ for which $|\delta_{I,J'}|$ is maximal. The columns $\pi^*(\iota(s_j))$ with $j\in J'$ form a basis of $\Im M$. Denote the coordinates of $v\in\Im M$ in this basis by $\xi=(\xi_j)_{j\in J'}$. Then $M_{I,J'}\xi=v_I$. Since the entries of $M$ are bounded on this subchart, Cramer's rule gives $|\xi|\le C|b|^{-m}|v|_J$. Moreover, $|s_j|_K\leq C|b|^{-m_1}$ for some $m_1>0$ (see Proposition \ref{prop:dual}). Thus $|v|_K\leq\sum_{j\in J'}|\xi_j||s_j|_K\leq C|b|^{-m-m_1}|v|_J$. Since there are only finitely many pairs of index sets $I,J'$, the constants can be chosen uniformly.

Set $q=\rank\FF_U$. Consider any subspace of dimension $q$ in a fiber of $E|_U$. The ratio of the metrics induced on the determinant of this subspace by $J$ and $K$ lies between the powers of exponent $q$ of the smallest and largest eigenvalues of $K^{-1}\iota^*J$. It follows that
\[
C^{-1}|b|^{2q(m+m_1)}\leq J_{\FF_U}/K_{\FF_U}\leq C|b|^{-2qm_0}.
\]
For every relatively compact open set $W_2\Subset W_0$, its inverse image is covered by finitely many such charts (since $\pi$ is proper). Taking logarithms gives $|u|\le C(1+\sum_at_{Y,a})$ on $W_2\cap U$.

As in the proof of Proposition \ref{prop:dual}, set $\eta_L=\prod_a\chi(t_{Y,a}/L)$. We claim that
\begin{equation}\label{eq:transfercut}
\sup_{L\ge2}\int_U(1+\sum_at_{Y,a})|\Delta\eta_L|\,\D V_\omega<\infty.
\end{equation}
Indeed, $|\Delta\eta_L|\D V_\omega=|\ddc\eta_L\wedge M_0|/(n-1)!\leq C|\ddc\eta_L|_\vartheta\,\vartheta^n$. For a single factor $\chi(t_{Y,a}/L)$, the complex Hessian is supported in the region $L\le t_{Y,a}\le2L$ and its norm is bounded by $C/L+C/(L^2|y_a|^2)$. In this region, $t_{Y,a}\le2L$, the integral of $|y_a|^{-2}$ in the normal direction is $O(L)$, and each $t_{Y,b}$ with $b\ne a$ is integrable in the remaining variables. If the two derivatives fall on distinct factors with indices $a\ne b$, the product of the first derivatives is bounded in absolute value by $C/(L^2|y_ay_b|)$, and $|y_ay_b|^{-1}$ remains integrable after multiplication by $1+\sum_ct_{Y,c}$. Summing over a finite cover gives \eqref{eq:transfercut}.

Now take a cutoff function $0\leq\phi\in C^\infty_c(W_0)$ identically equal to one on $W_1\Subset W_0$ and use in \eqref{eq:transfer} the test function $\phi\eta_L$. By \eqref{eq:adjoint}, the integral involving $\Delta u$ can be written as
\[
\frac1{(n-1)!}\int_{\pi^{-1}(W_0)\setminus B}u\,\ddc\big((\pi^*\phi)\eta_L M_0\big).
\]
In view of \eqref{eq:transfercut} and $|u|\le C(1+\sum_at_{Y,a})$, the term containing $\ddc\eta_L$ is uniformly bounded in $L$. Since $\pi^*\phi$ and $M_0$ are smooth, the absolute values of the remaining terms are bounded by the integral of $C(1+\sum_at_{Y,a})(1+|\D\eta_L|_\vartheta)$ with respect to $\vartheta^n$ over $\pi^{-1}(\operatorname{supp}\phi)\setminus B$. Locally, $|\D\chi(t_{Y,a}/L)|_\vartheta\leq C/(L|y_a|)$, so this integral has an upper bound independent of $L$. Returning to \eqref{eq:transfer}, we obtain $\int_{W_1\cap U}\eta_L|\dbar p|_J^2\D V_\omega\leq C$. The monotone convergence theorem then gives $\int_{W_1\cap U}|\dbar p|_J^2\D V_\omega<\infty$.

Since $p=p^{\dagger_J}$, we have $|\nabla_Jp|_J^2=2|\dbar p|_J^2$ on the open set where the corresponding sheaf is a subbundle. On $W_1\cap U$, integrate by parts using the cutoff functions in tubular neighborhoods from Lemma \ref{lem:cut}(2). This shows that $\nabla_Jp$ agrees with the weak derivative of $p$ even across the set of points where $\FF_U$ is not a subbundle. Indeed, $p$ is bounded and the derivatives of these cutoff functions tend to zero in $L^1$. To extend across $D\cup\Sigma$, we use $\eta_L$ in the integration by parts. Since $\int_U|\D\eta_L|^2\D V_\omega=O(L^{-1})$ (see the proof of Proposition \ref{prop:dual}), the terms containing $\D\eta_L$ vanish in the limit. Hence $p\in W^{1,2}_{\loc}(W_1)$, and $p$ is a weakly holomorphic projection with respect to $J$.

Applying Lemma \ref{lem:weak} to $p$ on $W_1$ gives a saturated coherent subsheaf $\mathcal S\subset\sO^N$. Put $\FF=\iota^{-1}(\mathcal S)$. The subsheaf $\FF$ is saturated because $E/\FF$ embeds in $\sO^N/\mathcal S$.

Two saturated subsheaves of $E$ agreeing generically are equal (each maps to zero in the torsion-free quotient by the other). In particular, $\FF|_{W_1\cap U}=\FF_U|_{W_1\cap U}$. These local extensions therefore glue to a unique saturated subsheaf $\FF\subset E$. Finally, choose $b$ so that $\theta(E)\subseteq E\otimes\Omega_X^1(bD)$. The composite $\FF\to E\xrightarrow{\theta}E\otimes\Omega_X^1(bD)\to(E/\FF)\otimes\Omega_X^1(bD)$ is zero on $U$, so it vanishes identically by torsion-freeness.
\end{proof}

\subsection{The determinant near a singular locus}\label{sec:det}
On a coordinate neighborhood with a splitting frame $e_1,\ldots,e_r$, let $\met$ denote the diagonal metric in \eqref{eq:d}. Given a Hermitian metric $J$ and a real number $\varepsilon>0$, consider the estimate
\begin{equation}\label{eq:small}
C_\varepsilon^{-1}\prod_i|z_i|^{2\varepsilon}\met\leq J\leq C_\varepsilon\prod_i|z_i|^{-2\varepsilon}\met.
\end{equation}

\begin{lemma}\label{lem:det}
Suppose that $H=K$ or that $H$ is an adapted solution of \eqref{eq:hym}. Then $\det H=c\,k_E$ for some constant $c>0$, and near a general point of each $D_i$, the estimate \eqref{eq:small} holds for $J=H$. In the case of an adapted solution, \eqref{eq:small} holds on every coordinate neighborhood with a splitting frame. In both cases, $\log(H_\FF/k_\FF)\in L^2_{\loc}(X)$ for every saturated subsheaf $\FF\subset E$ of positive rank.
\end{lemma}
\begin{proof}
First take $H=K$. The equality $\det K=k_E$ follows from \eqref{eq:normK}, and \eqref{eq:log} holds away from $Z$ by Proposition \ref{prop:dual}. Since $W^A\leq C_\varepsilon\prod_i|z_i|^{-2\varepsilon}$, the estimate \eqref{eq:small} holds near a general point of each $D_i$. Now suppose that $H$ is an adapted solution. Taking the trace of \eqref{eq:hym} gives $\I\La F_{\det H}=r\lambda_E=\I\La F_{k_E}$, so $u_E=\log(\det H/k_E)$ satisfies Laplace's equation $\Delta u_E=0$ throughout $U$. Near a general point of $D_i$, the ratio $\det\met/k_E$ lies between two positive constants (see \eqref{eq:d} and \eqref{eq:line}). Taking the exponent in \eqref{eq:upper} to be $\varepsilon/r$ and then taking determinants gives $u_E\le C_\varepsilon+\varepsilon\tau_i$ for every $\varepsilon>0$.

To apply Corollary \ref{cor:maximum}, it remains to show that $(u_E)_+\in L^2_{\loc}(X)$. Choose local sections $s_1,\ldots,s_r$ of $E$ that are linearly independent on a dense open set. Write their exterior product as $s_1\wedge\cdots\wedge s_r=fe$, where $e$ is a holomorphic frame of $\det E$ and $f$ is a holomorphic function with $f\not\equiv0$. For $\bc=0$, the adaptedness condition gives $|s_j|_H\leq C\prod_{i\leq\ell}|z_i|^{-1}$ on a smaller coordinate neighborhood. Dividing both sides of Hadamard's inequality
\[
|f|^2|e|_{\det H}^2\leq\prod_{j=1}^r|s_j|_H^2
\]
by $|f|^2|e|_{k_E}^2$ and using \eqref{eq:line}, we obtain almost everywhere
\begin{equation}\label{eq:s6-upperE}
u_E\leq C+C\sum_{i\leq\ell}\tau_i+2|\log|f||.
\end{equation}
Since $\tau_i$ and $\log|f|$ are locally square integrable, it follows from \eqref{eq:s6-upperE} that $(u_E)_+\in L^2_{\loc}(X)$. Corollary \ref{cor:maximum} therefore gives $u_E=\log c$ for some constant $c>0$. On every coordinate neighborhood with a splitting frame, $\det(\met^{-1}H)=c\,k_E/\det\met$ lies between two positive constants. Consider the $r-1$ largest eigenvalues of the matrix $\met^{-1}H$. The estimate \eqref{eq:upper} with exponent $\varepsilon/r$ gives an upper bound for these eigenvalues, which yields the lower bound in \eqref{eq:small}.

Set $q=\rank\FF$ and define $u_\FF=\log(H_\FF/k_\FF)$ on the open set where $\FF$ is a subbundle in $U$. Choose sections $s_1,\ldots,s_q$ of $\FF$ that are linearly independent at a general point, and then sections $s_{q+1},\ldots,s_r$ of $E$ that together with the preceding ones form a frame on a dense open subset of the coordinate neighborhood in question. Let $e_\FF$ be a local holomorphic frame of $\det\FF$ and $e$ a local holomorphic frame of $\det E$. Write
\[
s_1\wedge\cdots\wedge s_q=ge_\FF,\qquad s_1\wedge\cdots\wedge s_r=fe,
\]
where $g,f$ are holomorphic functions, neither of which vanishes identically.

First suppose that $H$ is an arbitrary adapted metric. Hadamard's inequality gives $|g|^2|e_\FF|_{H_\FF}^2\leq\prod_{j=1}^q|s_j|_H^2$. Applying \eqref{eq:line} to $k_\FF$ and estimating the norms of the sections $s_1,\ldots,s_q$ for $\bc=0$ as in the proof of \eqref{eq:s6-upperE}, we obtain
\begin{equation}\label{eq:s6-upperF}
u_\FF\leq C\Bigl(1+\sum_{i\leq\ell}\tau_i\Bigr)+2|\log|g||.
\end{equation}
Now let $H$ solve \eqref{eq:hym}. For the lower bound, we start with
\[
|f|^2|e|_{\det H}^2\leq|s_1\wedge\cdots\wedge s_q|_{\wedge^qH}^2\prod_{j>q}|s_j|_H^2.
\]
Plugging in $\det H=c\,k_E$ and $|s_1\wedge\cdots\wedge s_q|_{\wedge^qH}^2=|g|^2\E^{u_\FF}|e_\FF|_{k_\FF}^2$, we obtain
\[
\E^{u_\FF}\geq\frac{c|f|^2|e|_{k_E}^2}{|g|^2|e_\FF|_{k_\FF}^2\prod_{j>q}|s_j|_H^2}.
\]
Now $g$ is bounded, and $|s_j|_H\leq C\prod_{i\leq\ell}|z_i|^{-1}$ for $j>q$; taking logarithms and using \eqref{eq:line} gives
\[
u_\FF\geq-C\Bigl(1+\sum_{i\leq\ell}\tau_i\Bigr)-2|\log|f||.
\]
By \eqref{eq:s6-upperF} and the local square integrability of $\log|f|$ and $\log|g|$, we obtain $u_\FF\in L^2_{\loc}(X)$.

For $H=K$ we pull the exterior products back to $Y$. By Proposition \ref{prop:dual} the logarithms $\log|s_j|_K$ are bounded above by $C(1+\sum_at_{Y,a})$ on a smaller chart of $Y$. Since $\det K=k_E$, the inequalities for the two exterior products give
\[
|u_\FF\comp\pi|\leq C\Bigl(1+\sum_{i\leq\ell}\tau_i\comp\pi+\sum_at_{Y,a}\Bigr)+2|\log|f\comp\pi||+2|\log|g\comp\pi||.
\]
The logarithms on the right are locally square integrable with respect to $\vartheta^n$. Since $\pi$ is proper and $\pi^*\omega^n\le C\vartheta^n$, we also have $u_\FF\in L^2_{\loc}(X)$ in the case of $K$.
\end{proof}

\begin{proposition}[Degree formula]\label{prop:degree}
Let $\FF\subset E$ be a saturated subsheaf invariant under $\theta$, of rank $q>0$, and let $J$ be either the metric $K$ or an adapted solution of \eqref{eq:hym}. Let $\Pi$ denote the orthogonal projection with respect to $J$ onto $\FF$, defined on the open subset of $U$ where this subsheaf is a subbundle. Then
\begin{equation}\label{eq:cw}
2\pi\,\pdeg(\FF_*)=\int_U\tr(\Pi\calK_J)\D V_\omega-\int_U|\Dth\Pi|_J^2\D V_\omega.
\end{equation}
Both integrals in \eqref{eq:cw} are finite. For an adapted solution, \eqref{eq:cw} and finiteness hold just the same for any filtered sheaf as in Definition \ref{def:sheaf} and any meromorphic Higgs field.
\end{proposition}
\begin{proof}
For parabolic bundles and their subsheaves on a Gauduchon surface, the degree is handled in \cite[Props.~3.4, 3.8 and 3.9]{LiTian2025}. Here $J_\FF$ may pick up logarithmic factors even at a general point of $D_i$. Set $u=\log(J_\FF/k_\FF)$ to compare $J_\FF$ and $k_\FF$. By Lemma \ref{lem:det}, we have $u\in L^2_{\loc}(X)$. On the subbundle locus, \eqref{eq:gauss} and \eqref{eq:line} give
\begin{equation}\label{eq:du}
\Delta u=|\Dth\Pi|_J^2-\tr(\Pi\calK_J)+2\pi\,\pdeg(\FF_*)/V.
\end{equation}
If $J=K$, then $|\tr(\Pi\calK_K)|\leq C\mathcal W$, which is integrable by \eqref{eq:dual} (taking $f=1$). For an adapted solution, $\tr(\Pi\calK_J)=q\lambda_E$ directly.

To integrate \eqref{eq:du}, we first need to show there is no leftover measure along $D$. Pick a general point of $D_i$. Near this point, we can find a normal coordinate $z$, a splitting frame $e_1,\ldots,e_r$ of $E$, and a holomorphic frame $v_1,\ldots,v_q$ of $\FF$ adapted to the induced flag along $D_i$; this works outside an analytic subset of codimension at least two in $X$ (away from it, $E/\FF$ is locally free and $\FF|_{D_i}$ intersects each step of the flag on $E|_{D_i}$ in constant rank).

Let $\alpha_j$ be the weight of $v_j$ along $D_i$, and write $v_j=\sum_k A_{kj}e_k$, with $a_{ik}$ the weight of $e_k$. By \eqref{eq:div}, a sufficient condition for $z$ to divide $A_{kj}$ is that $a_{ik}<\alpha_j$. It follows that $|v_j|_{\met}\leq C|z|^{\alpha_j}$ (since $0\leq a_{ik},\alpha_j<1$). Fix a weight $\alpha$. By the definition of the induced filtration, the images of the vectors $v_j$ with $\alpha_j=\alpha$ in $\Gr_i^\alpha E$ are linearly independent. For each $\alpha$, choose rows of weight $\alpha$ that together with the columns for which $\alpha_j=\alpha$ determine a nonzero minor. Let $I$ be the set of indices of all the rows thus chosen. The submatrix $A_I$ is square, and once its rows and columns are ordered by weight, it is block triangular along $D_i$ with invertible diagonal blocks. Shrinking the coordinate neighborhood if necessary, we have $|\det A_I|\geq c>0$. Note that $\sum_{k\in I}a_{ik}=\sum_j\alpha_j=b_i(\FF)$. Since the coefficient of $\bigwedge_{k\in I}e_k$ in the expansion of $v_1\wedge\cdots\wedge v_q$ is $\det A_I$, we have
\[
c|z|^{2b_i(\FF)}\leq|v_1\wedge\cdots\wedge v_q|_{\wedge^q\met}^2\leq C|z|^{2b_i(\FF)}.
\]
To pass to the $q$-th exterior power, take the exponent in \eqref{eq:small} to be $\varepsilon/q$ and then apply \eqref{eq:line} to $k_\FF$. This gives $|u|\leq C_\varepsilon+\varepsilon(1-\log|z|^2)$ near the chosen point of $D_i$.

By Lemma \ref{lem:cut}(1), the identity \eqref{eq:du} extends in the sense of distributions across the open subset of each $D_i$ where the preceding estimate for $|u|$ holds. The remaining set is contained in an analytic subset of $X$ of codimension at least two. This subset is the union of $\Sigma$, the loci where the components meet, the loci where $\FF$ or $E/\FF$ fails to be locally free, and the loci where the terms of the flags or their intersections with $\FF|_{D_i}$ fail to have their generic ranks. When $J=K$, we must also include $Z$. By Lemma \ref{lem:cut}(2), since $u\in L^2_{\loc}(X)$, we have $|\Dth\Pi|_J^2\in L^1(U)$, and the identity \eqref{eq:du} extends to all of $X$. In \eqref{eq:du}, taking the constant function $1$ as a test function gives \eqref{eq:cw} since $\Delta^*1=0$.

Now suppose that the metric in question is an adapted solution. The proof of Lemma \ref{lem:det} uses only $\I\La F_{\det J}=r\lambda_E$ and $\sP^{\bc}(J)=E^{\bc}$. To compare $J_\FF$ and $k_\FF$ near a general point of $D_i$, we need only the local splitting of the flags and \eqref{eq:small}. Moreover, in the proof of \eqref{eq:du}, the Higgs field enters only on $U$, where we use \eqref{eq:gauss} and $\calK_J=\lambda_{E}I$. The same proof therefore applies to any meromorphic Higgs field admitting an adapted solution.
\end{proof}

\section{The converse and uniqueness}\label{sec:converse}

Suppose that $H$ is adapted to $E_*$ and that $A$ is a holomorphic endomorphism of $E|_U$ such that $|A|_H\leq C$. Since $|Av|_H\leq C|v|_H$, we have $A(\sP^{\bc}(H))\subset\sP^{\bc}(H)=E^{\bc}$ for every $\bc$. Thus $A$ extends to a filtration-preserving endomorphism of $E_*$ (take $\bc=\boldsymbol0$ and retain the action on each lattice). By torsion-freeness, every polynomial identity satisfied by $A$ on $U$ holds on all of $E$. Likewise, if $[\theta,A]=0$ on $U$, the commutator $[\theta,A]:E\to E\otimes\Omega_X^1(bD)$ vanishes identically on $X$. When $A$ is an idempotent endomorphism commuting with $\theta$, we have the decomposition $E^{\bc}=A(E^{\bc})\oplus(I-A)(E^{\bc})$ for every $\bc$. If $(E_*,\theta)$ is semi-good, so are both filtered Higgs summands by Lemma \ref{lem:analytic}.

\begin{proposition}\label{prop:converse}
Every semi-good filtered Higgs sheaf $(E_*,\theta)$ admitting an adapted solution $H$ of \eqref{eq:hym} is polystable. In addition, any saturated Higgs subsheaf $\FF$ satisfying $\mu_\omega(\FF_*)=\mu_\omega(E_*)$ splits off as an $H$-orthogonal filtered Higgs summand.
\end{proposition}
\begin{proof}
Take a saturated Higgs subsheaf $\FF\subset E$ of rank $q>0$, and write $\Pi$ for the $H$-orthogonal projection onto $\FF$ over the subbundle locus inside $U$. Inserting $\tr(\Pi\calK_H)=q\lambda_E$ into \eqref{eq:cw} yields
\begin{equation}\label{eq:slope}
2\pi q\bigl(\mu_\omega(E_*)-\mu_\omega(\FF_*)\bigr)=\int_U|\Dth\Pi|_H^2\D V_\omega.
\end{equation}
This immediately implies $\mu_\omega(\FF_*)\leq\mu_\omega(E_*)$, proving that $(E_*,\theta)$ is semistable. When $q=r$, saturation forces $\FF=E$. Assume now that $0<q<r$ and $\mu_\omega(\FF_*)=\mu_\omega(E_*)$. By \eqref{eq:slope} we have $\dbar\Pi=0$ and $[\theta,\Pi]=0$ on the subbundle locus. Since $\Pi=\Pi^{\dagger_H}$, we also have $\partial_H\Pi=0$. By Hartogs' theorem, $\Pi$ extends holomorphically across the locus in $U$ where $E/\FF$ fails to be locally free. The identities $\Pi^2=\Pi=\Pi^{\dagger_H}$, $\nabla_H\Pi=0$ and $[\theta,\Pi]=0$ hold on $U$ by continuity. Since $|\Pi|_H^2=q$, $\Pi$ preserves every growth lattice and thus defines a filtered Higgs idempotent on $X$. Both $\Pi(E)$ and $\FF$ are saturated in $E$ and agree generically, so $\Pi(E)=\FF$. Setting $\GG=(I-\Pi)(E)$ gives an $H$-orthogonal decomposition $E_*=\FF_*\oplus\GG_*$ into semi-good filtered Higgs sheaves.

By additivity of the parabolic degree, $\mu_\omega(\GG_*)=\mu_\omega(E_*)$. We can continue decomposing on the original open set $U$. Take a saturated Higgs subsheaf $\mathcal A\subset\FF$. Then $\mathcal A$ is also saturated in $E$, since $E/\mathcal A\cong(\FF/\mathcal A)\oplus\GG$ is torsion-free. In codimension one, $\FF$ and $E$ induce the same flag on $\mathcal A$, so $\mu_\omega(\mathcal A_*)\leq\mu_\omega(\FF_*)$ by \eqref{eq:slope}. Assume equality holds. Then the $H$-orthogonal projection onto $\mathcal A$ extends to a filtered Higgs idempotent on $E_*$ that kills $\GG$; restricting it splits $\mathcal A_*$ off inside $\FF_*$. Interchanging $\FF$ and $\GG$, we apply the same argument to $\GG_*$. Each nontrivial decomposition yields direct summands of strictly smaller rank. Repeating this procedure, we eventually decompose the sheaf into an orthogonal direct sum of stable filtered Higgs sheaves, all of slope $\mu_\omega(E_*)$.
\end{proof}

\subsection{Morphisms and uniqueness}

\begin{proposition}\label{prop:unique}
Let $(E_{i,*},\theta_i)$ ($i=1,2$) be two semi-good filtered Higgs sheaves of the same slope, and let $H_i$ be adapted solutions of \eqref{eq:hym}. Set $\Sigma_i=\operatorname{Sing}E_i$ and $U=X^\circ\setminus(\Sigma_1\cup\Sigma_2)$. Restriction induces a bijection between filtered Higgs morphisms $E_{1,*}\to E_{2,*}$ and bundle morphisms $T:E_1|_U\to E_2|_U$ that are parallel with respect to the respective Chern connections and intertwine $\theta_1,\theta_2$ as well as their adjoints.

In particular, any two adapted solutions $H_1,H_2$ on the same filtered Higgs sheaf define the same Chern connection. The positive definite $H_1$-self-adjoint endomorphism $B=H_1^{-1}H_2$ is a parallel filtered Higgs automorphism, and the eigenbundles of $B$ define a filtered direct sum decomposition of the sheaf whose summands are pairwise orthogonal with respect to both metrics. On each summand, $H_2$ is a constant multiple of $H_1$. If the filtered Higgs sheaf is stable, $B$ is a scalar endomorphism.
\end{proposition}
\begin{proof}
Li and Tian \cite[proof of Th.~7.3, p.~62]{LiTian2026} compare two metrics on the same parabolic bundle by considering the graph of the identity. Here we consider the graph of a filtered Higgs morphism $T:E_{1,*}\to E_{2,*}$. Set $E_*=E_{1,*}\oplus E_{2,*}$, $\theta=\theta_1\oplus\theta_2$, and $H=H_1\oplus H_2$. As observed after Definition \ref{def:adapt}, restricting $H_i$ to $U$ does not change $\sP^{\bc}(H_i)$. It follows from $|(v,w)|_H^2=|v|_{H_1}^2+|w|_{H_2}^2$ that $\sP^{\bc}(H)=E_1^{\bc}\oplus E_2^{\bc}=E^{\bc}$. Since $\lambda_{E_1}=\lambda_{E_2}=\lambda_E$, the metric $H$ satisfies \eqref{eq:hym}. On a common coordinate neighborhood obtained by taking roots, take the direct sum of the two decompositions and group together the summands corresponding to the same irregular value. Thus, although the union of two good sets of irregular values need not be good, $(E_*,\theta)$ is still semi-good.

Consider the graph $\FF=\{(v,Tv)\mid v\in E_1\}$. It is a saturated subsheaf (since $(v,w)\mapsto w-Tv$ induces an isomorphism from $E/\FF$ to $E_2$). It follows from $\theta_2T=(T\otimes\Id)\theta_1$ that $\theta(\FF)\subset\FF\otimes\Omega^1_X(bD)$ for sufficiently large $b$. The maps $v\mapsto(v,Tv)$ and $(v,Tv)\mapsto v$ both preserve all the lattices, so equipping the graph with the induced filtration gives $\FF_*\cong E_{1,*}$. Applying \eqref{eq:cw} to the orthogonal projection with respect to $H$, denoted by $\Pi$, with image $\FF|_U$, we obtain
\[
\int_U|\Dth\Pi|_H^2\D V_\omega
=2\pi\rank E_1\bigl(\mu_\omega(E_*)-\mu_\omega(E_{1,*})\bigr)=0.
\]
Thus $\dbar\Pi=0$ and $[\theta,\Pi]=0$, whence, by taking adjoints, $\partial_H\Pi=0$ and $[\theta^{\dagger_H},\Pi]=0$. The graph of $T$ is therefore invariant under $\nabla_{H_1}\oplus\nabla_{H_2}$ and $\theta_1^{\dagger_{H_1}}\oplus\theta_2^{\dagger_{H_2}}$. Applying these two operators to $(v,Tv)$ gives, respectively,
\[
\nabla_{H_2}(Tv)=T\nabla_{H_1}v,\qquad
\theta_2^{\dagger_{H_2}}T=T\theta_1^{\dagger_{H_1}}.
\]

Conversely, suppose that a parallel morphism $T:E_1|_U\to E_2|_U$ intertwines the two Higgs fields as well as their adjoints. Being holomorphic and of constant norm, $T$ maps $\sP^{\bc}(H_1)=E_1^{\bc}$ into $\sP^{\bc}(H_2)=E_2^{\bc}$ for every $\bc$. These extensions agree on the intersections of the lattices, and by torsion-freeness, $\theta_2T=(T\otimes\Id)\theta_1$ holds on $X$ as an equality of meromorphic maps.

Now consider two adapted solutions on the same filtered Higgs sheaf and take $T=I$. Then $\nabla_{H_2}=\nabla_{H_1}$ and $\theta^{\dagger_{H_2}}=\theta^{\dagger_{H_1}}$. The common connection preserves both metrics, so $\nabla_{H_1}B=0$. Substituting the equality of the adjoints into $\theta^{\dagger_{H_2}}=B^{-1}\theta^{\dagger_{H_1}}B$ gives $[B,\theta^{\dagger_{H_1}}]=0$ and then, by self-adjointness, $[B,\theta]=0$. The eigenvalues of $B$ are positive. They are constant since this endomorphism is parallel and $U$ is connected. In particular, $B$ and $B^{-1}$ are bounded with respect to $H_1$ and hence both extend to filtered Higgs automorphisms. The spectral projections of $B$, which are polynomials in $B$, yield a decomposition of the sheaf into a direct sum of filtered Higgs sheaves whose summands are pairwise orthogonal with respect to both $H_1$ and $H_2$. We have $H_2=bH_1$ on $\ker(B-bI)$, and every nonzero $\ker(B-bI)$ has slope $\mu_\omega(E_*)$ by \eqref{eq:slope}. If the sheaf is stable, $B$ has only one eigenvalue.
\end{proof}

\begin{example}[Why the constant must be fixed in advance]\label{ex:constant}
It is essential to fix the value of the constant $\lambda_E$ in \eqref{eq:hym} in advance for Proposition \ref{prop:converse} to hold. Let $X$ be the product of two elliptic curves, equipped with the flat product metric. Let $D$ be a fiber of the first projection and choose $x\in D$. Set $E=\sO_X\oplus M$, where $M=\sO_X(D)$, take all weights to be zero, and set $\theta=0$. By \eqref{eq:line}, there exists on $M$ a smooth metric $h$ such that $\I\La F_h=c=2\pi\deg_\omega M/V>0$.

We construct a metric with contracted curvature $c$ on $\sO_X|_U$. Choose flat unitary coordinates $z=(z_1,z_2)$ centered at $x$ and a smooth cutoff function $\eta$ supported in this coordinate neighborhood and identically equal to one near $x$. Set $v=-\eta|z|^{-2}$. Then, in the sense of distributions, $\Delta v=a\delta_x+f$, where $a>0$ and $f$ is a smooth function. Indeed, in real dimension four, $-|z|^{-2}$ is harmonic away from the origin, and the outward flux of its gradient across small spheres centered at the origin is a positive constant. It follows from $\Delta^*1=0$ that $\int_Xf\D V_\omega=-a$. Take $b=cV/a$. Then $\int_X(-c-bf)\D V_\omega=0$, so the equation $\Delta w=-c-bf$ admits a smooth solution $w$ on all of $X$. The sum $u=bv+w$ is bounded above and satisfies $\Delta u=-c$ away from $x$.

The metric $\E^u$ on $\sO_X|_U$ has contracted curvature $c$. Since $\E^u$ is bounded above, we have the inclusion $\sO_X(-\lceil c_1\rceil D)\subset\sP^{c_1}(\E^u)$ for every real number $c_1$. Conversely, $\E^u$ extends across $D\setminus\{x\}$ as a smooth positive definite metric. Let $s$ be a local section of $\sP^{c_1}(\E^u)$ and let $z_1$ be a coordinate normal to $D$. The function $z_1^{-\lceil c_1\rceil}s$ is then holomorphic away from $x$ by the Laurent expansion given after Definition \ref{def:adapt}. Hartogs' theorem extends $z_1^{-\lceil c_1\rceil}s$ across $x$. Hence $\sP^{c_1}(\E^u)=\sO_X(-\lceil c_1\rceil D)$, so $H=\E^u\oplus h$ is adapted and satisfies $\calK_H=cI$. However, $\lambda_E=c/2$ and $M$ destabilizes $E_*$ since $\deg_\omega M>\mu_\omega(E_*)=\deg_\omega M/2$.
\end{example}

\section{Existence by Dirichlet exhaustion}\label{sec:existence}

When $D\cup\Sigma=\varnothing$, we take $U_{T_j}=U=X$ for all $j$ and solve the equations directly on $X$, with no boundary conditions. Now suppose $D\cup\Sigma\ne\varnothing$. The divisor $B$ on $Y$ is then nonempty, so
\[
\varphi=\varphi_Y=2+\sum_at_{Y,a}
\]
defines a proper exhaustion function on $U=Y\setminus B$. As a special case, if $D=\varnothing$ while $\Sigma\ne\varnothing$, the components of $B$ over $\Sigma$ are used to form $\varphi$.

\subsection{Variation along a path of metrics}\label{sec:path}
Derivative bounds for the Dirichlet solutions come from integrating how $\calK_{J_t}$ varies along a path of Hermitian metrics $J_t$. For the curvature integral in Section \ref{sec:energy}, we will also need the variation of $\I\Psi_{J_t}$ before contracting with $\omega$.

\begin{lemma}\label{lem:path}
Let $s$ be a smooth $J_0$-self-adjoint endomorphism and put $J_t=J_0\exp(ts)$. Then, defining $G_t$ as in \eqref{eq:path-pos}, we have
\begin{gather}
\partial_t\tr(s\,\I\Psi_{J_t})=
G_t-\tfrac12\ddc\tr(s^2),\label{eq:path-form}\\
G_t=\I\tr\big(\partial_{J_t}s\wedge\dbar s+
[\theta,s]\wedge[\theta,s]^{\dagger_{J_t}}\big),
\qquad\La G_t=|\Dth s|_{J_t}^2.\label{eq:path-pos}
\end{gather}
In particular, $G_t$ is semipositive.
\end{lemma}
\begin{proof}
First, $s^{\dagger_{J_t}}=s$ for every $t$ (since $s$ commutes with $\exp(ts)$). In a holomorphic frame, set $A_t=J_t^{-1}\partial J_t$. It follows from $\dot J_t=J_ts$ and $\partial_t(J_t^{-1})=-sJ_t^{-1}$ that
\[
\dot A_t=-sA_t+A_ts+\partial s=\partial_{J_t}s,\qquad\dot F_{J_t}=\dbar\partial_{J_t}s,\qquad\partial_t\theta^{\dagger_{J_t}}=[\theta^{\dagger_{J_t}},s].
\]
The contribution of the curvature term $F_{J_t}$ to $\partial_t\tr(s\,\I\Psi_{J_t})$ is
\[
\I\tr(s\dbar\partial_{J_t}s)
=\I\dbar\tr(s\partial_{J_t}s)-\I\tr(\dbar s\wedge\partial_{J_t}s)
=-\tfrac12\ddc\tr(s^2)+\I\tr(\partial_{J_t}s\wedge\dbar s),
\]
where in the last step we used $\tr(s\partial_{J_t}s)=\tfrac12\partial\tr(s^2)$ and interchanged the two one-forms under the trace. Next, set $B=[\theta^{\dagger_{J_t}},s]=-[\theta,s]^{\dagger_{J_t}}$ to differentiate $[\theta,\theta^{\dagger_{J_t}}]$. Moving $\theta$ past $B$ under the trace gives
\[
\tr(s[\theta,B])=\tr((s\theta-\theta s)\wedge B)=\tr([\theta,s]\wedge[\theta,s]^{\dagger_{J_t}}).
\]
Adding the contributions of $F_{J_t}$ and $[\theta,\theta^{\dagger_{J_t}}]$ gives \eqref{eq:path-form}. The compatibility of the Chern connection with $J_t$ gives $\partial_{J_t}s=(\dbar s)^{\dagger_{J_t}}$. Every $(1,0)$-vector $v$ then satisfies $G_t[v]=|\dbar s(\bar v)|_{J_t}^2+|[\theta(v),s]|_{J_t}^2$. A sum over an $\omega$-unitary basis gives $\La G_t=|\Dth s|_{J_t}^2$.
\end{proof}

\subsection{The equation with prescribed determinant}
When $D\cup\Sigma\ne\varnothing$, select regular values $T_j$ of $\varphi$ increasing to infinity and define $U_{T_j}=\{\varphi<T_j\}$. Take parameters $0<\epsilon_j\le1$ along with a smooth function $b$ on $U$ satisfying $0<b\le1$. We simply put $b=1$ if $U=X$; for $U\ne X$, the function $b$ will be chosen later via a local estimate. Both $\omega$ on $U$ and the metric $K$ from \eqref{eq:normK} stay fixed throughout this section. Introduce $\Gamma=\calK_K-\lambda_EI$. Identity \eqref{eq:line} forces $\tr\Gamma=0$, since $\det K=k_E$. We look for a solution on $U_{T_j}$ to

\begin{equation}\label{eq:dirichlet}
\calK_{H_j}+\epsilon_j b s_j=\lambda_EI,\qquad s_j=\log(K^{-1}H_j),\qquad H_j|_{\partial U_{T_j}}=K,\qquad\det H_j=k_E.
\end{equation}
Li and Tian \cite[Th.~3.1 and proof of Th.~1.1 in \S4]{LiTian2025} invoke an existence theorem on a noncompact manifold that demands bounded contracted curvature for the reference metric. In our case, Proposition \ref{prop:dual} provides a weighted integral estimate for $\Gamma$, which need not be bounded. We apply the continuity method to solve \eqref{eq:dirichlet} instead, covering both compact domains with smooth boundary and the closed-manifold case. With our eventual choice of $b$, we will find $\sup_{U_{T_j}}\epsilon_j b|s_j|_K\to0$ in the semistable case as $\epsilon_j\to 0^+$. When $\partial U_{T_j}\ne\varnothing$ and $b$ is constant, the equation and boundary data for $H_j$ coincide with those in \cite[Th.~5.1]{ZhangZhangZhang2021}, using reference metric $K$ and parameter $\epsilon_j b$.

Fix an index $j$ and abbreviate $M=\overline{U_{T_j}}$ and $\epsilon=\epsilon_j>0$. Let us write $g=K^{-1}H$, $s=\log g$, and $C_0=\sup_M|\Gamma|_K$. We require $\det H=k_E$ on $M$, adding $H=K$ on $\partial M$ whenever $\partial M\ne\varnothing$. Consider, for $0\le t\le1$,
\[
K_t=K\exp\left(\frac{1-t}{\epsilon b}\Gamma\right),\qquad
\mathcal P_t(H)=\calK_H-\lambda_EI+\epsilon b\log(K_t^{-1}H)=0.
\]
Since $\Gamma$ is self-adjoint with respect to $K$ and has trace zero, each $K_t$ is a Hermitian metric with $\det K_t=\det K$. Moreover, by \eqref{eq:line}, $\mathcal P_t(H)$ is trace-free and self-adjoint with respect to $H$. For $t=0$, we have $\epsilon b\log(K_0^{-1}K)=-\Gamma$, so $H=K$ clearly solves the equation. For $t=1$, we have $K_1=K$ and the equation reduces to \eqref{eq:dirichlet}.

\smallskip
\noindent\emph{Openness.}
Let $H$ be a solution. Let $\mathfrak h_H$ denote the real vector bundle of trace-free $H$-self-adjoint endomorphisms of $E$. Nearby metrics can be written as $H\E^v$ with $v\in C^{2,\alpha}(M,\mathfrak h_H)$ ($0<\alpha<1$), where we impose $v|_{\partial M}=0$ when $\partial M\ne\varnothing$. The map $v\mapsto\E^{v/2}\mathcal P_t(H\E^v)\E^{-v/2}$ is smooth with values in $C^{0,\alpha}(M,\mathfrak h_H)$. Let $L$ denote its linearization at $v=0$. Since $\mathcal P_t(H)=0$, the terms arising from differentiating the left and right factors in the conjugation vanish in $Lv$. Note that the principal part of $Lv$ is $-\Delta v$. Set $P=K_t^{-1}H$. Then $\partial_u(K_t^{-1}H\E^{uv})|_{u=0}=Pv$, where we differentiate along the curve $H\E^{uv}$. Contracting \eqref{eq:path-form} with $\omega$, evaluating at $u=0$, and using \eqref{eq:path-pos}, we obtain
\[
\tr(vLv)=-\tfrac12\Delta|v|_H^2+|\Dth v|_H^2+\epsilon b\tr\bigl(v\,\D\log_P(Pv)\bigr),
\]

where $\D\log_P$ denotes the differential of the matrix logarithm at $P$. Choose an orthonormal basis with respect to $H$ consisting of eigenvectors of $P$ with respective eigenvalues $d_p>0$. Differentiating the integral formula for $\log P$ gives
\[
\tr\bigl(v\,\D\log_P(Pv)\bigr)=\sum_{p,q}|v_{pq}|^2\int_0^\infty\frac{d_p\,\D x}{(d_p+x)(d_q+x)}.
\]
Indeed, in the integral representation of $\log P$, the integrand is $(1+x)^{-1}I-(P+xI)^{-1}$ and its derivative in the direction $Pv$ is $(P+xI)^{-1}Pv(P+xI)^{-1}$. By the symmetry $|v_{pq}|=|v_{qp}|$, we may replace $d_p$ in the numerator by $(d_p+d_q)/2$. After integration, the coefficient of $|v_{pq}|^2$ is one if $d_p=d_q$. If $d_p\ne d_q$, this coefficient is
\[
\frac{d_p+d_q}{2}\frac{\log d_p-\log d_q}{d_p-d_q}\ge1,
\]
by the convexity of $x\mapsto1/x$ on the interval with endpoints $d_p,d_q$. Thus we obtain
\begin{equation}\label{eq:log-deriv}
\tr\bigl(v\,\D\log_P(Pv)\bigr)\ge|v|_H^2.
\end{equation}
Now suppose that $Lv=0$. Then $\tfrac12\Delta|v|_H^2\ge\epsilon b|v|_H^2$. The maximum principle forces $v=0$ since $\epsilon b>0$, even when $\partial M=\varnothing$. Next, choose a metric connection $\nabla$ on $\mathfrak h_H$ to compute the index of $L$. Taking the adjoint with respect to the Riemannian metric associated with $\omega$, we see that $L$ and $\tfrac12\nabla^*\nabla+I$ have the same principal symbol. Linear interpolation between these two operators, retaining the Dirichlet condition when $\partial M\ne\varnothing$, gives an elliptic homotopy to an invertible operator. Thus $L$ has index zero and is therefore invertible. Openness now follows from the implicit function theorem and elliptic regularity.

\smallskip
\noindent\emph{Estimates for the metric and its derivatives at the boundary.}
Let $H$ be a solution of $\mathcal P_t(H)=0$ and set $h=|s|_K$. Along the curve $H_u=K\E^{us}$, we have $s^{\dagger_{H_u}}=s$ and $|s|_{H_u}=h$. Since $\frac{\D}{\D u}(K_t^{-1}H_u)=(K_t^{-1}H_u)s$, taking in \eqref{eq:log-deriv} the values $P=K_t^{-1}H_u$ and $v=s$ gives
\[
\tr\bigl(s(\log(K_t^{-1}H)-\log(K_t^{-1}K))\bigr)
=\int_0^1\tr\left(s\,\frac{\D}{\D u}\log(K_t^{-1}H_u)\right)\D u\ge h^2.
\]
Next, integrate the contracted version of \eqref{eq:path-form} along $H_u$; inserting $\calK_H=\lambda_EI-\epsilon b\log(K_t^{-1}H)$ together with $\epsilon b\log(K_t^{-1}K)=-(1-t)\Gamma$ leads to
\[
\tfrac12\Delta h^2=\int_0^1|\Dth s|_{H_u}^2\,\D u+\tr\bigl(s(\Gamma+\epsilon b\log(K_t^{-1}H))\bigr)
\ge\int_0^1|\Dth s|_{H_u}^2\,\D u+\epsilon b h^2+t\tr(s\Gamma).
\]
Any positive maximum of $h$ must occur in the interior of $M$, because $h=0$ on $\partial M$. At a maximum point, $\epsilon b h^2\le-t\tr(s\Gamma)\le C_0h$, so $\sup_M h\le C_0/(\epsilon\inf_M b)$. For fixed $M,\epsilon,b$, both $g$ and $g^{-1}$ are therefore bounded uniformly in $t$.

Assume now that $\partial M\ne\varnothing$, and put $h_\eta=(h^2+\eta^2)^{1/2}$ for $\eta>0$. Since $s$ is $H_u$-self-adjoint with $|s|_{H_u}=h$, we get
\[
|\dbar h_\eta|^2=h_\eta^{-2}|\tr(s\dbar s)|^2\le|\dbar s|_{K\E^{us}}^2.
\]
It follows from $\tfrac12\Delta h^2=h_\eta\Delta h_\eta+|\dbar h_\eta|^2$ and $t\tr(s\Gamma)\ge-C_0h_\eta$ that $\Delta h_\eta\ge-C_0$. Solve $\Delta w=-C_0$ on each connected component of $M$ with nonempty boundary, with zero boundary data. The maximum principle gives $h_\eta\le w+\eta$, and letting $\eta\to 0^+$, we obtain $|s|_K\le w$. If $\nu_{\rm in}$ denotes the inward unit normal to $\partial M$, we obtain $|\nabla_{K,\nu_{\rm in}}s|_K\le\partial_{\nu_{\rm in}}w$ by dividing both sides by the distance to the boundary measured along the inward normal and passing to the limit. All tangential derivatives of $s$ vanish on $\partial M$.

\smallskip
\noindent\emph{Interior estimates and closedness.}
We now establish the first-derivative bound for the stationary equation (see \cite[Eqs.~(3.4)--(3.5)]{ZhangZhangZhang2021} for the parabolic analogues). Denote the difference of the Chern connections by $T=g^{-1}\partial_Kg=\partial_H-\partial_K$. Write $\nabla$ for the connection that the Chern connections of $\omega$ and $H$ induce on $\Omega_M^1\otimes\End(E)$, as well as on tensor products with differential forms. Measure tensor norms using $\omega$ and $H$, and put $|\nabla T|^2=|\nabla'T|^2+|\nabla''T|^2$; we claim
\begin{equation}\label{eq:grad}
\Delta\tr g\ge c|T|^2-C,\qquad\Delta|T|^2\ge\tfrac12|\nabla T|^2-C(1+|T|^2).
\end{equation}
Let us rewrite $\mathcal P_t(H)=0$ to spell out how $c,C$ in \eqref{eq:grad} depend on the data:
\[
\I\La F_H=\mathcal R_t(x,H)
=\lambda_EI-\I\La[\theta,\theta^{\dagger_H}]-\epsilon b\log(K_t^{-1}H).
\]
On any coordinate patch, those constants depend only on the fixed data, upper bounds on $g,g^{-1}$, and bounds on $\mathcal R_t(x,H)$ along with its first derivatives in the base and matrix variables. At $t=1$, we have $K_1=K$. On a relatively compact patch, the bounds on $g,g^{-1}$ and the fixed data already suffice to choose $c,C$ independently of the domain and of $0<\epsilon\le1$.

Apply the Chern--Bochner formula to $\Id_E:(E,K)\to(E,H)$ to obtain the first inequality in \eqref{eq:grad}. If $\nabla_{\Hom}$ denotes the Chern connection on the homomorphism bundle, then $|\Id_E|_{K,H}^2=\tr g$ and $\nabla'_{\Hom}\Id_E=T$. The preceding estimates for $g$ and $g^{-1}$ give $c|T|^2\le|T|_{K,H}^2\le C|T|^2$. Since $\I\La F_H=\mathcal R_t(x,H)$ and $\I\La F_K$ are bounded, the curvature term is also bounded.

We now prove the second inequality in \eqref{eq:grad}. Write $\omega=\I g_{p\bar q}\D z_p\wedge\D\bar z_q$, reserving the indexed notation $g_{p\bar q},g^{p\bar q}$ for the metric on the base manifold and its inverse. In a holomorphic frame, we have $\partial H=H(K^{-1}\partial K+T)$. Since $H$ is a Hermitian matrix, the absolute values of the first derivatives of all its entries are bounded by $C(1+|T|)$. We now differentiate $\I\La F_H=\mathcal R_t(x,H)$, noting that on the endomorphism bundle, $\partial_H-\partial_K=[T,\cdot]$. We obtain
\[
|\nabla'(\I\La F_H)|+|\nabla'F_K|\le C(1+|T|),
\]
since $\nabla'F_K$ differs from the corresponding covariant derivative with respect to $K$ only by the action of $T$ on $F_K$ by commutation. Combining $F_H-F_K=\dbar T$ with the Bianchi identity for $F_H$ gives
\[
\nabla_{\bar q}T_i=F_{K,i\bar q}-F_{H,i\bar q},\qquad
\nabla_pF_{H,i\bar q}=\nabla_iF_{H,p\bar q}-\mathsf T^k_{pi}F_{H,k\bar q},
\]
where $\mathsf T^k_{pi}$ denotes the torsion of the Chern connection of $\omega$. In holomorphic coordinates, all mixed Christoffel symbols vanish, and the Christoffel symbols $\Gamma^k_{pi}$ in the holomorphic directions satisfy $\mathsf T^k_{pi}=\Gamma^k_{pi}-\Gamma^k_{ip}$. Taking the covariant derivative of $\nabla_{\bar q}T_i$ and then contracting with $g^{p\bar q}$ gives
\[
g^{p\bar q}\nabla_p\nabla_{\bar q}T_i
=g^{p\bar q}\nabla_pF_{K,i\bar q}-\nabla_i(\I\La F_H)+g^{p\bar q}\mathsf T^k_{pi}F_{H,k\bar q}.
\]
Since $|F_H|\le C+|\nabla''T|$, we obtain $|g^{p\bar q}\nabla_p\nabla_{\bar q}T|\le C(1+|T|+|\nabla''T|)$. On the other hand, $g^{p\bar q}[\nabla_p,\nabla_{\bar q}]T$ is the result of applying the contracted curvature of $\Omega_M^1\otimes\End(E)$ to $T$. The norm of the contribution from $\Omega_M^1$ is bounded by $C|T|$, and that of the commutator with $\I\La F_H$ by $2|\I\La F_H||T|$. Expanding $\Delta|T|^2$ using the compatibility of the connection with the metric, we thus obtain
\[
\Delta|T|^2\ge|\nabla T|^2-C|T|(1+|T|+|\nabla''T|).
\]
We absorb the cross term using $C|T||\nabla''T|\le\tfrac12|\nabla''T|^2+\tfrac12 C^2|T|^2$, which proves \eqref{eq:grad}.

Choose $B$ large enough that \eqref{eq:grad} implies $\Delta(|T|^2+B\tr g)\ge|T|^2-C_B$. At any point where $|T|^2+B\tr g$ attains an interior maximum, we necessarily have $|T|^2\le C_B$. On $\partial M$, the equality $g=\E^s=I$ gives $T=\partial_Ks$. The preceding estimate for the normal derivative and the vanishing of the tangential derivatives then give a bound for the boundary values of $|T|$. Since we already know that $\tr g$ is bounded, $\sup_M|T|$ has an upper bound independent of $t$. Set $A_p=H^{-1}\partial_pH$. Then
\[
\Delta H=g^{p\bar q}A_q^*HA_p-H\mathcal R_t(x,H),
\]
and consequently $\Delta H$ is uniformly bounded by the estimates already obtained for $H,T$ and $\mathcal R_t(x,H)$. Interior and boundary $W^{2,q}$ estimates for $q>2n$, together with Sobolev embedding and Schauder estimates, produce uniform bounds on $H$ of every order (using $H|_{\partial M}=K$ when $\partial M\ne\varnothing$). Suppose we are given solutions at parameters $t_\nu\to t$. A subsequence then converges smoothly to a solution of $\mathcal P_t(H)=0$ with determinant $k_E$ and the prescribed boundary value. Closedness follows, and hence \eqref{eq:dirichlet} admits a solution at $t=1$.

\subsection{A scalar estimate}
Consider next a holomorphic bundle map $T:E_1\to E_2$ on an open subset of $U$. Equip each $E_i$ ($i=1,2$) with a Hermitian metric $J_i$ and an endomorphism-valued $(1,0)$-form $\theta_i$, assuming $\theta_2T=T\theta_1$. Endow $\calH=\Hom(E_1,E_2)$ with the metric induced by $J_1,J_2$, and denote the Chern connection of $\calH$ by $\nabla$. Setting $\calK_{J_i}=\I\La(F_{J_i}+[\theta_i,\theta_i^{\dagger_{J_i}}])$, we find that wherever $T\ne0$,
\begin{equation}\label{eq:bochner}
\Delta\log|T|^2
=\frac{|\nabla'T|^2}{|T|^2}
-\frac{|\langle\nabla'T,T\rangle|^2}{|T|^4}
+\frac{|\theta_2^\dagger T-T\theta_1^\dagger|^2}{|T|^2}
-\frac{\langle\calK_{J_2}T-T\calK_{J_1},T\rangle}{|T|^2}.
\end{equation}
The first two terms on the right of \eqref{eq:bochner} sum to a nonnegative quantity by the Cauchy--Schwarz inequality.

For the proof of \eqref{eq:bochner}, let $\nabla_i$ denote the Chern connection of $(E_i,J_i)$. One gets $F_\calH T=F_{J_2}T-TF_{J_1}$ directly from $(\nabla T)v=\nabla_2(Tv)-T\nabla_1v$. Introduce $u=|T|^2$ and pick a holomorphic frame of $\calH$ normal at the point in question. In this frame, the metric matrix of $\calH$ has vanishing first derivatives at that point, and its mixed derivative in the directions $p,\bar q$ equals $-(F_\calH)_{p\bar q}$. Differentiating the coefficients of $T$ and the metric matrix then yields
\[
\partial u=\langle\nabla'T,T\rangle,\qquad\Delta u=|\nabla'T|^2-\langle\I\La F_\calH T,T\rangle.
\]

Fix an $\omega$-unitary coframe and define $C_p(T)=\theta_{2,p}T-T\theta_{1,p}$, so that $C_p^\dagger(T)=\theta_{2,p}^\dagger T-T\theta_{1,p}^\dagger$. Left and right multiplication commute, so
\[
[C_p,C_p^\dagger](T)=[\theta_{2,p},\theta_{2,p}^\dagger]T-T[\theta_{1,p},\theta_{1,p}^\dagger].
\]
Because $C_p(T)=0$, one sees at once that $\langle[C_p,C_p^\dagger](T),T\rangle=|C_p^\dagger(T)|^2$. Summing over $p$ rewrites $-\langle\I\La F_\calH T,T\rangle$ as $|\theta_2^\dagger T-T\theta_1^\dagger|^2-\langle\calK_{J_2}T-T\calK_{J_1},T\rangle$. Plugging these expressions into $\Delta\log u=u^{-1}\Delta u-u^{-2}|\partial u|^2$ establishes \eqref{eq:bochner}. No derivatives of $\theta_i$ enter this computation, and it remains valid even when the auxiliary forms $\theta_i$ are not integrable.

We now return to the solutions of \eqref{eq:dirichlet} and define $v_j=\log(\tr(\E^{s_j})/r)$. The arithmetic-geometric mean inequality implies $v_j\ge0$, since $\tr s_j=0$. Let $d_1,\ldots,d_r$ be the eigenvalues of $s_j$, and put $d_{\max}=\max_p d_p$. Both $d_{\max}\le v_j+\log r$ and $d_p=-\sum_{q\ne p}d_q\ge-(r-1)d_{\max}$ hold; it follows that $|s_j|_K\le C_r(1+v_j)$ and $v_j\le|s_j|_K$. Apply \eqref{eq:bochner} to $\Id_E:(E,K)\to(E,H_j)$ with $\theta_1=\theta_2=\theta$ to get
\[
\Delta v_j\ge-|\Gamma|_K+\epsilon_j b\frac{\tr(s_j\E^{s_j})}{\tr(\E^{s_j})}\ge-|\Gamma|_K.
\]
Indeed, \eqref{eq:dirichlet} shows that the curvature contribution to $\Delta v_j$ carries the numerator $\tr(\E^{s_j}\Gamma)+\epsilon_j b\tr(s_j\E^{s_j})$. Note that $\tr(\E^{s_j}\Gamma)\ge-|\Gamma|_K\tr(\E^{s_j})$. In addition, $\tr(s_j\E^{s_j})=\sum_pd_p(\E^{d_p}-1)\ge0$, because $\sum_pd_p=0$ and $d_p(\E^{d_p}-1)\ge0$ for every $p$.

Extend $v_j$ and $s_j$ by zero to all of $U$. The bound $\Delta v_j\ge-|\Gamma|_K$ still holds on $U$ in the sense of distributions. After all, on $\partial U_{T_j}$ the condition $s_j=0$ forces $v_j=0$ and $\D v_j=r^{-1}\D\tr(s_j)=0$, as $\tr(s_j)=0$ throughout $U_{T_j}$. Integration by parts therefore leaves no boundary term. For any $A\Subset U$, inequality \eqref{eq:mean} gives
\begin{equation}\label{eq:localL1}
\sup_A|s_j|_K\le C_A(1+\ell_j),\qquad\ell_j=\frac1V\int_{U_{T_j}}|s_j|_K\D V_\omega.
\end{equation}
Let us examine what $C_A$ depends on. Cover $\overline A$ with finitely many coordinate balls $B'$ that fit inside larger concentric balls $B'\Subset B\Subset U$. In local coordinates with $B=\{|z|<R\}$, pick $C_B>0$ satisfying $C_B\Delta|z|^2\ge\sup_B|\Gamma|_K$. Applying \eqref{eq:mean} to $v_j+C_B|z|^2$ and recalling $0\le v_j\le|s_j|_K$ along with $|s_j|_K\le C_r(1+v_j)$ establishes \eqref{eq:localL1}, with $C_A$ independent of $b$, $T_j$, and $\epsilon_j$.

When $U$ is noncompact, choose a locally finite smooth partition of unity $\{\chi_\nu\}$ on $U$ subordinate to relatively compact open sets $A_\nu$, and set
\[
b=\sum_\nu\frac{\chi_\nu}{1+C_{A_\nu}},\qquad V_b=\int_U b\,\D V_\omega>0.
\]
Multiplying \eqref{eq:localL1} for $A=A_\nu$ by $\chi_\nu/(1+C_{A_\nu})$ and summing over $\nu$ gives
\begin{equation}\label{eq:b}
b|s_j|_K\le C(1+\ell_j)\quad\text{on }U.
\end{equation}
For noncompact $U$ we can take $C=1$ in \eqref{eq:b} since $\sum_\nu\chi_\nu C_{A_\nu}/(1+C_{A_\nu})\le1$. The function $b$ may tend to zero near $D\cup\Sigma$, so \eqref{eq:b} allows $|s_j|_K$ to grow there as $j\to\infty$. If $U=X$, then $b=1$, $V_b=V$ and \eqref{eq:b} follows from \eqref{eq:localL1} with $A=X$.

\subsection{The integral identity}
Consider a $K$-self-adjoint endomorphism $s$. Define $\ad s(T)=sT-Ts$ for all $T\in\End(E)$, together with
\[
Q_a(x)=\int_0^a\E^{tx}\D t\qquad(0<a<\infty).
\]
Observe that $\ad s$ is self-adjoint under the metric on $\End(E)$ determined by $K$. Take a $K$-orthonormal eigenbasis of $s$ having eigenvalues $d_p$; one then reads off $(\ad s(T))_{pq}=(d_p-d_q)T_{pq}$. We extend $\ad s$ to endomorphism-valued forms coefficientwise. Next, let $s_j=\log(K^{-1}H_j)$ and introduce
\[
\calE_j=\int_{U_{T_j}}\langle Q_1(\ad s_j)\Dth s_j,\Dth s_j\rangle_K\,\D V_\omega.
\]
Suppose $H_j$ solves \eqref{eq:dirichlet}. Lemma \ref{lem:path} then yields
\begin{equation}\label{eq:energy}
\calE_j+\epsilon_j\int_{U_{T_j}}b|s_j|_K^2\D V_\omega=-\int_{U_{T_j}}\tr(\Gamma s_j)\D V_\omega.
\end{equation}
To verify this, substitute $J_t=K\exp(ts_j)$ into \eqref{eq:path-form}, contract with $\omega$, and integrate over $U_{T_j}\times[0,1]$. Because $s_j=0$ along $\partial U_{T_j}$, the function $\tr(s_j^2)$ and its first derivatives all vanish on $\partial U_{T_j}$. Integrating by parts and invoking \eqref{eq:adjoint}, we find $\int_{U_{T_j}}\Delta\tr(s_j^2)\D V_\omega=\int_{U_{T_j}}\tr(s_j^2)\ddc M_\omega=0$, where the final equality uses the Gauduchon condition. We also integrate the $t$-derivative term in \eqref{eq:path-form} and apply \eqref{eq:dirichlet}. This produces
\[
\int_{U_{T_j}}\tr\bigl(s_j\I\La(\Psi_{H_j}-\Psi_K)\bigr)\D V_\omega=-\int_{U_{T_j}}\bigl(\tr(s_j\Gamma)+\epsilon_j b|s_j|_K^2\bigr)\D V_\omega.
\]
It remains to handle $\La G_t=|\Dth s_j|_{J_t}^2$. At a fixed point, pick a $K$-orthonormal eigenbasis $e_1,\ldots,e_r$ of $s_j$ with eigenvalues $d_1,\ldots,d_r$, along with its dual basis $e^1,\ldots,e^r$. The basis endomorphisms $e_p\otimes e^q$ are mutually $J_t$-orthogonal and satisfy $|e_p\otimes e^q|_{J_t}^2=\E^{td_p}/\E^{td_q}$. It follows that
\[
\int_0^1|\Dth s_j|_{J_t}^2\,\D t=\sum_{p,q}Q_1(d_p-d_q)|(\Dth s_j)_{pq}|_{\omega}^2.
\]
More precisely, $Q_1(x)=(\E^x-1)/x$ for $x\ne0$ and $Q_1(0)=1$. Integration over $U_{T_j}$ gives $\calE_j$, proving \eqref{eq:energy}.

To compare our conventions with those of \cite[Eq.~(1.6) and Prop.~2.6]{ZhangZhangZhang2021}, set $\Psi(x,y)=Q_1(y-x)$. In the definition preceding formula (2.6) of that paper, the authors assign the weight $\Psi(d_p,d_q)$ to $e_p\otimes e^q$. Under our convention, $e_p\otimes e^q$ maps $e_q$ to $e_p$, so the corresponding weight is $\int_0^1\E^{t(d_p-d_q)}\D t=\Psi(d_q,d_p)=Q_1(d_p-d_q)$. The sign of the difference $d_p-d_q$ determines which matrix entries vanish in \eqref{eq:tri}.

\subsection{A scalar Sobolev estimate}
Now set $h_j=|s_j|_K$ on $U_{T_j}$ and extend $h_j$ by zero outside this open set. As $s_j|_{\partial U_{T_j}}=0$ and $U_{T_j}\Subset U=Y\setminus B$, the extended function belongs to both $W^{1,2}(X)$ and $W^{1,2}(Y)$. At any point with $h_j>0$, select a $K$-orthonormal eigenbasis of $s_j$ with eigenvalues $d_p$. One computes
\[
\dbar h_j=h_j^{-1}\tr(s_j\dbar s_j)=\sum_p(d_p/h_j)(\dbar s_j)_{pp}.
\]
Note that $\sum_p d_p^2=h_j^2$, so the Cauchy--Schwarz inequality gives $|\dbar h_j|^2\le\sum_p|(\dbar s_j)_{pp}|^2$. In addition, $h_j$ has zero weak derivative almost everywhere on $\{h_j=0\}$. Each diagonal term $|(\Dth s_j)_{pp}|^2$ enters $\calE_j$ with weight $Q_1(0)=1$, which implies $D_0(h_j)\le\calE_j$. Using \eqref{eq:energy}, $|\Gamma|_K\le C\mathcal W$ and \eqref{eq:dual} with $m(h_j)=\ell_j$, we obtain
\[
\calE_j+\epsilon_j\int_U b h_j^2\D V_\omega\le C\int_Uh_j\mathcal W\D V_\omega\le C'(\ell_j+\calE_j^{1/2}).
\]
By $C'\calE_j^{1/2}\le\tfrac12\calE_j+\tfrac12(C')^2$, we get $\tfrac12\calE_j+\epsilon_j\int_U b h_j^2\D V_\omega\le C(1+\ell_j)$. Using $D_0(h_j)\le\calE_j$ and applying \eqref{eq:dual} once more, we conclude that
\begin{equation}\label{eq:path}
D_0(h_j)+\calE_j+\epsilon_j\int_U b h_j^2\D V_\omega+\int_Uh_j\mathcal W\D V_\omega\le C(1+\ell_j).
\end{equation}

\subsection{The normalized limit}
We follow \cite{uhlenbeck_yau1986existence} and \cite[Prop.~5.3, Lems.~5.4--5.6 and p.~887]{simpson1988construct} to construct weakly holomorphic projections satisfying the hypotheses of Proposition \ref{prop:extend}. In the semistable case we retain the term $\epsilon_j\int_U b h_j^2\D V_\omega$ in \eqref{eq:energy} to estimate $\epsilon_j\ell_j$.

\begin{proposition}\label{prop:bound}
Let $H_j$ solve \eqref{eq:dirichlet} and let $\ell_j$ be given by \eqref{eq:localL1}. If $(E_*,\theta)$ is stable, then $(\ell_j)$ is bounded. If $(E_*,\theta)$ is semistable, then $\epsilon_j\ell_j\to0$ when $\epsilon_j\to 0^+$, and $(\ell_j)$ is bounded when $\inf_j\epsilon_j>0$.
\end{proposition}
\begin{proof}
Suppose that $\ell_j\to\infty$ along a subsequence. Define the rescaled quantities $u_j=s_j/\ell_j$ and $b_j=|u_j|_K=h_j/\ell_j$. Combining \eqref{eq:path} with the Poincar\'e inequality on $X$ provides
\begin{equation}\label{eq:uj}
\frac1V\int_Xb_j\D V_\omega=1,\quad D_0(b_j)\le C/\ell_j,\quad\|b_j-1\|_{W^{1,2}(X)}\le C\ell_j^{-1/2}.
\end{equation}
Divide \eqref{eq:energy} through by $\ell_j$ to find
\begin{equation}\label{eq:scaled}
\int_{U_{T_j}}\langle Q_{\ell_j}(\ad u_j)\Dth u_j,\Dth u_j\rangle_{K,\omega}\D V_\omega
+\epsilon_j\ell_j\int_U b b_j^2\D V_\omega=-\int_U\tr(\Gamma u_j)\D V_\omega.
\end{equation}
To verify this equality, it suffices to observe that $\Dth s_j=\ell_j\Dth u_j$ and $\ell_jQ_1(\ell_jx)=\int_0^{\ell_j}\E^{tx}\D t=Q_{\ell_j}(x)$ (including at $x=0$). Since $s_j|_{\partial U_{T_j}}=0$, no boundary terms arise when computing the first weak derivatives after extension by zero. Combining the estimate $|\Gamma|_K\le C\mathcal W$ with \eqref{eq:dual} and \eqref{eq:uj} gives $\int_U|\tr(\Gamma u_j)|\D V_\omega\le C\int_U b_j\mathcal W\D V_\omega\le C'$. Moreover, $b_j\to1$ in $L^2(X)$ and $0<b\le1$, so $\int_U b b_j^2\D V_\omega\to V_b>0$. Since $Q_{\ell_j}>0$, the identity \eqref{eq:scaled} ensures that $\epsilon_j\ell_j$ is uniformly bounded. Passing to a further subsequence, we may assume that $\epsilon_j\ell_j\to m_\infty\ge0$.

Let $A\Subset U$ be any relatively compact domain. By the estimate \eqref{eq:localL1}, we have $\sup_A|u_j|_K\le C_A(1+\ell_j^{-1})$. Thus all differences between eigenvalues of $u_j$ on $A$ lie in a fixed compact interval for all sufficiently large $j$. On this interval, $Q_{\ell_j}\ge Q_1\ge c_A>0$, so \eqref{eq:scaled} gives $\int_A|\Dth u_j|_K^2\D V_\omega\le C_A'$. Since $u_j$ is self-adjoint with respect to $K$, we have $\partial_Ku_j=(\dbar u_j)^{\dagger_K}$ and $|\nabla_Ku_j|^2=2|\dbar u_j|^2$. Choose a local frame on a neighborhood of an arbitrary closed coordinate ball contained in $U$. The connection matrix of $\nabla_K$ is then bounded on this ball. The ordinary first derivatives of $u_j$ are therefore locally uniformly bounded in the $L^2$ norm. By Rellich compactness and a diagonal argument we may assume that $u_j$ converges to $u$ weakly in $W^{1,2}_{\loc}(U)$, strongly in $L^2_{\loc}(U)$ and almost everywhere. It follows from \eqref{eq:uj} and $u_j=u_j^{\dagger_K}$, $\tr u_j=0$ that $|u|_K=1$, $u=u^{\dagger_K}$ and $\tr u=0$ almost everywhere.

We claim that
\[
\int_U\tr(\Gamma u_j)\D V_\omega\longrightarrow\int_U\tr(\Gamma u)\D V_\omega.
\]
The convergence of $\int_A\tr(\Gamma u_j)\D V_\omega$ to $\int_A\tr(\Gamma u)\D V_\omega$ follows from $u_j\to u$ in $L^2(A)$ and the boundedness of $\Gamma$ on $A$. Since $|u_j-u|_K\le b_j+1\le 2+|b_j-1|$, we have
\[
\int_{U\setminus A}|\tr(\Gamma(u_j-u))|\D V_\omega\le C\int_{U\setminus A}\mathcal W\D V_\omega+C\int_U|b_j-1|\mathcal W\D V_\omega.
\]
By \eqref{eq:dual} and \eqref{eq:uj}, the integral involving $|b_j-1|$ tends to zero. Let $A$ exhaust $U$ and apply the integrability $\mathcal W\in L^1(U)$, which follows from \eqref{eq:dual} for $f=1$.

Choose any $a>0$. Once $j$ is large enough, both $A\subset U_{T_j}$ and $Q_{\ell_j}\ge Q_a$ hold. Discard the integral over $U_{T_j}\setminus A$ in \eqref{eq:scaled}; this leads to
\[
-\int_U\tr(\Gamma u_j)\D V_\omega\ge\epsilon_j\ell_j\int_U b b_j^2\D V_\omega+\int_A\langle Q_a(\ad u_j)\Dth u_j,\Dth u_j\rangle_{K,\omega}\D V_\omega.
\]
Let $M_j=Q_a(\ad u_j)^{1/2}$ and $M=Q_a(\ad u)^{1/2}$. Over $A$, the operators $M_j$ remain uniformly bounded and converge to $M$ almost everywhere. Dominated convergence then shows that every $\End(E)$-valued one-form $\zeta\in L^2(A)$ satisfies $M_j\zeta\to M\zeta$ strongly in $L^2(A)$. Since $M_j$ is self-adjoint, we have
\[
\langle M_j\Dth u_j,\zeta\rangle_{L^2}=\langle\Dth u_j,M_j\zeta\rangle_{L^2}\longrightarrow\langle\Dth u,M\zeta\rangle_{L^2}.
\]
Indeed, $\dbar u_j\rightharpoonup\dbar u$ in $L^2(A)$ and $[\theta,u_j]\to[\theta,u]$ strongly in $L^2(A)$ since $\theta$ is bounded on $A$. Applying weak lower semicontinuity to $\|M_j\Dth u_j\|_{L^2(A)}^2$ and then letting $A$ exhaust $U$, we obtain
\begin{equation}\label{eq:limit}
V_b m_\infty+\int_U\tr(\Gamma u)\D V_\omega+\int_U\langle Q_a(\ad u)\Dth u,\Dth u\rangle_K\D V_\omega\leq0.
\end{equation}
We know $|u|_K=1$ almost everywhere and $\min_{[-2,2]}Q_1>0$. Specializing \eqref{eq:limit} to $a=1$ thus forces $\Dth u\in L^2(U,K)$. Pick a $K$-orthonormal eigenbasis of $u$ at almost every point, and denote its eigenvalues (counted with multiplicity) by $d_1,\ldots,d_r$. Functional calculus guarantees that $\langle Q_a(\ad u)\Dth u,\Dth u\rangle_K$ is measurable; in this basis it expands as $\sum_{p,q}Q_a(d_p-d_q)|(\Dth u)_{pq}|^2$. Send $a\nearrow\infty$. Then $Q_a(x)$ increases monotonically to $+\infty$ if $x\ge0$, and to $-1/x$ if $x<0$. Monotone convergence applied to \eqref{eq:limit} yields
\begin{gather}
(\Dth u)_{pq}=0\quad\text{if }d_p\geq d_q\quad\text{almost everywhere},\label{eq:tri}\\
V_b m_\infty+\int_U\tr(\Gamma u)\D V_\omega+
\int_U\sum_{d_p<d_q}
\frac{|(\Dth u)_{pq}|^2}{d_q-d_p}\D V_\omega\leq0.
\label{eq:cost}
\end{gather}

We show that the eigenvalues of $u$ are constant almost everywhere. For $1\le k\le r$, the weak product rule and \eqref{eq:tri} give $\dbar\tr(u^k)=k\tr(u^{k-1}\dbar u)=0$. Since $\tr(u^k)$ is real-valued and $U$ is connected, $\tr(u^k)$ is constant almost everywhere. By Newton's identities, the characteristic polynomial of $u$ is constant almost everywhere. Denote the distinct eigenvalues by $\nu_1<\cdots<\nu_s$. Necessarily $s\ge2$, since $\tr u=0$ and $|u|_K=1$ rule out a scalar endomorphism.

Set $\delta_\alpha=\nu_{\alpha+1}-\nu_\alpha$ for $1\le\alpha<s$ and define the interpolation polynomial
\[
p_\alpha(x)=\sum_{h=1}^{\alpha}\prod_{\substack{1\le k\le s\\k\ne h}}\frac{x-\nu_k}{\nu_h-\nu_k}.
\]
The operator $\Pi_\alpha=p_\alpha(u)$ is the orthogonal projection with respect to $K$ onto $\bigoplus_{h\le\alpha}\ker(u-\nu_hI)$, since $p_\alpha(\nu_h)=1$ for $h\le\alpha$ and $p_\alpha(\nu_h)=0$ for $h>\alpha$. Since $u$ is bounded, the weak product rule gives $\Pi_\alpha\in W^{1,2}_{\loc}(U)$. If $d_p\ne d_q$, the matrix entries satisfy
\[
(\Dth\Pi_\alpha)_{pq}=\frac{p_\alpha(d_p)-p_\alpha(d_q)}{d_p-d_q}(\Dth u)_{pq}.
\]
To see why, expand $\Dth(u^k)=\sum_{j=0}^{k-1}u^j(\Dth u)u^{k-1-j}$. Evaluating after differentiation in an eigenbasis of $u$ shows that $(\Dth u)_{pq}$ appears in $(\Dth(u^k))_{pq}$ with coefficient $\sum_{j=0}^{k-1}d_p^jd_q^{k-1-j}=(d_p^k-d_q^k)/(d_p-d_q)$ when $d_p\ne d_q$. If $d_p=d_q$, then $(\Dth u)_{pq}=0$ by \eqref{eq:tri}, so $(\Dth\Pi_\alpha)_{pq}=0$ as well. The nonzero gaps $|d_p-d_q|$ stay bounded away from zero, so $\Dth\Pi_\alpha\in L^2(U,K)$. Any nonvanishing entry of $\Dth\Pi_\alpha$ must satisfy $d_p\le\nu_\alpha<d_q$ in view of \eqref{eq:tri}. That implies $(I-\Pi_\alpha)\Dth\Pi_\alpha=0$; explicitly, $(I-\Pi_\alpha)\dbar\Pi_\alpha=0$ and $(I-\Pi_\alpha)\theta\Pi_\alpha=0$.

Next let us rewrite $u$ and the $\Dth u$-term of the integrand in \eqref{eq:cost} using $\Pi_\alpha$ and $\Dth\Pi_\alpha$. Both of the following identities hold pointwise almost everywhere:
\[
u=\nu_sI-\sum_{\alpha<s}\delta_\alpha\Pi_\alpha,\qquad\sum_{\alpha<s}\delta_\alpha|\Dth\Pi_\alpha|^2=\sum_{d_p<d_q}\frac{|(\Dth u)_{pq}|^2}{d_q-d_p}.
\]
Specifically, $\nu_sI-\sum_{\alpha<s}\delta_\alpha\Pi_\alpha$ restricts on $\ker(u-\nu_jI)$ to multiplication by $\nu_s-\sum_{\alpha=j}^{s-1}\delta_\alpha=\nu_j$. For the second identity, suppose $d_p=\nu_i<\nu_j=d_q$. Only the indices $i\le\alpha<j$ contribute to $|(\Dth u)_{pq}|^2$ in $\sum_{\alpha<s}\delta_\alpha|\Dth\Pi_\alpha|^2$, yielding a total coefficient of
\[
\frac{\delta_i+\dots+\delta_{j-1}}{(\nu_j-\nu_i)^2}=\frac1{d_q-d_p}.
\]
The remaining entries, with $d_p\ge d_q$, vanish: $(\Dth\Pi_\alpha)_{pq}=0$ for every $\alpha$ by \eqref{eq:tri} and the product rule.

Proposition \ref{prop:extend} associates to each $\Pi_\alpha$ a saturated Higgs subsheaf $\FF_\alpha\subset E$ of rank $0<q_\alpha<r$. Plug the formulas for $u$ and $\sum_{d_p<d_q}|(\Dth u)_{pq}|^2/(d_q-d_p)$ back into \eqref{eq:cost}. Combining $\tr\Gamma=0$ and $\Gamma=\calK_K-\lambda_EI$ with \eqref{eq:cw} leads to
\[
0\ge V_b m_\infty+\sum_{\alpha<s}\delta_\alpha
\int_U\bigl(|\Dth\Pi_\alpha|^2-\tr(\Gamma\Pi_\alpha)\bigr)\D V_\omega
=V_b m_\infty+2\pi\sum_{\alpha<s}\delta_\alpha q_\alpha
\bigl(\mu_\omega(E_*)-\mu_\omega(\FF_{\alpha,*})\bigr).
\]
When $(E_*,\theta)$ is stable, each difference $\mu_\omega(E_*)-\mu_\omega(\FF_{\alpha,*})$ is strictly positive, which is impossible. If instead $(E_*,\theta)$ is semistable, these differences are all nonnegative; this forces $V_b m_\infty\le0$, so $m_\infty=0$. As a consequence, every subsequence with $\ell_j\to\infty$ contains a further subsequence along which $\epsilon_j\ell_j\to0$. Suppose first that $\epsilon_j\to 0^+$. If $\epsilon_j\ell_j\ge c>0$ along some subsequence, then $\ell_j\ge c/\epsilon_j\to\infty$ there, contradicting that conclusion. Suppose instead that $\inf_j\epsilon_j>0$; then any subsequence with $\ell_j\to\infty$ satisfies $\epsilon_j\ell_j\to\infty$, another contradiction.
\end{proof}

\subsection{Recovering the growth lattices}\label{sec:growth}

\begin{lemma}\label{lem:upgrade}
Suppose $H$ is a smooth metric on $E|_U$ with $\det H=k_E$ and bounded $|\calK_H|_H$, and assume that the scalar function $h=|\log(K^{-1}H)|_K$ lies in $W^{1,2}(X)$. Then $H$ is adapted and obeys \eqref{eq:section-growth}. In addition, \eqref{eq:log} holds on any chart that admits a splitting frame.
\end{lemma}
\begin{proof}
Let $\Omega$ be a coordinate chart, $\bc$ a multi-index, and $\rho:\widetilde\Omega\to\Omega$ a covering as in Lemma \ref{lem:analytic}. When $\Omega\cap D=\varnothing$, take $\rho$ to be the identity with $\act=0$ as the only irregular value; this applies even if the center of $\Omega$ lies in $\Sigma$.

In \eqref{eq:root} at index $e\bc$, the summand of $\rho_*L_e^{e\bc}$ labeled by $\boldsymbol k=0$ equals $E^{\bc}$. Every local section of $E^{\bc}$ pulls back to a section of $L_e^{e\bc}$. Take any summand $\GG\subset L_e^{e\bc}$ of irregular value $\act$, with rank $r'=\rank\GG$. Pick generators $s_1,\ldots,s_{N_0}$ and expand $R_\act=\sum_{i\le\ell}A_i\,\D w_i/w_i+\sum_{p>\ell}A_p\,\D w_p$.

Define $\chi_i(T)=\det(TI-A_i)$ on the locally free locus of $\GG$ for $i\le\ell$, and then extend its coefficients holomorphically. Lemma \ref{lem:res} applies to the index $e\bc$ as well, showing that the roots of $\chi_i|_{w_i=0}$ and their algebraic multiplicities are both constant. Following Section \ref{sec:model}, surround the distinct roots $\lambda$ with pairwise disjoint circles $\gamma_{i,\lambda}$. After shrinking $\widetilde\Omega$, we may arrange that $\chi_i(\zeta)\ne0$ on all of $\widetilde\Omega$ whenever $\zeta\in\gamma_{i,\lambda}$. We can express the resolvent $(\zeta I-A_i)^{-1}$ as a polynomial in $A_i$ whose coefficients are holomorphic. To verify this, introduce $L_\zeta(T)=(\chi_i(\zeta)-\chi_i(T))/(\zeta-T)$, so that
\[
(\zeta I-A_i)L_\zeta(A_i)=\chi_i(\zeta)I,\qquad\chi_i(\zeta)\ne0.
\]
The Cayley--Hamilton theorem verifies $(\zeta I-A_i)L_\zeta(A_i)=\chi_i(\zeta)I$ where $\GG$ is locally free, and torsion-freeness extends it everywhere. Dividing the integral of the resolvent over $\gamma_{i,\lambda}$ by $2\pi\I$ produces $P_{i,\lambda}\in\End(\GG)$. Both the products $P_{\bl}=\prod_iP_{i,\lambda_i}$ and the operators $N_i=A_i-\sum_{\bl}\lambda_iP_{\bl}$ leave $\GG$ invariant and commute with every $A_p$.

Over the dense open subset of $\{w_i=0\}$ where $\GG$ is locally free, $N_i$ restricts to $A_i-\lambda I$ on the generalized $\lambda$-eigenspace of $A_i$. Thus $\det(xI-N_i)|_{w_i=0}=x^{r'}$ on that open set, and holomorphicity extends the identity to the whole of $\{w_i=0\}$. It follows from the Cayley--Hamilton theorem that
\[
N_i^r=w_iB_i,\qquad B_i\in\End(\GG).
\]
More precisely, writing $\det(xI-N_i)=x^{r'}+\sum_{k<r'}c_kx^k$ and multiplying the Cayley--Hamilton identity by $N_i^{r-r'}$, we may take
\[
B_i=-\sum_{k=0}^{r'-1}(c_k/w_i)N_i^{r-r'+k}.
\]
Each $c_k$ is divisible by $w_i$, and $r-r'+k\ge0$. Thus the expression for $B_i$ defines an endomorphism of $\GG$ even at points where $\GG$ is not locally free.

On $\rho^{-1}(\Omega\cap U)$, construct the trivial bundle with basis $b_{\bl,j,\bm}$. As in \eqref{eq:generators}, the indices range respectively over the tuples $\bl=(\lambda_i)_{i\le\ell}$ (whose entries are roots of the corresponding polynomials $\chi_i|_{w_i=0}$), the generators $s_j$ ($1\le j\le N_0$), and the multi-indices $\bm$ such that $0\le m_i<r$. Set $\hat\tau_i=1-\log|w_i|^2$, equip this trivial bundle with a diagonal metric $J$, and define a holomorphic morphism $S$ from this bundle to $\GG$ by the formulas
\[
|b_{\bl,j,\bm}|_J^2=\prod_i\hat\tau_i^{-2m_i},\qquad Sb_{\bl,j,\bm}=N_1^{m_1}\cdots N_\ell^{m_\ell}P_{\bl}s_j.
\]
Now take the orthogonal direct sum of the preceding source bundles over all $\act$ and all sheets of $\rho$. Again denote by $J$ the direct sum metric and by $S$ the morphism with values in $E|_{\Omega\cap U}$ obtained by summing the images fiberwise. Since analytic continuation merely permutes the sheets, $|S|_{J,H}^2$ is single-valued on $\Omega\cap U$. It follows from $\sum_{\bl}P_{\bl}=I$ that on each sheet, $\sum_{\bl}Sb_{\bl,j,\boldsymbol0}=s_j$. Since the sections $s_j$ generate $\GG$ for each $\act$, the morphism $S$ is surjective.

We construct a one-form $M$ with values in the endomorphisms of the source bundle of $S$ such that $\theta S=SM$. First put the scalar term $\D\act\,I$ on the summand indexed by $\act$. To lift $R_\act$, write $B_is_j=\sum_kb_{ikj}s_k$ ($1\le i\le\ell$) and $A_ps_j=\sum_ka_{pkj}s_k$ ($\ell<p\le n$). Since only finitely many sections are involved, after shrinking $\widetilde\Omega$ if necessary, we may choose the coefficients $b_{ikj}$ and $a_{pkj}$ to be holomorphic. On the block indexed by $\bl$, the coefficient of $\D w_i/w_i$ in $M-\D\act\,I$ is the sum of $\lambda_iI$ and a shift operator. The latter maps $b_{\bl,j,\bm}$ to $b_{\bl,j,\bm+\be_i}$ if $m_i<r-1$, and when $m_i=r-1$, it maps $b_{\bl,j,\bm}$ to $w_i\sum_kb_{ikj}b_{\bl,k,\bm-(r-1)\be_i}$. For $p>\ell$, the coefficient of $\D w_p$ in $M-\D\act\,I$ maps $b_{\bl,j,\bm}$ to $\sum_ka_{pkj}b_{\bl,k,\bm}$. Since $A_p$ and $B_i$ commute with all the $P_{\bl}$ and all the $N_h$, the relation $N_i^r=w_iB_i$ gives $\theta S=SM$ independently of the choice of the coefficients $a_{pkj}$ and $b_{ikj}$.

Pass to the orthonormal basis with respect to $J$ consisting of the vectors $\bigl(\prod_i\hat\tau_i^{m_i}\bigr)b_{\bl,j,\bm}$. When the shift operator increases $m_i$ by one, the corresponding matrix entry is $\hat\tau_i^{-1}$, as is the case for $m_i<r-1$. When $m_i=r-1$, the absolute value of the matrix entry $w_ib_{ikj}\hat\tau_i^{r-1}$ is bounded by $C|w_i|\hat\tau_i^{r-1}\le C/\hat\tau_i$. Since the indices $\bl,j,\bm$ range over a fixed finite set, the Hilbert--Schmidt norm of the shift operator is bounded by $C/\hat\tau_i$. On the other hand, the entries $a_{pkj}$ of the matrix multiplying $\D w_p$ in $M-\D\act\,I$ ($p>\ell$) are bounded. Recall that $\D w_i/w_i=\D z_i/(ez_i)$ and $\hat\tau_i\asymp\tau_i$. After subtracting $(\D\act+\sum_i\lambda_i\D w_i/w_i)I$ on each block, the remaining one-form has norm at most $C(1+\sum_i|z_i|^{-1}\tau_i^{-1})$ with respect to the metrics $J$ and $\omega$. These scalar terms cancel on each block in $[M,M^{\dagger_J}]$. Moreover, the curvature of the line bundle spanned by $b_{\bl,j,\bm}$ is $2\sum_i m_i\partial\dbar\log\hat\tau_i$, whence
\[
|\I\La(F_J+[M,M^{\dagger_J}])|_J\leq CP_0.
\]
Since $\theta S=SM$, we may apply \eqref{eq:bochner} to $S$ even if $M\wedge M\ne0$. Since $|\calK_H|_H$ is bounded, we obtain $\Delta\log|S|_{J,H}^2\ge-CP_0$. Fix sufficiently large constants $A,B>0$ and set $|z|^2=\sum_{p=1}^n|z_p|^2$. The local computation used to establish \eqref{eq:p} shows that the function
\[
v=\log|S|_{J,H}^2-\sum_ic_i\log|z_i|^2-A\sum_i\log\tau_i+B|z|^2
\]
is subharmonic on $\Omega\cap U$.

To extend the inequality $\Delta v_+\ge0$ across $\Omega\setminus U$, we first verify that $v_+=\max(v,0)$ belongs to $L^2_{\loc}(\Omega)$. Note that $H\le\E^hK$. Each column $Sb_{\bl,j,\bm}$ is, by \eqref{eq:root}, a meromorphic linear combination of the pullbacks of local generators of $E$, with coefficients that can have poles only along the hypersurfaces $w_i=0$ ($i\le\ell$). If $\Omega\cap D=\varnothing$, these coefficients are holomorphic. There exists $N$ such that on each sheet, the absolute values of all the coefficients are bounded by $C|\prod_i z_i|^{-N}$. The factor $\prod_i\hat\tau_i^{2m_i}$ appearing in the squared norm of $S$ grows at most polynomially in the $\tau_i$. Proposition \ref{prop:dual} gives an estimate for the norm with respect to $K$ of local sections of $E$. Identifying $U$ with $Y\setminus B$, we obtain
\[
v_+\le h+C\Big(1+\sum_i\tau_i+\sum_at_{Y,a}\Big)
\]
on $\Omega\cap U$. We have $h\in W^{1,2}(X)$, and the logarithmic functions $t_{Y,a}$ are locally square integrable on $Y$ with respect to the measure $\vartheta^n$. In view of $\omega_0^n\le C\vartheta^n$, we conclude that $v_+\in L^2_{\loc}(\Omega,\D V_\omega)$.

Work near a point of $D\setminus(Z\cup\operatorname{Sing}D)$ and write $D=\{z_1=0\}$. We claim that $v_+\le h+C(1+\log\tau_1)$. Away from $Z$, the metric $K$ satisfies \eqref{eq:log} by Proposition \ref{prop:dual}. Choose a splitting frame $e_k$ with respective weights $a_{1k}$ and expand $Sb_{\bl,j,\bm}\in L_e^{e\bc}$ in the frame $\rho^*e_k$. By \eqref{eq:pullback} and \eqref{eq:lattice}, the coefficient of $\rho^*e_k$ has order at least $\lceil e(c_1-a_{1k})\rceil$ in $w_1$. The contribution of this term to the norm is bounded by $C|w_1|^{\lceil e(c_1-a_{1k})\rceil+ea_{1k}}\le C|z_1|^{c_1}$, where the norm is taken with respect to $\rho^*\met$. It follows that $|S|_{J,H}^2\le C\E^h\tau_1^{C'}|z_1|^{2c_1}$. Taking logarithms on both sides and subtracting $c_1\log|z_1|^2$ immediately gives the claimed estimate for $v_+$.

To control the cutoff error near $z_1=0$, we show that every function $g\in W^{1,2}_{\loc}(\Omega)$ satisfies
\[
\int\frac{|g|^2}{|z_1|^2\tau_1^2}\D V_\omega<\infty
\]
on any smaller coordinate neighborhood relatively compact in the original one. Multiply $g$ by a fixed cutoff function so that $g$ has compact support in $\Omega$. First suppose that $g$ is a smooth real-valued function whose support is disjoint from $D$. Let $\kappa=\I\sum_p\D z_p\wedge\D\bar z_p$ denote the flat coordinate metric and set $I_g=\int |g|^2|\partial\log\tau_1|_\kappa^2\D V_\kappa$. Away from $D$, we have $-\ddc\log\tau_1=\I\partial\log\tau_1\wedge\dbar\log\tau_1$. Multiplying both sides by $|g|^2\kappa^{n-1}/(n-1)!$, integrating by parts, and then applying the Cauchy--Schwarz inequality gives $I_g\le2I_g^{1/2}\|\partial g\|_{L^2(\kappa)}$. Note that $|\partial\log\tau_1|_\kappa^2=1/(|z_1|^2\tau_1^2)$. Moreover, on every coordinate neighborhood relatively compact in the original one, $\kappa$ and $\omega$ are uniformly equivalent. For an arbitrary function $g$, it suffices to treat its real and imaginary parts separately, argue by approximation in $W^{1,2}$ as in the proof of Proposition \ref{prop:dual}, and then apply Fatou's lemma. In particular, we may take $g=h+C(1+\log\tau_1)$, since radial integration shows that $\log\tau_1,\partial\log\tau_1\in L^2_{\loc}(\Omega)$.

Introduce the cutoff function $\chi_T=\chi(\tau_1/T)$ used in the proof of Lemma \ref{lem:cut}(1). The absolute value of the term containing $v_+\Delta\chi_T$ is bounded by
\[
C\left(\int_{T\le\tau_1\le2T}\frac{v_+^2}{|z_1|^2\tau_1^2}\D V_\omega\right)^{1/2}\left(\int_{T\le\tau_1\le2T}\frac{\tau_1^2}{T^4|z_1|^2}\D V_\omega\right)^{1/2}.
\]
The bound $v_+\le h+C(1+\log\tau_1)$ and the estimate for $I_g$ show that the first factor is uniformly bounded. Radial integration shows that the second factor is $O(T^{-1/2})$. All terms containing $\D\chi_T$ tend to zero since $v_+\in L^2_{\loc}(\Omega)$ and $\|\D\chi_T\|_2\to0$. Thus the inequality $\Delta v_+\ge0$ extends in the sense of distributions across $D\setminus(Z\cup\operatorname{Sing}D)$. Lemma \ref{lem:cut}(2) then allows us to extend it across $Z\cup\operatorname{Sing}D$. For every $\Omega'\Subset\Omega$, continuity on $U$ and \eqref{eq:mean} imply that $v_+$ is bounded on $\Omega'\cap U$. On this set, we have $|S|_{J,H}^2\le CW^A\prod_i|z_i|^{2c_i}$. Since $|b_{\bl,j,\boldsymbol0}|_J=1$ and $s_j=\sum_{\bl}Sb_{\bl,j,\boldsymbol0}$, the estimate $|s_j|_H^2\le CW^A\prod_i|z_i|^{2c_i}$ holds on each sheet. The pullback of any section of $E^{\bc}$ is locally a holomorphic linear combination of the generators $s_j$ taken from all the direct summands $\GG$. Estimating these coefficients on a smaller coordinate neighborhood gives \eqref{eq:section-growth}.

Applying \eqref{eq:section-growth} to each vector $e_j$ of the splitting frame with $c_i=a_{ij}$ gives $H\le CW^A\met$. It follows from $\det H=k_E$ and \eqref{eq:line} that the ratio $\det H/\det\met$ lies between two positive constants. The upper bound for $H$ gives an upper bound for all but the smallest eigenvalue of $\met^{-1}H$, whence $H\ge C^{-1}W^{-A}\met$ after increasing $A$ and $C$ if necessary. Away from $Z$, the equality $\sP^{\bc}(H)=E^{\bc}$ follows from \eqref{eq:log} and the Laurent series argument following Definition \ref{def:adapt}. To extend the equality across $Z$, reflexivity of $E^{\bc}$ gives $\sP^{\bc}(H)\subset E^{\bc}$, while the reverse inclusion $E^{\bc}\subset\sP^{\bc}(H)$ follows directly from \eqref{eq:section-growth}.
\end{proof}

\subsection{Interior regularity and passage to the limit}
Suppose that $\sup_j\ell_j<\infty$ and choose a coordinate ball $B_0\Subset U$ such that $\overline B_0\subset U_{T_j}$ for all sufficiently large $j$. The matrices $H_j$ and $H_j^{-1}$ are uniformly bounded on $B_0$ by \eqref{eq:localL1}. Set $g_j=K^{-1}H_j$ and $T=g_j^{-1}\partial_Kg_j$. Then \eqref{eq:grad} holds on $B_0$ with constants independent of $j$ for two reasons. First, $b$ has a positive lower bound on $\overline B_0$. Second, for $0<\epsilon_j\le1$, the function $\mathcal R_1(x,H)$ (with $\epsilon=\epsilon_j$) and its first derivatives with respect to the base and matrix variables are uniformly bounded at $(x,H_j(x))$ for all $x\in\overline B_0$.

Choose a smooth cutoff function $\psi$ supported in $B_0$ and identically equal to one on $B_1\Subset B_0$. The mixed terms in $\Delta(\psi^2|T|^2)$ are bounded in absolute value by $\tfrac14\psi^2|\nabla T|^2+C_\psi|T|^2$. Set $f_j=\psi^2|T|^2+A\tr g_j$. Choosing $A$ sufficiently large and independent of $j$, we obtain $\Delta f_j\ge|T|^2-C_A$ from \eqref{eq:grad}. At any interior maximum of $f_j$, we necessarily have $|T|^2\le C_A$, while on $\partial B_0$ we immediately have $f_j=A\tr g_j$. Since $\tr g_j$ is uniformly bounded, it follows that $\sup_{B_1}|T|^2\le\sup_{B_0}f_j\le C$. The identity $\partial H_j=H_j(K^{-1}\partial K+T)$ shows that the first derivatives of $H_j$ are uniformly bounded on $B_1$.

Set $A_p=H_j^{-1}\partial_pH_j$. Applying to the equation $\Delta H_j=g^{p\bar q}A_q^*H_jA_p-H_j\mathcal R_1(x,H_j)$ the interior $W^{2,q}$ estimates and the interior Schauder estimates yields uniform bounds for derivatives of all orders on smaller balls. Passing to a diagonal subsequence, we may assume that $\epsilon_j\to\epsilon\in[0,1]$ and that $H_j$ converges with all its derivatives on compact subsets of $U$ to a Hermitian metric $H$ satisfying
\begin{equation}\label{eq:pertlimit}
\det H=k_E,\qquad\calK_H-\lambda_EI=-\epsilon b s,\qquad s=\log(K^{-1}H).
\end{equation}
Combining \eqref{eq:path} with the Poincar\'e inequality bounds the sequence $h_j=|s_j|_K$ in $W^{1,2}(X)$. Because of local convergence on $U$, every weak limit coincides almost everywhere with $h=|s|_K$. The embedding $W^{1,2}(X)\hookrightarrow L^2(X)$ is compact, so $h_j\to h$ in $L^2(X)$, implying $\ell_j\to m(h)$. Taking the limit in \eqref{eq:b} yields $bh\le C(1+m(h))$. Together with $|s|_H=|s|_K$, \eqref{eq:pertlimit} implies $|\calK_H-\lambda_EI|_H\le C\epsilon(1+m(h))$. Lemma \ref{lem:upgrade} then shows that $H$ is adapted and obeys both \eqref{eq:section-growth} and \eqref{eq:log}.

\begin{theorem}[DUY correspondence]\label{thm:main}
Let $(E_*,\theta)$ be a semi-good filtered Higgs sheaf on $(X,D)$. Then $(E_*,\theta)$ is $\mu_\omega$-polystable if and only if there exists a smooth adapted Hermitian metric on $E|_U$, denoted by $H$, satisfying
\[
\calK_H=\I\La\bigl(F_H+[\theta,\theta^{\dagger_H}]\bigr)=\lambda_EI,\qquad\lambda_E=\frac{2\pi\mu_\omega(E_*)}{V}.
\]
For any such metric $H$ and any local section $s$ of $E^{\bc}$, we have, on every smaller coordinate neighborhood,
\[
|s|_H^2\leq CW^A\prod_{i=1}^{\ell}|z_i|^{2c_i},
\]
where the constants $C,A$ may depend on the coordinate neighborhood, on $\bc$, and on $s$. If the coordinate neighborhood is disjoint from $D$, this estimate reduces to $|s|_H^2\le C$ and holds even near points of $\Sigma$. In any splitting frame, the metric satisfies
\[
C^{-1}W^{-A}\met\leq H\leq CW^A\met.
\]
Finally, for any two adapted solutions $H_1$ and $H_2$, the endomorphism $H_1^{-1}H_2$ is parallel with respect to the Chern connection of $H_1$ and extends to an automorphism of $(E_*,\theta)$. In the stable case, $H_1^{-1}H_2$ is a positive scalar.
\end{theorem}
\begin{proof}
Suppose first that $(E_*,\theta)$ is stable and consider, for a sequence $\epsilon_j\to 0^+$, the corresponding equations \eqref{eq:dirichlet}. By Proposition \ref{prop:bound}, we have $\sup_j\ell_j<\infty$. The sequence of metrics $H_j$ therefore has a subsequence converging to an adapted metric $H$ that solves \eqref{eq:pertlimit} with $\epsilon=0$, that is, \eqref{eq:hym}.

Now suppose that $(E_*,\theta)=\bigoplus_a(E_{a,*},\theta_a)$ is polystable and choose a solution $H_a$ on each stable summand. Because $\mu_\omega(E_{a,*})=\mu_\omega(E_*)$, their orthogonal sum $H=\bigoplus_a H_a$ solves $\calK_H=\lambda_EI$. Over a local ring, every direct summand of a free module is free, so $\Sigma=\bigcup_a\operatorname{Sing}E_a$. We may thus restrict each $H_a$ to $U$ without changing the growth lattices, by the observation after Definition \ref{def:adapt}. Since $|s|_H^2=\sum_a|s_a|_{H_a}^2$ for $s=(s_a)$, we obtain $\sP^{\bc}(H)=\bigoplus_a E_a^{\bc}=E^{\bc}$ and \eqref{eq:section-growth}. Lemma \ref{lem:det} gives $\det H=c k_E$ for some $c>0$. The upper bound $H\le CW^A\met$ and the lower bound for $\det H/\det\met$ give \eqref{eq:log} as in the proof of Lemma \ref{lem:upgrade}.

Proposition \ref{prop:converse} proves the converse, and Proposition \ref{prop:unique} gives the assertions concerning $H_1^{-1}H_2$. In particular, for any adapted solution $H'$, the eigenvalues of $H^{-1}H'$ are positive constants. Hence $C^{-1}H\le H'\le CH$, and the estimates \eqref{eq:section-growth} and \eqref{eq:log} continue to hold for $H'$.
\end{proof}

\begin{theorem}\label{thm:approx}
Let $(E_*,\theta)$ be a semi-good filtered Higgs sheaf on $(X,D)$. Then $(E_*,\theta)$ is $\mu_\omega$-semistable if and only if, for every $\delta>0$, there exists a smooth adapted Hermitian metric $H$ on $E|_U$ such that
\begin{equation}\label{eq:approx}
\sup_U|\calK_H-\lambda_EI|_H<\delta.
\end{equation}
Moreover, we can choose $H$ so that $\det H=k_E$ and both estimates in Theorem \ref{thm:main} hold, namely \eqref{eq:section-growth} for sections of each lattice and \eqref{eq:log} in any splitting frame. The constants $C,A$ may depend on $\delta$.
\end{theorem}
\begin{proof}
Suppose first that $(E_*,\theta)$ is semistable. Fix $0<\epsilon\le1$ and set $\epsilon_j=\epsilon$ throughout the exhaustion. Proposition \ref{prop:bound} gives $\sup_j\ell_j\le C_\epsilon$. The sequence of metrics $H_{j,\epsilon}$ solving \eqref{eq:dirichlet} therefore has a subsequence converging to a metric $H_\epsilon$ satisfying \eqref{eq:pertlimit}. If we extend the logarithm by zero outside $U_{T_j}$, the numbers $\ell_{j,\epsilon}=m(|\log(K^{-1}H_{j,\epsilon})|_K)$ converge along this subsequence to $\ell(\epsilon)=m(|\log(K^{-1}H_\epsilon)|_K)$.

Now take any sequence $\epsilon_k\in(0,1]$ tending to zero. Select strictly increasing indices $j_k$ from the convergent subsequence for $\epsilon_k$ such that $|\ell_{j_k,\epsilon_k}-\ell(\epsilon_k)|\le1$. As a result, $T_{j_k}\to\infty$ whenever $D\cup\Sigma\ne\varnothing$. We apply Proposition \ref{prop:bound} to $H_{j_k,\epsilon_k}$ and find $\epsilon_k\ell_{j_k,\epsilon_k}\to0$, so $\epsilon_k\ell(\epsilon_k)\to0$ holds for every such sequence. Combining \eqref{eq:pertlimit} with the estimate $b|\log(K^{-1}H_\epsilon)|_K\le C(1+\ell(\epsilon))$ from \eqref{eq:b}, we obtain
\[
\sup_U|\calK_{H_\epsilon}-\lambda_EI|_{H_\epsilon}\le C\epsilon(1+\ell(\epsilon))\longrightarrow0.
\]

Also, $\det H_\epsilon=k_E$ follows from \eqref{eq:pertlimit}, while Lemma \ref{lem:upgrade} shows that $H_\epsilon$ is adapted and satisfies both \eqref{eq:section-growth} and \eqref{eq:log}.

For the converse, start with an adapted metric $H$ for which $|\calK_H|_H$ is bounded. Consider a saturated $\theta$-invariant subsheaf $\FF$ of rank $0<q<r$. Denote by $\Pi$ the $H$-orthogonal projection onto $\FF$ over the subbundle locus inside $U$, and define $u=\log(H_\FF/k_\FF)$. Since the argument proving \eqref{eq:s6-upperF} relies only on adaptedness, we still have $u_+\in L^2_{\loc}(X)$. Take a frame of $\FF$ adapted to the induced flag near a general point of each $D_i$, just as in the proof of Proposition \ref{prop:degree}. Estimate \eqref{eq:upper} yields $H_\FF/k_\FF\le C_\varepsilon |z_i|^{-2q\varepsilon}$, which translates to $u\le C_\sigma+\sigma\tau_i$ for all $\sigma>0$.

Given $N>0$, set $v_N=\log(1+\E^{u+N})$ and $q_N=\E^{u+N}/(1+\E^{u+N})$. Substituting into the identity $\Delta v_N=q_N\Delta u+q_N(1-q_N)|\partial u|^2$ the expression given by \eqref{eq:du}, we obtain
\[
\Delta v_N\ge q_N\bigl(|\Dth\Pi|_H^2-\tr(\Pi\calK_H)+2\pi\,\pdeg(\FF_*)/V\bigr).
\]
Note that the estimate $0\le v_N\le N+\log2+u_+$ holds for each fixed $N$. As in the proof of Proposition \ref{prop:degree}, we first apply Lemma \ref{lem:cut}(1) near general points of $D_i$ and then Lemma \ref{lem:cut}(2) to extend across the remaining analytic subset, which has codimension at least two. In the expression for $\Delta v_N$, set $g=q_N|\Dth\Pi|_H^2+q_N(1-q_N)|\partial u|^2\ge0$ and $f=q_N(\tr(\Pi\calK_H)-2\pi\,\pdeg(\FF_*)/V)$. Because $|\calK_H|_H$ is bounded, the estimate $|f|\le C$ holds uniformly in $N$. Test $\Delta v_N=g-f$ against $1$ over $X$; by \eqref{eq:adjoint}, $\int_Ug\D V_\omega=\int_Uf\D V_\omega$. Now $q_N\to1$ almost everywhere, so Fatou's lemma (for $g$) together with dominated convergence (for $f$) leads to
\[
2\pi\,\pdeg(\FF_*)+\int_U|\Dth\Pi|_H^2\D V_\omega\le\int_U\tr(\Pi\calK_H)\D V_\omega.
\]
For $H$ satisfying \eqref{eq:approx}, we have $\tr(\Pi\calK_H)\le q(\lambda_E+\delta)$, hence $2\pi\,\pdeg(\FF_*)\le q(\lambda_E+\delta)V$. Letting $\delta\to 0^+$ gives $\mu_\omega(\FF_*)\le\mu_\omega(E_*)$, proving semistability.
\end{proof}

\subsection{Semistability and polystability of tensor products}

On a smooth projective variety, Mochizuki considered stable reflexive filtered $\lambda$-flat sheaves which are good filtered bundles off a subset of the divisor of codimension at least two in the variety. By restriction to curves he proved that their reflexive filtered tensor product is polystable \cite[Cond.~4.9, Prop.~4.10]{Mochizuki2021good}. For Higgs sheaves we can use the metrics of Theorems \ref{thm:main} and \ref{thm:approx} directly on a compact Gauduchon manifold.

\begin{corollary}\label{cor:tensor}
Let $(E_{1,*},\theta_1)$ and $(E_{2,*},\theta_2)$ be semi-good filtered Higgs sheaves of positive ranks on $(X,D)$. Their reflexive filtered tensor product is $\mu_\omega$-semistable (resp.\ $\mu_\omega$-polystable) if and only if both factors are $\mu_\omega$-semistable (resp.\ $\mu_\omega$-polystable). Taking duals, symmetric powers, and nonzero exterior powers also preserves semistability and polystability.
\end{corollary}
\begin{proof}
We use the notation of Section \ref{sec:tensor} and denote the Higgs field of $T_*$ by $\theta$. If both factors are semistable, then for any given $\delta>0$ we choose metrics $H_i$ as in Theorem \ref{thm:approx} so that the error is strictly less than $\delta$, the determinant condition $\det H_i=k_{E_i}$ holds, and the estimates \eqref{eq:section-growth} and \eqref{eq:log} are satisfied. If both factors are polystable, we take the solutions given by Theorem \ref{thm:main} and set $\delta=0$. On $U_0=X^\circ\setminus(\operatorname{Sing}E_1\cup\operatorname{Sing}E_2)$, set $J=H_1\otimes H_2$. Lemma \ref{lem:tensor} and the vanishing of the mixed commutators give
\[
\lambda_T=\lambda_{E_1}+\lambda_{E_2},\qquad
\calK_J=\calK_{H_1}\otimes I+I\otimes\calK_{H_2}.
\]
Consequently, $|\calK_J-\lambda_TI|_J\leq(\sqrt{r_1}+\sqrt{r_2})\delta$. For the filtered dual of a single factor, take $U_0=X^\circ\setminus\operatorname{Sing}E_1$ and set $J=H_1^\vee$. Then $\calK_J=-{}^t\calK_{H_1}$ and $\lambda_T=-\lambda_{E_1}$, where $(T_*,\theta)$ denotes this filtered dual. In this case the error is bounded above by $\delta$.

We show that formula \eqref{eq:cw} holds for the metric $J$ on $U_0$. This requires some care because we take the double dual in \eqref{eq:tensor}. Fix a saturated $\theta$-invariant subsheaf $\FF\subset T$ of rank $q>0$. On the open subset of $U_0$ where this subsheaf is a subbundle, let $\Pi$ denote the orthogonal projection with respect to $J$ onto $\FF$ and set $u=\log(J_\FF/k_\FF)$. Near a general point of each $D_i$, the estimate \eqref{eq:log} holds for $J$ in the frame \eqref{eq:tensor-frame}. Indeed, in this frame the diagonal metric \eqref{eq:d} is precisely the tensor product of the diagonal metrics of the factors or, in the dual case, the dual of the diagonal metric of the factor. The estimates for the minors in the proof of Proposition \ref{prop:degree} thus give $|u|\leq C_\varepsilon+\varepsilon\tau_i$ for every $\varepsilon>0$.

To prove that $u\in L^2_{\loc}(X)$, choose $r_i$ generically linearly independent local holomorphic sections of each $E_i$. Let $G_i$ be their Gram matrix and $f_i$ the coefficient of their wedge product in a local holomorphic frame of $\det E_i$. The estimate \eqref{eq:section-growth} at index zero gives $|G_i|\leq CW^A$. Moreover, $\det H_i$ is a positive constant multiple of $k_{E_i}$ by Lemma \ref{lem:det} or by the choice of metric in Theorem \ref{thm:approx}. It then follows from \eqref{eq:line} that $|\log\det G_i|\leq C(1+\sum_j\tau_j+|\log|f_i||)$ almost everywhere. By the cofactor formula, $\log^+|G_i|$ and $\log^+|G_i^{-1}|$ belong to $L^2_{\loc}(X)$, where $\log^+t=\max(0,\log t)$.

In the resulting meromorphic frame of $T$, let $G$ be the Gram matrix of the metric $J$. It is equal to $G_1\otimes G_2$ or $\left(G_1^{-1}\right)^t$. Thus both preceding estimates also hold for $G$. Take a local holomorphic frame of $\det\FF$. The coordinates of its image in $(\bigwedge^q T)^{**}$ with respect to the exterior power of the meromorphic frame are meromorphic, and at least one of them is not identically zero. If $v$ denotes the column vector of these coordinates, the squared norm of this local frame with respect to $J_\FF$ lies between $|G^{-1}|_{\op}^{-q}|v|^2$ and $|G|_{\op}^q|v|^2$. To see that the logarithm of $|v|$ is locally square integrable, it suffices to write the coordinates over a common holomorphic denominator and then use any numerator that is not identically zero to obtain a lower bound (see Section \ref{sec:removal}). Combining this result with \eqref{eq:line} proves the assertion about $u$.

Now \eqref{eq:du} holds on the open set where the subsheaf is a subbundle, and $\tr(\Pi\calK_J)$ is bounded. As in the proof of Proposition \ref{prop:degree}, we apply Lemma \ref{lem:cut}(1) at general points of the components of $D$ and then Lemma \ref{lem:cut}(2) to the remaining set, which contains, in particular, the singular loci of the factors. Taking $1$ as the test function, we obtain
\[
2\pi\,\pdeg(\FF_*)+\int_{U_0}|\Dth\Pi|_J^2\D V_\omega
=\int_{U_0}\tr(\Pi\calK_J)\D V_\omega\leq q(\lambda_T+C\delta)V,
\]
where $C$ depends only on the ranks of the factors. Letting $\delta$ tend to zero gives semistability. When $\delta=0$, equality of slopes implies $\dbar\Pi=[\theta,\Pi]=0$. As in Proposition \ref{prop:converse}, $\Pi$ extends holomorphically to all of $U_0$. Near a general point of $D_i$, the boundedness of $\Pi$ with respect to $J$ and the estimate \eqref{eq:log} show that this projection preserves each lattice defined by the growth conditions. Here the lattice $T^{\bc}$ is precisely the growth lattice of index $\bc$. By reflexivity, the projection extends across the remaining set of codimension at least two to an endomorphism of each $T^{\bc}$. Thus $\Pi$ is an idempotent endomorphism in the category of filtered Higgs sheaves, and by saturation its image is $\FF_*$.

By additivity of degree and rank, every nonzero direct summand of a semistable sheaf in the category of filtered Higgs sheaves has the same slope as the original sheaf and is itself semistable. Indeed, any saturated Higgs subsheaf of a direct summand is also saturated in the whole sheaf, and the induced flags agree in both cases. When $\delta=0$, we have also shown that every saturated Higgs subsheaf of the same slope is a direct summand. Restricting the corresponding retractions to each direct summand shows that each summand also has this property. Polystability now follows by induction on the rank, as in Proposition \ref{prop:converse}. Applying the preceding argument on direct summands to the two idempotent endomorphisms of tensor powers in Lemma \ref{lem:tensor} proves the assertions about symmetric and exterior powers.

Conversely, let $\FF\subset E_1$ be a saturated subsheaf invariant under $\theta_1$ and satisfying $0<\rank\FF<r_1$. Then $\FF_*\otimes E_{2,*}$ is a saturated filtered Higgs subsheaf of $T_*$. Indeed, in codimension one we can choose a splitting frame of $E_{1,*}$ extending a splitting frame of $\FF_*$. To do so, it suffices to extend a basis compatible with the induced flag to a basis compatible with the original flag and to lift the first basis vectors to $\FF$. Formula \eqref{eq:tensor-frame} then gives the assertion in codimension one. By reflexivity, the inclusion extends to the whole space, and the lattices agree everywhere with the induced lattices. In particular, if a local section of $T$ belongs generically to this subsheaf, then it also belongs to it in codimension one by saturation in codimension one, and hence everywhere. By the slope formula in Lemma \ref{lem:tensor}, semistability of $T_*$ implies semistability of $E_{1,*}$ and, similarly, of $E_{2,*}$.

Now suppose that $T_*$ is polystable and that $\mu_\omega(\FF_*)=\mu_\omega(E_{1,*})$. Theorem \ref{thm:main} and Proposition \ref{prop:converse} give a filtered Higgs projection $P$ onto $\FF_*\otimes E_{2,*}$. Take its normalized partial trace $A=r_2^{-1}\tr_{E_2}P$. Generically $A$ has image in $\FF$ and is the identity on $\FF$. It commutes with $\theta_1$ since the partial trace of $[I\otimes\theta_2,P]$ vanishes. To check the filtration, use the unnormalized vectors $e_j\otimes f_k$ near a general point of $D_i$. The coefficient from $e_j\otimes f_k$ to $e_l\otimes f_k$ has order at least
\[
\lceil(a_{ij}+b_{ik})-(a_{il}+b_{ik})\rceil=\lceil a_{ij}-a_{il}\rceil,
\]
by applying $P$ to the lattice of index $(a_{ij}+b_{ik})\be_i$. Summing over $k$ gives exactly the required divisibility for $A$. Reflexivity extends $A$ to all lattices of $E_{1,*}$, and saturation identifies its image with $\FF$. Thus every such $\FF_*$ splits off, proving polystability of the first factor. Interchanging the two factors gives the conclusion for the second factor.
\end{proof}

\section{The second Chern character of the reference metric}\label{sec:reference}

Assume that $n\ge2$. In this section and in Section \ref{sec:spectral}, we work on the auxiliary compact Gauduchon pair $(X,D,\omega)$ (see Section \ref{sec:model}) with a semi-good filtered Higgs bundle $(E_*,\theta)$ equipped with the metric $K$ given by Proposition \ref{prop:model} and defined on $U=X\setminus D$. Let $\Omega$ be a smooth real form of type $(n-2,n-2)$ on $X$ such that $\partial\dbar\Omega=0$, and set $p=\int_X\pch_2(E_*)\wedge\Omega$. We allow $\Omega$ to degenerate because we will later take $\Omega$ to be the pullback of a form under a modification. We will verify the integrability of the coefficients of the Chern forms with respect to a smooth Hermitian metric on $X$, independently of the choice of $\Omega$. We first compute the integral $\int_U\tr(F_J\wedge F_J)\wedge\Omega$ for a metric $J$ constructed directly from the parabolic weights and then compare the Chern forms of $J$ and $K$. When $D=\varnothing$, the sums over the components of $D$ are empty, and the cutoff function $\xi_M$ introduced below is identically one for sufficiently large $M$.

\subsection{A metric made from the weights}

Cover $X$ by finitely many coordinate neighborhoods. On each neighborhood $U_\nu$, choose a splitting frame $(e_{\nu j})_j$ and coordinates such that $z_{\nu i}=0$ is a local equation for $D_i$. Let $a_{\nu ij}$ denote the weight of $e_{\nu j}$ along $D_i$ and choose the functions $\chi_\nu$ as in Section \ref{sec:model} so that $\operatorname{supp}\chi_\nu\subset U_\nu$ and $\sum_\nu\chi_\nu^2=1$. Define the Hermitian metric $J$ on $E|_U$ by
\[
J^{-1}=\sum_{\nu,j}\chi_\nu^2f_{\nu j}f_{\nu j}^*,\qquad f_{\nu j}=\prod_iz_{\nu i}^{-a_{\nu ij}}e_{\nu j},
\]
where $i$ ranges over all indices such that $D_i\cap U_\nu\ne\varnothing$. Switching the branches of the powers of $z_{\nu i}$ multiplies $f_{\nu j}$ by a scalar of unit modulus; hence $f_{\nu j}f_{\nu j}^*$ is single-valued on $U_\nu\setminus D$.

\begin{lemma}\label{lem:pure}
With $\met$ denoting the metric in \eqref{eq:d}, the comparison $C^{-1}\met\le J\le C\met$ holds on every relatively compact subchart carrying a splitting frame $(e_j)_j$. In addition,
\begin{equation}\label{eq:pure}
\pm\I F_J\le C\gamma I,\qquad\int_U\tr(F_J\wedge F_J)\wedge\Omega=-8\pi^2p,
\end{equation}
with the integral converging absolutely.
\end{lemma}
\begin{proof}
Pick a point $x$ together with a splitting frame $(e_j)_j$ defined around $x$, and set $f_j=\prod_iz_i^{-a_{ij}}e_j$ on a sector inside $U$. By shrinking the coordinate neighborhood of $x$, we may assume that only the functions $\chi_\nu$ with $x\in\operatorname{supp}\chi_\nu$ occur in $J^{-1}$. Write $f_{\nu j}=\sum_k f_k(T_\nu)_{kj}$. If the component $D_i$ passes through $x$, relation \eqref{eq:div} allows us to factor out of $(T_\nu)_{kj}$ a power of $z_i$ with exponent $a_{ik}-a_{\nu ij}+\mathbf1_{\{a_{ik}<a_{\nu ij}\}}\in[0,1)$. After we factor out the powers corresponding to all components $D_i$ passing through $x$, the remaining factor is a holomorphic function whose derivatives of all orders are bounded on a slightly smaller coordinate neighborhood, since the quotients $z_{\nu i}/z_i$ are holomorphic units. Interchanging the two sets of weights gives a similar expression for $T_\nu^{-1}$. Choose $\delta\in(0,1]$ no larger than any of the strictly positive exponents occurring in $T_\nu$ or $T_\nu^{-1}$. Then for every $v=\sum_iv_i\partial_{z_i}$ we have
\[
|T_\nu|+|T_\nu^{-1}|\le C,\qquad
|\partial T_\nu(v)|\le C\Bigl(|v|_\omega+\sum_{i=1}^{\ell}|z_i|^{-1+\delta}|v_i|\Bigr)\le C'\sqrt{\gamma[v]}.
\]

In the frame $(f_j)_j$, the matrix of $\met$ is $I$, and $G=J^{-1}=\sum_\nu\chi_\nu^2T_\nu T_\nu^*$ satisfies $C^{-1}I\le G\le CI$. In the expansion of $\partial\dbar G$, each holomorphic factor $T_\nu$ and each antiholomorphic factor $T_\nu^*$ is differentiated at most once. The smoothness of the functions $\chi_\nu$ gives $|\partial G|_\gamma+|\partial\dbar G|_\gamma\le C$. From $J^{-1}\partial J=-(\partial G)G^{-1}$ we deduce $|F_J|_{J,\gamma}\le C$, which immediately implies $\pm\I F_J\le C\gamma I$. The constants $\delta$ and $C$ can be chosen uniformly for sufficiently small perturbations of the weights, provided that all equalities and strict inequalities among the weights along each $D_i$ are preserved. Since $\omega\le\gamma$, we have $|\tr(F_J\wedge F_J)\wedge\Omega|\le C_\Omega\gamma^n$, and \eqref{eq:moments} implies that $\int_U\gamma^n<\infty$.

We now compute $\int_U\tr(F_J\wedge F_J)\wedge\Omega$. Suppose first that all weights are rational with common denominator $N$. By the equivalence of categories in \cite[Prop.~3.3]{JiangLi2026v2}, we may view $E_*$ as an orbifold vector bundle. We compute its Chern character in Bott--Chern cohomology (for the algebraic formula in the case of rational weights, see \cite[Th.~5.8]{IyerSimpson2008}).

Let $\pi:\mathcal X\to X$ denote the natural projection from the orbifold obtained by taking roots of order $N$ along $D$. In local charts, $\pi$ takes the form $z_i=w_i^N$ ($1\le i\le\ell$) and leaves the other coordinates fixed, while $\mu_N^\ell$ acts on $(w_1,\ldots,w_\ell)$ by componentwise multiplication. Let $R_i=(\pi^{-1}D_i)_{\rm red}$, so $NR_i=\pi^*D_i$, and set $m_{ij}=Na_{ij}$. Local frames for the orbifold bundle $V_*$ attached to $E_*$ are formed by $u_j=\prod_iw_i^{-m_{ij}}\pi^*e_j$. Take a transition coefficient along $R_i$ going from a frame element of weight $b/N$ to one of weight $b'/N$. If $[d]_N$ denotes the least nonnegative residue of $d$ modulo $N$, then \eqref{eq:div} implies that this entry carries the factor $w_i^{b'-b+N\mathbf1_{\{b'<b\}}}=w_i^{[b'-b]_N}$. The transitions among the frames $(u_j)_j$ are then holomorphic across each $R_i$. On the root charts, each $f_{\nu j}$ pulls back to the matching vector $u_{\nu j}$ up to a phase factor. As a result, $\sum_{\nu,j}(\pi^*\chi_\nu)^2u_{\nu j}u_{\nu j}^*$ extends $\pi^*J^{-1}$ to a smooth positive definite inverse metric on $V_*$.

Consider the \emph{Grothendieck ring} of orbifold vector bundles, where short exact sequences define addition and tensor products define multiplication. We establish the identity
\begin{equation}\label{eq:orb}
\sum_{0\le k_i<N}[\pi^*E^{-\boldsymbol k/N}(-\textstyle\sum_ik_iR_i)]=[V_*]\prod_i\Big(\sum_{k=0}^{N-1}[\sO(-kR_i)]\Big).
\end{equation}
The proof of \eqref{eq:orb} proceeds one divisor $R_i$ at a time. Given $S\subset\{1,\ldots,m\}$ and integers $0\le k_i<N$, define $A^S_{\boldsymbol k}\subset V_*$ as the subsheaf locally spanned by $v_j^S=\prod_{i\in S}w_i^{[m_{ij}+k_i]_N}u_j$ (dropping factors whose divisors miss the chart). Let us check that the spans of $(v_j^S)_j$ match on overlaps. Express $v_j^S$ in another frame $(u'_l)_l$, and for $i\in S$ let $b=m_{ij}$ and $b'=m'_{il}$. Along $R_i$, the vanishing order of the $u'_l$-coefficient is at least $[b'-b]_N+[b+k_i]_N\ge[b'+k_i]_N$. It follows that $v_j^S$ lies in the span of the local generators $(v'_l)^S$ from the second chart; swapping the two frames proves the reverse inclusion. This confirms that $A^S_{\boldsymbol k}$ is a well-defined, full-rank locally free subsheaf. When $S=\varnothing$, clearly $A^\varnothing_{\boldsymbol k}=V_*$. At the other extreme, $S=\{1,\ldots,m\}$, the identity $b+k_i+N\lceil(-k_i-b)/N\rceil=[b+k_i]_N$ combines with \eqref{eq:lattice} to yield $A^S_{\boldsymbol k}=\pi^*E^{-\boldsymbol k/N}(-\sum_ik_iR_i)$.

Now fix $i\notin S$ and hold every index fixed except $k=k_i$. Abbreviate $R=R_i$, $A=A^S_{\boldsymbol k}$, and $C_k=A^{S\cup\{i\}}_{\boldsymbol k}$. Notice that $A$ does not depend on $k$ because $i\notin S$. We show that $\sum_{k=0}^{N-1}[C_k]=\sum_{k=0}^{N-1}[A(-kR)]$. Set $B_{k,h}=C_k+A(-hR)$ for $0\le h\le N-1$. Expressed in the frame $(v_j^S)_j$ of $A$, the subsheaf $B_{k,h}$ is generated along $R$ by $w_i^{\min([m_{ij}+k]_N,h)}v_j^S$. Each $B_{k,h}$ is therefore locally free, with endpoints $B_{k,0}=A$ and $B_{k,N-1}=C_k$.

When $h<N-1$, the inclusion $A(-hR)\subset B_{k,h}$ induces a surjection $A(-hR)|_R\to B_{k,h}/B_{k,h+1}$, and the class of $w_i^hv_j^S$ remains nonzero just when $[m_{ij}+k]_N>h$. Recall from \eqref{eq:root} that $\zeta\in\mu_N$ acts on sections via pullback along $w_i\mapsto\zeta^{-1}w_i$. Since $i\notin S$, all factors of $v_j^S$ indexed by $S$ stay invariant, so $\zeta$ scales $v_j^S|_R$ by $\zeta^{m_{ij}}$. Those vectors $v_j^S|_R$ with $m_{ij}=b$ span the \emph{character space} of $A|_R$ for $\zeta\mapsto\zeta^b$, and twisting by $-hR$ shifts every character by a factor of $\zeta^{-h}$. For each fixed $b$, there are exactly $N-1-h$ indices $k$ such that $[b+k]_N>h$. It follows that $\bigoplus_k(B_{k,h}/B_{k,h+1})\cong(A(-hR)|_R)^{\oplus(N-1-h)}$. Compare this filtration with the one whose terms are $\bigoplus_k A(-\min(k,h)R)$. Only the indices $k>h$ contribute at step $h$, so the two filtrations have the same successive quotients.

These quotients are torsion sheaves supported on $R$, whereas the classes in \eqref{eq:orb} are those of vector bundles. Set $P_h=\bigoplus_kB_{k,h}$ and $Q_h=\bigoplus_kA(-\min(k,h)R)$, regard $T_h=(A(-hR)|_R)^{\oplus(N-1-h)}$ as a sheaf on $\mathcal X$, and identify both quotients $P_h/P_{h+1}$ and $Q_h/Q_{h+1}$ with this sheaf. Projecting the fiber product $P_h\times_{T_h}Q_h$ onto each factor gives two short exact sequences
\[
\begin{aligned}
0&\longrightarrow Q_{h+1}\longrightarrow P_h\times_{T_h}Q_h
\longrightarrow P_h\longrightarrow0,\\
0&\longrightarrow P_{h+1}\longrightarrow P_h\times_{T_h}Q_h
\longrightarrow Q_h\longrightarrow0.
\end{aligned}
\]
This fiber product is locally free because the surjection onto $P_h$ splits locally and, in each orbifold chart, we can average the local splitting over the corresponding finite group. Computing $[P_h\times_{T_h}Q_h]$ in these two ways gives $[P_h]-[P_{h+1}]=[Q_h]-[Q_{h+1}]$. Since $P_0=Q_0=A^{\oplus N}$, summing over $h$ gives $[P_{N-1}]=[Q_{N-1}]$, that is, $\sum_k[C_k]=\sum_k[A(-kR)]$. Applying this summation over $k_i$ in turn for every $i$ strips $i$ out of $S$ and inserts a factor of $\sum_{k=0}^{N-1}[\sO(-kR_i)]$. Running from $S=\{1,\ldots,m\}$ down to $S=\varnothing$ recovers \eqref{eq:orb}.

As shown right after Lemma \ref{lem:bc}, the Chern character valued in real orbifold Bott--Chern cohomology behaves additively on short exact sequences and multiplicatively on tensor products. Apply $\ch$ to \eqref{eq:orb} and keep terms up to degree four. Once we expand the product and substitute $[R_i]=\pi^*[D_i]/N$, we find
\[
\ch(V_*)=\pi^*\left(\frac{\sum_{\boldsymbol k}\E^{-\sum_ik_i[D_i]/N}\ch(E^{-\boldsymbol k/N})}{\sum_{\boldsymbol k}\E^{-\sum_ik_i[D_i]/N}}\right).
\]
By \eqref{eq:lattice}, we have $E^{-\boldsymbol t}=E^{-\boldsymbol k/N}$ for every $\boldsymbol t\in\boldsymbol k/N+[0,1/N)^m$. Making the change of variables $t_i=k_i/N+u_i$ on each of these small cubes, we can write the numerator of \eqref{eq:pch} as the product of $\sum_{\boldsymbol k}\E^{-\sum_ik_i[D_i]/N}\ch(E^{-\boldsymbol k/N})$ and the integral
\[
I_N=\int_{[0,1/N]^m}\exp\Bigl(-\sum_iu_i[D_i]\Bigr)\,\D\boldsymbol u,
\]
while the denominator of \eqref{eq:pch} reduces to $I_N\sum_{\boldsymbol k}\E^{-\sum_ik_i[D_i]/N}$. Since the degree-zero component of $I_N$ is $N^{-m}$, the cohomology class $I_N$ is invertible. Canceling $I_N$ gives the equality $\ch(V_*)=\pi^*\pch(E_*)$ in all degrees up to and including four. Next, pair $\ch_2(V_*)$ with $\pi^*\Omega$ and integrate over $\mathcal X$. Over $U$, the map $\pi$ has degree one, and $-\tr(F_J\wedge F_J)/(8\pi^2)$ is the form representing the second component of the Chern character. Since each divisor $R_i$ has measure zero with respect to any smooth volume form, we obtain \eqref{eq:pure}.

In the general case of real weights, approximate the weights $a_{\nu ij}$ by rational numbers $a_{\nu ij}^{(s)}$, preserving, along each $D_i$, the flags and all equalities and strict inequalities among the weights. Denote the resulting filtered bundle and metric by $E_{*,s}$ and $J_s$, respectively. Since the splitting frames and the functions $\chi_\nu$ are fixed, the convergence $J_s\to J$ is smooth on compact subsets of $U$. The dominated convergence theorem, \eqref{eq:moments}, and the uniform estimate $|\tr(F_{J_s}\wedge F_{J_s})\wedge\Omega|\le C_\Omega\gamma^n$ ensure convergence of the corresponding Chern integrals. Only finitely many lattices enter \eqref{eq:pch}; provided $-t_i-a_{\nu ij}\notin\ZZ$ for all weights, we have $E_s^{-\boldsymbol t}=E^{-\boldsymbol t}$ for every sufficiently large $s$. Dominated convergence in \eqref{eq:pch} therefore yields $\pch_2(E_{*,s})\to\pch_2(E_*)$. Taking the limit of \eqref{eq:pure} applied to $J_s$ extends the identity to arbitrary real weights.
\end{proof}

\subsection{Integrability of the Chern forms}

Our next goal is to bound $\mathcal T\wedge\gamma^{n-1}$ and $\mathcal T^2\wedge\omega^{n-2}$, where $\mathcal T$ is the form from \eqref{eq:T}. When we integrate by parts, $\D\Omega\ne0$ must be permitted. Fix a smooth nonincreasing function $\xi:\RR\to[0,1]$ that equals one on $(-\infty,1]$ and vanishes on $[2,\infty)$. Recalling $\varphi=2+\sum_it_i$ from Section \ref{sec:model}, define $\xi_M=\xi(\varphi/M)$ for $M>1$. Each $\xi_M$ is compactly supported in $U$, and $\xi_M\nearrow 1$ pointwise on $U$.

\begin{lemma}\label{lem:form-moments}
For every $q\ge0$, we have
\begin{equation}\label{eq:form-moments}
\int_Ul^q\mathcal T\wedge\gamma^{n-1}<\infty,\qquad
\int_U\mathcal T^2\wedge\omega^{n-2}<\infty.
\end{equation}
In particular, $\tr(F_K\wedge F_K)$ and $\tr(F_K\wedge[\theta,\theta^{\dagger_K}])$ have integrable coefficients with respect to the smooth Hermitian form $\omega$.
\end{lemma}
\begin{proof}
We take the norms of forms with respect to $\gamma$. Since $|\partial t_i|_\gamma\le t_i$ and $\ddc t_i$ extends smoothly to $X$, we have $|\partial\varphi|_\gamma\le\varphi$ and $|\ddc\varphi|_\gamma\le C$. Differentiating $l=1+\log\varphi$ gives $|\partial l|_\gamma+|\ddc l|_\gamma\le C$. Because the derivatives of $\xi_M$ have support inside the region $M\le\varphi\le2M$, we also get $|\partial\xi_M|_\gamma+|\ddc\xi_M|_\gamma\le C$ uniformly in $M$. Recall the defining formula for $\gamma$:
\[
\gamma=\omega+\sum_i\bigl(t_i^{-1}\ddc t_i-\ddc\log t_i\bigr).
\]
Differentiating $t_i^{-1}$ yields $|\partial(t_i^{-1})|_\gamma+|\ddc(t_i^{-1})|_\gamma\le C/t_i$, while both $\ddc\log t_i$ and $\ddc t_i$ are closed. Smoothness of $\omega$ on $X$, coupled with $\omega\le\gamma$, then implies $|\partial\gamma|_\gamma+|\dbar\gamma|_\gamma+|\ddc\gamma|_\gamma\le C$. Since $\ddc a$ is closed and $l\ge1$, we deduce from \eqref{eq:T} that
\[
|\partial\mathcal T|_\gamma+|\dbar\mathcal T|_\gamma+|\ddc\mathcal T|_\gamma\le Cl^4.
\]

Integration by parts using the cutoff function $\xi_M$ gives
\[
\left|\int_U\xi_Ml^q\ddc a\wedge\gamma^{n-1}\right|
=\left|\int_Ua\,\ddc(\xi_Ml^q\gamma^{n-1})\right|
\le C_q\int_Ul^{q+1}\gamma^n.
\]
Indeed, we have $|a|\le Cl$ and $|\ddc(\xi_Ml^q\gamma^{n-1})|_\gamma\le C_ql^q$, where the latter estimate uses the fact that $l\ge1$. On the other hand, the contribution of the term $C_0(\gamma+l^4\omega)$ in \eqref{eq:T} is bounded above by $C\int_Ul^{q+4}\gamma^n$ in the integral $\int_U\xi_Ml^q\mathcal T\wedge\gamma^{n-1}$. In view of \eqref{eq:moments}, the integral $\int_U\xi_Ml^q\mathcal T\wedge\gamma^{n-1}$ is therefore bounded uniformly in $M$. Since $\mathcal T\ge0$ and $\xi_M$ increases to one, the monotone convergence theorem gives $\int_Ul^q\mathcal T\wedge\gamma^{n-1}<\infty$.

Next, use \eqref{eq:T} to expand one of the factors of $\mathcal T^2$ in the integral $\int_U\xi_M\mathcal T^2\wedge\omega^{n-2}$. For the part containing $\ddc a$, we have
\[
\left|\int_U\xi_M\ddc a\wedge\mathcal T\wedge\omega^{n-2}\right|
=\left|\int_Ua\,\ddc(\xi_M\mathcal T\wedge\omega^{n-2})\right|
\le C\int_Ul\,\mathcal T\wedge\gamma^{n-1}+C\int_Ul^5\gamma^n.
\]
To justify the bound on the right-hand side, consider the expansion of $\ddc(\xi_M\mathcal T\wedge\omega^{n-2})$ term by term. If neither derivative falls on $\mathcal T$, we obtain $\mathcal T\wedge\ddc(\xi_M\omega^{n-2})$. Diagonalizing $\mathcal T$ in a unitary coframe for $\gamma$ and using $|\ddc(\xi_M\omega^{n-2})|_\gamma\le C$, we obtain $|\mathcal T\wedge\ddc(\xi_M\omega^{n-2})|\le C\mathcal T\wedge\gamma^{n-1}$. Each term in which at least one derivative falls on $\mathcal T$ is bounded in absolute value by $Cl^4\gamma^n$ before multiplication by $a$. For the remaining part, we have $\xi_M C_0(\gamma+l^4\omega)\wedge\mathcal T\wedge\omega^{n-2}\le Cl^4\mathcal T\wedge\gamma^{n-1}$. Using the first estimate in \eqref{eq:form-moments} with $q=1,4$ and the estimate in \eqref{eq:moments} with $q=5$, we can pass to the limit as $M\nearrow\infty$ by the monotone convergence theorem.

Set $A=\mathcal T+\gamma$ to estimate the coefficients of the two trace forms. Combining \eqref{eq:form-moments} with \eqref{eq:moments} yields $\int_UA^2\wedge\omega^{n-2}<\infty$. Pick an $\omega$-unitary frame $(v_i)_i$ diagonalizing $A$, with eigenvalues $\lambda_i>0$, and pass to the $A$-unitary frame $(v_i/\sqrt{\lambda_i})_i$. Because \eqref{eq:comm} and \eqref{eq:T} hold diagonally for all unit vectors, polarization bounds every entry of $F_K$ and $[\theta,\theta^{\dagger_K}]$ uniformly. Back in $(v_i)_i$, each $(i,\bar j)$-coefficient has operator norm at most $C\sqrt{\lambda_i\lambda_j}$. Inside $F_K\wedge F_K$ and $F_K\wedge[\theta,\theta^{\dagger_K}]$, a product of coefficients indexed by $(i,\bar j)$ and $(k,\bar h)$ can contribute only when $i\ne k$ and $j\ne h$; its norm is bounded by
\[
C\sqrt{\lambda_i\lambda_k\lambda_j\lambda_h}\le C(\lambda_i\lambda_k+\lambda_j\lambda_h).
\]
The sum $\sum_{i<k}\lambda_i\lambda_k$ is equal, up to a constant factor depending only on the dimension, to the density of $A^2\wedge\omega^{n-2}$ with respect to $\D V_\omega$. Thus the coefficients of $\tr(F_K\wedge F_K)$ and $\tr(F_K\wedge[\theta,\theta^{\dagger_K}])$ are integrable.
\end{proof}

\subsection{Comparison of the Chern forms}

\begin{proposition}\label{prop:compare}
Let $K$ be the metric of Proposition \ref{prop:model}. Consider a smooth real form of type $(n-2,n-2)$, denoted by $\Omega$, defined on $X$ and satisfying $\ddc\Omega=0$. Then
\[
\int_U\tr(F_K\wedge F_K)\wedge\Omega=-8\pi^2\int_X\pch_2(E_*)\wedge\Omega.
\]
The integral over $U$ converges absolutely. The formula and absolute convergence also hold for any Hermitian metric $K$ satisfying \eqref{eq:log} and $\pm\I F_K\le C\gamma I$.
\end{proposition}
\begin{proof}
Start with the metric of Proposition \ref{prop:model}: the form $\tr(F_K\wedge F_K)$ is integrable by Lemma \ref{lem:form-moments}. If $\pm\I F_K\le C\gamma I$, we can pick $\mathcal T=\gamma$ in the proof of Lemma \ref{lem:form-moments} for $\tr(F_K\wedge F_K)$, since \eqref{eq:moments} yields \eqref{eq:form-moments} for $\gamma$. Take the metric $J$ from Lemma \ref{lem:pure}, and define $s=\log(J^{-1}K)$, $J_t=J\exp(ts)$, and $F_t=F_{J_t}$ for $0\le t\le1$. Combining \eqref{eq:log} with $C^{-1}\met\le J\le C\met$ bounds both the eigenvalues of $J^{-1}K$ and their reciprocals by $CW^A$. On each smaller chart we have $\log W\le Cl$, while $s$ is self-adjoint with respect to every $J_t$; together these imply $|s|_{J_t}\le Cl$ uniformly in $t$. Set
\[
E_t=\I\tr(\partial_{J_t}s\wedge\dbar s)\ge0.
\]
Differentiating along $J_t$ gives
\begin{align}
\frac{\D}{\D t}\tr(F_t\wedge F_t)&=2\ddc\tr(s\,\I F_t),\label{eq:var1}\\
\frac{\D}{\D t}\tr(s\,\I F_t)&=E_t-\tfrac12\ddc\tr(s^2).\label{eq:var2}
\end{align}
To check the first identity, combine $\dot F_t=\dbar\partial_{J_t}s$ with the Bianchi identities $\dbar F_t=\partial_{J_t}F_t=0$ to find
\[
\tfrac12\partial_t\tr(F_t\wedge F_t)=\tr(\dbar\partial_{J_t}s\wedge F_t)=\dbar\partial\tr(sF_t)=\ddc\tr(s\,\I F_t).
\]
Substituting $\theta=0$ into \eqref{eq:path-form} produces \eqref{eq:var2} right away.

Integrating \eqref{eq:var2} in $t$ from zero to one, we obtain
\[
\int_0^1E_t\,\D t=\tr(s\,\I(F_K-F_J))+\tfrac12\ddc\tr(s^2).
\]
We have $\pm\tr(s\,\I(F_K-F_J))\le Cl(\mathcal T+\gamma)$. Indeed, in a $K$-unitary eigenframe of $s$, the diagonal entries of $\I F_K$ lie between $-C\mathcal T$ and $C\mathcal T$ by \eqref{eq:T}, or by hypothesis when $\mathcal T=\gamma$. In a $J$-unitary eigenframe of $s$, \eqref{eq:pure} gives the bounds $\pm C\gamma$ for the diagonal entries of $\I F_J$. The eigenvalues of $s$ have absolute value at most $Cl$ in both frames. We now pair the formula for $\int_0^1E_t\,\D t$ with $\xi_M\gamma^{n-1}$. Integrating the $\tfrac12\ddc\tr(s^2)$ term by parts leads to
\[
\tfrac12\left|\int_U\tr(s^2)\ddc(\xi_M\gamma^{n-1})\right|\le C\int_Ul^2\gamma^n.
\]
Because $E_t\ge0$, monotone convergence applies as $M\nearrow\infty$. Combining that limit with \eqref{eq:form-moments} and \eqref{eq:moments} shows that
\[
\int_U\left(\int_0^1E_t\,\D t\right)\wedge\gamma^{n-1}<\infty.
\]

Next, integrate \eqref{eq:var1} and insert the relation $\tr(s\,\I F_t)=\tr(s\,\I F_J)+\int_0^t E_u\,\D u-\tfrac{t}{2}\ddc\tr(s^2)$ from \eqref{eq:var2}. It follows that
\[
\tr(F_K\wedge F_K)-\tr(F_J\wedge F_J)=2\ddc Q,\qquad
Q=\tr(s\,\I F_J)+\int_0^1(1-t)E_t\,\D t,
\]
where the term containing $\ddc\tr(s^2)$ drops out because $(\ddc)^2=0$. Moreover, we have $|\tr(s\,\I F_J)|_\gamma\le Cl$ and, by semipositivity, $|E_t|_\gamma\le\Lambda_\gamma E_t$. Since $l\gamma^n$ and $(\int_0^1E_t\,\D t)\wedge\gamma^{n-1}$ are integrable, we have $\int_U|Q|_\gamma\gamma^n<\infty$. Now pair the equality $\tr(F_K\wedge F_K)-\tr(F_J\wedge F_J)=2\ddc Q$ with $\xi_M\Omega$ and integrate by parts. The term containing $2\ddc Q$ becomes
\[
2\int_UQ\wedge\ddc(\xi_M\Omega).
\]
Recall that $\ddc\Omega=0$. Thus each term in the expansion of $\ddc(\xi_M\Omega)$ contains a derivative of $\xi_M$ and has uniformly bounded norm with respect to $\gamma$. We deduce that $2|\int_UQ\wedge\ddc(\xi_M\Omega)|\le C_\Omega\int_{\{\varphi\ge M\}}|Q|_\gamma\gamma^n\to0$. The dominated convergence theorem then gives $\int_U\tr(F_K\wedge F_K)\wedge\Omega=\int_U\tr(F_J\wedge F_J)\wedge\Omega$. The right-hand side is equal to $-8\pi^2p$ by Lemma \ref{lem:pure}.
\end{proof}

\section{Removing the scalar polar terms}\label{sec:spectral}

Fix a semi-good filtered Higgs bundle $(E_*,\theta)$ on $(X,D)$ equipped with the model metric $K$ of Proposition \ref{prop:model}. Consider the spectral set $S_b\subset\Omega_X^1(bD)$ of Section \ref{sec:closure}. Removing from $U$ a proper analytic subset gives an open set $U'$ over which the projection $S_b\to X$ is a finite unramified covering. Locally above $U'$, the set $S_b$ breaks up as a disjoint union of graphs of distinct joint eigenforms $\eta_\nu$ of $\theta$. Over a coordinate neighborhood, these graphs are called the \emph{sheets}, and we denote by $m_\nu$ the \emph{multiplicity} with which $\eta_\nu$ sits on the diagonal of a simultaneous triangularization of $\theta$. As we will see below, $m_\nu$ is locally constant. Given a Hermitian form $\omega$ on $X$, define
\begin{equation}\label{eq:specnum}
S_\omega(\theta)=\int_{U'}\sum_\nu m_\nu|\D\eta_\nu|_\omega^2\,\D V_\omega.
\end{equation}
Analytic continuation merely permutes the pairs $(\eta_\nu,m_\nu)$, so the integrand of \eqref{eq:specnum} is well defined on $U'$. Proper analytic subsets have zero measure. Given two choices of $U'$, one can therefore integrate over their overlap instead, so $S_\omega(\theta)$ does not depend on the choice of $U'$. The same expression \eqref{eq:specnum} applies both to the original reflexive sheaf on $X$ and to the filtered bundle on the modification of Proposition \ref{prop:resolve}, using in each case the Hermitian form on the corresponding base.

For any Hermitian metric $J'$ on $E|_U$, set $\alpha_{J'}=\I\tr(\theta\wedge\theta^{\dagger_{J'}})$. To compute the contribution of $\theta$ to the Chern integral, we need to integrate by parts an expression involving $\alpha_K$, where $K$ still denotes the metric of Proposition \ref{prop:model}. Near $D$, however, the positive form $\alpha_K$ may grow much faster than $\gamma$. We therefore subtract from $\alpha_K$ the part $\alpha_{\rm sp}$ arising from the diagonal terms obtained by simultaneously triangularizing the components of $\theta$. Since only the joint eigenforms and their multiplicities enter the definition of $\alpha_{\rm sp}$, we can compute $\ddc\alpha_{\rm sp}$ on resolutions of the components of $S_b$.

\begin{proposition}\label{prop:eigen}
There is a positive $(1,1)$-current $\alpha_{\rm sp}$ on $U$ with locally integrable coefficients that satisfies $\alpha_{\rm sp}|_{U'}=\I\sum_\nu m_\nu\eta_\nu\wedge\bar\eta_\nu$. With $K$ the metric from Proposition \ref{prop:model}, the inequalities
\begin{equation}\label{eq:excess}
0\le\alpha_K-\alpha_{\rm sp}\le C\gamma
\end{equation}
hold as currents on $U$.
In addition, pushing forward smooth forms from compact complex manifolds yields a positive $(2,2)$-current $P_{\rm sp}$ of finite mass on $X$ satisfying
\[
\ddc\alpha_{\rm sp}=P_{\rm sp}|_U,\qquad
P_{\rm sp}|_{U'}=\sum_\nu m_\nu\D\eta_\nu\wedge\overline{\D\eta_\nu}.
\]
Also, $P_{\rm sp}$ puts zero mass on every proper analytic subset of $X$. Assume now that $\D\Omega=0$. Suppose that on a dense open set $X_+\subset X$ the form $\Omega$ is a strictly positive multiple of the $(n-2)$-th power of a positive form of type $(1,1)$. Suppose further that $\Omega$ is semipositive on $X\setminus X_+$. Then $P_{\rm sp}=0$.
\end{proposition}
\begin{proof}
\emph{Resolution of the spectral set.} Let $S_{b,1},\ldots,S_{b,N}$ denote the irreducible components of $S_b\subset\Omega_X^1(bD)$ that dominate $X$, each endowed with its reduced structure. The projection $S_b\to X$ is finite. To obtain the open set $U'$ (see \eqref{eq:specnum}), we remove from $U$ the images of the components that do not dominate $X$, the images of the intersections of distinct components, and, for each $S_{b,j}$, the images of its singular locus and its ramification locus. Near any point of $U'$, choose a holomorphic vector field $v$ such that the functions $\eta_\nu(v)$ take pairwise distinct values. The Riesz projection of $\theta(v)$ for $\eta_\nu(v)$ has rank $m_\nu$, so $m_\nu$ is locally constant. The part of $S_{b,j}$ over $U'$ is connected, since it is obtained from the regular locus of the irreducible space $S_{b,j}$ by removing a proper analytic subset. Thus all the sheets of $S_{b,j}$ have a common multiplicity, say $d_j$.

For each $S_{b,j}$ choose a resolution $q_j:Y_j\to S_{b,j}$ with $Y_j$ smooth and compact such that the reduced inverse image of $D$ is a simple normal crossing divisor $B_j$. We first resolve $S_{b,j}$ and then take an embedded resolution of the inverse image of $D$ (see \cite[Introd., (0.1)(2) and Th.~1.6]{BierstoneMilman97} and \cite[p.~611 and Th.~1.3]{BierstoneMilman08}). Denote by $\pi_j:Y_j\to X$ the composite of $q_j$ with the projection $S_{b,j}\to X$. We may shrink $U'$ by a proper analytic subset so that each $\pi_j$ is unramified over $U'$. The tautological covector on $\Omega_X^1(bD)$, pulled back to $Y_j$ by $q_j$ and composed with $\D\pi_j$, gives a meromorphic one-form on $Y_j$, holomorphic on $Y_j\setminus B_j$. To carry out the local calculation, fix an index $j$ and omit the subscript $j$ from $Y_j,B_j,\pi_j$, calling the one-form $\eta$.

\emph{A local primitive modulo logarithmic forms.} We claim that near any point of $Y$, a decomposition
\begin{equation}\label{eq:primitive}
\eta=\D f+\zeta,\qquad f\in\sO_Y(*B),\qquad\zeta\in\Omega_Y^1(\log B)
\end{equation}
holds on some coordinate polydisc $V$ containing that point. When $V\cap B=\varnothing$, the choice $f=0$ and $\zeta=\eta$ works at once. Near a point of $B$, choose coordinates $t_a$ such that $B\cap V=\{\prod_{a\le k}t_a=0\}$. Let $z_i$ denote the coordinates locally defining $D$ ($i\le\ell$). For each of them we have $z_i\comp\pi=u_i\prod_{a\le k}t_a^{m_{ia}}$, where $u_i$ is a holomorphic unit and the $m_{ia}\ge0$ are integers. Let $\rho$ be the cover of Lemma \ref{lem:analytic} given by the equations $z_i=w_i^e$ ($i\le\ell$). Define the map $\rho':V'\to V$ by setting $t_a=s_a^e$ for $a\le k$ and $t_a=s_a$ for the remaining indices. Choosing a holomorphic root of order $e$ of each function $u_i\comp\rho'$ gives a map $g$ from $V'$ to the $w$-coordinate neighborhood such that $\rho\comp g=\pi\comp\rho'$. Indeed, we have $g^*w_i=(u_i\comp\rho')^{1/e}\prod_{a\le k}s_a^{m_{ia}}$ for $i\le\ell$ and $g^*w_i=z_i\comp\pi\comp\rho'$ for $i>\ell$. For $i\le\ell$ we obtain
\[
g^*(\D w_i/w_i)=\frac1e\frac{\D(u_i\comp\rho')}{u_i\comp\rho'}+\sum_{a\le k}m_{ia}\frac{\D s_a}{s_a}.
\]
For $i>\ell$ the form $g^*\D w_i$ is holomorphic. Let $\epsilon_i=\D w_i/w_i$ for $i\le\ell$ and $\epsilon_i=\D w_i$ otherwise, and put $\lambda_a=\D s_a/s_a$ for $a\le k$ and $\lambda_a=\D s_a$ otherwise. Writing $R_\act=\sum_iR_{\act,i}\epsilon_i$ and $g^*\epsilon_i=\sum_ac_{ia}\lambda_a$, we get
\[
g^*R_\act=\sum_aA_{\act,a}\lambda_a,\qquad A_{\act,a}=\sum_i c_{ia}g^*R_{\act,i}.
\]
By \eqref{eq:formal} and Lemma \ref{lem:analytic}, each $A_{\act,a}$ acts on the pullbacks of the lattices in the $\act$-summand. In fact, the characteristic polynomial of each $A_{\act,a}$ has holomorphic coefficients on $V'$. To see why, look at $\det(TI-\sum_ix_iR_{\act,i})$ as a polynomial in $T,x_1,\ldots,x_n$. Its coefficients start out holomorphic on the locally free locus of the lattices, so by Hartogs' theorem they extend across the whole $w$-chart. Pulling them back along $g$ and plugging in $x_i=c_{ia}$ leaves us with $\det(TI-A_{\act,a})$, with holomorphic coefficients on $V'$.

Set $V'_\circ=V'\setminus(\rho')^{-1}B$. On the dense open set $(\pi\comp\rho')^{-1}U'$, the pullback $(\rho')^*\eta$ is a joint eigenform of $g^*\rho^*\theta$, as linear combinations preserve simultaneous triangularity. Now choose a meromorphic representative of each irregular value $\act$ and write $(\rho')^*\eta-\D(g^*\act)=\sum_ah_{\act,a}\lambda_a$ on $V'_\circ$. For each $\act$, the equations $\det(h_{\act,a}I-A_{\act,a})=0$, with $a$ ranging over all indices, jointly define a closed analytic subset $Z_\act\subset V'_\circ$. The sets $Z_\act$ already cover $(\pi\comp\rho')^{-1}U'$ by Lemma \ref{lem:analytic} and \eqref{eq:formal}, so their union is all of $V'_\circ$. Now $V'_\circ$ is connected, being a product of disks and punctured disks. It therefore cannot be a finite union of proper analytic subsets. Thus $Z_\act=V'_\circ$ for some $\act$. For each $a$, we thus obtain a monic polynomial equation with $h_{\act,a}$ as a root and coefficients holomorphic on $V'$. The standard bound on the roots of a monic polynomial shows that $|h_{\act,a}|$ is locally bounded near $(\rho')^{-1}B$. Consequently, $h_{\act,a}$ extends holomorphically to $V'$.

Set $f'=g^*\act$ and $\zeta'=\sum_ah_{\act,a}\lambda_a$, and let $\Gamma$ be the product of the groups of $e$-th roots of unity, acting coordinatewise on the $s_a$ for $a\le k$. Averaging the equality $(\rho')^*\eta=\D f'+\zeta'$ over $\Gamma$ gives
\[
(\rho')^*\eta=\D\left(\frac1{|\Gamma|}\sum_{\sigma\in\Gamma}\sigma^*f'\right)+\frac1{|\Gamma|}\sum_{\sigma\in\Gamma}\sigma^*\zeta'.
\]
In the Laurent expansion of this average of $f'$, the exponents of $s_1,\ldots,s_k$ are all divisible by $e$. Thus the average can be written as $(\rho')^*f$ with $f\in H^0(V,\sO_Y(*B))$. Moreover, each $\lambda_a$ is invariant under the action of $\Gamma$. Indeed, we have $\lambda_a=(\rho')^*(\D t_a/t_a)/e$ for $a\le k$ and $\lambda_a=(\rho')^*\D t_a$ for the remaining indices. In the coframe $(\lambda_a)$, the coefficients of the average of $\zeta'$ are invariant holomorphic functions on $V'$ and hence descend to holomorphic functions on $V$. Thus the average of $\zeta'$ can be written as $(\rho')^*\zeta$, where $\zeta$ is a logarithmic 1-form on $V$. This proves \eqref{eq:primitive}.

\emph{Differentiation on the resolution.} Choose local decompositions $\eta=\D f_\nu+\zeta_\nu$ on open sets $V_\nu$ covering $Y$, as permitted by \eqref{eq:primitive}. On $V_\mu\cap V_\nu$, the difference $f_\mu-f_\nu$ is holomorphic. Indeed, if it had a pole along an irreducible component of $B$, its normal derivative would have a pole of order at least two at a general point of that component. But $\D(f_\mu-f_\nu)=\zeta_\nu-\zeta_\mu$ is a logarithmic form, a contradiction. In particular, the residues of $\zeta_\mu$ and $\zeta_\nu$ agree on $V_\mu\cap V_\nu$. Along each irreducible component of $B$, these residues glue to a holomorphic function, which is necessarily constant by compactness. Thus we can write locally $\zeta_\nu=\sum_{a\le k}c_a\D t_a/t_a+\zeta_0$, where the $c_a$ are constants and $\zeta_0$ is holomorphic. Since $\D\eta=\D\zeta_0$ away from $B$, the 2-form $\beta=\D\eta$ extends holomorphically to all of $Y$.

Suppose now that $\D\Omega=0$ and that $\Omega$ satisfies the positivity assumptions of the proposition on $X_+$ and $X\setminus X_+$. To prove that $\beta=0$, choose a smooth partition of unity $\{\psi_\nu\}$ subordinate to $\{V_\nu\}$ and define the function $F=\sum_\nu\psi_\nu f_\nu$ on $Y\setminus B$. On $V_\nu$, the function $F-f_\nu=\sum_\mu\psi_\mu(f_\mu-f_\nu)$ admits a smooth extension. The coefficients of $\eta-\partial F=\zeta_\nu-\partial(F-f_\nu)$ are therefore locally integrable on $Y$.

We show that the equality $\partial(\eta-\partial F)=\beta$ holds on $Y$ in the sense of currents. Indeed, each locally integrable factor $1/t_a$ depends only on $t_a$, so in $\partial(\D t_a/t_a)$ the only potentially nonzero derivative is multiplied by $\D t_a\wedge\D t_a=0$. Thus on $V_\nu$ we have $\partial\zeta_\nu=\partial\zeta_0=\beta$ in the sense of currents, while the smooth extension of $F-f_\nu$ satisfies $\partial^2(F-f_\nu)=0$. Note that $\bar\beta\wedge\pi^*\Omega$ is $\partial$-closed. Pairing $\partial(\eta-\partial F)=\beta$ with this form and applying Stokes' theorem on $Y$ gives
\[
\int_Y\beta\wedge\bar\beta\wedge\pi^*\Omega=0.
\]
Note that $\beta\wedge\bar\beta\wedge\pi^*\Omega$ is nonnegative. At points over $X_+$ where $\pi$ has full rank, the integrand equals a positive multiple of the squared norm of $\beta$ times the volume form of the pulled-back positive $(1,1)$-form defining $\Omega$. Because $\pi$ is generically finite, $\beta$ must vanish on a dense open subset of $Y$, so it vanishes identically on $Y$. This shows $\D\eta=0$ on $Y\setminus B$.

\emph{Pushforward to $X$.} Let us restore the index $j$ and denote by $\eta^{(j)}$ and $\beta^{(j)}$ the forms $\eta$ and $\beta$ on $Y_j$. Let $\alpha_{\rm sp}$ on $U$ and $P_{\rm sp}$ on $X$ be given by
\[
\alpha_{\rm sp}=\sum_jd_j(\pi_j)_*(\I\eta^{(j)}\wedge\overline{\eta^{(j)}}),\qquad P_{\rm sp}=\sum_jd_j(\pi_j)_*(\beta^{(j)}\wedge\overline{\beta^{(j)}}),
\]
where in defining $\alpha_{\rm sp}$ we restrict $\pi_j$ to $\pi_j^{-1}(U)$. Both of these currents are positive. For every $j$, the preimage $\pi_j^{-1}(U\setminus U')$ has zero measure inside $\pi_j^{-1}(U)$, where $\I\eta^{(j)}\wedge\overline{\eta^{(j)}}$ is smooth. The current $\alpha_{\rm sp}$ therefore puts no mass on $U\setminus U'$. Above $U'$, each map $\pi_j$ is locally a disjoint union of isomorphisms, leaving $\alpha_{\rm sp}|_{U'}=\I\sum_\nu m_\nu\eta_\nu\wedge\bar\eta_\nu$. Also, $\alpha_{\rm sp}$ has locally integrable coefficients on $U$.

Every $\beta^{(j)}$ is smooth on the compact manifold $Y_j$, and $\pi_j^{-1}(Z)$ remains a proper analytic subset of $Y_j$ whenever $Z\subset X$ is a proper analytic subset. The current $P_{\rm sp}$ thus has finite mass and assigns no mass to $Z$. When $\Omega$ obeys the closedness and positivity hypotheses, the argument above shows $\beta^{(j)}=0$ for all $j$, forcing $P_{\rm sp}=0$. Over $\pi_j^{-1}(U)$, the holomorphicity of $\eta^{(j)}$ yields $\ddc(\I\eta^{(j)}\wedge\overline{\eta^{(j)}})=\beta^{(j)}\wedge\overline{\beta^{(j)}}$. We get $\ddc\alpha_{\rm sp}=P_{\rm sp}|_U$, since differentiation commutes with proper pushforward. Over $U'$, one finds $P_{\rm sp}|_{U'}=\sum_\nu m_\nu\D\eta_\nu\wedge\overline{\D\eta_\nu}$. From this,
\[
\int_X P_{\rm sp}\wedge\frac{\omega^{n-2}}{(n-2)!}=S_\omega(\theta)<\infty.
\]
The reason is simple: in an $\omega$-unitary coframe on $U'$, one has $\D\eta_\nu\wedge\overline{\D\eta_\nu}\wedge\omega^{n-2}/(n-2)!=|\D\eta_\nu|_\omega^2\D V_\omega$, while $P_{\rm sp}$ carries no mass on $X\setminus U'$.

\emph{The estimate for $\alpha_K-\alpha_{\rm sp}$.} Fix a point $x\in U'$ and a tangent vector $v\in T_x^{1,0}X$. Pick a $K$-orthonormal basis of $E_x$ putting the matrix $A$ of $\theta(v)$ into upper triangular form. Along the diagonal of $A$, the values $\eta_\nu(v)$ appear with multiplicities $m_\nu$, which leaves $\alpha_K[v]-\alpha_{\rm sp}[v]=\sum_{p<q}|A_{pq}|^2$. Pick any $1\le k<r$. Expanding the commutator yields
\[
\sum_{p=1}^k[A,A^*]_{pp}=\sum_{p\le k,q}|A_{pq}|^2-\sum_{p\le k,q}|A_{qp}|^2=\sum_{p\le k<q}|A_{pq}|^2.
\]
In the second equality, the entries in the upper-left $k$ by $k$ block of $A$ cancel out, while $A_{qp}=0$ for $p\le k<q$. Notice that for $p<q$, the term $|A_{pq}|^2$ occurs exactly for $k=p,\ldots,q-1$. Meanwhile, every diagonal entry of $[A,A^*]$ is bounded in modulus by $\|[A,A^*]\|_{\op}$. Add these identities over $k$ to find
\[
\sum_{p<q}|A_{pq}|^2\le\sum_{p<q}(q-p)|A_{pq}|^2\le\frac{r(r-1)}2\|[A,A^*]\|_{\op}.
\]
Combining this estimate with \eqref{eq:comm} forces $0\le\alpha_K[v]-\alpha_{\rm sp}[v]\le C\gamma[v]$ for all $x\in U'$ and $v\in T_x^{1,0}X$. That settles \eqref{eq:excess} on $U'$. Both $\alpha_K$ and $\gamma$ are smooth across $U$, whereas $\alpha_{\rm sp}$ assigns zero mass to $U\setminus U'$. Hence \eqref{eq:excess} holds as a current inequality on all of $U$.
\end{proof}

For the original reflexive sheaf $(E_*,\theta)$, let $\pi:Y\to X$ and $(V_*,\theta_Y)$ be as in Proposition \ref{prop:resolve}. Write $P_{{\rm sp},Y}$ for the current given by Proposition \ref{prop:eigen} on $Y$ and set $P_{\rm sp}=\pi_*P_{{\rm sp},Y}$. Choose $U'$ as in the proof of Proposition \ref{prop:eigen} for the spectral set on $X$. Since $\pi$ identifies $Y\setminus B$ with $U$, the eigenforms and their multiplicities agree over $U'$. Hence $P_{\rm sp}$ restricts to $\sum_\nu m_\nu\D\eta_\nu\wedge\overline{\D\eta_\nu}$ there. The current $P_{{\rm sp},Y}$ gives no mass to the proper analytic subset $\pi^{-1}(X\setminus U')$, so its pushforward gives no mass to $X\setminus U'$. Thus $P_{\rm sp}$ is the extension by zero of this form, independently of the modification. Since the pushforward has finite mass, the same computation in a unitary coframe gives $S_\omega(\theta)<\infty$ for every Hermitian form $\omega$ on $X$.

Suppose now that $D=\varnothing$. Prior to any modification, form the spectral set $S_b\subset\Omega_X^1$ from Section \ref{sec:closure} and resolve each component $S_{b,j}$ that dominates $X$. Even over $\Sigma$ the tautological form on $\Omega_X^1$ is holomorphic, so on each compact resolution $q_j:Y_j\to S_{b,j}$ the pullback $\eta^{(j)}$ is holomorphic. Write $Y=Y_j$, $\pi=\pi_j$ and $\eta=\eta^{(j)}$. If $\partial\dbar\omega^{n-2}=0$ on $X$, integrating $\ddc(\I\eta\wedge\bar\eta)=\D\eta\wedge\overline{\D\eta}$ by parts gives
\[
\int_Y\D\eta\wedge\overline{\D\eta}\wedge\pi^*\frac{\omega^{n-2}}{(n-2)!}
=\int_Y\I\eta\wedge\bar\eta\wedge\pi^*\ddc\frac{\omega^{n-2}}{(n-2)!}=0.
\]
Multiplying the integral on each $Y_j$ by $d_j$ and summing over $j$ gives $S_\omega(\theta)=0$ by \eqref{eq:specnum}.

We return to the auxiliary filtered Higgs bundle. For a metric $H$ on $E|_U$ let $\mathcal R_H$ be the curvature of the Hitchin--Simpson connection $\nabla_H+\theta+\theta^{\dagger_H}$. Denote the component of type $(2,2)$ of $\tr(\mathcal R_H\wedge\mathcal R_H)$ by $\mathcal C(H)$. To compute the contribution of $\theta$ to the Chern integral, we will use the identity
\begin{equation}\label{eq:trans}
\mathcal C(H)=\tr(F_H\wedge F_H)+2\ddc\alpha_H.
\end{equation}
Let us check the signs in \eqref{eq:trans}. Set $\theta^\dagger=\theta^{\dagger_H}$, $B_H^\dagger=\dbar\theta^\dagger$, and $C=[\theta,\theta^\dagger]$. The components of $\mathcal R_H$ of types $(2,0)$, $(1,1)$, and $(0,2)$ are then $B_H=\partial_H\theta$, $F_H+C$, and $B_H^\dagger$, respectively. Indeed, we have $\dbar\theta=0$ by holomorphicity and $\partial_H\theta^\dagger=0$ by compatibility of the Chern connection with $H$. Finally, integrability gives $\theta\wedge\theta=\theta^\dagger\wedge\theta^\dagger=0$. Denoting wedge product with composition by juxtaposition, we have $C=\theta\theta^\dagger+\theta^\dagger\theta$ and
\[
\tr(C^2)=\tr(\theta\theta^\dagger\theta\theta^\dagger)+\tr(\theta^\dagger\theta\theta^\dagger\theta)=0
\]
since moving the last one-form to the front of the trace gives the sign $(-1)^3$. The two other terms in the expansion of $C^2$ contain $\theta^2$ or $(\theta^\dagger)^2$. Taking the $(2,2)$-component of $\tr(\mathcal R_H^2)$ gives
\begin{equation}\label{eq:s10-expansion}
\mathcal C(H)-\tr(F_H^2)=2\tr(F_HC)+2\tr(B_HB_H^\dagger).
\end{equation}
On the other hand, the graded Leibniz rule gives
\[
\begin{aligned}
\partial\dbar\tr(\theta\theta^\dagger)&=-\partial\tr(\theta\dbar\theta^\dagger)
=-\tr(B_HB_H^\dagger)+\tr(\theta\partial_H\dbar\theta^\dagger)\\
&=-\tr(B_HB_H^\dagger)+\tr(\theta[F_H,\theta^\dagger])
=-\tr(B_HB_H^\dagger)-\tr(F_HC).
\end{aligned}
\]
The third equality follows from $\partial_H\dbar\theta^\dagger=[F_H,\theta^\dagger]$, since $(\partial_H+\dbar)^2$ acts on endomorphisms by commutation with $F_H$ and $\partial_H\theta^\dagger=0$. In the last equality, moving the first $\theta$ past $F_H\theta^\dagger$ of degree three gives a minus sign. Since $\ddc\alpha_H=\I^2\partial\dbar\tr(\theta\theta^\dagger)$, substitution in \eqref{eq:s10-expansion} gives \eqref{eq:trans}.

\begin{corollary}\label{cor:weighted}
Every coefficient of $\mathcal C(K)$ is absolutely integrable. If $\partial\dbar\Omega=0$, then
\[
\int_U\mathcal C(K)\wedge\Omega=-8\pi^2p+2\int_XP_{\rm sp}\wedge\Omega.
\]
\end{corollary}
\begin{proof}
Set $R=\alpha_K-\alpha_{\rm sp}$. Then $\ddc\alpha_K=\ddc R+P_{\rm sp}|_U$. First pair the identity \eqref{eq:trans} for $H=K$ with $\xi_M\omega^{n-2}$, where $\xi_M=\xi(\varphi/M)$. Inequality \eqref{eq:excess} gives $|R|_\gamma\le C$. Combining the estimates for $|\partial\xi_M|_\gamma$ and $|\ddc\xi_M|_\gamma$ (see the proof of Lemma \ref{lem:form-moments}) with the inequality $\omega\le\gamma$ and the smoothness of $\omega$ on $X$, we obtain $|\ddc(\xi_M\omega^{n-2})|_\gamma\le C$ uniformly in $M$. Hence
\[
\left|\int_U\ddc R\wedge\xi_M\omega^{n-2}\right|
=\left|\int_U R\wedge\ddc(\xi_M\omega^{n-2})\right|\le C\int_U\gamma^n.
\]
The integral of $\gamma^n$ is finite by \eqref{eq:moments}. By Proposition \ref{prop:eigen} we have
\[
0\le\int_U\xi_M P_{\rm sp}\wedge\omega^{n-2}\le\int_XP_{\rm sp}\wedge\omega^{n-2}<\infty.
\] Lemma \ref{lem:form-moments} gives absolute integrability of the coefficients of $\tr(F_K^2)$ and $\tr(F_K[\theta,\theta^{\dagger_K}])$. Combining \eqref{eq:trans} and \eqref{eq:s10-expansion} for $H=K$, we thus obtain
\[
\int_U\xi_M\tr(B_KB_K^\dagger)\wedge\omega^{n-2}\le C.
\]
In a unitary coframe for $\omega$, only terms of $B_K$ and $B_K^\dagger$ with the same pair of indices contribute to the integral, so $\tr(B_KB_K^\dagger)\wedge\omega^{n-2}=(n-2)!|B_K|_{K,\omega}^2\D V_\omega$. The monotone convergence theorem gives $B_K\in L^2(U,K,\omega)$ since $\xi_M$ increases to one. Thus the coefficients of $\tr(B_KB_K^\dagger)$ are absolutely integrable, and by \eqref{eq:s10-expansion} so are those of $\mathcal C(K)$.

Now set $H=K$ in \eqref{eq:trans} and pair the resulting equality with $\xi_M\Omega$. Each term in the expansion of $\ddc(\xi_M\Omega)$ contains a derivative of $\xi_M$ since $\ddc\Omega=0$. Its support is therefore contained in the region $M\le\varphi\le2M$. Integration by parts gives
\[
\left|\int_U\ddc R\wedge\xi_M\Omega\right|=\left|\int_U R\wedge\ddc(\xi_M\Omega)\right|\le C_\Omega\int_{\{\varphi\ge M\}}\gamma^n\longrightarrow0.
\]
The integral $\int_U\xi_M P_{\rm sp}\wedge\Omega$ tends to $\int_XP_{\rm sp}\wedge\Omega$, as the current $P_{\rm sp}$ assigns no mass to $X\setminus U$. Apply dominated convergence to $\mathcal C(K)$ and $\tr(F_K^2)$. Together with $\int_U\tr(F_K^2)\wedge\Omega=-8\pi^2p$ from Proposition \ref{prop:compare}, this produces the claimed identity.
\end{proof}

\section{Curvature energy and pluriharmonicity}\label{sec:energy}

\subsection{The curvature integral on the modification}
Consider again the semi-good filtered Higgs sheaf $(E_*,\theta)$ on $(X,D)$, and identify $U$ with $Y\setminus B$ via the modification $\pi$ from Proposition \ref{prop:resolve}. Suppose $n\ge2$, and write $\Omega=\omega^{n-2}/(n-2)!$. We call $\omega$ an \emph{astheno-K\"ahler metric} if it satisfies $\partial\dbar\Omega=0$. In this case, set $p=\int_X\pch_2(E_*)\wedge\Omega$. For the metric $K$ (see \eqref{eq:normK}), we claim that the coefficients of $\pi^*\mathcal C(K)$ are integrable on $Y$ and that, if $\partial\dbar\Omega=0$, we have
\begin{equation}\label{eq:descend}
\int_U\mathcal C(K)\wedge\Omega=-8\pi^2p+2S_\omega(\theta).
\end{equation}
First, the coefficients of $\mathcal C(K_Y)$ are integrable on $Y$ by Corollary \ref{cor:weighted}. The scalar factor in \eqref{eq:normK} changes neither $\alpha_{K_Y}$ nor the trace-free part of $F_{K_Y}$. Thus we deduce from \eqref{eq:curvK} and \eqref{eq:trans} that
\[
\mathcal C(K)-\mathcal C(K_Y)=\frac1r\bigl((\pi^*F_{k_E})^2-F_{k_V}^2\bigr).
\]
Both $\pi^*F_{k_E}$ and $F_{k_V}$ extend smoothly to $Y$ by \eqref{eq:line}. Integrability follows right away. Next assume $\partial\dbar\Omega=0$. Integrating $\mathcal C(K)-\mathcal C(K_Y)$ against $\pi^*\Omega$ gives
\[
-\frac{4\pi^2}r\int_X(\alpha^2-\pi_*\alpha_Y^2)\wedge\Omega=0
\]
by \eqref{eq:line} and \eqref{eq:push}. Now apply Corollary \ref{cor:weighted} to $K_Y$ with test form $\pi^*\Omega$. Since $\pi_*P_{{\rm sp},Y}=P_{\rm sp}$, \eqref{eq:specnum} gives $\int_Y P_{{\rm sp},Y}\wedge\pi^*\Omega=\int_X P_{\rm sp}\wedge\Omega=S_\omega(\theta)$. Plugging in $\pi_*\pch_2(V_*)=\pch_2(E_*)$ (see \eqref{eq:push}), we get \eqref{eq:descend}. If $\D\Omega=0$, Proposition \ref{prop:eigen} applied to $\pi^*\Omega$ gives $P_{{\rm sp},Y}=0$ and hence $S_\omega(\theta)=0$.

\subsection{The pointwise curvature identity}
We next compute $\mathcal C(H)\wedge\Omega$ pointwise. In \cite[Prop.~3.4, pp.~878--879]{simpson1988construct}, the trace-free part of the curvature is primitive. For the solutions of \eqref{eq:dirichlet}, the trace-free part of $\calK_{H_j}$ is $-\epsilon_j b s_j$, so we retain the contraction in the computation.

\begin{lemma}\label{lem:energy-norm}
Let $n\ge2$ and let $H$ be a smooth Hermitian metric on $U$. Then
\begin{equation}\label{eq:norm}
\mathcal C(H)\wedge\Omega=\bigl(|\Psi_H|^2+2|B_H|^2-|\calK_H|^2\bigr)\D V_\omega.
\end{equation}
\end{lemma}
\begin{proof}
Take a local unitary coframe $(\zeta^p)_p$, and write $\Psi_H=\sum_{p,q}U_{p\bar q}\zeta^p\wedge\bar\zeta^q$ and $\theta=\sum_p\theta_p\zeta^p$. We have $U_{q\bar p}=U_{p\bar q}^\dagger$ (from unitarity of the Chern connection and the identity $[\theta_p,\theta_q^\dagger]^\dagger=[\theta_q,\theta_p^\dagger]$). Note also that
\[
(\zeta^p\wedge\bar\zeta^q)\wedge(\zeta^a\wedge\bar\zeta^b)\wedge\Omega=(\delta_{pb}\delta_{aq}-\delta_{pq}\delta_{ab})\D V_\omega.
\]
Indeed, the left-hand side is zero unless $p\ne a$ and $\{q,b\}=\{p,a\}$. If $q=p$ and $b=a$, two missing factors of $\I$ give a factor of $-1$. Interchanging $q$ and $b$ reverses the sign, and the factorial in $\Omega$ exactly cancels the number of permutations of the remaining indices. Multiplying by $\tr(U_{p\bar q}U_{a\bar b})$ and summing over all indices, we obtain
\[
\tr(\Psi_H\wedge\Psi_H)\wedge\Omega
=\left(\sum_{p,q}\tr(U_{p\bar q}U_{q\bar p})-
\tr\left[\left(\sum_pU_{p\bar p}\right)^2\right]\right)\D V_\omega
=(|\Psi_H|^2-|\calK_H|^2)\D V_\omega,
\]
since $\sum_pU_{p\bar p}=\I\La\Psi_H=\calK_H$ is a Hermitian endomorphism, so that $\tr(\calK_H^2)=|\calK_H|^2$.

Now write $B_H=\sum_{p<q}V_{pq}\zeta^p\wedge\zeta^q$. In $B_H\wedge B_H^\dagger\wedge\Omega$, only the terms for which the two pairs of indices coincide survive. The minus sign introduced by moving $\bar\zeta^p$ past $\zeta^q$ exactly cancels the one arising from $\I^2$, whence $\tr(B_H\wedge B_H^\dagger)\wedge\Omega=\sum_{p<q}\tr(V_{pq}V_{pq}^\dagger)\D V_\omega=|B_H|^2\D V_\omega$. We also have $\tr(B_H^\dagger\wedge B_H)=\tr(B_H\wedge B_H^\dagger)$, since $B_H$ and $B_H^\dagger$ are both forms of degree two. Adding these terms in $\mathcal C(H)\wedge\Omega$ gives \eqref{eq:norm}.
\end{proof}

\subsection{Estimates over a tubular neighborhood}

If $H$ is a solution of \eqref{eq:pertlimit}, the function $|\log(K^{-1}H)|_K$ need not be bounded. To integrate the variation of $\mathcal C(H_t)$, we will use a cutoff near $Z$. We first need to estimate integrals over tubular neighborhoods involving $\log(K^{-1}H)$ and $G_t$ in \eqref{eq:path-form}.

\begin{lemma}\label{lem:tube}
Let $H$ be a smooth Hermitian metric on $E|_U$ satisfying \eqref{eq:section-growth}, with $\det H=k_E$ and $|\calK_H|_H$ bounded. Put
\[
s=\log(K^{-1}H),\qquad h=|s|_K,\qquad H_t=K\exp(ts),\qquad G=\int_0^1G_t\,\D t,\qquad g=\La G,
\]
where $G_t$ is given by \eqref{eq:path-pos} with $J_t=H_t$. In a coordinate neighborhood $A$ in $X$ write $z=(z',z'')$ with $z'\in\CC^k$, $k\ge3$. For $A'\Subset A$ let $N_\rho=A'\cap U\cap\{|z'|<\rho\}$. Then for every $\delta>0$ we have
\begin{equation}\label{eq:tube}
\int_{N_\rho}\bigl((1+h)\mathcal W+g\bigr)\D V_\omega\le C_\delta\rho^{2k-2-\delta}.
\end{equation}
In particular, choosing $0<\delta<2k-4$ gives $\int_{N_\rho}((1+h)\mathcal W+g)\D V_\omega=o(\rho^2)$. The constants may depend on the bounds in \eqref{eq:section-growth} and on $\sup_U|\calK_H|_H$.
\end{lemma}
\begin{proof}
Let $J=\{a:\pi(B_a)\subset Z\}$ index the exceptional components $B_a$ of $B$. We first show that on $Y\setminus B$,
\begin{equation}\label{eq:tube-h}
h\le C\Bigl(1+l_Y+\sum_{a\in J}t_{Y,a}\Bigr).
\end{equation}
We need the restriction $a\in J$ in \eqref{eq:tube-h} because we will use the vanishing of $(\pi^*\omega)^{n-1}$ along the exceptional components to integrate powers of $t_{Y,a}$.

Take a splitting frame $v_1,\ldots,v_r$ of $V_*$ on a chart of $Y$, with weights $b_{aj}$ along $B_a=\{w_a=0\}$. In products over $a$, we include only those components that meet the coordinate neighborhood under consideration. Set $q=\prod_{a\in J}w_a$. Fix $j$. Take $c_i=b_{aj}$ if $B_a$ is the strict transform of $D_i$ and meets this coordinate neighborhood, and $c_i=0$ otherwise. Next, let $u_1,\ldots,u_{N_0}$ be local generators of $E^{\bc}$ on $X$. After shrinking the coordinate neighborhood on $Y$ if necessary, we can write
\[
q^Nv_j=\sum_{\nu=1}^{N_0}f_\nu\pi^*u_\nu
\]
where $N\ge0$ and the $f_\nu$ are holomorphic functions. To see this, let $\mathcal M$ denote the image of $\pi^*E^{\bc}$ in $V(*B)$. This sheaf is coherent because the pole orders of the pullback sections $\pi^*u_\nu$ are bounded on this coordinate neighborhood. Away from the exceptional divisor, $v_j$ belongs to $\mathcal M$ by \eqref{eq:lattice} and Proposition \ref{prop:resolve}. Moreover, on this coordinate neighborhood we have $\pi^{-1}(Z)=\{q=0\}$ by the principalization used in the proof of Proposition \ref{prop:resolve}. Thus the support of the coherent quotient sheaf $\mathcal Q=(\mathcal M+\sO v_j)/\mathcal M$ is contained in $\{q=0\}$. By the analytic Nullstellensatz, $q^N$ annihilates $\mathcal Q$ for some nonnegative integer $N$, that is, $q^Nv_j\in\mathcal M$.

Now let $z_i$ be a local defining equation for $D_i$. Its pullback has vanishing order one along the strict transform of $D_i$ and zero along each of the other strict transforms. Up to a holomorphic unit, the remaining factors of $\pi^*z_i$ are all powers of the exceptional coordinates. Thus $\pi^*\tau_i\le C\exp(l_Y)$, and the exceptional factors in $\prod_i|\pi^*z_i|^{2c_i}$ remain bounded since $c_i\ge0$. Applying \eqref{eq:section-growth} to each $u_\nu$ and using the expression for $q^Nv_j$ obtained above, we find
\[
|v_j|_H^2\le C|q|^{-2N}\exp(Cl_Y)\prod_{a\notin J}|w_a|^{2b_{aj}}.
\]
On the other hand, applying \eqref{eq:log} on $Y$ gives $K_Y\ge C^{-1}\exp(-Cl_Y)\met$ in the frame $(v_j)_j$, where $\met(v_j,v_j)=\prod_a|w_a|^{2b_{aj}}$. The isomorphism between the determinant bundles is meromorphic, and the weights of the two determinants agree along each strict transform. Thus $\pi^*k_E/k_V$ is the product of a smooth strictly positive function and real powers of $|w_a|$ for $a\in J$. From \eqref{eq:normK} and the inequality $|\sum_jx_jv_j|_H^2\le r\sum_j|x_j|^2|v_j|_H^2$ we deduce $H\le C|q|^{-C}\exp(Cl_Y)K$. Consequently, each eigenvalue of $s$ is bounded above by $C(1+l_Y+\sum_{a\in J}t_{Y,a})$. As $\tr s=\log(\det H/\det K)=0$, the estimate \eqref{eq:tube-h} follows.

Set $\omega_0=\pi^*\omega$ and $M_0=\omega_0^{n-1}$. By \eqref{eq:weights} and \eqref{eq:T}, we have
\begin{equation}\label{eq:tube-majorant}
\mathcal W\D V_\omega\le C\bigl(\mathcal T_Y+\gamma_Y+\vartheta\bigr)\wedge M_0\le C'P_Y\vartheta\wedge M_0.
\end{equation}
The second inequality in \eqref{eq:tube-majorant} follows from $\gamma_Y\le CP_Y\vartheta$, $|\ddc a_Y|_\vartheta\le CP_Y$ and $l_Y^4\le CP_Y$. Along each $B_a$ with $a\in J$, the rank of $\D\pi|_{TB_a}$ is at most $n-3$ since $\pi(B_a)\subset Z$. Hence $\D\pi$ has rank at most $n-2$ on $B_a$ and every coefficient of $M_0$ vanishes on $B_a$. By smoothness, $\vartheta\wedge M_0\le C|w_a|\vartheta^n$ near $B_a$. It follows that for every finite $p\ge1$,
\begin{equation}\label{eq:tube-moments}
\int_U(1+h)^p\mathcal W\D V_\omega<\infty.
\end{equation}
To see why, observe from \eqref{eq:tube-h} and \eqref{eq:tube-majorant} that it is enough to check the integrability of $l_Y^pP_Y$ and $t_{Y,a}^pP_Y$ ($a\in J$) against $\vartheta\wedge M_0$. First, \eqref{eq:moments} gives $l_Y^pP_Y\in L^1(Y,\vartheta^n)$. When $a\in J$, the bound on $\vartheta\wedge M_0$ locally reduces the second integral to integrating $C|w_a|t_{Y,a}^pP_Y$ against $\vartheta^n$; this is finite because $|w_a|t_{Y,a}^p$ stays bounded.

Pick $A'\Subset A''\Subset A$ and a smooth cutoff $0\le\chi_\rho\le1$ on $X$ supported inside $A''\cap\{|z'|<2\rho\}$ that equals one on $N_\rho$. Specifically, form $\chi_\rho$ as the product of a fixed cutoff equal to one near $\overline{A'}$ and a cutoff function of $z'/\rho$. One gets $|\D\chi_\rho|\le C\rho^{-1}$ and $|\ddc\chi_\rho|\le C\rho^{-2}$. We assert that
\begin{equation}\label{eq:tube-W}
\int_U\chi_\rho\mathcal W\D V_\omega\le C_\delta\rho^{2k-2-\delta}
\end{equation}
holds for every $\delta>0$. Below, we make no notational distinction between a function on $X$ and its pullback to $Y$. Let $u\in\bigcap_{1\le p<\infty}L^p(Y,\vartheta^n)$; integrating by parts in the sense of currents shows that
\[
\left|\int_Y\chi_\rho\ddc u\wedge M_0\right|
=\left|\int_Yu\,\ddc(\chi_\rho M_0)\right|
\le C\rho^{-2}\int_{\pi^{-1}(\operatorname{supp}\chi_\rho)}|u|\omega_0^n
\le C_p\rho^{2k-2-2k/p}.
\]
Write $\ddc(\chi_\rho M_0)=\pi^*\ddc(\chi_\rho\omega^{n-1})$. Prior to pulling back, every term of $\ddc(\chi_\rho\omega^{n-1})$ (including those with first derivatives of $\omega^{n-1}$) is dominated in absolute value by $C\rho^{-2}\omega^n$. H\"older's inequality, along with $\omega_0^n\le C\vartheta^n$ and $\int_{\operatorname{supp}\chi_\rho}\omega^n=O(\rho^{2k})$, produces the exponent $2k-2-2k/p$.

Now specialize to $u=T=1-\log|s_F|^2$ from the proof of Proposition \ref{prop:dual}, and select $p$ so that $2k/p<\delta$. As currents on $Y$, we have $b\vartheta\le C\omega_0-\ddc T$, because the Poincar\'e--Lelong formula \cite[Prop.~A.2]{LiTian2025} contributes the extra term $2\pi[F]$ to $-\ddc T$. Locally, $T$ splits into a smooth function plus constant multiples of $-\log|w_a|^2$. We have $\int_0^1r|\log r|^p\,\D r<\infty$ for all finite $p\ge1$, which implies $T\in L^p(Y,\vartheta^n)$. If we bound the integral of $\chi_\rho\ddc T\wedge M_0$ using integration by parts and invoke $\int_Y\chi_\rho\omega_0^n=O(\rho^{2k})$, we find
\[
\int_Y\chi_\rho\vartheta\wedge M_0\le C_\delta\rho^{2k-2-\delta}.
\]
We also have $\int_Y\chi_\rho l_Y^4\vartheta\wedge M_0\le C_\delta\rho^{2k-2-\delta}$. Indeed, applying H\"older's inequality with respect to the measure $\chi_\rho\vartheta\wedge M_0$ bounds the left-hand side by $C_p(\int_Y\chi_\rho\vartheta\wedge M_0)^{1-1/p}$, using $l_Y^{4p}\in L^1(Y,\vartheta^n)$ (from \eqref{eq:moments}). We just replace $\delta$ by $\delta/2$ in the bound on $\int_Y\chi_\rho\vartheta\wedge M_0$ and take $p$ large enough.

Now consider $u=a_Y$ or $u=\log t_{Y,a}$. The current $\ddc u$ on $Y$ extends $\ddc u|_{Y\setminus B}$ by integration and puts no mass on $B$. To justify this, observe that on $Y\setminus B$ the bounds $|u|\le Cl_Y$, $|\partial u|_\vartheta^2\le CP_Y$, and $|\ddc u|_\vartheta\le CP_Y$ all hold. Introduce the cutoffs $\eta_L=\prod_a\chi(t_{Y,a}/L)$ from Section \ref{sec:dual}, which satisfy $\|\D\eta_L\|_{L^2(Y,\vartheta)}\to0$, and integrate by parts first for $u$, then for $\dbar u$. As $u,\dbar u\in L^2(Y,\vartheta)$, Cauchy--Schwarz drives every term with $\D\eta_L$ to zero, while the integrals where $\eta_L$ stays undifferentiated converge by dominated convergence. Notice that
\[
\frac{\I\partial t_{Y,a}\wedge\dbar t_{Y,a}}{t_{Y,a}^2}
=-\ddc\log t_{Y,a}+\frac{\ddc t_{Y,a}}{t_{Y,a}}
\]
holds on $Y\setminus B$, with $\ddc t_{Y,a}$ extending smoothly. Our bounds on $\int_Y\chi_\rho\ddc u\wedge M_0$ and $\int_Y\chi_\rho(1+l_Y^4)\vartheta\wedge M_0$, inserted into \eqref{eq:T}, show that $\int_Y\chi_\rho(\mathcal T_Y+\gamma_Y+\vartheta)\wedge M_0$ is at most $C_\delta\rho^{2k-2-\delta}$. The estimate \eqref{eq:tube-W} follows right away from the first inequality in \eqref{eq:tube-majorant}. From \eqref{eq:tube-moments} and \eqref{eq:tube-W} (at $\delta/2$), H\"older's inequality implies $\int_U\chi_\rho(1+h)\mathcal W\D V_\omega\le C_\delta\rho^{2k-2-\delta}$.

Finally, integrate \eqref{eq:path-form} over $t$ from zero to one and contract with $\omega$. This leads to
\[
\tfrac12\Delta h^2=g-\tr\bigl(s(\calK_H-\calK_K)\bigr).
\]
Because $|s|_H=|s|_K$, the bound $|\tr(s(\calK_H-\calK_K))|\le Ch\mathcal W$ holds. Near any point of $D_i$ away from $Z\cup\bigcup_{j\ne i}D_j$, \eqref{eq:tube-h} shows that $h^2=O(1+(\log\tau_i)^2)$. In addition, \eqref{eq:tube-moments} implies $h^2\in L^2(X)$. Given $g\ge0$, the formula for $\tfrac12\Delta h^2$ extends across the smooth locus of $D$ outside $Z$ by Lemma \ref{lem:cut}(1), and across $Z\cup\operatorname{Sing}D$ by Lemma \ref{lem:cut}(2). Pair $\tfrac12\Delta h^2$ with $\chi_\rho$. By \eqref{eq:adjoint} we have $|\Delta^*\chi_\rho|\le C\rho^{-2}$, and hence
\[
\int_{N_\rho}g\,\D V_\omega\le C\rho^{-2}\int_{\operatorname{supp}\chi_\rho}h^2\D V_\omega+C\int_U\chi_\rho h\mathcal W\D V_\omega.
\]
For every $1<p<\infty$, H\"older's inequality and \eqref{eq:tube-moments} give $\rho^{-2}\int_{\operatorname{supp}\chi_\rho}h^2\D V_\omega\le C_p\rho^{2k-2-2k/p}$. Choosing $2k/p<\delta$ and using the estimate for $\int_U\chi_\rho(1+h)\mathcal W\D V_\omega$, we obtain \eqref{eq:tube}.
\end{proof}

\subsection{Comparison of curvature integrals}

Now let $H$ be a metric satisfying the hypotheses of Lemma \ref{lem:tube}. Set
\[
A(H)=\tr(s\,\I\Psi_K)+\int_0^1(1-t)G_t\,\D t.
\]
Then $|A(H)|_\omega\le C(h\mathcal W+g)$, since $G_t\ge0$ (see \eqref{eq:path-pos}) and $|\Psi_K|_{K,\omega}\le\mathcal W$. From the proof of Lemma \ref{lem:tube}, we know that $h\mathcal W,g\in L^1(U)$; extend $A(H)$ to $X$ by integration, assigning no mass to $X\setminus U$.

\begin{proposition}\label{prop:domain}
Suppose $H$ arises as a smooth limit on compact subsets of $U$ of solutions $H_j$ to \eqref{eq:dirichlet}, where $\ell_j$ from \eqref{eq:localL1} stays bounded and $\epsilon_j\to\epsilon\ge0$ as in \eqref{eq:pertlimit}. Then
\begin{equation}\label{eq:domain}
\int_U\bigl(|\Psi_H|^2+2|B_H|^2\bigr)\D V_\omega
\le\int_U|\calK_H|^2\D V_\omega+\int_U\mathcal C(K)\wedge\Omega+2\int_U A(H)\wedge\ddc\Omega.
\end{equation}
This implies $\Psi_H,B_H\in L^2(U,H,\omega)$.
\end{proposition}
\begin{proof}
The discussion after \eqref{eq:pertlimit} and Lemma \ref{lem:upgrade} show that $H$ meets the hypotheses of Lemma \ref{lem:tube}. To begin, restrict to an arbitrary open subset on which both $K$ and $H$ are smooth. Along the path $H_t=K\exp(ts)$, one computes
\[
\frac{\D}{\D t}\mathcal C(H_t)=2\ddc\tr(s\,\I\Psi_{H_t}).
\]
To verify this, differentiate $\alpha_{H_t}$ to get $\I\tr(\theta\wedge[\theta^{\dagger_{H_t}},s])=\I\tr(s[\theta,\theta^{\dagger_{H_t}}])$, and evaluate $\partial_t\mathcal C(H_t)$ using \eqref{eq:trans} and \eqref{eq:var1}. Next, integrate \eqref{eq:path-form} against $(1-t)\D t$:
\[
\int_0^1\tr(s\,\I\Psi_{H_t})\,\D t=A(H)-\tfrac14\ddc\tr(s^2).
\]
Apply $2\ddc$ to both sides. Because $(\ddc)^2=0$, this yields
\begin{equation}\label{eq:transA}
\mathcal C(H)-\mathcal C(K)=2\ddc A(H).
\end{equation}
When $U=X$, integrating \eqref{eq:transA} against $\Omega$ and invoking \eqref{eq:norm} shows that equality holds in \eqref{eq:domain}. Assume from now on that $D\cup\Sigma\ne\varnothing$.

\smallskip
\noindent\emph{Convergence near $D\setminus Z$.}
For $H_j$ on $U_{T_j}$, let $G_{j,t}$ denote the form in \eqref{eq:path-pos} along $K\exp(ts_j)$. Put $G_j=\int_0^1 G_{j,t}\,\D t$, $g_j=\La G_j$ and $A_j=A(H_j)$. Extend $G_j,g_j,A_j$ by zero outside $U_{T_j}$. We claim that on every compact subset of $X\setminus Z$,
\begin{equation}\label{eq:strongA}
g_j\longrightarrow g,\qquad A_j\longrightarrow A(H)\qquad\text{in }L^1.
\end{equation}
We first show that on each such compact subset, with a constant independent of $j$,
\[
h_j\le C(1+l_Y).
\]
In a slightly larger neighborhood disjoint from $Z$, we identify $Y$ with $X$ via $\pi$. The metrics $\omega$ and $\vartheta$ are uniformly equivalent here, and $|\Gamma|_K=|\calK_K-\lambda_EI|_K\le CP_Y$ follows from \eqref{eq:model} and \eqref{eq:curvK}. For each $j$, consider the zero extension of $v_j=\log(\tr(\E^{s_j})/r)$. By \eqref{eq:bochner}, it satisfies $\Delta v_j\ge-|\Gamma|_K\ge-CP_Y$ in the sense of distributions across $\partial U_{T_j}$, since $v_j=\D v_j=0$ on $\partial U_{T_j}$. It also vanishes identically near $D$. For the smooth metric $\omega$, taking $C'$ sufficiently large, we deduce from \eqref{eq:p} that $\Delta(v_j-C'L_Y)\ge-C''$ (the inequality $-\Delta L_Y\ge cP_Y-C$ extends across $D$ by the cutoff argument for $\log t_{Y,a}$ in Lemma \ref{lem:tube}). Approximation by smooth convex functions gives $\Delta(v_j-C'L_Y)_+\ge-C''$ on $U_{T_j}$, and $(v_j-C'L_Y)_+$ vanishes identically near both $\partial U_{T_j}$ and $D$. We have $0\le(v_j-C'L_Y)_+\le h_j$, and $\int_Uh_j\,\D V_\omega=V\ell_j$ is bounded. By \eqref{eq:mean}, the function $(v_j-C'L_Y)_+$ is therefore uniformly bounded on the compact set under consideration. It follows that $h_j\le C(1+l_Y)$, since $h_j\le C_r(1+v_j)$ and $L_Y\asymp l_Y$.

Now let $\chi$ be a smooth nonnegative function with compact support in $X\setminus Z$. Observe that $h_j^2=\tr(s_j^2)$ and $\D h_j^2$ vanish identically on $\partial U_{T_j}$. Integrating \eqref{eq:path-form} along the path $K\exp(ts_j)$, then contracting with $\omega$ and using \eqref{eq:dirichlet}, we obtain
\[
\int_U\chi g_j\,\D V_\omega
=\frac12\int_Uh_j^2\Delta^*\chi\,\D V_\omega
-\int_U\chi\bigl(\epsilon_j b h_j^2+\tr(s_j\Gamma)\bigr)\D V_\omega.
\]
On $\operatorname{supp}\chi$, the two integrands on the right-hand side are dominated by $C_\chi(1+l_Y)^2$ and $C_\chi(1+l_Y)P_Y$, respectively, since $h_j\le C(1+l_Y)$ and $|\Gamma|_K\le CP_Y$. Both bounds are integrable by \eqref{eq:moments}. The dominated convergence theorem, \eqref{eq:pertlimit}, and the distributional formula for $\tfrac12\Delta h^2$ (see Lemma \ref{lem:tube}) imply $\int_U\chi g_j\,\D V_\omega\to\int_U\chi g\,\D V_\omega$. Applying the dominated convergence theorem also to $\chi\min(g_j,g)$, we obtain $\int_U\chi|g_j-g|\D V_\omega\to0$ (since $g_j\ge0$ and $g_j\to g$ pointwise on $U$). The terms $\tr(s_j\I\Psi_K)$ converge in $L^1_{\loc}(X\setminus Z)$, since on each compact set they are dominated by $C(1+l_Y)P_Y$. The forms $\int_0^1(1-t)G_{j,t}\,\D t$ converge pointwise on $U$, and their norms are bounded above by $g_j$. Uniform integrability therefore gives \eqref{eq:strongA}.

\smallskip
\noindent\emph{Concave cutoff functions on the domains of the Dirichlet problems.}
Let $\rho$ be a smooth real-valued function with compact support in $X\setminus Z$. Define $Q=\rho^2\Omega$, and let $f_j=1-\varphi^2/T_j^2$ on $\overline{U_{T_j}}$. The form $A_j$ may not vanish on $\partial U_{T_j}$, so for integration by parts we introduce
\[
A_j'=A_j-\tfrac14\ddc\tr(s_j^2)=\int_0^1\tr(s_j\,\I\Psi_{K\exp(ts_j)})\,\D t.
\]
Both $A_j'$ and $f_j$ are zero on $\partial U_{T_j}$, and $\ddc A_j'=\ddc A_j$ on $U_{T_j}$. Integrating by parts twice in \eqref{eq:transA} produces
\begin{equation}\label{eq:dirtrans}
\int_{U_{T_j}}f_j\bigl(\mathcal C(H_j)-\mathcal C(K)\bigr)\wedge Q
=2\int_{U_{T_j}}A_j\wedge\ddc(f_jQ).
\end{equation}
More precisely, this first leaves $2\int_{U_{T_j}}A_j'\wedge\ddc(f_jQ)$. The integral of $\ddc\tr(s_j^2)\wedge\ddc(f_jQ)$ drops out by Stokes' theorem, because $\D\tr(s_j^2)=0$ on $\partial U_{T_j}$ and $\ddc(f_jQ)$ is closed.

Let $R_j=\ddc(f_jQ)-f_j\ddc Q$. The form $\ddc\varphi$ extends smoothly across $D$ on $\operatorname{supp}\rho$, where also $|\partial\varphi|_{\gamma_Y}\le\varphi$. The norm $|R_j|_{\gamma_Y}$ is therefore bounded uniformly in $j$ and converges pointwise to zero on $U$. First let us bound $\tr(s_j\I\Psi_K)\wedge R_j$. Together, \eqref{eq:T}, \eqref{eq:comm}, \eqref{eq:curvK}, and $h_j\le C(1+l_Y)$ imply $\pm\tr(s_j\I\Psi_K)\le C(1+l_Y)(\mathcal T_Y+\gamma_Y)$. Diagonalizing $\mathcal T_Y+\gamma_Y$ in a unitary coframe for $\gamma_Y$, we see that $|\tr(s_j\I\Psi_K)\wedge R_j|$ is bounded above by
\[
C(1+l_Y)(\mathcal T_Y+\gamma_Y)\wedge\gamma_Y^{n-1},
\]
and this bound is integrable by Lemma \ref{lem:form-moments}. Consequently, $\int_{U_{T_j}}\tr(s_j\I\Psi_K)\wedge R_j\to0$.

For $\int_0^1(1-t)G_{j,t}\,\D t$ we will use a one-sided estimate. We claim that for every semipositive $(1,1)$-form $P$ on $U_{T_j}$, we have
\begin{equation}\label{eq:concave}
P\wedge R_j\le C_\rho\bigl(T_j^{-1}+(\varphi/T_j)^2\bigr)(\La P)\D V_\omega
\end{equation}
on $\operatorname{supp}\rho$. Diagonalizing $P$ in a unitary coframe and summing reduces \eqref{eq:concave} to the case $P=\I v\wedge\bar v$, where $v$ is a $(1,0)$-form. Direct differentiation gives
\[
\ddc f_j=-\frac{2\varphi}{T_j^2}\ddc\varphi-\frac2{T_j^2}\I\partial\varphi\wedge\dbar\varphi.
\]
Now expand $P\wedge\ddc f_j\wedge Q$. The part containing $\ddc\varphi$ is bounded in absolute value by $C_\rho T_j^{-1}|v|^2\D V_\omega$, whereas the term containing $\I\partial\varphi\wedge\dbar\varphi$ is exactly $-2T_j^{-2}\rho^2|\partial\varphi\wedge v|^2\D V_\omega$. Next consider the two cross terms in $P\wedge R_j$ containing $\partial f_j$ or $\dbar f_j$. Their sum is bounded above by
\[
C_\rho\frac{\varphi}{T_j^2}|\rho|\,|\partial\varphi\wedge v|\,|v|\D V_\omega,
\]
since $|\partial Q|+|\dbar Q|\le C_\rho|\rho|$ and, in the wedge products, $\partial f_j=-2\varphi\partial\varphi/T_j^2$ is wedged with $v$ and $\dbar f_j$ with $\bar v$. By Young's inequality, this upper bound is itself bounded above by $(T_j^{-2}\rho^2|\partial\varphi\wedge v|^2+C_\rho(\varphi/T_j)^2|v|^2)\D V_\omega$. The term containing $|\partial\varphi\wedge v|^2$ can be absorbed by the negative term in $P\wedge\ddc f_j\wedge Q$ (which arises from the concavity of $x\mapsto1-x^2/T_j^2$). Since $|v|^2=\La P$, we obtain \eqref{eq:concave}.

Now take $P=\int_0^1(1-t)G_{j,t}\,\D t$. Then $0\le\La P\le g_j$. On $U_{T_j}$, the factor $T_j^{-1}+(\varphi/T_j)^2$ is uniformly bounded, and it tends to zero pointwise on $U$. From \eqref{eq:strongA}, $g_j\to g$ in $L^1(\operatorname{supp}\rho)$, so the right-hand side of \eqref{eq:concave} integrates to zero in the limit. Thus $\limsup_j\int_{U_{T_j}}A_j\wedge R_j\le0$. Again by \eqref{eq:strongA}, $\int_{U_{T_j}} f_jA_j\wedge\ddc Q\to\int_UA(H)\wedge\ddc Q$. Because $\mathcal C(K)\wedge Q$ is absolutely integrable, the integral of $f_j\mathcal C(K)\wedge Q$ also converges. Finally, $|\calK_{H_j}|_{H_j}$ is uniformly bounded by \eqref{eq:dirichlet}, \eqref{eq:b}, and the bound on $\ell_j$. Combine \eqref{eq:dirtrans} with \eqref{eq:norm}. Passing to the limit with dominated convergence for $f_j\rho^2|\calK_{H_j}|^2$ and Fatou's lemma for $f_j\rho^2(|\Psi_{H_j}|^2+2|B_{H_j}|^2)$ leads to
\begin{equation}\label{eq:localC}
\int_U\rho^2(|\Psi_H|^2+2|B_H|^2)\D V_\omega
\le\int_U\rho^2|\calK_H|^2\D V_\omega+\int_U\mathcal C(K)\wedge Q+2\int_U A(H)\wedge\ddc Q.
\end{equation}

\smallskip
\noindent\emph{Extension across $Z$.}
Next, we prove \eqref{eq:localC} for arbitrary smooth real $\rho$ on $X$. Start with a chart in $X\setminus\operatorname{Sing}Z$ where $Z$ is cut out by $z'=0$ in $k\ge3$ normal coordinates. For $\rho$ compactly supported in the chart, apply \eqref{eq:localC} to $\rho_a=\rho\zeta(z'/a)$, where $\zeta$ is smooth, zero in the unit ball and one outside the ball of radius two. Since $|A(H)|_\omega\le C(h\mathcal W+g)$, the integrals involving derivatives of $\zeta(z'/a)$ in $\int_UA(H)\wedge\ddc(\rho_a^2\Omega)$ are bounded by
\[
Ca^{-2}\int_{N_{2a}}(h\mathcal W+g)\,\D V_\omega=o(1)
\]
by Lemma \ref{lem:tube}. The integrals on the right of \eqref{eq:localC} in which $\zeta(z'/a)$ is undifferentiated converge by absolute integrability. Applying Fatou's lemma to the integral of $\rho_a^2(|\Psi_H|^2+2|B_H|^2)$ gives \eqref{eq:localC} on the chart. Suppose more generally that $\rho$ has compact support in $X\setminus\operatorname{Sing}Z$. Select a subordinate smooth partition of unity $(\chi_\nu)_\nu$ and define $\beta_\nu=\chi_\nu/(\sum_\mu\chi_\mu^2)^{1/2}$. Apply \eqref{eq:localC} to each $\rho\beta_\nu$ and add the results. Every integral in sight is linear in $\rho^2$, and since $\sum_\nu\beta_\nu^2=1$, we recover \eqref{eq:localC} for $\rho$. Now replace $Z$ with $\operatorname{Sing}Z$ and iterate the extension using Lemma \ref{lem:tube} at smooth points of $\operatorname{Sing}Z$. Each iteration lowers the dimension. After finitely many steps, setting $\rho=1$ in \eqref{eq:localC} becomes valid and establishes \eqref{eq:domain}.
\end{proof}

\begin{theorem}\label{thm:energy}
Assume $n\ge2$, and let $(E_*,\theta)$ be a semi-good filtered Higgs sheaf on $(X,D)$. For every adapted solution $H$ of \eqref{eq:hym} and, in the semistable case, for each metric $H=H_\epsilon$ constructed in the proof of Theorem \ref{thm:approx}, we have
\[
\int_U\bigl(|\Psi_H|^2+2|B_H|^2\bigr)\D V_\omega<\infty.
\]
If $\partial\dbar\Omega=0$, every adapted solution $H$ of \eqref{eq:hym} satisfies
\begin{equation}\label{eq:hs-energy}
\int_U\bigl(|\Psi_H|_{H,\omega}^2+2|B_H|_{H,\omega}^2\bigr)\D V_\omega\leq-8\pi^2p+\frac{4\pi^2d^2}{rV}+2S_\omega(\theta).
\end{equation}
\end{theorem}
\begin{proof}
Proposition \ref{prop:domain} gives $\Psi_H,B_H\in L^2$ for the solution constructed in the stable case in Theorem \ref{thm:main} and for each metric $H_\epsilon$ in Theorem \ref{thm:approx} with $\epsilon>0$ fixed. When $\ddc\Omega=0$, substituting \eqref{eq:descend} into \eqref{eq:domain} gives
\begin{equation}\label{eq:limsup}
\int_U(|\Psi_H|^2+2|B_H|^2)\D V_\omega\le-8\pi^2p+2S_\omega(\theta)+\int_U|\calK_H|^2\D V_\omega.
\end{equation}
For a stable sheaf the exact solution has $\calK_H=\lambda_EI$, so $\int_U|\calK_H|^2\D V_\omega=r\lambda_E^2V=4\pi^2d^2/(rV)$ gives \eqref{eq:hs-energy}.

For a polystable sheaf, take the orthogonal direct sum $H$ of the solutions on the stable summands over $U$. Restricting each solution to $U$ does not change the integrals, since the additional analytic subsets removed from the locally free loci of the summands have measure zero. The parabolic Chern character in \eqref{eq:pch} is additive, and $S_\omega(\theta)$ is additive by \eqref{eq:specnum} since the multiplicities add. For summands of degrees $d_i$ and ranks $r_i$ we have $\sum_i d_i^2/r_i=\sum_i r_i(d/r)^2=d^2/r$. Thus $\Psi_H,B_H\in L^2$, and when $\ddc\Omega=0$, summing \eqref{eq:hs-energy} over the stable summands gives \eqref{eq:hs-energy} for $H$. Finally, by Proposition \ref{prop:unique}, any other adapted solution $H'$ induces the same Chern connection and the same adjoint of $\theta$ as $H$. The positive endomorphism $H^{-1}H'$ is parallel and commutes with $\Psi_H$ and $B_H=\partial_H\theta$. Conjugation by $(H^{-1}H')^{1/2}$ therefore fixes $\Psi_H$ and $B_H$, so $|\Psi_{H'}|_{H',\omega}=|\Psi_H|_{H,\omega}$ and $|B_{H'}|_{H',\omega}=|B_H|_{H,\omega}$.
\end{proof}

In the case of a curve, $B_H=0$ and $|\Psi_H|_{H,\omega}=|\calK_H|_H$. Because $V<\infty$, one gets $\Psi_H\in L^2$ both for exact solutions and for any metric satisfying \eqref{eq:approx}.

\subsection{Admissibility at interior singularities}\label{sec:interior}

A smooth Hermitian metric $H$ on $E|_U$ is called \emph{locally admissible} on $X^\circ$ if
\begin{equation}\label{eq:bs}
\int_{A\setminus\Sigma}|F_H|_{H,\omega}^2\,\D V_\omega<\infty,\qquad
\sup_{A\setminus\Sigma}|\La F_H|_H<\infty
\quad\text{for each }A\Subset X^\circ.
\end{equation}
When $D=\varnothing$, \eqref{eq:bs} reduces to the Bando--Siu admissibility condition.

\begin{proposition}\label{prop:admissibility}
Suppose $(E_*,\theta)$ is a semi-good filtered Higgs sheaf on $(X,D)$. Let $H$ be an adapted solution of \eqref{eq:hym} or, for a semistable sheaf, one of the metrics $H_\epsilon$ constructed in the proof of Theorem \ref{thm:approx}. Then $H$ is locally admissible on $X^\circ$, and $|\theta|_{H,\omega}$ is locally bounded up to $\Sigma\cap X^\circ$.

In Theorem \ref{thm:main} one may equivalently require that the solution be locally admissible on $X^\circ$ and adapted near $D$, including at the points of $\Sigma\cap D$.
\end{proposition}
\begin{proof}
Suppose first that $H$ is an adapted solution of \eqref{eq:hym} or one of the metrics $H_\epsilon$. To bound $|\theta|_{H,\omega}$ near a point of $\Sigma\cap X^\circ$, we work on a coordinate ball $B\Subset X^\circ$ and write $\theta=\sum_\nu A_\nu\,\D z_\nu$. Every $A_\nu$ is a holomorphic endomorphism of $E|_B$; integrability forces $[A_\nu,A_\mu]=0$ for all $\mu$. Apply \eqref{eq:bochner} to $T=A_\nu\oplus\Id_E$, where $(E\oplus E)|_{B\setminus\Sigma}$ is equipped with the Higgs field $\theta\oplus\theta$ and the metric $H\oplus H$. The quotient $|\langle[\calK_{H\oplus H},T],T\rangle|/|T|^2$ is bounded, since $\calK_{H\oplus H}=\calK_H\oplus\calK_H$ is bounded. For an exact solution, this quotient vanishes. Thus
\[
u_\nu=\log(r+|A_\nu|_H^2)\ge0,\qquad\Delta u_\nu\ge-C\quad\text{off }\Sigma.
\]
To apply \eqref{eq:mean} near points of $\Sigma$, we first verify that $u_\nu\in L^2_{\loc}(B)$. After shrinking $B$ if necessary, we can choose $r$ sections $s_a$ of $E$ that are linearly independent at a general point and satisfy $s_1\wedge\cdots\wedge s_r=fe$, where $e$ is a local frame of $\det E$. As the metric is adapted, $|s_a|_H$ and $|A_\nu s_a|_H$ are locally bounded since $B\cap D=\varnothing$. Moreover, $|e|_{\det H}^2$ is locally bounded below by a strictly positive constant both for exact solutions (by Lemma \ref{lem:det}) and for approximate metrics (since $\det H_\epsilon=k_E$). Let $G$ and $G_\nu$ be the Gram matrices of $(s_a)_a$ and $(A_\nu s_a)_a$, respectively. Their entries are locally bounded, and $\det G=|f|^2|e|_{\det H}^2\ge c|f|^2$. Thus $|A_\nu|_H^2=\tr(G^{-1}G_\nu)\le C|f|^{-2}$ wherever $f\ne0$. It follows that $u_\nu\in L^2_{\loc}(B)$, since $\log|f|\in L^2_{\loc}(B)$. Choosing $C'$ sufficiently large and applying Lemma \ref{lem:cut}(2) to $u_\nu+C'|z|^2$, we see that $\Delta(u_\nu+C'|z|^2)\ge0$ in the sense of distributions on $B$. It then follows from \eqref{eq:mean} that $u_\nu$ is bounded above on any smaller concentric ball and hence that $|\theta|_{H,\omega}$ is locally bounded.

Now let $A\Subset X^\circ$. Cover $\overline A$ by finitely many balls on each of which $|\theta|_{H,\omega}$ is bounded on the complement of $\Sigma$. The identities $F_H=\Psi_H-[\theta,\theta^{\dagger_H}]$ and $\I\La\Psi_H=\calK_H$ give
\[
|\La F_H|\le\sup_U|\calK_H|_H+C_A,\qquad|F_H|\le|\Psi_H|+C_A\quad\text{on }A\setminus\Sigma.
\]
When $n\ge2$, the boundedness of $\calK_H$ and the fact that $\Psi_H\in L^2$ (Theorem \ref{thm:energy}) imply \eqref{eq:bs}. In dimension one, $E$ is locally free and $H$ is smooth, so \eqref{eq:bs} is immediate.

Conversely, let $H$ be a solution of \eqref{eq:hym} satisfying \eqref{eq:bs} and adapted near $D$. By Definition \ref{def:adapt}, it suffices to show that $|s|_H$ is locally bounded near $\Sigma\cap X^\circ$ for every local holomorphic section $s$ of $E$. In the compact K\"ahler case, Li, Zhang, and Zhang \cite[p.~28, between Eqs.~(4.53) and (4.54)]{LiZhangZhang2017} used a theorem of Bando and Siu to estimate the norms of holomorphic sections invariant under $\theta$. Since the bounds in \eqref{eq:bs} may depend on the distance to $D$, we give a local argument here.

Take a coordinate ball $B\Subset X^\circ$. If $s$ is a holomorphic section of $E$ over $B\setminus\Sigma$, it extends to $B$ by reflexivity. Set $v=\log(1+|s|_H^2)$. Applying \eqref{eq:bochner} to the morphism $(s,1)$ from the trivial line bundle to $E\oplus\sO$ (with the target equipped with the metric $H\oplus1$ and both Higgs fields taken to be zero), we obtain
\[
\Delta v\ge-C,\qquad\frac{\partial^2v}{\partial w\,\partial\bar w}\ge-C|F_H|_{H,\omega}
\]
where $w$ denotes an arbitrary fixed linear coordinate direction. Here $\Delta v\ge-C$ follows from the estimate for $|\La F_H|_H$ in \eqref{eq:bs}. To estimate $\partial_w\partial_{\bar w}v$, we restrict the Chern connection to each coordinate disk in the direction $w$ and apply \eqref{eq:bochner} there.

Next fix a point $x\in\Sigma\cap B$ and choose a complex line through $x$ that is not contained in $\Sigma$. In this line, a sufficiently small closed disk centered at the chosen point meets $\Sigma$ only at $x$. Take coordinates $(z',w)$ centered at $x$ in which the line is given by $z'=0$. Shrinking along the $z'$-directions produces a closed polydisc $P'\times\overline{\Delta_a}\subset B$ with $P'\times\partial\Delta_a$ disjoint from $\Sigma$. As $\dim_{\CC}\Sigma\le n-2$, each smooth stratum of $\Sigma\cap(P'\times\overline{\Delta_a})$ projects onto a measure-zero subset of $P'$. It follows that $\{z'\}\times\overline{\Delta_a}$ avoids $\Sigma$ for almost every $z'\in P'$. Notice that $v$ takes uniformly bounded boundary values on $P'\times\partial\Delta_a$. Green's formula on the disc, applied to $\partial_w\partial_{\bar w}v\ge-C|F_H|_{H,\omega}$, gives
\[
\sup_{|w|\le a/2}v(z',w)\le C+C\left(\int_{|\zeta|<a}|F_H(z',\zeta)|_{H,\omega}^2\,\D A(\zeta)\right)^{1/2},
\]
where $\D A$ stands for the Euclidean area form. Indeed, for $|w|\le a/2$, the nonnegative Green kernel of the negative Laplacian on $\Delta_a$ is at most $C_a(1+|\log|w-\zeta||)$. Its $L^2$ norm in the variable $\zeta$ is uniformly bounded. The Cauchy--Schwarz inequality therefore gives the preceding estimate for $\sup_{|w|\le a/2}v(z',w)$. Squaring both sides and integrating with respect to $z'$, we obtain $v\in L^2_{\loc}$ near $x$ in view of \eqref{eq:bs}. For $C'$ sufficiently large, the inequality $\Delta(v+C'|z|^2)\ge0$ extends across $\Sigma$ by Lemma \ref{lem:cut}(2). It then follows from \eqref{eq:mean} that $v$ is bounded on a smaller ball. Thus $|s|_H^2=\E^v-1$ is locally bounded at $x$, as required for the metric to be adapted.
\end{proof}

\begin{example}[Why interior admissibility is a local condition]\label{ex:interior}
Let $M$ be a connected compact K\"ahler manifold (possibly a point). Equip $X=\mathbb P^1\times M$ with the product K\"ahler form. Fix an affine coordinate $z$ on $\mathbb P^1$ and set $D_0=\{0,1,\infty\}$ and $D=D_0\times M$. In what follows, we suppress pullback by the projection onto $\mathbb P^1$ in the notation for bundles and differential forms. Equip $E=\sO(-1)\oplus\sO$ with the trivial filtration of weight zero and set
\[
\theta=\begin{pmatrix}0&\beta\\0&0\end{pmatrix}+\D z\,I,
\qquad
\beta:\sO\xrightarrow{\cong}\sO(-1)\otimes\Omega^1_{\mathbb P^1}(\log D_0).
\]
Such an isomorphism $\beta$ exists since $\deg\Omega^1_{\mathbb P^1}(\log D_0)=1$. At infinity, the scalar part $\D z\,I$ has irregular value $z$, whereas $\theta-\D z\,I$ is logarithmic. Thus $\theta$ is good and satisfies $\theta\wedge\theta=0$. At a general point, the nonzero nilpotent part $\theta-\D z\,I$ preserves only one line, namely $\ker(\theta-\D z\,I)=\sO(-1)$. Consequently, $\sO(-1)$ is the unique saturated invariant subsheaf of rank one in $E$. We have $\deg_\omega\sO(-1)<\mu_\omega(E_*)$ since $\deg_\omega\sO(-1)=2\mu_\omega(E_*)<0$, which proves stability.

Now let $H$ be an adapted solution of \eqref{eq:hym}. Near infinity, set $w=1/z$ and write $\theta-\D z\,I=N(w)\D w/w$. Let $(e_1,e_2)$ be a local holomorphic frame of $\sO(-1)\oplus\sO$ compatible with the direct sum decomposition. Then $Ne_1=0$ and $Ne_2=N_{12}e_1$, where $N_{12}$ is a holomorphic unit. Since all weights are zero, we deduce from \eqref{eq:log} that $|N|_H\ge|N_{12}||e_1|_H/|e_2|_H\ge c(1-\log|w|^2)^{-A}$ for some constant $A$. Choose an orthonormal basis for $H$ whose first vector spans $\ker N$. In this basis, only the $(1,2)$ entry can be nonzero, so $N$ satisfies $|[N,N^{\dagger_H}]|_H=\sqrt2\,|N|_H^2$. Observe that the scalar part $\D z\,I$ makes no contribution to $[\theta,\theta^{\dagger_H}]$. Taking the trace-free part of \eqref{eq:hym}, we obtain
\[
|F_H|_{H,\omega}\ge c|\La F_H^\perp|_H\ge\frac{c'}{|w|^2(1-\log|w|^2)^{2A}},\qquad F_H^\perp=F_H-r^{-1}\tr(F_H)I.
\]
For the second inequality we used the fact that $|\D w|_\omega^2$ is bounded below by a strictly positive constant (since the product metric is smooth). The resulting lower bound for $|F_H|_{H,\omega}^2$ is not integrable in the normal direction, since $\int_0^\delta t^{-3}(1-\log t^2)^{-4A}\D t=\infty$. Thus $F_H\notin L^2(U,H,\omega)$ for every adapted solution on the stable good filtered Higgs bundle $(E_*,\theta)$.
\end{example}

\section{The discriminant and the equality case}\label{sec:discr}

We denote the trace-free part of $\Psi_H$ by $\Psi_H^\perp=\Psi_H-r^{-1}\tr(\Psi_H)I$.

\subsection{The trace contribution}
In this subsection suppose $n\ge2$ and $\partial\dbar\Omega=0$. By \eqref{eq:line}, the form $\sigma=\I F_{k_E}/(2\pi)$ extends smoothly to $X$, represents $\alpha$, and satisfies $\La\sigma=d/V$. Applying the computation in Lemma \ref{lem:energy-norm} to $\sigma$, we obtain
\[
\sigma^2\wedge\Omega=\bigl((\La\sigma)^2-|\sigma|^2\bigr)\D V_\omega.
\]
Integrating over $X$ and using $\La\sigma=d/V$, we obtain
\begin{equation}\label{eq:trace-int}
\frac1r\int_U|F_{k_E}|^2\D V_\omega=\frac{4\pi^2}{r}\left(\frac{d^2}V-\int_X\alpha^2\wedge\Omega\right).
\end{equation}
For $J=H_j$ in \eqref{eq:dirichlet} or $J=H_\epsilon$ constructed in the proof of Theorem \ref{thm:approx}, we have $\det J=k_E$. If $J=H$ is an adapted solution of \eqref{eq:hym}, then $\det J=c k_E$ with $c>0$ by Lemma \ref{lem:det}. In all three cases, $\tr\Psi_J=F_{\det J}=F_{k_E}$ since $\tr[\theta,\theta^{\dagger_J}]=0$. The orthogonal decomposition $\Psi_J=\Psi_J^\perp+r^{-1}F_{k_E}I$ gives $|\Psi_J|^2=|\Psi_J^\perp|^2+r^{-1}|F_{k_E}|^2$.

\subsection{Local scalar normalization}

\begin{lemma}\label{lem:proj}
Let $(E_*,\theta)$ be a semi-good filtered Higgs sheaf on $(X,D)$. Suppose that $H$ is adapted, that $\Psi_H^\perp=B_H=0$, and that the curvature of $\det H$ extends smoothly across $D\cup\Sigma$. Then $E_*$ is a filtered bundle, $H$ satisfies \eqref{eq:log} in every frame splitting the filtration, and locally the metric obtained by multiplying $H$ by a smooth strictly positive function defines a wild harmonic bundle. Moreover, on every smaller coordinate neighborhood we have $\pm\I F_H\le C\gamma I$, where $\gamma=\omega+\sum_i\I\partial t_i\wedge\dbar t_i/t_i^2$ and $t_i=1-\log|\sigma_i|^2$ is defined on $X^\circ$.
\end{lemma}
\begin{proof}
Work on a coordinate ball. By continuity, the smooth extension of the real form $\I F_{\det H}$ is closed. There exists a smooth real-valued function $u$ such that $\ddc u=\I F_{\det H}/r$ by the local $\partial\dbar$-lemma. Set $H'=\E^uH$. Multiplying the metric by $\E^u$ subtracts $\partial\dbar u\,I$ from the original curvature $F_H$ and leaves the adjoint of the Higgs field unchanged. Since $\nabla_{H'}-\nabla_H=\partial u\,I$, the induced connection on $\End E$ also remains unchanged. Thus
\[
\I\Psi_{H'}=\I\Psi_H-\ddc u\,I=0,\qquad\partial_{H'}\theta=\partial_H\theta=0.
\]
We first use $H'$ to show that $\Sigma\cap X^\circ=\varnothing$. Otherwise, choose a smooth point $x$ of the reduced analytic set $\Sigma\cap X^\circ$ and a coordinate polydisk $P\subset X^\circ$ centered at $x$ such that $\Sigma\cap P=\{z_1=\cdots=z_k=0\}$ with $k\ge3$. Set $T=P\cap\{z_1=0\}$. The metric $H'$ is pluriharmonic on $P\setminus T$. To verify tameness along $T$, write locally $\theta=\sum_\nu A_\nu\,\D z_\nu$, with coefficients defined on $P\setminus\Sigma$. The logarithmic coefficients of $\theta$ along $T$ are then $z_1A_1,A_2,\ldots,A_n$. By Hartogs' theorem, the coefficients of the characteristic polynomials of $z_1A_1,A_2,\ldots,A_n$ extend across $\Sigma$. As in the argument for $S_b$ (see Section \ref{sec:closure}), these monic equations show that the projection of the closure of the spectrum in $\Omega_P^1(\log T)$ onto $P$ is finite. The only irregular value is zero.

By \cite[Th.~7.4.3]{Mochizuki2011}, the growth lattice $L$ of index zero for $H'$ along $T$ is locally free. Since $H'$ extends smoothly across $T\setminus\Sigma$, the Laurent expansion following Definition \ref{def:adapt} (with all weights zero) gives $L=E$ on $P\setminus\Sigma$. Since the sheaves $L$ and $E$ are both reflexive, this equality extends across $\Sigma\cap P$, contradicting $x\in\operatorname{Sing}E$. Thus $U=X^\circ$.

After shrinking the coordinate ball, $\E^u$ and $\E^{-u}$ are bounded, so $\sP^{\bc}(H')=\sP^{\bc}(H)=E^{\bc}$ for every $\bc$. By Section \ref{sec:closure}, $H'$ locally defines a wild harmonic bundle. We now show that $H'$ is \emph{acceptable}, that is, its Chern curvature is locally bounded with respect to the product Poincar\'e metric. The difficulty is that at turning points the set of irregular values in \eqref{eq:formal} need not be good.

\emph{Endomorphisms in charts obtained by taking roots.} Take the map $\rho$ obtained by taking roots as in Lemma \ref{lem:analytic}. Denote the covering polydisk by $V$, its coordinate divisors by $D_{i,e}=\{w_i=0\}$ ($i\le\ell$), and the complement of their union by $V^*$. Set $h=\rho^*H'$ and $\Theta=\rho^*\theta$, both defined on $V^*$. Then $h$ is a pluriharmonic metric with flat determinant metric. Its growth lattices are precisely the normalized lattices $L_e^{\bc}$. Indeed, the deck group preserves the metric, so the projections onto the various character spaces preserve the growth conditions. For the character $\boldsymbol k$ (see \eqref{eq:root}), the corresponding sections have the form $w^{-\boldsymbol k}\rho^*s$. The estimate in Definition \ref{def:adapt} at index $\bc$ on the cover corresponds exactly to the estimate for $s$ at index $(\bc+\boldsymbol k)/e$ on the base, since $|z_i|=|w_i|^e$ and the estimate is required for every $\varepsilon>0$. Thus
\[
\rho_*\sP^{\bc}(h)=\bigoplus_{0\le k_i<e}w^{-\boldsymbol k}\sP^{(\bc+\boldsymbol k)/e}(H')=\rho_*L_e^{\bc}.
\]
This equality holds in the direct image of the sheaf of sections over $V^*$. Since $\rho$ is finite, the equality also holds before taking the direct image.

Let $P_\act$ denote the projections of Lemma \ref{lem:analytic}. Taking the direct sum of the logarithmic remainders, we can write
\[
\Theta=\sum_{\act\in\Irr}\D\act\,P_\act+\sum_{i\le\ell}A_i\frac{\D w_i}{w_i}+\sum_{p>\ell}A_p\D w_p.
\]
The $P_\act$ and the $A_p$ commute pairwise and preserve each $L_e^{\bc}$. For $i\le\ell$, set $\chi_i(w,T)=\det(TI-A_i)$ on $V^*$. As in Section \ref{sec:growth}, we extend the coefficients of this polynomial holomorphically to $V$ by computing them on the locus where one of the lattices is locally free and then applying Hartogs' theorem. The polynomial $\chi_i^0(T)=\chi_i(w,T)|_{w_i=0}$ is constant along $D_{i,e}$ by Lemma \ref{lem:res}. Choose pairwise disjoint closed disks centered at the distinct roots $\lambda$ and shrink $V$ so that all eigenvalues lie in the interiors of these disks. Denote the corresponding Riesz projections by $P_{i,\lambda}$ and set
\[
N_i=A_i-\sum_\lambda\lambda P_{i,\lambda},\qquad \hat\tau_i=1-\log|w_i|^2.
\]
It remains to establish local freeness at the origin. On the circles bounding the discs, the resolvent is the polynomial in $A_i$ obtained by substituting $T=A_i$ in
\[
\frac{\chi_i(w,\zeta)-\chi_i(w,T)}{(\zeta-T)\chi_i(w,\zeta)}.
\]
Indeed, the Cayley--Hamilton identity extends to every lattice by torsion-freeness. Thus the $P_{i,\lambda}$ and $N_i$ preserve the lattices and commute with each other and with all the preceding endomorphisms. If $\beta$ is an eigenvalue in the disc about $\lambda$ and $m_\lambda$ is the multiplicity of $\lambda$ in $\chi_i^0$, we have
\[
|\beta-\lambda|^{m_\lambda}\le C|\chi_i^0(\beta)|=C|\chi_i^0(\beta)-\chi_i(w,\beta)|\le C'|w_i|.
\]
Here the other roots of $\chi_i^0$ stay a positive distance from the disc. In particular $|\beta-\lambda|\le C|w_i|^{1/r}$.

\emph{A bound for endomorphisms commuting with $\Theta$.} For a fixed $i\le\ell$, write $s=w_i$ and denote all remaining variables by $y$. Let $c_i(\act)$ be the sum of the terms of strictly negative degree in $s$ in the Laurent expansion of $\act$, whose coefficients are meromorphic in $y$. Remove from $D_{i,e}$ its intersections with the other components and the zeros of the leading coefficients of all nonzero polar parts of the form $c_i(\act)$ or $c_i(\act)-c_i(\act')$. Let $Z$ be the union, over all $i$, of these intersections and the zero sets on $D_{i,e}$ of the numerators obtained by clearing the monomial denominators in $y$ from the leading coefficients. Each of these numerators is a nonzero germ of a holomorphic function on $D_{i,e}$, so $Z$ is an analytic subset of codimension at least two in $V$.

Near any point of $D_{i,e}\setminus Z$, group together the direct summands with the same polar part $c_i(\act)=c$ and take $c$ as representative. The resulting set is good because the leading coefficients in question are all units and there is only one divisor here. On each group of summands, $\Theta-\D c\,I$ is a tame Higgs field in the sense of \cite[Def.~7.1.1]{Mochizuki2011}. Indeed, the characteristic polynomials of the logarithmic coefficients have holomorphic coefficients, and the coefficient of $\D s/s$ on the original summand indexed by $\act$ changes only by the addition of $s\partial_s(\act-c)I$, which vanishes on $s=0$. By Lemma \ref{lem:res}, its residue polynomial therefore remains constant. On the entire bundle, the new regular coefficient of $\D s/s$ is
\[
A'_i=A_i+\sum_{\act\in\Irr}s\partial_s\bigl(\act-c_i(\act)\bigr)P_\act.
\]
Each change is a scalar of order $O(s)$ on the corresponding summand. Consequently, after shrinking this neighborhood if necessary, the Riesz projections of $A'_i$ are still the $P_{i,\lambda}$, and in the cluster corresponding to $\lambda$ the distance from each eigenvalue to $\lambda$ remains $O(|s|^{1/r})$. This verifies \cite[\S7.2.1, Eq.~(93)]{Mochizuki2011}. Taking the original holomorphic structure (parameter zero) in \cite[Cor.~7.2.10]{Mochizuki2011}, we see that $h$ is acceptable near this point.

Let $T$ be a holomorphic endomorphism on $V^*$ commuting with $\Theta$ and preserving every $L_e^{\bc}$. We claim that $|T|_h$ is bounded on smaller polydiscs. In fact, restricting the computation of \eqref{eq:bochner} to a holomorphic disc with coordinate $t$ and writing $\Theta_t=\Theta(\partial_t)$ on the disc, we get
\[
\partial_t\partial_{\bar t}|T|_h^2=|\nabla'_tT|_h^2+|[\Theta_t^{\dagger_h},T]|_h^2,
\]
where $\nabla'$ is induced by $h$ on endomorphisms. Thus $|T|_h^2$ and $f=\log(1+|T|_h^2)$ are plurisubharmonic, the latter by Cauchy--Schwarz.

At the points of $D_{i,e}\setminus Z$, acceptability, flatness of the determinant and the identification of the growth lattices allow us to apply \cite[Prop.~21.3.3]{Mochizuki2011}. Indeed, $T$ preserves all the lattices and hence each of the filtrations on every lattice. Thus $|T|_h\le C_\varepsilon|s|^{-\varepsilon}$ for every $\varepsilon>0$, locally uniformly in $y$. For any fixed $\delta>0$, the function $f+\delta\log|s|$ tends to $-\infty$ as $s\to0$, as we see by choosing $2\varepsilon<\delta$. Apply the maximum principle on annuli in the normal direction with fixed outer radius, then let the inner radius tend to zero and finally let $\delta\to 0^+$. This gives a local upper bound for $f$, which therefore extends as a plurisubharmonic function across each $D_{i,e}\setminus Z$.

To complete the argument, take through each point of $Z$ a complex line that meets $Z$ only at that point within a small closed disk. The boundaries of all sufficiently small translates of this disk lie in a common compact subset of $V\setminus Z$. Among these parallel disks, those disjoint from $Z$ form a dense family, since the projection of $Z$ along this line onto a transverse hyperplane has measure zero. The maximum principle applied to these disks gives a common upper bound. By continuity, this bound holds throughout the intersection of a smaller neighborhood with $V^*$. This proves the assertion. In particular, the $P_\act,A_p,P_{i,\lambda}$ and the $N_i$ are all bounded with respect to $h$.

\emph{Estimates at turning points.} For $i\le\ell$ and each polar part $c$, set
\[
Q_{i,c}=\sum_{c_i(\act)=c}P_\act.
\]
We will show that after shrinking $V^*$, there exist $C,\delta,\epsilon>0$ such that
\begin{equation}\label{eq:turning}
\begin{aligned}
|Q_{i,c}-Q_{i,c}^{\dagger_h}|_h&\le C\exp(-\delta/|w_i|),\\
|P_{i,\lambda}-P_{i,\lambda}^{\dagger_h}|_h&\le C|w_i|^\epsilon,\qquad |N_i|_h\le C/\hat\tau_i.
\end{aligned}
\end{equation}
Fix $i$ and write again $w=(s,y)$ with $s=w_i$. We choose a product of circles $K=\{|y_j|=r_j\text{ for all }j\}$ such that $\{0\}\times K$ misses $Z$. To see this, consider the finitely many nonzero holomorphic germs in $y$ obtained by clearing denominators in the leading coefficients used above for this $i$. Choose positive numbers $b_j$ linearly independent over $\mathbb Q$ and set $r_j=t^{b_j}$. In each power series there is a unique term of least weight $\sum_jb_j\nu_j$ among the nonzero terms $a_\nu y^\nu$. On $K$ the remaining terms divided by that term tend uniformly to zero as $t\to 0^+$, by absolute convergence at a fixed small $t$. Thus small enough radii work for all the germs at once. When $n=1$ we just use the single point of the divisor.

Around each point of $\{0\}\times K$ use the single-divisor decomposition above. In \cite[\S2.1.3, Eq.~(11)]{Mochizuki2011}, for a single divisor, the last truncation is at order $-1$ and thus retains the entire polar part. Hence \cite[Cor.~7.2.2]{Mochizuki2011} gives the first estimate in \eqref{eq:turning}, which concerns $Q_{i,c}$ (if there is only one group, $Q_{i,c}=I$). From \cite[Cors.~7.2.5--7.2.6]{Mochizuki2011} we deduce the second estimate as well as
\[
\Bigl|A'_i-\sum_\lambda\lambda P_{i,\lambda}\Bigr|_h\le C/\hat\tau_i.
\]
Here we have multiplied the estimate for the coefficient of $\D s$ by $|s|$. Since the $P_\act$ are bounded with respect to $h$, we have $|A'_i-A_i|_h\le C|s|$, which also gives the estimate for $N_i$. These estimates hold on neighborhoods with $s=0$ removed. Taking a finite cover of $\{0\}\times K$, we can therefore choose common constants and a single radius $r_0>0$ such that all these estimates hold for $0<|s|<r_0$ and $y\in K$.

For any projection $Q=Q_{i,c}$ or $P_{i,\lambda}$, the Hilbert--Schmidt norm satisfies
\[
|Q-Q^{\dagger_h}|_h^2=2\bigl(|Q|_h^2-\rank Q\bigr),
\]
since $Q^2=Q$. By the preceding argument, the right-hand side and $|N_i|_h^2$ are bounded plurisubharmonic functions. Fix $s$ such that $0<|s|<r_0$. As functions of $y$, they extend as plurisubharmonic functions across the other coordinate divisors. Applying the maximum principle successively in each variable $y_j$, we see that each of these functions is bounded above on the entire polydisk by its supremum on $K$. This proves \eqref{eq:turning} for the chosen index $i$. We may choose different radii for different $i$ and then shrink the polydisk one last time.

\emph{Curvature estimate.} On $V^*$, consider the simultaneous decomposition with projections
\[
\Pi_b=P_\act\prod_{i\le\ell}P_{i,\lambda_i},\qquad b=(\act,\bl),
\]
omitting the zero summands. Set $E_b=\im\Pi_b$ and $h_0=\bigoplus_b h|_{E_b}$. Write $\langle x,y\rangle_h=\langle Gx,y\rangle_{h_0}$. We have $C^{-1}I\le G\le CI$, since $|x|_{h_0}^2=\sum_b|\Pi_bx|_h^2$, the projections are bounded, and $x=\sum_b\Pi_bx$. In the calculations below, $\|\cdot\|$ and $*$ denote the operator norm and the adjoint with respect to $h_0$, respectively.

Let $v$ be a unit vector for the product Poincar\'e metric. Then $|\D w_i(v)|\le C|w_i|\hat\tau_i$ for $i\le\ell$ and $|\D w_p(v)|\le C$ for $p>\ell$. On $E_b$, we have
\[
\Theta(v)|_{E_b}=a_b(v)I+R_b(v),\qquad
a_b(v)=\D\act(v)+\sum_{i\le\ell}\lambda_i\frac{\D w_i(v)}{w_i}.
\]
By \eqref{eq:turning} and the boundedness of the $A_p$ for $p>\ell$, the norm of the remainder $R_b(v)$ is bounded above by $C$ uniformly in $v$.

Consider $b=(\act,\bl)$ and $b'=(\act',\bl')$. Let $I_{bb'}$ be the set of indices $i$ for which $\act-\act'$ has a pole along the corresponding divisor, and set $J_{bb'}=\{i:\lambda_i\ne\lambda'_i\}$. Let $G_{bb'}:E_{b'}\to E_b$ denote the corresponding block of $G$. We claim that
\begin{equation}\label{eq:turning-gram}
\bigl(1+|a_b(v)-a_{b'}(v)|^2\bigr)\|G_{bb'}\|\le C.
\end{equation}
Indeed, if a projection $Q$ acts as the identity on $E_b$ and vanishes on $E_{b'}$, then for $x\in E_b$ and $y\in E_{b'}$ we have
\[
\langle x,G_{bb'}y\rangle_{h_0}=\langle x,y\rangle_h
=\langle x,(Q^{\dagger_h}-Q)y\rangle_h.
\]
For each $i\in I_{bb'}$ we may take $Q=Q_{i,c_i(\act)}$, and for each $j\in J_{bb'}$ we may take $Q=P_{j,\lambda_j}$. It thus follows from \eqref{eq:turning} that $\|G_{bb'}\|$ is bounded above by $C\exp(-\delta/|w_i|)$ for each such $i$ and also by $C|w_j|^\epsilon$ for each such $j$.

Write $\act-\act'=F\prod_{i\in I_{bb'}}w_i^{-m_i}$, where $F$ is holomorphic and may vanish. The estimates for $v$ give
\[
|\D(\act-\act')(v)|\le C\Bigl(1+\sum_{i\in I_{bb'}}\hat\tau_i\Bigr)\prod_{i\in I_{bb'}}|w_i|^{-m_i}.
\]
If $I_{bb'}$ is nonempty, the geometric mean of the exponential upper bounds for $\|G_{bb'}\|$ is
\[
C\exp\Bigl(-\frac{\delta}{|I_{bb'}|}\sum_{i\in I_{bb'}}|w_i|^{-1}\Bigr).
\]
Its product with the square of the preceding upper bound remains bounded. If $I_{bb'}$ is empty, the differential itself is bounded. In $a_b(v)-a_{b'}(v)$, the sum of the remaining terms is bounded in absolute value by $C\sum_{j\in J_{bb'}}\hat\tau_j$, and $\hat\tau_j^2\|G_{bb'}\|\le C\hat\tau_j^2|w_j|^\epsilon\le C$ for each such $j$. This proves \eqref{eq:turning-gram}.

Take another unit vector $v'$ and set $A=\Theta(v)$ and $B=\Theta(v')$. Since $B^{\dagger_h}=G^{-1}B^*G$, we have
\[
\begin{aligned}
G[A,B^{\dagger_h}]G^{-1}
&=[GAG^{-1},B^*]\\
&=[A,B^*]+[[G,A],B^*]G^{-1}-[G,A]G^{-1}[G,B^*]G^{-1}.
\end{aligned}
\]
The first term on the last line agrees with $[R_b(v),R_b(v')^*]$ on $E_b$. To estimate the other terms, set $d_{bb'}(v)=|a_b(v)-a_{b'}(v)|+2C$, where $C$ bounds the norms of all the remainders. Block matrix multiplication gives
\[
\begin{aligned}
\|[G,A]_{bb'}\|&\le d_{bb'}(v)\|G_{bb'}\|,\\
\|[[G,A],B^*]_{bb'}\|&\le d_{bb'}(v')d_{bb'}(v)\|G_{bb'}\|.
\end{aligned}
\]
The first inequality also holds for $[G,B^*]$, with $v'$ in place of $v$. By \eqref{eq:turning-gram} these estimates are uniform, since $2d_{bb'}(v)d_{bb'}(v')\le d_{bb'}(v)^2+d_{bb'}(v')^2$. Since $G$ and $G^{-1}$ are bounded, $|F_h(v,\bar v')|_h=|[A,B^{\dagger_h}]|_h\le C$.

Downstairs, $\pm\I F_{H'}\le C\gamma I$ follows from $\D w_i/w_i=\D z_i/(ez_i)$ together with the comparability of $1-\log|w_i|^2$ and $1-\log|z_i|^2$. Add $\ddc u\,I$ to $\I F_{H'}$; we arrive at $\pm\I F_H\le C'\gamma I$.

We can now apply the prolongation theorem to $H'$, since it is acceptable and its determinant is flat. By \cite[Th.~21.3.1]{Mochizuki2011} the growth lattices $\sP^{\bc}(H')=E^{\bc}$ form a filtered bundle. With increasing indices $-\bc$, \cite[Th.~21.3.2, Eqs.~(411)--(412)]{Mochizuki2011} gives \eqref{eq:log} in any splitting frame. The same estimate holds for $H$ since $\E^{\pm u}$ are locally bounded.
\end{proof}

\subsection{The Bogomolov--Gieseker inequality and pluriharmonic metrics}

\begin{theorem}[Parabolic Bogomolov--Gieseker inequality]\label{thm:bg}
Assume $n\ge2$ and $\partial\dbar\Omega=0$. For any $\mu_\omega$-semistable semi-good filtered Higgs sheaf $(E_*,\theta)$ on $(X,D)$, we have
\begin{equation}\label{eq:bg}
\mathfrak D_\omega(E_*)=\frac{1}{2r}\int_X\alpha^2\wedge\Omega-p\geq0.
\end{equation}
Whenever $(E_*,\theta)$ is polystable, any adapted solution of \eqref{eq:hym} obeys
\begin{equation}\label{eq:tfenergy}
\int_U\bigl(|\Psi_H^\perp|^2+2|B_H|^2\bigr)\D V_\omega\leq8\pi^2\mathfrak D_\omega(E_*)+2S_\omega(\theta).
\end{equation}
For every adapted solution $H$ of \eqref{eq:hym} we have $\mathfrak D_\omega(E_*)=S_\omega(\theta)=0$ if and only if $\Psi_H^\perp=0$ and $B_H=0$. When $\Psi_H^\perp=B_H=0$, $E_*$ is a filtered bundle.
\end{theorem}
\begin{proof}
For a polystable sheaf, subtracting \eqref{eq:trace-int} from \eqref{eq:hs-energy} gives \eqref{eq:tfenergy}. For a semistable sheaf, let $H$ be one of the approximate solutions constructed in the proof of Theorem \ref{thm:approx}. Since $\det H=k_E$, subtracting \eqref{eq:trace-int} from \eqref{eq:limsup} gives
\[
\int_U\bigl(|\Psi_H^\perp|^2+2|B_H|^2\bigr)\D V_\omega
\le8\pi^2\mathfrak D_\omega(E_*)+2S_\omega(\theta)+\int_U|\calK_H-\lambda_EI|^2\D V_\omega.
\]
After all, $\tr(\calK_H-\lambda_EI)=0$ and $r\lambda_E^2V=4\pi^2d^2/(rV)$. Sending $\sup_U|\calK_H-\lambda_EI|_H$ to zero then yields
\[
0\le8\pi^2\mathfrak D_\omega(E_*)+2S_\omega(\theta).
\]
Given any $t>0$, the $\theta$-invariant and $t\theta$-invariant subsheaves coincide, with the same induced flags and degrees. Replacing $\act$ by $t\act$ and $R_\act$ by $tR_\act$ in \eqref{eq:formal} shows that $(E_*,t\theta)$ remains semi-good and semistable. Notice from \eqref{eq:specnum} that $S_\omega(t\theta)=t^2S_\omega(\theta)$; one gets $0\le8\pi^2\mathfrak D_\omega(E_*)+2t^2S_\omega(\theta)$ for all $t>0$. Passing to the limit $t\to 0^+$ establishes \eqref{eq:bg}.

Assume next that $(E_*,\theta)$ is polystable and let $H$ be an adapted solution of \eqref{eq:hym}. When $\mathfrak D_\omega(E_*)=S_\omega(\theta)=0$, we immediately get $\Psi_H^\perp=B_H=0$ from \eqref{eq:tfenergy}.

For the converse, assume $\Psi_H^\perp=B_H=0$. Over $U'$, denote by $P_\nu$ the local holomorphic projection onto the joint generalized eigenspace associated with $\eta_\nu$, along the sum of the remaining generalized eigenspaces. One constructs $P_\nu$ by applying the Riesz formula to a linear combination of the coefficients of $\theta$ that separates the joint eigenvalues. Differentiating $P_\nu^2=P_\nu$ implies $P_\nu(\partial_HP_\nu)P_\nu=(I-P_\nu)(\partial_HP_\nu)(I-P_\nu)=0$. Since $\theta$ commutes with $P_\nu$, we have $\tr((\partial_HP_\nu)\wedge\theta)=0$. Differentiating $m_\nu\eta_\nu=\tr(P_\nu\theta)$ and using $\dbar\eta_\nu=0$ now gives $m_\nu\D\eta_\nu=\tr(P_\nu B_H)=0$. Hence $S_\omega(\theta)=0$ by \eqref{eq:specnum}.

By Lemma \ref{lem:det} and \eqref{eq:line}, $F_{\det H}=F_{k_E}$ extends smoothly to $X$. Lemma \ref{lem:proj} shows that $E_*$ is a filtered bundle. We can therefore apply Proposition \ref{prop:compare} directly on $X$ to the metric $H$, using \eqref{eq:log} and $\pm\I F_H\le C\gamma I$ from Lemma \ref{lem:proj}. Set $C=[\theta,\theta^{\dagger_H}]$. Since $\Psi_H^\perp=0$, we have $F_H=r^{-1}F_{k_E}I-C$. Both $\tr C$ and $\tr(C^2)$ vanish, the latter by the graded trace computation in the proof of \eqref{eq:trans}. Hence
\[
-8\pi^2p=\int_U\tr(F_H^2)\wedge\Omega=\frac1r\int_XF_{k_E}^2\wedge\Omega=-\frac{4\pi^2}{r}\int_X\alpha^2\wedge\Omega.
\]
Thus $p=(2r)^{-1}\int_X\alpha^2\wedge\Omega$, i.e., $\mathfrak D_\omega(E_*)=0$.
\end{proof}

\begin{corollary}\label{cor:flat}
Suppose that $n=1$, or that $n\ge2$ and $\partial\dbar\Omega=0$. A semi-good filtered Higgs sheaf admits an adapted pluriharmonic metric if and only if it is polystable and $d=0$, with $p=S_\omega(\theta)=0$ when $n\ge2$. In this case it is a semi-good filtered Higgs bundle, $\alpha=0$ in Bott--Chern cohomology, and every adapted solution of \eqref{eq:hym} is pluriharmonic.
\end{corollary}
\begin{proof}
Suppose that $(E_*,\theta)$ is polystable, that $d=0$, and that $p=S_\omega(\theta)=0$ if $n\ge2$. By Theorem \ref{thm:main}, there exists an adapted solution of \eqref{eq:hym}. If $n\ge2$, the right-hand side of \eqref{eq:hs-energy} vanishes, so $\Psi_H=B_H=0$ for every adapted solution $H$. On a curve, $B_H=0$ for reasons of bidegree, and \eqref{eq:hym} implies $\Psi_H=0$ (since $\La$ is injective on $(1,1)$-forms and $\lambda_E=0$).

Conversely, let $H$ be an adapted pluriharmonic metric. Since $F_{\det H}=\tr\Psi_H=0$, the sheaf $E_*$ is a filtered bundle in every dimension by Lemma \ref{lem:proj}. We first compute the degree and then verify that the metric satisfies \eqref{eq:hym} with the correct constant. Set $u=\log(\det H/k_E)$. Since the determinant metric is flat, we have $\Delta u=2\pi d/V$.

In a frame $(e_j)$ splitting the filtration, the estimate \eqref{eq:upper} gives $u\le C_\varepsilon+\varepsilon\sum_i\tau_i$ for every $\varepsilon>0$. We now seek a lower bound. Recall that a metric is said to be \emph{acceptable} if its Chern curvature is locally bounded with respect to the product Poincar\'e metric. Here $H$ is acceptable by Lemma \ref{lem:proj}, and since it is adapted, its prolongation is $E_*$. Let $G$ be the Gram matrix of the vectors $\prod_i|z_i|^{-a_{ij}}e_j$. Applying \cite[Ths.~21.3.1--21.3.2, Eqs.~(411)--(412)]{Mochizuki2011} with flat determinant and increasing weights $-a_{ij}$, we find $A,C>0$ such that
\[
C^{-1}\Bigl(1+\sum_i\tau_i\Bigr)^{-A}I\le G\le C\Bigl(1+\sum_i\tau_i\Bigr)^A I.
\]
From \eqref{eq:line} and $b_i(E)=\sum_j a_{ij}$, we have $u=\log\det G+O(1)$, so taking determinants gives $|u|\le C(1+\log W)$.

By Lemma \ref{lem:cut}, used first away from the crossings and then across them, $\Delta u=2\pi d/V$ holds in the sense of distributions on $X$. One then gets $2\pi d=\langle\Delta u,1\rangle=0$, since $\Delta^*1=0$. So $H$ satisfies \eqref{eq:hym} with $\lambda_E=0$. By Proposition \ref{prop:converse}, $(E_*,\theta)$ is polystable, and $\det H$ is a constant multiple of $k_E$ by Lemma \ref{lem:det}. In particular, $F_{k_E}=0$, so $\alpha=0$ by \eqref{eq:line}. Finally, if $n\ge2$, the equality case of Theorem \ref{thm:bg} gives $\mathfrak D_\omega(E_*)=S_\omega(\theta)=0$, and hence $p=0$.
\end{proof}

By Section \ref{sec:closure}, the harmonic bundle in Corollary \ref{cor:flat} is wild. It is good wild if $(E_*,\theta)$ is good, and in general becomes good wild after a modification which is an isomorphism over $X^\circ$ by \cite[Th.~2.19]{Mochizuki2021good}.

In the K\"ahler case the pairings defining $d$ and, for $n\ge2$, $p$ are the ordinary cohomological ones. When $[\omega]=c_1(L)$ for an ample line bundle, our slope is the algebraic slope divided by $(n-1)!$, and the corresponding factor for $p$ is $1/(n-2)!$ for $n\ge2$. With these conventions, Corollary \ref{cor:flat} and Proposition \ref{prop:unique} recover the existence and uniqueness results for Higgs bundles in \cite[Th.~1.4]{Mochizuki2006} and \cite[Prop.~2.22, Th.~2.23 and Cor.~2.24]{Mochizuki2021good}. For the local prolongation of tame harmonic bundles, see \cite[\S2.2.1, Ths.~8.58--8.59 and Cor.~8.89]{Mochizuki2007I} in the case $\lambda=0$. The growth sheaves, indexed by the increasing indices $\boldsymbol b=-\bc$, are locally free, the induced filtrations are compatible, and the Higgs field maps each lattice into its tensor product with $\Omega_X^1(\log D)$. For the corresponding result with the convention $\lambda\ne0$, see \cite[Rem.~1.2 and Prop.~2.53]{Mochizuki2009tameII}. In the good wild case, the local prolongation is given by \cite[Th.~2.20]{Mochizuki2021good}.

For instance, take $X=\mathbb P^2$ with homogeneous coordinates $[X_0:X_1:X_2]$, $D=\{X_2=0\}$ and the trivial line bundle with weight zero. For $\theta=\D(X_0/X_2)$ the constant metric is adapted and pluriharmonic. At $[0:1:0]$ the irregular value is $x/z$ in the coordinates $x=X_0/X_1$, $z=X_2/X_1$. After $z=w^e$ the leading coefficient of $x/w^e$ vanishes at the origin. Adding a holomorphic germ does not change this coefficient, and any other representative giving a logarithmic remainder differs by a holomorphic germ, since the differential of a function with a pole cannot be logarithmic. Thus even in rank one the conclusion of Corollary \ref{cor:flat} need not give a good filtered Higgs bundle on $(X,D)$.

\begin{example}[An eigenform that is not closed]\label{ex:spectral}
The following example shows that the condition $\partial\dbar\omega^{n-2}=0$, even together with the Gauduchon condition, does not suffice to eliminate $S_\omega(\theta)$ from the statement of Corollary \ref{cor:flat}. Consider the holomorphic maps on $\CC^3$ defined by
\[
(z_1,z_2,z_3)\longmapsto
(z_1+a,z_2+b,z_3+c+2\bar a z_1+(\bar b-2a)z_2),\qquad a,b,c\in\ZZ[\I].
\]
Denote these maps by $T_{a,b,c}$ and set $L_{a,b}(z_1,z_2)=2\bar a z_1+(\bar b-2a)z_2$. They form a group (since $L_{a,b}(a',b')\in\ZZ[\I]$) with composition given by $T_{a,b,c}T_{a',b',c'}=T_{a+a',b+b',c+c'+L_{a,b}(a',b')}$ and inversion by $T_{a,b,c}^{-1}=T_{-a,-b,-c+L_{a,b}(a,b)}$. This group acts freely and properly discontinuously. To check proper discontinuity, take any two compact sets: only finitely many pairs $(a,b)$ shift the projection of one so that it meets the other, and for each such pair there are only finitely many values of $c$. The quotient $X$ is also compact, as we can first move $z_1,z_2$ and then $z_3$ into closed fundamental squares. The smooth invariant $(1,0)$-coframe
\[
u=\D z_1,\qquad v=\D z_2,\qquad w=\D z_3-2\bar z_1\D z_1-(\bar z_2-2z_1)\D z_2
\]
satisfies $\D u=\D v=0$ and
\[
\partial w=\beta=2u\wedge v,\qquad\dbar w=\xi=2u\wedge\bar u+v\wedge\bar v.
\]
We take the Hermitian form $\omega=\I(u\wedge\bar u+v\wedge\bar v+w\wedge\bar w)$. Note that $\xi\wedge\bar\xi=\beta\wedge\bar\beta=4u\wedge v\wedge\bar u\wedge\bar v$, so we get
\[
\partial\dbar\omega=\I(\xi\wedge\bar\xi-\beta\wedge\bar\beta)=0.
\]
The structure equations also show that $\partial\dbar\omega^2$ is a constant multiple of $\omega^3$. Yet $\partial\dbar\omega^2$ integrates to zero by Stokes' theorem, so $\omega$ is Gauduchon.

Let $A=\CC/\ZZ[\I]$; the first two coordinates descend to a holomorphic submersion $(p_1,p_2):X\to A\times A$. Introduce $D_j=p_j^{-1}(0)$ ($j=1,2$). Their union $D=D_1\cup D_2$ is a simple normal crossings divisor. Endow $\sO_A([0])$, the degree-one line bundle of the origin, with a constant-curvature metric. Let $\sigma_j$ be the pullback of its canonical section by $p_j$. The fundamental square has unit area, and $\I\D z\wedge\D\bar z=2\D x\wedge\D y$. It follows that $p_1^*\sO_A([0])$ and $p_2^*\sO_A([0])$ carry curvatures $\pi u\wedge\bar u$ and $\pi v\wedge\bar v$, respectively. The one-form
\[
\eta=w-\frac1\pi\bigl(2\partial\log|\sigma_1|^2+\partial\log|\sigma_2|^2\bigr)
\]
is then holomorphic on $X\setminus D$. Indeed, $\dbar\partial\log|\sigma_1|^2=\pi u\wedge\bar u$ and $\dbar\partial\log|\sigma_2|^2=\pi v\wedge\bar v$ there, so $\dbar\eta=\xi-2u\wedge\bar u-v\wedge\bar v=0$. If $s_j$ is a local defining function of $D_j$, then $\eta+\pi^{-1}(2\D s_1/s_1+\D s_2/s_2)$ is smooth and hence holomorphic by continuity of its $\dbar$-derivative. Thus $\eta$ is logarithmic and $\D\eta=\beta\ne0$ on $X\setminus D$. The trivial line bundle with weights zero and $\theta=\eta$ is stable with $d=p=0$. The constant metric solves \eqref{eq:hym}, but $B_H=\D\eta$ for every metric $H$. In particular \eqref{eq:hs-energy} is an equality with positive left-hand side.
\end{example}

\begingroup
\renewcommand{\addcontentsline}[3]{}
\section*{Declaration of AI use}
The idea of constructing a model metric at the prescribed parabolic weights is due to the authors. The authors used GPT-6.3 Astra to work out details of the proof.
\endgroup

\bibliographystyle{amsalpha}
\bibliography{hol}
\end{document}